\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage[margin=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,longtable,array,enumitem,xcolor,indentfirst}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,hyperfootnotes=false]{hyperref}
\usepackage{listings,textcomp}
\usepackage{bookmark}
\numberwithin{equation}{section}

\renewcommand{\theHsection}{\arabic{part}.main.\arabic{section}}
\makeatletter
\let\ClusterContentsWrite\addtocontents
\newcommand{\ClusterMainContents}{%
  \begingroup
  \renewcommand{\l@part}[2]{\@dottedtocline{0}{0em}{2em}{##1}{##2}}%
  \tableofcontents
  \endgroup}
\let\ClusterBibliography\thebibliography
\newcommand{\ClusterPartContents}[1]{%
  \renewcommand{\thesection}{\arabic{section}}%
  \renewcommand{\theHsection}{\arabic{part}.main.\arabic{section}}%
  \setcounter{section}{0}%
  \setcounter{subsection}{0}%
  \setcounter{equation}{0}%
  \setcounter{tocdepth}{2}%
  \section*{Contents}%
  \@starttoc{#1}%
  \renewcommand{\addtocontents}[2]{%
    \def\ClusterContentsTarget{##1}\def\ClusterTocExtension{toc}%
    \ifx\ClusterContentsTarget\ClusterTocExtension
      \ClusterContentsWrite{#1}{##2}%
    \else
      \ClusterContentsWrite{##1}{##2}%
    \fi}%
  \renewcommand{\thebibliography}[1]{%
    \ClusterBibliography{##1}%
    \addcontentsline{toc}{section}{\refname}}%
  \renewcommand{\appendix}{%
    \setcounter{section}{0}%
    \setcounter{subsection}{0}%
    \renewcommand{\thesection}{\Alph{section}}%
    \renewcommand{\theHsection}{\arabic{part}.appendix.\Alph{section}}%
  }%
}
\makeatother

\theoremstyle{plain}
\newtheorem{ClusterOnetheorem}{Theorem}[section]
\newtheorem{ClusterOneproposition}[ClusterOnetheorem]{Proposition}
\newtheorem{ClusterOnelemma}[ClusterOnetheorem]{Lemma}
\newtheorem{ClusterOnecorollary}[ClusterOnetheorem]{Corollary}
\theoremstyle{definition}
\newtheorem{ClusterOnedefinition}[ClusterOnetheorem]{Definition}
\newtheorem{ClusterOneproblem}[ClusterOnetheorem]{Problem}
\theoremstyle{remark}
\newtheorem{ClusterOneremark}[ClusterOnetheorem]{Remark}
\newcommand{\ClusterOneC}{\mathbb C}
\newcommand{\ClusterOneZ}{\mathbb Z}
\newcommand{\ClusterOneQ}{\mathbb Q}
\newcommand{\ClusterOneU}{\mathcal U}
\newcommand{\ClusterOneA}{\mathcal A}
\newcommand{\ClusterOneR}{\mathcal R}
\newcommand{\ClusterOnecO}{\mathcal O}
\DeclareMathOperator{\ClusterOneGL}{GL}
\DeclareMathOperator{\ClusterOneMat}{Mat}
\DeclareMathOperator{\ClusterOneSpec}{Spec}
\DeclareMathOperator{\ClusterOneFrac}{Frac}
\DeclareMathOperator{\ClusterOneCl}{Cl}
\DeclareMathOperator{\ClusterOnePic}{Pic}
\DeclareMathOperator{\ClusterOnetr}{tr}
\DeclareMathOperator{\ClusterOnediag}{diag}
\DeclareMathOperator{\ClusterOnerank}{rank}
\DeclareMathOperator{\ClusterOnecodim}{codim}
\DeclareMathOperator{\ClusterOneAd}{Ad}
\DeclareMathOperator{\ClusterOnead}{ad}
\DeclareMathOperator{\ClusterOneHom}{Hom}
\DeclareMathOperator{\ClusterOneEnd}{End}
\DeclareMathOperator{\ClusterOneim}{im}
\theoremstyle{plain}
\newtheorem{ClusterTwotheorem}{Theorem}[section]
\newtheorem{ClusterTwoproposition}[ClusterTwotheorem]{Proposition}
\newtheorem{ClusterTwolemma}[ClusterTwotheorem]{Lemma}
\newtheorem{ClusterTwocorollary}[ClusterTwotheorem]{Corollary}
\theoremstyle{definition}
\newtheorem{ClusterTwodefinition}[ClusterTwotheorem]{Definition}
\newtheorem{ClusterTworemark}[ClusterTwotheorem]{Remark}
\newtheorem{ClusterTwoexample}[ClusterTwotheorem]{Example}
\newtheorem{ClusterTwoproblem}[ClusterTwotheorem]{Problem}
\newtheorem{ClusterTwoconjecture}[ClusterTwotheorem]{Conjecture}
\newcommand{\ClusterTwoZ}{\mathbb Z}
\newcommand{\ClusterTwoQ}{\mathbb Q}
\newcommand{\ClusterTwoC}{\mathbb C}
\newcommand{\ClusterTwoN}{\mathbb N}
\newcommand{\ClusterTwoA}{\mathbb A}
\newcommand{\ClusterTwoP}{\mathbb P}
\DeclareMathOperator{\ClusterTwoHom}{Hom}
\DeclareMathOperator{\ClusterTwoEnd}{End}
\DeclareMathOperator{\ClusterTwoExt}{Ext}
\DeclareMathOperator{\ClusterTwoSpec}{Spec}
\DeclareMathOperator{\ClusterTwodiag}{diag}
\DeclareMathOperator{\ClusterTwotr}{tr}
\DeclareMathOperator{\ClusterTworank}{rank}
\DeclareMathOperator{\ClusterTwosgn}{sgn}
\DeclareMathOperator{\ClusterTwoord}{ord}
\DeclareMathOperator{\ClusterTwogr}{gr}
\theoremstyle{plain}
\newtheorem{ClusterThreetheorem}{Theorem}[section]
\newtheorem{ClusterThreeproposition}[ClusterThreetheorem]{Proposition}
\newtheorem{ClusterThreelemma}[ClusterThreetheorem]{Lemma}
\newtheorem{ClusterThreecorollary}[ClusterThreetheorem]{Corollary}
\theoremstyle{definition}
\newtheorem{ClusterThreedefinition}[ClusterThreetheorem]{Definition}
\newtheorem{ClusterThreeexample}[ClusterThreetheorem]{Example}
\theoremstyle{remark}
\newtheorem{ClusterThreeremark}[ClusterThreetheorem]{Remark}
\newcommand{\ClusterThreeF}{\mathbb F}
\newcommand{\ClusterThreeZ}{\mathbb Z}
\newcommand{\ClusterThreeA}{\mathcal A}
\newcommand{\ClusterThreeU}{\mathcal U}
\DeclareMathOperator{\ClusterThreeGL}{GL}
\DeclareMathOperator{\ClusterThreeSL}{SL}
\DeclareMathOperator{\ClusterThreeSp}{Sp}
\DeclareMathOperator{\ClusterThreeSpec}{Spec}
\DeclareMathOperator{\ClusterThreeFrac}{Frac}
\DeclareMathOperator{\ClusterThreePf}{Pf}
\DeclareMathOperator{\ClusterThreeRes}{Res}
\DeclareMathOperator{\ClusterThreediag}{diag}
\newcommand{\ClusterThreepair}[2]{\langle #1,#2\rangle}
\newcommand{\ClusterThreeeps}{\varepsilon}
\newcommand{\ClusterThreetr}{\mathsf T}
\theoremstyle{plain}
\newtheorem{ClusterFourtheorem}{Theorem}[section]
\newtheorem{ClusterFourproposition}[ClusterFourtheorem]{Proposition}
\newtheorem{ClusterFourlemma}[ClusterFourtheorem]{Lemma}
\newtheorem{ClusterFourcorollary}[ClusterFourtheorem]{Corollary}
\theoremstyle{definition}
\newtheorem{ClusterFourdefinition}[ClusterFourtheorem]{Definition}
\newtheorem{ClusterFourproblem}[ClusterFourtheorem]{Problem}
\newtheorem{ClusterFourexample}[ClusterFourtheorem]{Example}
\theoremstyle{remark}
\newtheorem{ClusterFourremark}[ClusterFourtheorem]{Remark}
\DeclareMathOperator{\ClusterFourSpec}{Spec}
\DeclareMathOperator{\ClusterFourFrac}{Frac}
\DeclareMathOperator{\ClusterFourHom}{Hom}
\DeclareMathOperator{\ClusterFourSkew}{Skew}
\DeclareMathOperator{\ClusterFourGL}{GL}
\newcommand{\ClusterFourQ}{\mathbb Q}
\newcommand{\ClusterFourC}{\mathbb C}
\newcommand{\ClusterFourA}{\mathcal A}
\newcommand{\ClusterFourUp}{\mathcal U}
\newcommand{\ClusterFourun}{\mathscr U}
\newcommand{\ClusterFourTT}{\mathcal T}

\theoremstyle{plain}
\newtheorem*{acknowledgments}{Acknowledgments}

\title{New Cluster Phenomena and Cluster Structures (III)\\[.55em]
\large Matrix Spectral Fibers, Nodal Hom Spaces,\\
Finite Classical Quotients, and Type \texorpdfstring{II$_1$}{II1} Unprojections}
\author{Qiyue Tang}
\date{9 December 2026}
\hypersetup{
  pdftitle={New Cluster Phenomena and Cluster Structures (III)},
  pdfauthor={Qiyue Tang},
  pdfsubject={Matrix spectral fibers, nodal Hom spaces, finite classical quotients, and type II1 unprojections}
}

\begin{document}
\maketitle
\begin{abstract}
We construct cluster structures in four settings. For tuples of
invertible matrices, we identify the coordinate rings with generalized
upper cluster algebras and the coordinate rings of all spectral fibers
with the specialized upper Laurent intersections when the characteristic
polynomials have nonzero constant terms, including fibers with
repeated roots. For explicit bundles of adjacent ranks and equal degree
on a nodal genus-one curve in characteristic zero, we identify the
coordinate rings of their Hom spaces with upper cluster algebras and
their integral quantizations with quantum upper cluster algebras. The
ranks are \(n+1\) and \(n\), and the common degree \(N\) satisfies
\(n\ge2\), \(N\ge2n+1\), and \(\gcd(N,n(n+1))=1\).
We realize specified open quotients for finite symplectic groups as
Jacobi parameter spaces with type-\(A\) cluster structures, and give a
Weyl--Hankel realization for vector--covector quotients in general and
special linear type. For generic type II$_1$ unprojections in
characteristic zero, we construct ordinary cluster structures on norm
principal opens and give a finite cover by such opens above the complement
of the unprojection centre.
\end{abstract}
\begingroup
\renewcommand{\thefootnote}{}%
\endgroup
\ClusterMainContents

\medskip

\begin{acknowledgments}
I thank Mingze Li for suggesting
that I use AI to look for new cluster structures and cluster phenomena.
\end{acknowledgments}

\clearpage
\part{Upper cluster structures on matrix spectral fibers}
\begingroup
\let\theorem\ClusterOnetheorem
\let\endtheorem\endClusterOnetheorem
\let\proposition\ClusterOneproposition
\let\endproposition\endClusterOneproposition
\let\lemma\ClusterOnelemma
\let\endlemma\endClusterOnelemma
\let\corollary\ClusterOnecorollary
\let\endcorollary\endClusterOnecorollary
\let\definition\ClusterOnedefinition
\let\enddefinition\endClusterOnedefinition
\let\problem\ClusterOneproblem
\let\endproblem\endClusterOneproblem
\let\remark\ClusterOneremark
\let\endremark\endClusterOneremark
\let\C\ClusterOneC
\let\Z\ClusterOneZ
\let\Q\ClusterOneQ
\let\U\ClusterOneU
\let\A\ClusterOneA
\let\R\ClusterOneR
\let\cO\ClusterOnecO
\let\GL\ClusterOneGL
\let\Mat\ClusterOneMat
\let\Spec\ClusterOneSpec
\let\Frac\ClusterOneFrac
\let\Cl\ClusterOneCl
\let\Pic\ClusterOnePic
\let\tr\ClusterOnetr
\let\diag\ClusterOnediag
\let\rank\ClusterOnerank
\let\codim\ClusterOnecodim
\let\Ad\ClusterOneAd
\let\ad\ClusterOnead
\let\Hom\ClusterOneHom
\let\End\ClusterOneEnd
\let\im\ClusterOneim
\ClusterPartContents{cpart1}

\section{Introduction}\label{IIIp1:sec:introduction}

We construct a generalized cluster seed on a tuple of invertible matrices
whose internal partial-product trailing minors are mutable.  We prove that
its upper cluster algebra is the matrix coordinate ring and that the
corresponding equality holds on every fixed-characteristic-polynomial
fiber, including fibers with repeated roots.

Fix integers $n\geq3$ and $m\geq2$. Let $K_j$ be the matrix coordinate
on the $j$th factor of $(\GL_n)^m$, and put
\[
 V=(\GL_n)^m,\qquad R=\C[V],\qquad
 M_0=I_n,\qquad M_j=K_1\cdots K_j\quad(1\leq j\leq m).
\]
For integers $a\leq b$, write $[a,b]=\{a,a+1,\ldots,b\}$.
The trailing principal minors are
\[
 D_{j;i}=\det(M_j)_{[i,n],[i,n]}
 \qquad(1\leq j\leq m,\ 2\leq i\leq n).
\]
Write
\[
 \det(TI_n-K_j)=\sum_{s=0}^{n}(-1)^s e_s(K_j)T^{n-s},
 \qquad e_0(K_j)=1,\qquad \delta_j=e_n(K_j).
\]
The ground ring for the universal seed is
\begin{equation}\label{IIIp1:eq:intro-ground}
 A=\C\bigl[\delta_j^{\pm1},e_s(K_j),D_{m;i}
       \mid 1\leq j\leq m,\ 1\leq s<n,\ 2\leq i\leq n\bigr].
\end{equation}
In particular, the final trailing minors are polynomial frozen variables.
For monic polynomials $f_1,\ldots,f_m\in\C[T]$ of degree $n$ with
$f_j(0)\ne0$, let $X_f$ be the scheme-theoretic fiber defined by
\begin{equation}\label{IIIp1:eq:intro-fiber}
 \det(TI_n-K_j)=f_j(T)\qquad(1\leq j\leq m).
\end{equation}
These equations mean equality of every coefficient of the two polynomials.

An upper cluster algebra is the intersection of the Laurent polynomial
rings of its mutable clusters over the chosen ground ring.  After fixing
the characteristic coefficients, we use the same intersection for the
specialized mutation pattern.  This definition permits zero intermediate
coefficients in the exchange polynomials.  The exact Laurent charts proved
below make this specialization well defined at every $f$ in
\eqref{IIIp1:eq:intro-fiber}.

We call the seed functions other than the characteristic coefficients
the geometric functions. Their ordered tuple is the geometric frame.

\begin{theorem}[Main theorem]\label{IIIp1:thm:main}
For every $m\geq2$ and $n\geq3$, the functions in
Section~\ref{IIIp1:sec:seed} form an explicit generalized cluster seed
$\Sigma_{m,n}$ with the following properties.
\begin{enumerate}
\item Its geometric frame has $N=mn(n-1)$ functions and
$r=N-(n-1)$ mutable variables.  Every $D_{j;i}$ with $j<m$ is mutable;
the $n-1$ functions $D_{m;i}$ are frozen.  There are $m$ exchange directions
of degree $n$, one for each characteristic polynomial, and all other
directions have degree $1$.  The extended exchange matrix has rank $r$,
and every cluster variable is regular on $V$.
\item Over the ground ring \eqref{IIIp1:eq:intro-ground},
\[
 \mathcal U_A(\Sigma_{m,n})=R.
\]
\item For every $f$ in \eqref{IIIp1:eq:intro-fiber}, the upper Laurent
intersection of the coefficient-specialized pattern satisfies
\[
 \mathcal U_f=\C[X_f].
\]
It is already the intersection of the initial Laurent ring and the $r$
Laurent rings obtained by one mutation.  The functions $D_{m;i}$ remain
polynomial frozen variables in these rings.
\end{enumerate}
\end{theorem}

The seed construction is proved in Theorem~\ref{IIIp1:thm:seed}; the two ring
identifications are Theorems~\ref{IIIp1:thm:universal} and~\ref{IIIp1:thm:fibers}.
The scheme $X_f$ contains every Jordan form with the prescribed
characteristic polynomials.  Different factors may have common
eigenvalues, and each individual polynomial may have roots of any
multiplicity.

\subsection{Background}

Fomin and Zelevinsky introduced cluster algebras in their study of total
positivity and canonical bases~\cite{IIIp1:FZ02}.  Their mutation rule produces
distinguished generators from overlapping transcendence bases.
Berenstein, Fomin and Zelevinsky then introduced upper cluster algebras
and finite upper bounds, and identified the coordinate rings of double
Bruhat cells with upper cluster algebras~\cite{IIIp1:BFZ05}.  In this approach,
a coordinate-ring presentation requires both explicit exchange relations
and control of functions along the divisors omitted by the Laurent
charts.  Compatible Poisson brackets provide a way to determine exchange
matrices from log-canonical coordinates; this viewpoint was developed by
Gekhtman, Shapiro and Vainshtein~\cite{IIIp1:GSV03}.

Chekhov and Shapiro introduced polynomial exchange relations in connection
with Teichm\"uller spaces with orbifold points~\cite{IIIp1:CS14}.
Gekhtman, Shapiro and Vainshtein constructed generalized cluster
structures on the Drinfeld double of $\GL_n$ and on the Poisson dual
matrix space~\cite{IIIp1:GSV18}.  Their single-matrix coordinates consist of
minors and Krylov determinants, and their exceptional exchange relation
contains the characteristic coefficients of the matrix.  Theorem~3.8 and
Remark~3.9(1) of~\cite{IIIp1:GSV18} give the single-matrix structure and its
extension to the whole matrix space with polynomial trailing frozen
minors.  These are the single-block inputs used here.  The same paper
fixes the characteristic coefficients on the intersection of a generic
conjugacy orbit in $\mathrm{SL}_n$ with its Gauss domain.
Remark~3.9(2) attributes the suggestion of this orbit construction to
D.~Gaiotto, communicated by A.~Braverman.  The fiber statement in
Theorem~\ref{IIIp1:thm:main} includes
the singular characteristic fibers and their entire codimension-one
boundary.

The subsequent staircase construction of Gekhtman, Shapiro and
Vainshtein~\cite{IIIp1:GSVStaircase} produces generalized exchanges from
determinant identities.  Its examples include a regular complete
structure on $\GL_6$ with two degree-$2$ directions
\cite[Proposition~6.1]{IIIp1:GSVStaircase}.
Their work on the Drinfeld double and periodic band matrices establishes
further compatibility and completeness results~\cite{IIIp1:GSVBand}.
Voloshyn constructed families of generalized structures on the Drinfeld
double associated with Belavin--Drinfeld data~\cite{IIIp1:Voloshyn23}, and
Gekhtman and Voloshyn developed corresponding structures for Poisson
duals~\cite{IIIp1:GV25}.

Gluing along frozen data also has a long history.
Fock and Goncharov introduced amalgamation of cluster varieties and
its use in Poisson--Lie groups~\cite[Section~2.2]{IIIp1:FG06}.
Goncharov and Shen developed compatible gluing constructions for the
cluster Poisson and cluster $K_2$ spaces associated with local systems
\cite[Sections~20.1.4--20.1.7]{IIIp1:GS19}.
Shen related coordinate rings of dual Poisson--Lie groups to cluster
Poisson algebras with Weyl group actions~\cite{IIIp1:Shen20}.
For double Bott--Samelson spaces, Mizuno proved that certain endpoint
strata are cluster localizations and that their product decompositions
are quasi-cluster isomorphisms~\cite[Theorem~1.1]{IIIp1:Mizuno26}.
These constructions supply geometric models for the interaction between
gluing, freezing, and product charts.

Birational transfer results provide a closer algebraic comparison.
Voloshyn's marked quasi-isomorphisms compare seeds with different mutable
ranks~\cite{IIIp1:Voloshyn25}.  His Proposition~4.9 transfers the inclusion of
the coordinate ring in the upper cluster algebra once the Laurent rings
of the marked one-step mutations contain that coordinate ring;
Remark~4.12 extends the framework to generalized structures.
In the present construction, Gauss decomposition gives this type of
monomial correspondence after the internal $D_{j;i}$ are inverted.
The required Laurent inclusions at their mutation directions are
proved by an extension argument along divisors in the universal family.

Gekhtman, Shapiro and Vainshtein's regular-pullback construction treats
the denominators introduced by dominant rational maps and formulates
conditions for recovering the full upper cluster algebra~\cite{IIIp1:GSV26b}.
Their construction on $\GL_n$ associated with two Cremmer--Gervais
data~\cite{IIIp1:GSV26a} gives a direct precedent for joining such pullbacks:
Section~2.7 identifies common frozen vertices, unfreezes a shared vertex,
and supplies its determinant exchange.  Proposition~2.16 verifies that
exchange, and Theorem~2.17 proves regularity and completeness.
The present seed applies these ideas to an arbitrary number of spectral
blocks, makes all internal partial-product trailing minors mutable, and
retains the final trailing divisors in the coordinate ring.  Its
additional fiber theorem identifies the specialized upper intersection
on each complete characteristic fiber.

The geometry of characteristic fibers is part of the classical theory
of the adjoint quotient, developed by Kostant~\cite{IIIp1:Kostant63}.
Picard groups of homogeneous spaces are described by stabilizer
characters in Popov's work~\cite{IIIp1:Popov74}.
The connection between divisor class groups and exchange factors has
also been studied within cluster theory: Garcia Elsener, Lampe and
Smertnig used localization to compute class groups of acyclic cluster
algebras~\cite{IIIp1:GELS19}, and Pompili obtained a factor-count formula for
upper cluster algebras satisfying the starfish condition
\cite[Theorem~4.8]{IIIp1:Pompili26}.
Our proof uses the unit--divisor localization sequence on the
characteristic fiber itself.  The explicit computation records the
root multiplicities, including the torsion they produce.

\subsection{The coupling and the fiber argument}

The coordinate functions in Section~\ref{IIIp1:sec:seed} are Krylov
determinants $\Psi_{j;k\ell}$ and mixed minors $Z_{j;ab}$ of consecutive
partial products, together with the $D_{j;i}$.  At each internal trailing
minor, write $E_{j;i}$ for its mutant.  The exchange is
\begin{equation}\label{IIIp1:eq:intro-seam}
 D_{j;i}E_{j;i}
 =Z_{j;i,i+1}Z_{j+1;i-1,n}
  +Z_{j;i-1,i}Z_{j+1;i,n},
 \qquad j<m,\quad 2\leq i\leq n,
\end{equation}
with the boundary conventions given there.  Thus $\Sigma_{m,n}$ has
$(m-1)(n-1)$ mutation directions that couple adjacent blocks.
Inverting the internal trailing minors gives a Gauss chart in which the
remaining exchanges are monomial transforms of independent GSV blocks.
The functions $E_{j;i}$ provide the additional charts along the internal
trailing divisors.  A regular Poisson bracket makes the geometric frame
log-canonical with a nonsingular coefficient matrix.  At the generic
point of a seam divisor, this nondegeneracy and the independence of the
characteristic-coefficient differentials imply that the neighboring chart
dominates its exchange hypersurface.  Divisorial valuations then give the Laurent
inclusion needed for the universal equality.

For the fibers, we first prove exact coordinate-ring identities for the
universal Laurent charts and then specialize these identities.  Each
$X_f$ is normal and has a dense orbit of tuples of cyclic matrices under
componentwise conjugation; its complement has codimension at least two.
If the distinct roots of $f_j$ have
multiplicities $\mu_{j1},\ldots,\mu_{jd_j}$, the stabilizer-character
calculation gives
\begin{equation}\label{IIIp1:eq:intro-classgroup}
 \Cl(X_f)\cong
 \bigoplus_{j=1}^{m}
 \frac{\mathbb Z^{d_j}}{\mathbb Z(\mu_{j1},\ldots,\mu_{jd_j})}.
\end{equation}
The unit--divisor sequence therefore determines the number of prime
divisors outside the initial Laurent chart.  The ordinary exchange
directions and the distinct linear factors of the $m$ spectral exchanges
exhibit that many divisors in the one-step neighboring charts.  They
account for the entire codimension-one boundary.  Normality yields the
fiber equality, while the multiplicities in
\eqref{IIIp1:eq:intro-classgroup} agree with the vanishing orders of the
spectral exchange factors.

\section{Generalized seeds and upper rings}\label{IIIp1:sec:preliminaries}

We use the column convention for exchange matrices. Thus a seed with
\(r\) mutable variables and \(s\) frozen variables has an integer matrix
\(\widetilde B=(b_{ik})\) of size \((r+s)\times r\). Its leading
\(r\times r\) submatrix is skew-symmetrizable. The extended variables
\(x_1,\ldots,x_{r+s}\) are algebraically independent. For each mutable
label \(k\), choose a positive integer \(d_k\) dividing every mutable
entry \(b_{ik}\), \(i\le r\), and a string of frozen monomials
\(p_{k,0},\ldots,p_{k,d_k}\) with \(p_{k,0}=p_{k,d_k}=1\).
In this paper the nonconstant string entries are isolated frozen
variables: their rows of \(\widetilde B\) vanish.

Write \([a]_+=\max(a,0)\). Mutation at \(k\) replaces \(x_k\) by
\(x'_k\), where
\begin{equation}\label{IIIp1:eq:exchange-rule}
 x_kx'_k=
 \sum_{a=0}^{d_k}p_{k,a}
 \prod_{i=1}^{r}x_i^{\{a[b_{ik}]_++(d_k-a)[-b_{ik}]_+\}/d_k}
 \prod_{i=r+1}^{r+s}
 x_i^{\lfloor a[b_{ik}]_+/d_k\rfloor+
       \lfloor(d_k-a)[-b_{ik}]_+/d_k\rfloor}.
\end{equation}
The other variables remain fixed. The matrix changes by
\begin{equation}\label{IIIp1:eq:matrix-mutation}
 b'_{ij}=\begin{cases}
 -b_{ij},&i=k\text{ or }j=k,\\
 b_{ij}+[b_{ik}]_+[b_{kj}]_+-[-b_{ik}]_+[-b_{kj}]_+,&\text{otherwise},
 \end{cases}
\end{equation}
and the \(k\)-th string is reversed; all other strings are unchanged.
These are the generalized geometric mutation rules of
\cite[Section~2.1]{IIIp1:GSV18}, with their matrices transposed. A direction
with \(d_k=1\) has a binomial exchange. The exchange polynomial is the
right-hand side of \eqref{IIIp1:eq:exchange-rule}.

Let \(A\) be the polynomial ring in the frozen variables with a specified
subset of them inverted. For a cluster \(\boldsymbol x_t\), put
\[
 L_t=A[x_{t,1}^{\pm1},\ldots,x_{t,r}^{\pm1}],\qquad
 \U_A=\bigcap_t L_t\subset\Frac(A)(x_1,\ldots,x_r).
\]
The intersection ranges over every finite mutation word. The upper bound
at the initial seed is
\[
 \mathcal B_0=L_0\cap\bigcap_{k=1}^{r}L_k,
\]
where \(L_k\) is the ring of its neighbor at \(k\). A regular generalized
cluster structure on an affine variety means that every cluster variable
is a regular function. We call the structure complete over \(A\) when
its upper ring is the coordinate ring of the variety.

\begin{theorem}[Upper-bound and Laurent theorems]\label{IIIp1:thm:gsv-input}
Suppose \(\widetilde B\) has rank \(r\). For each string with
\(d_k>1\), form the \((d_k-1)\)-row matrix whose rows are the exponents
of the isolated frozen variables in \(p_{k,1},\ldots,p_{k,d_k-1}\).
If each such matrix has rank \(d_k-1\), then
\(\mathcal B_0=\U_A\). Every cluster variable belongs to every \(L_t\).
The assertion allows any ground ring between the polynomial and Laurent
polynomial rings in the frozen variables.
\end{theorem}

The upper-bound assertion is \cite[Theorem~3.11 and Section~4]{IIIp1:GSV18}.
The Laurent assertion is the generalized Laurent phenomenon in the same
conventions; see \cite[Section~2.1]{IIIp1:GSV18} and \cite{IIIp1:CS14}. We apply the
theorem only before fixing the characteristic coefficients. After fixing
them, some entries of a coefficient string may be zero. We use the
specialized rational mutation formulas and define their upper ring by
the displayed Laurent intersection. The exact localizations in
Proposition~\ref{IIIp1:prop:exact-charts} and Lemma~\ref{IIIp1:lem:fiber-charts}
ensure that every such chart is defined and every specialized cluster
variable is nonzero.

All rings and schemes below are over \(\C\). For a normal affine domain
\(T\), a prime divisor means a height-one prime of \(T\); its normalized
valuation is denoted by \(v_D\). We use
\(T=\bigcap_{\operatorname{ht}\mathfrak p=1}T_{\mathfrak p}\) inside
\(\Frac(T)\). The divisor class group \(\Cl(T)\) is the group of Weil
divisors modulo principal divisors. On a smooth variety this is its
Picard group \(\Pic\), the group of line bundles under tensor product.

\section{The coupled seed}\label{IIIp1:sec:seed}

Fix integers $n\geq3$ and $m\geq2$. Put
\[
 V=(\GL_n)^m,\qquad R=\C[V],\qquad
 M_0=I,\quad M_j=K_1\cdots K_j,\quad H_j=M_jM_{j-1}^{-1}.
\]
Here $K_j$ is the matrix coordinate on the $j$th factor. Write
\begin{align*}
 \det(tI-K_j)&=\sum_{a=0}^n(-1)^ae_a(K_j)t^{n-a},\\
 \delta_j&=e_n(K_j),\qquad c_{j;a}=(-1)^{(n-1)a}e_a(K_j)
 \quad(1\leq a<n).
\end{align*}
Thus the spectral coefficient ring and the ground ring are
\begin{equation}\label{IIIp1:eq:ground-rings}
 B=\C[\delta_j^{\pm1},c_{j;a}:1\leq j\leq m, 1\leq a<n],
 \qquad A=B[D_{m;2},\ldots,D_{m;n}].
\end{equation}
The functions $D_{j;a}$ are defined below. All rings in the paper are
subrings of $\Frac(R)$ until a spectral fiber is specified.

\subsection{Determinantal coordinates}

For an $n\times n$ matrix $U$, set
\[
 \Delta_a(U)=\det U_{[a,n],[a,n]},\qquad \Delta_{n+1}(U)=1,
\]
\[
 h_{ab}(U)=\det U_{[a,a+n-b],[b,n]}\quad(1\leq a\leq b\leq n).
\]
An interval of row or column indices is taken in increasing order.
Empty blocks are omitted and the determinant of the empty matrix is $1$.
Let $e_1,\ldots,e_n$ be the standard columns. For $k,l\geq1$ with
$k+l\leq n$, define the square matrix
\[
 \Phi_{kl}(U)=
 [e_{n-k+1},\ldots,e_n,
 Ue_{n-l+1},\ldots,Ue_n,
 U^2e_n,\ldots,U^{n-k-l+1}e_n]
\]
and put $\psi_{kl}(U)=s_{kl}\det\Phi_{kl}(U)$, where
\begin{equation}\label{IIIp1:eq:psi-signs}
 s_{kl}=\begin{cases}
 (-1)^{k(l+1)},&n\text{ even},\\
 (-1)^{(n-1)/2+k(k-1)/2+l(l-1)/2},&n\text{ odd}.
 \end{cases}
\end{equation}
The last block of $\Phi_{kl}$ is empty when $k+l=n$.

For $1\leq a\leq b\leq n+1$ and invertible matrices $P,Q$, define
\begin{equation}\label{IIIp1:eq:mixed-minor}
 Z_{ab}(P,Q)=(-1)^{(n-a)(b-a)}
 \det\begin{bmatrix}
 Q_{[b,n],[a,n]}\\ P_{[n-b+a+1,n],[a,n]}
 \end{bmatrix}.
\end{equation}
Its boundary values are
\begin{equation}\label{IIIp1:eq:Z-boundary}
 Z_{aa}(P,Q)=\Delta_a(Q),\qquad
 Z_{a,n+1}(P,Q)=\Delta_a(P).
\end{equation}
Our geometric coordinates are
\begin{align}
 \Psi_{j;kl}&=\det(M_{j-1})\psi_{kl}(H_j^t)
       &&(k,l\geq1, k+l\leq n),\label{IIIp1:eq:Psi}\\
 Z_{j;ab}&=Z_{ab}(M_{j-1},M_j)
       &&(2\leq a<b\leq n),\label{IIIp1:eq:Z}\\
 D_{j;a}&=\Delta_a(M_j)&& (2\leq a\leq n).\label{IIIp1:eq:D}
\end{align}
All these functions belong to $R$. There are $(n-1)^2$ functions of the
first two types in each block and $n-1$ of the third type. We order each
block by listing the $\Psi$ lexicographically, then the strict $Z$
lexicographically, then $D_{j;2},\ldots,D_{j;n}$. The total number of
geometric coordinates is
\[
 N=mn(n-1).
\]
All $\Psi$, all strict $Z$, and all $D_{j;a}$ with $j<m$ are mutable.
Only $D_{m;2},\ldots,D_{m;n}$ are geometric frozen variables. Thus the
mutable rank is $r=N-(n-1)$.

We use \eqref{IIIp1:eq:mixed-minor} for boundary labels even when they are not
listed in \eqref{IIIp1:eq:Z}. In particular,
\begin{equation}\label{IIIp1:eq:Z-Psi-boundary}
 Z_{j;1,b}=\Psi_{j;b-1,n-b+1}\quad(2\leq b\leq n).
\end{equation}
To check the sign, right multiplication by $M_{j-1}^{-1}$ reduces the
mixed determinant to a lower left minor of $H_j$, with the factor
$\det M_{j-1}$. Put $k=b-1$ and $l=n-b+1$. Expanding the first $k$ unit
columns of $\Phi_{kl}$ contributes $(-1)^{kl}$. If $n$ is even,
$k(l+1)+kl\equiv k\pmod2$, which is the exponent
$(n-1)(b-1)$ in \eqref{IIIp1:eq:mixed-minor}. If $n$ is odd, the total exponent
\[
 (n-1)/2+k(k-1)/2+l(l-1)/2+kl=(n^2-1)/2
\]
is even, as is $(n-1)(b-1)$. This proves \eqref{IIIp1:eq:Z-Psi-boundary}.

\subsection{Gauss coordinates}

The single matrix geometric frame is
\begin{equation}\label{IIIp1:eq:single-frame}
 \psi_{kl}(J^t),\quad
 z_{ab}(J):=(-1)^{(n-a)(b-a)}h_{ab}(J^t)\ (2\leq a<b\leq n),
 \quad d_a(J):=\Delta_a(J)\ (2\leq a\leq n).
\end{equation}
Its ordering is the one just specified. These are the transposed
coordinates of \cite[Section~3.4]{IIIp1:GSV18}. We use the following precise
parts of that result: the frame together with the $n$ characteristic
coefficients is algebraically independent; its mutable part is all the
$\psi$ and strict $z$; its only degree greater than one is $n$ at
$\psi_{11}$; its full generalized pattern is regular on $\Mat_n$; and
its upper algebra equals $\C[\Mat_n]$ when every tail $d_a$ and every
noninvertible characteristic coefficient is retained in the polynomial
ground ring. The last assertion is
\cite[Remark~3.9(1)]{IIIp1:GSV18}, including the matrix entry restoration in
Section~7.3.2. In particular, if $x^{(0)}$ is its mutable tuple and
$c^{(0)}$ its spectral tuple, then
\begin{equation}\label{IIIp1:eq:single-exact-chart}
 \C[\Mat_n][(x^{(0)})^{-1}]
 =\C[c^{(0)},d_2,\ldots,d_n,(x^{(0)})^{\pm1}].
\end{equation}
Here and below localization at a tuple means localization at its product.

\begin{proposition}\label{IIIp1:prop:gauss}
Let $S_{\mathrm{int}}=\prod_{j<m}\prod_{a=2}^nD_{j;a}$. On
$V[S_{\mathrm{int}}^{-1}]$, write
$M_{j-1}=R_{j-1}T_{j-1}$, with $R_{j-1}$ upper triangular and
$T_{j-1}$ lower unitriangular, and set
\[
 J_j=T_{j-1}K_jT_{j-1}^{-1},\qquad R_0=T_0=I.
\]
This is a regular isomorphism onto the product in which the tails of
$J_1,\ldots,J_{m-1}$ are invertible and $J_m\in\GL_n$ is unrestricted.
It preserves the characteristic polynomial of each factor. Moreover,
\begin{equation}\label{IIIp1:eq:prefix-tail}
 D_{j;a}=\prod_{s\leq j}d_a(J_s).
\end{equation}
The coordinates \eqref{IIIp1:eq:Psi}--\eqref{IIIp1:eq:D} and the spectral coefficients
are algebraically independent. If $x$ is their mutable tuple, then
\begin{equation}\label{IIIp1:eq:initial-exact-chart}
 R[x^{-1}]=A[x^{\pm1}].
\end{equation}
\end{proposition}

\begin{proof}
An invertible matrix has an upper--lower Gauss decomposition precisely
when all its proper trailing principal minors are nonzero. The entries
of both factors are regular after those minors are inverted; elimination
from the bottom right proves this assertion recursively. Suppose that
$J_j=\widehat R_j\widehat T_j$ is such a decomposition for $j<m$. From
$M_j=R_{j-1}J_jT_{j-1}$ one gets
\[
 R_j=R_{j-1}\widehat R_j,
 \qquad T_j=\widehat T_jT_{j-1},
 \qquad K_j=T_{j-1}^{-1}J_jT_{j-1}.
\]
These formulas give the inverse recursively. A trailing principal minor
of an upper matrix times a lower unitriangular matrix is the product of
the corresponding diagonal entries of the upper matrix. Consequently
\eqref{IIIp1:eq:prefix-tail} holds for $j<m$. It also holds for $j=m$: multiplication
on the left by the upper $R_{m-1}$ and on the right by the lower
unitriangular $T_{m-1}$ preserves the trailing block up to its upper
diagonal factor.

For an interval $I$, set $\boldsymbol{1}_I=\sum_{a\in I}e_a$ and $\boldsymbol{1}=\sum_{a=1}^ne_a$.
For a weight $w\in\Z^n$ write
$\chi_w(R)=\prod_sR_{ss}^{w_s}$. The diagonal conjugation weights of
the single matrix coordinates are
\begin{align}
 w(\psi_{kl})&=-\boldsymbol1+\boldsymbol1_{[n-k+1,n]}
      +\boldsymbol1_{[n-l+1,n]}+(n-k-l)e_n,\label{IIIp1:eq:psi-weight}\\
 w(z_{ab})&=-\boldsymbol1_{[a,a+n-b]}+\boldsymbol1_{[b,n]}.
 \label{IIIp1:eq:z-weight}
\end{align}
The $\psi(J^t)$ are invariant under upper unitriangular conjugation of
$J$, by the column operations in their defining determinants. Since
$H_j=R_{j-1}J_jR_{j-1}^{-1}$, this gives
\begin{equation}\label{IIIp1:eq:Psi-gauss}
 \Psi_{j;kl}=\det(M_{j-1})
       \chi_{w(\psi_{kl})}(R_{j-1})\psi_{kl}(J_j^t).
\end{equation}
For the mixed minor, multiply its stacked rows on the right by
$T_{j-1}^{-1}$. A lower unitriangular right factor preserves every
trailing column determinant. The rows from $M_{j-1}$ become rows of
$R_{j-1}$. Expansion along those upper triangular tail rows gives
\begin{equation}\label{IIIp1:eq:Z-gauss}
 Z_{j;ab}=D_{j-1;a}\chi_{w(z_{ab})}(R_{j-1})z_{ab}(J_j).
\end{equation}
Indeed, before the sign is inserted the scalar multiplier is
$D_{j-1;b}D_{j-1;n-b+a+1}$, which equals
$D_{j-1;a}\chi_{w(z_{ab})}(R_{j-1})$.

Set $D_{j-1;1}=\det M_{j-1}$ and $D_{j-1;n+1}=1$ for this calculation.
Since $R_{j-1;ss}=D_{j-1;s}/D_{j-1;s+1}$, the multiplier in
\eqref{IIIp1:eq:Psi-gauss} is
\[
 \prod_{a=2}^nD_{j-1;a}^{w_a-w_{a-1}}.
\]
Here $w_1=-1$ cancels the determinant prefix. For \eqref{IIIp1:eq:Z-gauss},
$w_1=0$, and its multiplier is
\[
 \prod_{a=2}^nD_{j-1;a}^{w_a-w_{a-1}+\delta_{a,a_0}}
 \quad\text{for the row }z_{a_0b}.
\]
Thus the transformation is integral monomial in geometric coordinates
and fixes all spectral coordinates.

For later use, let $L$ be the matrix with columns indexed by $a=2,\ldots,n$
and rows by the nontail coordinates of \eqref{IIIp1:eq:single-frame}, defined by
\begin{equation}\label{IIIp1:eq:L-definition}
 L_{\psi_{kl},a}=w(\psi_{kl})_a-w(\psi_{kl})_{a-1},
 \qquad L_{z_{bc},a}=w(z_{bc})_a-w(z_{bc})_{a-1}+\delta_{ab}.
\end{equation}
In formal logarithmic differentials the inverse transformation is
\begin{equation}\label{IIIp1:eq:monomial-inverse}
 \mathbf u_j=\mathbf U_j-L\mathbf D_{j-1},\qquad
 \mathbf d_j=\mathbf D_j-\mathbf D_{j-1},\qquad \mathbf D_0=0,
\end{equation}
where $\mathbf u_j,\mathbf d_j$ are the vectors of formal logarithmic
differentials of the old nontail and tail coordinates, and
$\mathbf U_j,\mathbf D_j$ are their new counterparts.
This is a unimodular transformation. Applying
\eqref{IIIp1:eq:single-exact-chart} to every factor and then
\eqref{IIIp1:eq:monomial-inverse} proves algebraic independence and
\eqref{IIIp1:eq:initial-exact-chart}. In this argument the internal tails are
units, whereas every final $d_a(J_m)=D_{m;a}/D_{m-1;a}$ remains a
polynomial variable times an internal unit.
\end{proof}

\subsection{Prime initial coordinates}

\begin{lemma}\label{IIIp1:lem:initial-primes}
Every initial geometric coordinate and every \(c_{j;a}\) is prime in
\(R\). Distinct such coordinates are not associated. 
\end{lemma}
\begin{proof}
The ring \(R\) is the localization of a polynomial ring in matrix
entries at the full determinants. It is a unique factorization domain,
and
\begin{equation}\label{IIIp1:eq:universal-units}
 R^\times=\C^\times\delta_1^{\Z}\cdots\delta_m^{\Z}.
\end{equation}
Indeed, the full determinants are distinct irreducible polynomials,
so localization introduces precisely their integral powers as units.

The changes from \((K_1,\ldots,K_m)\) to the prefix matrices
\((M_1,\ldots,M_m)\), and to the conjugate matrices
\((H_1,\ldots,H_m)\), are algebraic automorphisms of \(V\).
For the latter, reconstruct recursively
\(M_j=H_jM_{j-1}\) and
\(K_j=M_{j-1}^{-1}H_jM_{j-1}\). Each \(D_{j;i}\) is a proper
generic minor in prefix coordinates. For \(j>1\), each strict
\(Z_{j;ab}\) is a proper generic determinant in independent rows of
\(M_{j-1}\) and \(M_j\); for \(j=1\), expansion along the identity
rows reduces it to a proper minor of \(K_1\). Generic determinants
are irreducible: the locus of singular square matrices is the
irreducible closure of products of a matrix with one fewer column and
a matrix with one fewer row, and has codimension one. Their degrees
and row supports show that none of these proper minors is associated
to a full determinant. Thus they remain prime in \(R\).

The functions \(\psi_{kl}\) are irreducible polynomials by
\cite[Proposition~6.4]{IIIp1:GSV18}. Their diagonal conjugation weights in
\eqref{IIIp1:eq:psi-weight} have first component \(-1\), whereas every
determinant power has weight zero. They are therefore nonunits after
determinant localization. The formula
\(\Psi_{j;kl}=\det(M_{j-1})\psi_{kl}(H_j^t)\) therefore proves
their primeness as well.

For completeness, consider an elementary characteristic coefficient
\(e_a(K)\), \(1\le a<n\), in the polynomial ring of one matrix.
Conjugation by the connected group \(\GL_n\) preserves the finite set
of its irreducible factors, and hence preserves the line spanned by
each factor. Each factor is a semi-invariant for a character of
\(\GL_n\), necessarily \(\det^b\) for some integer \(b\).
Scalar matrices act trivially by conjugation, so \(nb=0\), and the
factor is invariant. Restriction to diagonal matrices identifies the
invariant polynomial ring with \(\C[e_1,\ldots,e_n]\): restriction
is injective because matrices with distinct eigenvalues are dense,
and its image consists of symmetric polynomials, all of which are
polynomials in the elementary symmetric functions. The variable
\(e_a\) is irreducible in this invariant ring. Consequently it is
irreducible in the full polynomial ring, and remains so after
inverting \(e_n=\det K\). Multiplication by the constant sign in
\(c_{j;a}\) does not affect this conclusion.

The full initial frame, together with the spectral variables, is
algebraically independent by Proposition~\ref{IIIp1:prop:gauss} and the
single-matrix frame. By \eqref{IIIp1:eq:universal-units}, an association
between distinct initial coordinates would give a nontrivial algebraic
relation among that frame and the determinants. Thus no such
association occurs.

\end{proof}

\subsection{The exchange matrix}

We define the exchange matrix as follows.
Let $\pi_+$, $\pi_0$, and $\pi_-$ be the strict upper, diagonal, and strict
lower projections on $\Mat_n$, and put
\[
 C=(\pi_--\pi_+)/2,\qquad
 c_-=C-\tfrac12I=-\pi_+-\tfrac12\pi_0,\qquad
 c_+=C+\tfrac12I=\pi_-+\tfrac12\pi_0.
\]
The symbol $I$ in these operator formulas is the identity operator.
For a rational function $f$ of $J$, the trace gradient is defined by
$df=\tr(\nabla f\,dJ)$. Define the single matrix bracket by
\begin{equation}\label{IIIp1:eq:single-hamiltonian}
 \{J,f\}=[J,c_-(\nabla f\,J)-c_+(J\nabla f)].
\end{equation}
For the ordered tuple $t$ in \eqref{IIIp1:eq:single-frame}, set
\begin{equation}\label{IIIp1:eq:Omega0}
 (\Omega_0)_{ab}=\frac{\{t_a,t_b\}}{t_at_b}.
\end{equation}
The entries are constants by the single matrix Poisson compatibility
in \cite[Sections~3.4 and~6.2]{IIIp1:GSV18}. Formula
\eqref{IIIp1:eq:single-hamiltonian}, applied to the displayed determinants,
therefore specifies every entry of $\Omega_0$.

For a geometric coordinate $f$, let $\varepsilon_f$ be its coordinate basis vector.
Let $F:\C^{n-1}\to\C^{n(n-1)}$ embed the tail coordinate positions,
and let $Q:\C^{n-1}\to\C^n$ send the basis vector $f_i$ to
$e_{i-1}-e_i$, for $2\leq i\leq n$. Set
\[
 \Gamma=Q^tQ,\qquad W=QF^t\Omega_0.
\]
For any map $T$ with domain $\C^{n-1}$, write $T_i=Tf_i$. Thus $\Gamma$ is the type $A_{n-1}$ Cartan matrix. If $\mathcal A$ denotes
the unimodular matrix of \eqref{IIIp1:eq:Psi-gauss}--\eqref{IIIp1:eq:prefix-tail},
define the skew matrix $\Omega_{\mathrm{mix}}$ by
\begin{equation}\label{IIIp1:eq:Omega-mix}
 (\Omega_{\mathrm{mix}})_{jj}=\Omega_0,\qquad
 (\Omega_{\mathrm{mix}})_{ij}=-\tfrac12W^tW\quad(i<j),\qquad
 (\Omega_{\mathrm{mix}})_{ji}=-(\Omega_{\mathrm{mix}})_{ij}^t,
\end{equation}
and put $\Omega=\mathcal A\Omega_{\mathrm{mix}}\mathcal A^t$.
Let $S$ be diagonal with entry $n$ at every $\Psi_{j;11}$ and entry $1$
elsewhere. The geometric rows of the exchange matrix are
\begin{equation}\label{IIIp1:eq:B-geometric}
 B_{\mathrm{geo}}=(\Omega^{-1}S)_{\text{mutable columns}}.
\end{equation}
The inverses and integrality in this formula are proved below.
Append the spectral rows
\begin{equation}\label{IIIp1:eq:spectral-rows}
 b_{\delta_j,\Psi_{j;11}}=1,\qquad
 b_{\delta_j,\Psi_{j;1,n-1}}=-1,\qquad
 b_{\delta_j,k}=0\text{ otherwise},\qquad b_{c_{j;a},k}=0.
\end{equation}
At $\Psi_{j;11}$ take degree $n$ and coefficient string
\begin{equation}\label{IIIp1:eq:coefficient-strings}
 p_{j;0}=p_{j;n}=1,\qquad p_{j;a}=c_{j;a}\quad(0<a<n).
\end{equation}
All other degrees are $1$ with endpoint coefficients $1$.
These data, with \eqref{IIIp1:eq:exchange-rule}, specify the mutation pattern.

\begin{theorem}\label{IIIp1:thm:seed}
The coordinates \eqref{IIIp1:eq:Psi}--\eqref{IIIp1:eq:D}, matrix
\eqref{IIIp1:eq:B-geometric}--\eqref{IIIp1:eq:spectral-rows}, and strings
\eqref{IIIp1:eq:coefficient-strings} form a generalized seed over $A$.
The extended exchange matrix has full mutable rank, its principal part
is skew-symmetrizable, and its geometric bracket matrix $\Omega$ is
invertible. The bracket extends regularly to $V$ and every spectral
coefficient is a Casimir. There are $m$ degree $n$ directions and
$(m-1)(n-1)$ additional degree one directions $D_{j;i}$.
Their exchanges are \eqref{IIIp1:eq:special-exchange} and
\eqref{IIIp1:eq:seam-exchange} below. Every initial replacement is regular on
$V$ and coprime to the variable it replaces.
\end{theorem}

\begin{proposition}\label{IIIp1:prop:coupled-matrix}
Formula \eqref{IIIp1:eq:B-geometric} is integral. Its inherited columns are
the single matrix GSV columns transported by $\mathcal A^{-t}$.
For $j<m$, the column at $D_{j;i}$ is the exponent difference of the
two monomials, in their displayed order, in \eqref{IIIp1:eq:seam-exchange}.
\end{proposition}

\begin{proof}
The two identities proved in Lemma~\ref{IIIp1:lem:inverse-columns} give an
inverse $K=\Omega_0^{-1}$ and
\begin{equation}\label{IIIp1:eq:inverse-column-identities}
 KF=\alpha+FH,\qquad K\mathsf N=-\beta-\tfrac12F\Gamma.
\end{equation}
Here $Hf_i=(f_{i-1}-f_{i+1})/2$, with out of range basis vectors zero;
$\alpha_i=\varepsilon_{v_i}-\varepsilon_{v_{i-1}}$, where
$v_1=\psi_{1,n-1}$, $v_i=z_{i,i+1}$ for $2\leq i<n$, and $v_n=1$;
$\beta_i=\varepsilon_{u_{i-1}}-\varepsilon_{u_i}$, where $u_a$ denotes
the coordinate equal to $J_{na}$ up to its fixed sign; and
\[
 \mathsf N_i=\varepsilon_{d_i}+\sum_{b>i}\varepsilon_{z_{ib}}.
\]
The vector of a constant coordinate is zero. Thus
$u_1=\psi_{n-1,1}$ up to sign, $u_a=z_{a,n}$ up to sign for
$2\leq a<n$, and $u_n=d_n$.

The tails commute, so $F^t\Omega_0F=0$. Since
$W^tW=-\Omega_0F\Gamma F^t\Omega_0$, multiplication gives
\begin{equation}\label{IIIp1:eq:mix-inverse}
 (\Omega_{\mathrm{mix}}^{-1})_{jj}=K,\qquad
 (\Omega_{\mathrm{mix}}^{-1})_{ij}=-\tfrac12F\Gamma F^t\quad(i<j).
\end{equation}
The lower blocks are negative transposes. All products involving two
off-diagonal corrections vanish because they contain
$F^t\Omega_0F$. This verifies the inverse.

Put $\mathcal C=\binom{L}{I_{n-1}}$. Equations
\eqref{IIIp1:eq:psi-weight}, \eqref{IIIp1:eq:z-weight}, and \eqref{IIIp1:eq:L-definition}
give, row by row,
\begin{equation}\label{IIIp1:eq:C-identities}
 \mathcal C=\Omega_0F\Gamma+\mathsf N,\qquad
 K\mathcal C=-\beta+\tfrac12F\Gamma,\qquad F^t\mathcal C=I_{n-1}.
\end{equation}
For example, the first summand in the first identity has row
$-w^tQ$, hence entry $w_i-w_{i-1}$; $\mathsf N$ contributes exactly the additional
$1$ in row $z_{ib}$ and the tail identity block. By
\eqref{IIIp1:eq:monomial-inverse}, $\mathcal A^{-1}$ has identity diagonal
blocks, subdiagonal blocks $-\mathcal C F^t$, and all other blocks zero.

Apply $\mathcal A^{-1}$ to the coordinate vector of $D_{j;i}$.
The result is $F_i$ in block $j$ and $-\mathcal C_i$ in block $j+1$.
Using \eqref{IIIp1:eq:mix-inverse} and $F^t\mathcal C=I$, every other block
cancels. The two surviving blocks are
\[
 z_j=KF_i+\tfrac12F\Gamma_i
     =\alpha_i+F(H+\Gamma/2)_i,\qquad
 z_{j+1}=\tfrac12F\Gamma_i-K\mathcal C_i=\beta_i.
\]
Set $T=H+\Gamma/2$; its column is $T_i=f_i-f_{i+1}$.
The explicit last-row weights give $W\beta_i=-Q_i$, while
$\mathsf N^t\beta_i=f_{i-1}-f_i$. Consequently
\[
 \mathcal C^t\beta_i=\Gamma_i+f_{i-1}-f_i=T_i.
\]
Skew-symmetry of $K$, together with \eqref{IIIp1:eq:C-identities}, gives
\[
 \mathcal C^tz_j=\beta^tF_i=-\delta_{in}f_n.
\]
Therefore $\mathcal A^{-t}z$ has exactly the blocks
\begin{equation}\label{IIIp1:eq:seam-column}
 \alpha_i\text{ in block }j,\qquad
 \beta_i\text{ in block }j+1,\qquad
 \delta_{in}\varepsilon_{D_{j-1;n}}\text{ in block }j-1,
\end{equation}
with the last block omitted if $j=1$. These are integral and are precisely
the exponent differences in \eqref{IIIp1:eq:seam-exchange}, including $i=2,n$.

For an inherited mutable coordinate, $\mathcal A^{-1}$ fixes its
coordinate vector and all off-diagonal blocks of
\eqref{IIIp1:eq:mix-inverse} annihilate it. Its column is consequently
$\mathcal A^{-t}$ times the old GSV column. It is integral. The special
geometric column is explicitly
\begin{equation}\label{IIIp1:eq:special-column}
 n(\varepsilon_{\Psi_{j;21}}-\varepsilon_{\Psi_{j;12}}).
\end{equation}
Thus every mutable entry in a degree-$n$ column is divisible by $n$,
as required by the generalized mutation rule.
The matrix $S\Omega^{-1}S$ is skew, so $S$ restricted to the mutable
coordinates symmetrizes the principal part. Invertibility of $\Omega$
implies full rank of its retained inverse columns. Finally, no determinant
prefix occurs in the monomial transformation. The GSV determinant row is
therefore unchanged and is exactly \eqref{IIIp1:eq:spectral-rows}; every seam
has zero spectral row. This proves the proposition.
\end{proof}

\subsection{Exchange polynomials and first neighbors}

For an inherited direction, substitute
\eqref{IIIp1:eq:Psi-gauss}--\eqref{IIIp1:eq:prefix-tail} into its GSV exchange
polynomial. Remove the common monomial given by the componentwise minimum
of the exponent vectors of its terms. The result is its normalized
exchange polynomial for \eqref{IIIp1:eq:B-geometric}. This prescription is
also a direct way to compute every ordinary inherited exchange. Only
earlier prefix tails and determinant units occur in a nonzero common
exponent: the exponent of a current tail is its original GSV frozen
exponent, whose minimum is zero. In particular the normalization never
divides by a final tail $D_{m;a}$.

The weights of $\psi_{12}$ and $\psi_{21}$ in
\eqref{IIIp1:eq:psi-weight} are equal. Thus the same prefix multiplier occurs
in all terms of the high degree exchange. Put $\sigma=(-1)^{n-1}$. Its
normalized form is
\begin{equation}\label{IIIp1:eq:special-exchange}
 \Psi_{j;11}\Psi'_{j;11}
 =\det(\sigma\Psi_{j;12}I+\Psi_{j;21}K_j)
 =\Psi_{j;12}^{n}+\sum_{a=1}^{n-1}c_{j;a}
       \Psi_{j;12}^{n-a}\Psi_{j;21}^{a}
       +\delta_j\Psi_{j;21}^{n}.
\end{equation}
The endpoint $\delta_j$ is supplied by the frozen floor exponent
$\lfloor a/n\rfloor$ in \eqref{IIIp1:eq:exchange-rule}. The intermediate
spectral coefficients are the isolated string entries
\eqref{IIIp1:eq:coefficient-strings}.

For $j<m$ and $2\leq i\leq n$, set
\begin{equation}\label{IIIp1:eq:seam-neighbor}
 E_{j;i}=-\det\begin{bmatrix}
 (M_{j+1})_{n,[i-1,n]}\\
 (M_j)_{[i+1,n],[i-1,n]}\\
 (M_{j-1})_{n,[i-1,n]}
 \end{bmatrix}.
\end{equation}
These are polynomial in prefix matrix entries, and
\begin{equation}\label{IIIp1:eq:seam-exchange}
 D_{j;i}E_{j;i}
 =Z_{j;i,i+1}Z_{j+1;i-1,n}
  +Z_{j;i-1,i}Z_{j+1;i,n}.
\end{equation}
Here all boundary symbols are interpreted by
\eqref{IIIp1:eq:Z-boundary}--\eqref{IIIp1:eq:Z-Psi-boundary}; in particular
$D_{0;i}=1$.

\begin{proof}[Proof of \eqref{IIIp1:eq:seam-exchange}]
Put $P=M_{j-1}$, $Q=M_j$, $T=M_{j+1}$, $s=n-i$, and let $W$ be the
ordered list of rows $Q_{i+1},\ldots,Q_n$. Write $q=Q_i$, $p=P_n$,
$t=T_n$, and define
\[
 a(v)=\det[W;v]_{[i,n]},\qquad
 b(u,v)=\det[W;u;v]_{[i-1,n]}.
\]
Modulo the span of $W$, the second determinant is an alternating form
on a two-dimensional space. The identity for a linear form and an
alternating form is
\[
 a(q)b(t,p)=a(p)b(t,q)+a(t)b(q,p).
\]
Direct row permutations in the definitions give
\begin{align*}
 D_{j;i}&=(-1)^sa(q),&E_{j;i}&=(-1)^{s+1}b(t,p),\\
 Z_{j;i,i+1}&=(-1)^sa(p),&Z_{j+1;i-1,n}&=(-1)^{s+1}b(t,q),\\
 Z_{j;i-1,i}&=-b(q,p),&Z_{j+1;i,n}&=a(t).
\end{align*}
Substitution proves \eqref{IIIp1:eq:seam-exchange}. The rank condition used
to take the two-dimensional quotient holds on a dense open set, and the
identity is polynomial, so it holds everywhere. The same calculation
allows $W$ empty, hence includes $i=n$.
\end{proof}

\begin{proposition}\label{IIIp1:prop:first-neighbors}
Every initial replacement belongs to $R$ and is coprime in $R$ to the
variable it replaces. For an inherited direction $k$, the full ring
$R$ is contained in its neighboring Laurent ring $L_k$ over $A$.
\end{proposition}

\begin{proof}
Initial geometric variables are pairwise nonassociate primes by
Lemma~\ref{IIIp1:lem:initial-primes}. On $R[S_{\mathrm{int}}^{-1}]$ an
inherited coordinate and its replacement are a GSV coordinate and its
replacement multiplied by units. Normalization uses only internal tails,
as proved above. The published single matrix equality with polynomial
tails, applied in the neighboring cluster, therefore gives $R\subset L_k$.
It also proves that the replacement is regular after $S_{\mathrm{int}}$
is inverted. Its expression as an exchange polynomial divided by the
initial coordinate permits only that coordinate as a prime denominator.
This prime is distinct from every factor of $S_{\mathrm{int}}$; hence the
denominator already cancels in $R$.

The old single matrix coordinate $f$ and its replacement
$f'$ are coprime. Otherwise primeness of $f$ gives $f\mid f'$ and makes
$f'/f$ regular. In the neighboring Laurent ring it equals $(f')^2/P_f$,
where $P_f$ is the exchange polynomial. The polynomial $P_f$ is a
nonunit: its endpoint monomials are distinct and have no common factor.
Since $f'$ is a Laurent unit, this quotient is not in that Laurent ring,
contrary to the single matrix upper equality. Coprimality transfers
through the Gauss isomorphism, and descends because the initial inherited
coordinate is prime and not inverted in $S_{\mathrm{int}}$.

For a seam, \eqref{IIIp1:eq:seam-neighbor} gives regularity directly. In the
independent prefix matrix coordinates, $E_{j;i}$ does not involve row
$i$ of $M_j$, whereas the prime $D_{j;i}$ depends nontrivially and linearly
on that row. Thus $D_{j;i}$ cannot divide $E_{j;i}$. The determinant in
\eqref{IIIp1:eq:seam-neighbor} is nonzero, also for $j=1$ and $i=n$; this follows
either by choosing independent displayed rows or directly from
\eqref{IIIp1:eq:seam-exchange} and independence of the initial coordinates.
Localization at full matrix determinants does not alter this conclusion,
since those determinants are not associates of $D_{j;i}$.
\end{proof}

To complete the proof of Theorem~\ref{IIIp1:thm:seed},
Proposition~\ref{IIIp1:prop:coupled-matrix} proves the matrix assertions and
identifies every exchange polynomial. The normalized coefficient
expressions at a special direction are $c_{j;a}^{\,n}/\delta_j^a$,
which are Casimirs. Proposition~\ref{IIIp1:prop:fusion-decoupling} below proves
that \eqref{IIIp1:eq:Omega-mix} is the bracket matrix of a regular Poisson
tensor on $V$; all the spectral functions are Casimirs for that tensor.
The generalized compatibility criterion in \cite[Proposition~2.5]{IIIp1:GSV18}
therefore applies. Finally, Proposition~\ref{IIIp1:prop:first-neighbors} proves
the stated assertions about the first replacements.

\section{The coordinate ring of the matrix space}\label{IIIp1:sec:universal}

We retain the seed and notation of Section~\ref{IIIp1:sec:seed}. In particular,
\[
 V=(\GL_n)^m,\qquad R=\C[V],\qquad
 A=B[D_{m;2},\ldots,D_{m;n}],
\]
\[
 B=\C[\delta_j^{\pm1},c_{j;a}:1\le j\le m,\ 1\le a<n].
\]
There are \(N=mn(n-1)\) geometric coordinates, of which
\(r=N-(n-1)\) are mutable, and \(mn\) independent spectral coordinates.

\subsection{Extension across a mutation divisor}

\begin{lemma}[Poisson divisor extension]\label{IIIp1:lem:extension}
Let \(T\) be a smooth affine integral algebra of dimension \(N+s\)
with a regular Poisson bracket. Let \(c_1,\ldots,c_s\) be central
functions, and let \(x_1,\ldots,x_N\in T\) be rational coordinates over
\(\C(c_1,\ldots,c_s)\). Partition the \(x_i\) into mutable and
frozen coordinates, and let \(A_0\) be the polynomial ring in the
central and frozen coordinates with specified central coordinates
inverted, each of which is a unit of \(T\). Suppose
\[
 T\subset L_0=A_0[x_i^{\pm1}:i\text{ mutable}].
\]
Fix a mutable label \(k\), suppose \(x'_k=P/x_k\in T\), and put
\(y_i=x_i\) for \(i\ne k\), \(y_k=x'_k\), and
\(L_k=A_0[y_i^{\pm1}:i\text{ mutable}]\).
Assume that \(L_k\) is a UFD, that \(P\) is irreducible in \(L_k\)
and is not associated to a frozen coordinate, and that a prime divisor
\(D\) of \(T\) satisfies the following conditions:
\begin{enumerate}
\item \(x_k\) vanishes on \(D\), and all the \(y_i\) are generically
nonzero on \(D\);
\item the differentials \(dc_1,\ldots,dc_s\) are independent at its
generic point;
\item \(\{y_i,y_j\}=\omega'_{ij}y_iy_j\), where the constant matrix
\(\Omega'\) is invertible.
\end{enumerate}
Then \(T\subset L_k\).
\end{lemma}
\begin{proof}
Invert the \(y_i\) near the generic point of \(D\). A linear relation
\(\sum_a\alpha_a\,dc_a+\sum_i\beta_i\,dy_i=0\), with coefficients
in the residue field of that point, can be paired with the Hamiltonian
vector fields of the \(y_j\). Centrality removes the first sum. The
matrix of the remaining pairing is
\(\diag(y)\Omega'\diag(y)\), so every \(\beta_i\) is zero.
Independence of the \(dc_a\) then gives \(\alpha_a=0\).
The morphism with coordinates \((c,y)\), between smooth spaces of
dimension \(N+s\), is consequently \emph{\'{e}tale} near this generic
point. Its image of \(D\) has dimension \(N+s-1\). The identity
\(x_ky_k=P\) places this image in the irreducible hypersurface
\(P=0\), so it is dense in that hypersurface.

Let \(g\in T\). Substitution of \(x_k=P/y_k\) into its expression
in \(L_0\) gives \(g=b/P^a\) with \(b\in L_k\) and \(a\ge0\).
No frozen denominator is introduced in this substitution.
Write \(b=P^\ell b_0\), where \(\ell\) is a nonnegative integer and
\(P\nmid b_0\). The dominance just proved gives \(v_D(b_0)=0\).
Since \(y_k\) is a unit at the generic point,
\(v_D(P)=v_D(x_k)>0\). Thus
\[
 0\le v_D(g)=(\ell-a)v_D(P),
\]
which implies \(\ell\ge a\). If the factorization was performed after
inverting the geometric frozen coordinates, divisibility descends to
\(L_k\): the prime \(P\) divides none of those coordinates. Hence
\(g\in L_k\).
\end{proof}

\begin{lemma}\label{IIIp1:lem:regular-spectrum}
A matrix is called cyclic when its minimal polynomial has degree \(n\),
equivalently when \(I,K,\ldots,K^{n-1}\) are linearly independent.
The characteristic differentials are independent at every cyclic
matrix. The noncyclic locus in \(\GL_n\) has codimension at
least three.
\end{lemma}
\begin{proof}
At a cyclic matrix \(K\), the matrices
\(I,K,\ldots,K^{n-1}\) are linearly independent. The differential
of \(\tr(K^a)\) is \(a\tr(K^{a-1}dK)\). The nondegenerate trace
pairing and the Newton identities therefore give independence of the
\(n\) characteristic differentials.

For a Jordan partition \(\pi\) of one eigenvalue multiplicity, let
\(\pi'_b\) be the number of its parts of size at least \(b\).
Its centralizer dimension is \(\sum_b(\pi'_b)^2\). This follows by
writing each Jordan block as \(\C[t]/(t^{a})\): the dimension of
\(\Hom_{\C[t]}(\C[t]/(t^a),\C[t]/(t^b))\) is \(\min(a,b)\).
The sum of these minima is the displayed sum of squares. A noncyclic
partition raises the total centralizer dimension from \(n\) to at
least \(n+2\). It also leaves at most \(n-1\) distinct eigenvalues.
A fixed Jordan-type stratum with \(d\) distinct eigenvalues and
centralizer dimension \(z\) has dimension at most \(n^2-z+d\),
by the conjugation parametrization with its \(d\) eigenvalue
parameters. Its codimension is at least \(z-d\ge3\).
There are finitely many Jordan types, which proves the assertion.
\end{proof}

\subsection{The universal equality}

\begin{theorem}\label{IIIp1:thm:universal}
The seed of Theorem~\ref{IIIp1:thm:seed} is a regular complete generalized
cluster structure on \(V\). Over the ground ring \(A\),
\begin{equation}\label{IIIp1:eq:universal-equality}
 \U_A=\mathcal B_0=\C[(\GL_n)^m].
\end{equation}
\end{theorem}
\begin{proof}
We first prove \(R\subset L_0\). Put
\(S_{\mathrm{int}}=\prod_{j<m}\prod_{i=2}^nD_{j;i}\).
The Gauss isomorphism of Proposition~\ref{IIIp1:prop:gauss} identifies
\(R[S_{\mathrm{int}}^{-1}]\) with a product of single-matrix rings
in which the tail minors of the first \(m-1\) factors are invertible.
The tails of the last factor satisfy
\(d_i(J_m)=D_{m;i}/D_{m-1;i}\), and remain polynomial variables.
By \cite[Remark~3.9(1)]{IIIp1:GSV18}, every entry of a single matrix is a
Laurent polynomial in the initial non-tail variables with polynomial
dependence on all its tails and characteristic coefficients.
The monomial coordinate change and the recursive inverse Gauss map
therefore put every entry of each \(K_j\), and every \(\delta_j^{-1}\),
in \(L_0\).

The same argument applies to an inherited first neighbor. Its
normalization removes a common monomial involving only internal
prefix minors and full determinants. Indeed, the exponents of the
current block tails in the single-matrix exchange have minimum zero;
the substitutions for preceding block tails use only internal prefix
minors. In the last block this observation preserves the minimum zero
of each exponent of \(D_{m;i}\). All removed factors are consequently
units in the inherited neighboring ring. The single-matrix Laurent
representations in that neighboring cluster give \(R\subset L_k\).

Consider a seam \(D_{j;i}\), \(j<m\). Its exchange is
\begin{equation}\label{IIIp1:eq:seam-universal}
 D_{j;i}E_{j;i}=
 Z_{j;i,i+1}Z_{j+1;i-1,n}
 +Z_{j;i-1,i}Z_{j+1;i,n}=P_{j;i}.
\end{equation}
After inverting all the geometric coordinates in this neighboring
chart, its right-hand side is a unit times \(1+t^v\), where the
integer exponent vector \(v\) is primitive. For \(2<i<n\), the
four strict labels are distinct and a variable occurs to the first
power in just one term. At \(i=2\), the boundary labels include
\(\Psi_{j;1,n-1}\) and \(\Psi_{j+1;n-1,1}\); at \(i=n\), they
include the distinct strict labels \(Z_{j;n-1,n}\) and
\(Z_{j+1;n-1,n}\). Setting \(D_{0;n}=1\) at the left endpoint
does not change this primitivity. A unimodular change of Laurent
coordinates takes \(t^v\) to a coordinate, so \(1+t^v\) is prime.
The two terms in \eqref{IIIp1:eq:seam-universal} have no common frozen
factor. Gauss's lemma gives irreducibility of \(P_{j;i}\) in the
actual neighboring ring, with the final frozen variables polynomial.

The divisor \(D_{j;i}=0\) is prime by Lemma~\ref{IIIp1:lem:initial-primes}.
Every other geometric coordinate and \(E_{j;i}\) is nonzero at its
generic point. Lemma~\ref{IIIp1:lem:regular-spectrum} shows that this
divisor cannot be contained in the noncyclic locus of any factor;
hence all \(mn\) spectral differentials are independent there.
The Poisson bracket of Theorem~\ref{IIIp1:thm:seed} is regular on \(V\),
has the spectral functions as Casimirs, and has an invertible
geometric logarithmic matrix. The same holds after mutation. More
explicitly, over the spectral field the transformation of logarithmic
differentials fixes all rows but the \(k\)-th and replaces that row
by \(-d\log x_k+d\log P\). Since \(P\) is independent of \(x_k\),
this transformation has determinant \(-1\). Compatibility gives
the constant logarithmic matrix in the neighboring chart, and
invertible congruence preserves its rank.
Lemma~\ref{IIIp1:lem:extension} now gives \(R\subset L_k\) for every seam.
We have proved \(R\subset\mathcal B_0\).

Conversely, let \(g\in\mathcal B_0\). Its expression in \(L_0\)
can have poles only along the initial mutable divisors. Each of
these is prime and is coprime to every denominator allowed in the
corresponding first neighboring ring, by
Lemma~\ref{IIIp1:lem:initial-primes} and Proposition~\ref{IIIp1:prop:first-neighbors}. Membership in that neighboring
ring gives a nonnegative valuation along the divisor. Thus \(g\)
has nonnegative valuation at every height-one prime of \(R\).
Normality gives \(g\in R\), and \(\mathcal B_0=R\).

The extended exchange matrix has rank \(r\). Each degree-\(n\)
direction has its own \(n-1\) isolated variables
\(c_{j;1},\ldots,c_{j;n-1}\); the corresponding coefficient
exponent matrix contains an identity block of size \(n-1\).
Theorem~\ref{IIIp1:thm:gsv-input} therefore gives
\(\mathcal B_0=\U_A\). Its Laurent assertion also puts every
cluster variable in \(\U_A=R\), proving regularity on the whole
matrix space.
\end{proof}

\begin{proposition}[Exact cluster charts]\label{IIIp1:prop:exact-charts}
For every cluster \(\boldsymbol x_t\), let
\(S_t=\prod_{k=1}^r x_{t,k}\). Then
\begin{equation}\label{IIIp1:eq:exact-chart}
 R[S_t^{-1}]=A[x_{t,1}^{\pm1},\ldots,x_{t,r}^{\pm1}].
\end{equation}
In particular this localization is free as a \(B\)-module, with
basis the monomials in the final frozen variables and the Laurent
monomials in the mutable variables.
\end{proposition}
\begin{proof}
The inclusion of \(R\) in the right-hand side follows from
Theorem~\ref{IIIp1:thm:universal}. Each cluster variable belongs to \(R\)
by the same theorem, so the reverse inclusion follows after inverting
\(S_t\). Algebraic independence of the cluster and frozen frame
gives the asserted free basis.
\end{proof}

\section{Fixed characteristic polynomials}\label{IIIp1:sec:fibers}

Fix monic polynomials
\begin{equation}\label{IIIp1:eq:fixed-polynomials}
 f_j(T)=\prod_{a=1}^{d_j}(T-\lambda_{j,a})^{\mu_{j,a}},
 \qquad
 \lambda_{j,a}\in\C^*,\quad
 \lambda_{j,a}\ne\lambda_{j,b}\ (a\ne b),\quad
 \sum_{a=1}^{d_j}\mu_{j,a}=n,
 \qquad 1\le j\le m.
\end{equation}
Here \(d_j\) is the number of distinct roots and the
\(\mu_{j,a}\) are positive integer multiplicities.
Let \(\chi_f:B\to\C\) assign to the central coordinates the
characteristic coefficients prescribed by \(f=(f_1,\ldots,f_m)\).
In particular, \(\chi_f(\delta_j)=(-1)^n f_j(0)\).
Set
\[
 R_f=R\otimes_{B,\chi_f}\C,
 \qquad X_f=\Spec R_f.
\]
Thus \(X_f\) is the scheme defined by
\(\det(TI-K_j)=f_j(T)\), for \(1\le j\le m\).
We use a bar for specialization of a universal regular function,
and write \(z_i=\overline{D}_{m;i}\), \(2\le i\le n\).
Throughout this section,
\[
 N=mn(n-1),\qquad r=N-(n-1).
\]
The Laurent intersection of the coefficient-specialized mutation
pattern, with ground ring \(\C[z_2,\ldots,z_n]\), is denoted by
\(\U_f\). This definition permits zero values of the intermediate
characteristic coefficients. Lemma~\ref{IIIp1:lem:fiber-charts} establishes
the required nonzero exchanges and independent coordinates for every
finite mutation word.

\subsection{Geometry and divisor classes}

\begin{proposition}\label{IIIp1:prop:fiber-geometry}
The scheme \(X_f\) is integral, normal, and a local complete
intersection of dimension \(N\). Its tuples of cyclic matrices form
a single open orbit \(O_f\) for componentwise conjugation by
\(G=(\GL_n)^m\). The complement of \(O_f\) has codimension at least
two, and
\begin{equation}\label{IIIp1:eq:cyclic-orbit}
 O_f\simeq G/H,
 \qquad H=\prod_{j=1}^m(\C[T]/(f_j))^\times.
\end{equation}
\end{proposition}

\begin{proof}
First consider the scheme \(Y_g\subset\Mat_n\) defined by one
monic polynomial \(g\) of degree \(n\). A matrix is \emph{cyclic}
if its minimal polynomial has degree \(n\), equivalently if
\(I,K,\ldots,K^{n-1}\) are linearly independent. There is one
cyclic conjugacy class with characteristic polynomial \(g\): its
Jordan form has one block for each distinct root, of size equal to
that root's multiplicity.

Every Jordan form with characteristic polynomial \(g\) lies in
the closure of this cyclic class. To see this for an eigenvalue
\(\lambda\) of multiplicity \(\mu\), choose its desired block
sizes and start with the upper triangular matrix having diagonal
\(\lambda\) and all superdiagonal entries equal to one. Replace
the entries separating the desired blocks by a parameter \(t\).
For \(t\ne0\), all superdiagonal entries are nonzero, and rescaling
the basis makes them all one. At \(t=0\), the matrix is the desired
direct sum of Jordan blocks. The direct sum of these families over
the distinct eigenvalues supplies the asserted degeneration.
Consequently, the support of \(Y_g\) is the closure of its cyclic
class and is irreducible.

The centralizer algebra of a cyclic matrix \(K\) is \(\C[K]\).
Indeed, if \(v,Kv,\ldots,K^{n-1}v\) is a cyclic basis, an operator
commuting with \(K\) is determined by its value at \(v\); this value
is \(p(K)v\) for a unique polynomial \(p\) of degree less than
\(n\). The centralizer therefore has dimension \(n\), and its
invertible elements form a nonempty open subset of the same
dimension. The cyclic class, and hence the support of \(Y_g\), has
dimension \(n^2-n\).

Write \(S=\C[k_{ab}:1\le a,b\le n]\), and let \(I_g\) be the
ideal generated by the \(n\) fixed characteristic-coefficient
equations. At a closed point of the support, the ambient local
ring is regular of dimension \(n^2\), and its quotient by these
equations has dimension \(n^2-n\). The dimension criterion for
regular sequences in a Cohen--Macaulay local ring makes these
\(n\) equations a regular sequence \cite[Tag 02JN]{IIIp1:Stacks}.
This property localizes, so \(Y_g\) is a local complete
intersection and is Cohen--Macaulay.

For \(1\le b\le n\), differentiation gives
\[
 d\tr(K^b)(V)=b\,\tr(K^{b-1}V).
\]
At a cyclic matrix, the nondegenerate trace pairing and the
independence of \(I,K,\ldots,K^{n-1}\) show that these \(n\)
differentials are independent. Newton identities express the
characteristic coefficients in the first \(n\) traces by a
triangular change with nonzero diagonal over \(\C\). Thus the
defining characteristic equations have independent differentials
on the cyclic class. The scheme is smooth there and generically
reduced. Its Cohen--Macaulay property implies \((S_1)\); generic
reducedness and \((S_1)\) imply reducedness
\cite[Tag 031R]{IIIp1:Stacks}. Its irreducible support makes it integral.

For completeness, the codimension of the other Jordan classes can
be read directly from their centralizers. For one eigenvalue,
let its block sizes be \(s_1,\ldots,s_b\), and let \(\pi'_u\)
be the number of these sizes that are at least \(u\). Commuting
maps between two blocks are module homomorphisms, and
\[
 \dim_{\C}\operatorname{Hom}_{\C[T]}
   \bigl(\C[T]/(T^{s_a}),\C[T]/(T^{s_c})\bigr)
 =\min(s_a,s_c).
\]
Indeed, the image of \(1\) can be any element annihilated by
\(T^{s_a}\) in the target; these elements form a vector space of
the displayed dimension. Summing over the blocks gives
\[
 \dim Z_{\Mat_n}(K)_\lambda
 =\sum_{a,c}\min(s_a,s_c)
 =\sum_{u\ge1}(\pi'_u)^2.
\]
The last equality counts, for each pair of blocks, the positive
integers not exceeding both block sizes. Since
\(\sum_u\pi'_u=\mu\), the excess over the cyclic centralizer
dimension is
\[
 \sum_{u\ge1}\pi'_u(\pi'_u-1).
\]
For a partition with more than one block, this is a positive even
integer and is at least two. Maps commuting with \(K\) preserve
its generalized eigenspaces, so the dimensions add over distinct
eigenvalues. Every noncyclic class has codimension at least two
in \(Y_g\). There are finitely many such classes, because the
partitions of the fixed multiplicities form a finite set. The
cyclic locus is open: independence of the first \(n\) powers is
an open rank condition. Smoothness on this locus gives \((R_1)\),
and Cohen--Macaulayness gives \((S_2)\). Serre's criterion proves
normality \cite[Tag 031S]{IIIp1:Stacks}.

Apply the same argument to the \(mn\) characteristic equations
in the \(mn^2\) entries of a matrix tuple. Its support is the
closure of the product cyclic orbit, is irreducible, and has
dimension \(N\). The equations form a regular sequence at every
closed point; their differentials are independent on the product
cyclic orbit. Hence the product scheme is reduced and integral.
Its noncyclic locus is a finite union of product orbits of
codimension at least two. The same \((R_1)\) and \((S_2)\)
argument proves normality. Since \(f_j(0)\ne0\), each fixed
determinant is nonzero, so these scheme fibers are already
contained in \((\GL_n)^m\).

Finally, at a cyclic tuple the centralizer in the \(j\)-th factor
is the group of units of \(\C[K_j]\simeq\C[T]/(f_j)\).
Its orbit is therefore the homogeneous space in
\eqref{IIIp1:eq:cyclic-orbit}.
\end{proof}

\begin{proposition}\label{IIIp1:prop:fiber-class-group}
The units and divisor class group of the full fiber are
\begin{equation}\label{IIIp1:eq:fiber-units-class}
 R_f^\times=\C^\times,
 \qquad
 \Cl(X_f)\simeq
 \bigoplus_{j=1}^m
 \frac{\mathbb Z^{d_j}}
      {\mathbb Z(\mu_{j,1},\ldots,\mu_{j,d_j})}.
\end{equation}
In particular,
\[
 \operatorname{rank}\Cl(X_f)=\sum_{j=1}^m(d_j-1),
 \qquad
 \Cl(X_f)_{\mathrm{tors}}
 \simeq\bigoplus_{j=1}^m
 \mathbb Z/\gcd_a(\mu_{j,a})\mathbb Z.
\]
\end{proposition}

\begin{proof}
The Chinese remainder theorem gives
\[
 H^{(j)}=(\C[T]/(f_j))^\times
 \simeq
 \prod_{a=1}^{d_j}
       (\C[\varepsilon]/(\varepsilon^{\mu_{j,a}}))^\times.
\]
In a factor of multiplicity \(\mu\), every unit has a unique
expression \(a(1+w)\), where \(a\in\C^*\) and
\(w\in\varepsilon\C[\varepsilon]/(\varepsilon^\mu)\).
The finite logarithm
\[
 \log(1+w)=\sum_{b=1}^{\mu-1}\frac{(-1)^{b+1}}{b}w^b
\]
and finite exponential are inverse algebraic group maps between
\(1+\varepsilon\C[\varepsilon]/(\varepsilon^\mu)\) and the
additive group of this nilpotent ideal. Hence
\begin{equation}\label{IIIp1:eq:centralizer-decomposition}
 H^{(j)}\simeq\prod_{a=1}^{d_j}
       (\mathbb G_m\times\mathbb G_a^{\mu_{j,a}-1}).
\end{equation}
Here \(\mathbb G_m\) and \(\mathbb G_a\) denote the multiplicative
and additive algebraic groups. In particular, \(H\) is smooth and
connected. Let \(a_{j,a}\)
denote its residue-scalar coordinates. Its characters are exactly
the monomials in these coordinates: an additive affine space has
only constant invertible regular functions, and a character is
one at the identity.

In the basis \(1,\varepsilon,\ldots,\varepsilon^{\mu-1}\),
multiplication by a local unit of residue \(a\) is triangular with
all diagonal entries equal to \(a\). It follows that the
determinant character of the \(j\)-th factor of \(G\) restricts
to
\begin{equation}\label{IIIp1:eq:det-character-restriction}
       \det_j|_H=\prod_{a=1}^{d_j}a_{j,a}^{\mu_{j,a}}.
\end{equation}

For an algebraic group \(L\), write
\(X^*(L)=\Hom_{\mathrm{alg.grp}}(L,\mathbb G_m)\) for its character group.
We compute \(\Pic(O_f)\) by descent. The coordinate ring of
\(G\) is a polynomial ring localized at the determinant primes.
It is factorial, with unit group
\[
 \C[G]^\times
 =\left\{c\prod_{j=1}^m\det(g_j)^{e_j}:
             c\in\C^*,\ e_j\in\mathbb Z\right\}.
\]
Since a line bundle on a smooth integral variety determines a
Weil divisor class, factoriality also gives \(\Pic(G)=0\).
The orbit map \(G\to O_f\) is a faithfully flat \(H\)-torsor.
Pull back a line bundle on \(O_f\) and choose a trivialization
on \(G\). Under the identification
\(G\times_{O_f}G\simeq G\times H\), its descent datum is an
invertible regular function \(\alpha(g,h)\). By
\eqref{IIIp1:eq:centralizer-decomposition}, every unit on \(G\times H\)
has the form
\[
 c\prod_{j=1}^m\det(g_j)^{e_j}
        \prod_{j=1}^m\prod_{a=1}^{d_j}a_{j,a}^{b_{j,a}}.
\]
The identity condition \(\alpha(g,1)=1\) forces \(c=1\) and
all \(e_j=0\). The remaining monomial is a character of \(H\)
and satisfies the descent cocycle condition. A change of
trivialization is multiplication by a unit on \(G\); it changes
this character by the restriction of a determinant character.
Conversely, each character of \(H\) gives such a descent datum,
which descends to a line bundle by effective faithfully flat
descent \cite[Tag 023T]{IIIp1:Stacks}. Therefore
\[
 \Pic(O_f)
 \simeq X^*(H)/\operatorname{res}X^*(G)
 \simeq\bigoplus_{j=1}^m
 \mathbb Z^{d_j}/\mathbb Z(\mu_{j,1},\ldots,\mu_{j,d_j}),
\]
where the last map is given by
\eqref{IIIp1:eq:det-character-restriction}. By
Proposition~\ref{IIIp1:prop:fiber-geometry}, deleting \(X_f\setminus
O_f\) removes no prime divisor. Thus restriction identifies their
Weil divisor class groups. The orbit is smooth, so
\(\Cl(X_f)\simeq\Cl(O_f)=\Pic(O_f)\). Applying the Euclidean
algorithm to each multiplicity vector gives its Smith normal
form, with single nonzero entry \(\gcd_a\mu_{j,a}\). This proves
the rank and torsion assertions.

A unit on \(X_f\) pulls back along \(G\to O_f\) to
\(c\prod_j\det(g_j)^{e_j}\). Right \(H\)-invariance and
\eqref{IIIp1:eq:det-character-restriction} imply
\(\mu_{j,a}e_j=0\) for every \(j,a\), because the residue
coordinates vary independently. All multiplicities are positive,
so every \(e_j=0\). The orbit is dense, and the original unit is
the constant \(c\).
\end{proof}

\subsection{Specialized charts}

\begin{lemma}\label{IIIp1:lem:fiber-charts}
For every universal seed \(t\), write its mutable tuple as
\(x_t=(x_{t,1},\ldots,x_{t,r})\) and let
\(S_t=\prod_{k=1}^r x_{t,k}\). There is an equality of subrings
of \(\Frac(R_f)\),
\begin{equation}\label{IIIp1:eq:specialized-exact-chart}
 R_f[\overline S_t^{-1}]
 =\C[z_2,\ldots,z_n,
       \overline x_{t,1}^{\pm1},\ldots,
       \overline x_{t,r}^{\pm1}],
\end{equation}
and the ring on the right is a polynomial/Laurent ring in the
displayed independent variables. Every finite specialized
mutation word is well-defined and gives the specializations of
the universal regular functions. In particular,
\(R_f\subseteq\U_f\).
\end{lemma}

\begin{proof}
The universal equality of Theorem~\ref{IIIp1:thm:universal}, together
with regularity of all seed coordinates, gives the exact chart
of Proposition~\ref{IIIp1:prop:exact-charts}:
\[
 R[S_t^{-1}]
 =B[D_{m;2},\ldots,D_{m;n},
       x_{t,1}^{\pm1},\ldots,x_{t,r}^{\pm1}].
\]
This is an equality of \(B\)-algebras, and the right side is an
abstract polynomial/Laurent algebra over \(B\). Tensoring along
\(\chi_f\) commutes with localization. The polynomial/Laurent
monomials form a free \(B\)-basis, so tensoring gives a nonzero
polynomial/Laurent algebra over \(\C\). Thus
\(R_f[\overline S_t^{-1}]\ne0\). Since \(R_f\) is a domain
by Proposition~\ref{IIIp1:prop:fiber-geometry}, this proves
\(\overline S_t\ne0\); localization embeds in \(\Frac(R_f)\)
and yields \eqref{IIIp1:eq:specialized-exact-chart}.

For adjacent universal seeds \(t,t'\) in direction \(k\), the
regular exchange identity
\[
        x_{t,k}x_{t',k}=P_{t,k}
\]
specializes in \(R_f\). Each of the two left-hand factors is
nonzero, by the exact chart of its seed. Hence the specialized
exchange polynomial is nonzero, and the rational replacement in
either direction is defined. Induction on the length of a finite
mutation word identifies its coordinates with the specialized
universal coordinates. Their independence follows from
\eqref{IIIp1:eq:specialized-exact-chart}. That same equality places
\(R_f\) in every specialized Laurent ring, proving the final
inclusion.
\end{proof}

\subsection{The boundary and the upper ring}

\begin{lemma}\label{IIIp1:lem:boundary-count}
Let \(x_1,\ldots,x_r\) be the initial mutable coordinates on
\(X_f\), obtained by specialization, and put
\(V_0=X_f\setminus V(x_1\cdots x_r)\). The number \(h\) of
prime divisors contained in \(X_f\setminus V_0\) is
\begin{equation}\label{IIIp1:eq:boundary-count}
                  h=r+\sum_{j=1}^m(d_j-1).
\end{equation}
\end{lemma}

\begin{proof}
Write the boundary prime divisors as \(E_1,\ldots,E_h\).
The localization sequence for divisors on a normal variety is
\begin{equation}\label{IIIp1:eq:divisor-localization}
\begin{split}
 1\longrightarrow R_f^\times
 \longrightarrow\mathcal O(V_0)^\times
 \xrightarrow{\operatorname{div}}
 \bigoplus_{b=1}^h\mathbb Z E_b
 \longrightarrow\Cl(X_f)
 \longrightarrow\Cl(V_0)\longrightarrow0.
\end{split}
\end{equation}
Indeed, a divisor on \(V_0\) extends by closure to \(X_f\).
A class trivial on \(V_0\) has a representative supported on its
complement, after subtracting a principal divisor. A principal
divisor supported on this complement is the divisor of a
rational function that is a unit on \(V_0\). Finally, a unit
there whose divisor is zero extends, together with its inverse,
across all height-one points and hence over the normal variety.
These observations give each exactness assertion in
\eqref{IIIp1:eq:divisor-localization}.

Lemma~\ref{IIIp1:lem:fiber-charts} identifies \(\mathcal O(V_0)\)
with \(\C[z_2,\ldots,z_n,x_1^{\pm1},\ldots,x_r^{\pm1}]\).
This ring is factorial, and its units modulo \(\C^\times\)
are freely generated by \(x_1,\ldots,x_r\).
Proposition~\ref{IIIp1:prop:fiber-class-group} therefore reduces
\eqref{IIIp1:eq:divisor-localization} to
\[
 0\longrightarrow\mathbb Z^r
 \longrightarrow\mathbb Z^h
 \longrightarrow\Cl(X_f)\longrightarrow0.
\]
Taking ranks and using \eqref{IIIp1:eq:fiber-units-class} gives
\eqref{IIIp1:eq:boundary-count}. The image lattice can have a finite
index in its saturation; its cokernel retains the torsion in
\eqref{IIIp1:eq:fiber-units-class}.
\end{proof}

\begin{theorem}\label{IIIp1:thm:fibers}
For every tuple of polynomials in \eqref{IIIp1:eq:fixed-polynomials},
the coupled pattern satisfies
\begin{equation}\label{IIIp1:eq:fiber-upper-equality}
                     \U_f=\C[X_f].
\end{equation}
The intersection of its initial Laurent ring with its \(r\)
first-neighbor Laurent rings already equals \(\C[X_f]\).
The ground ring is \(\C[z_2,\ldots,z_n]\).
\end{theorem}

\begin{proof}
For direction \(k\), let \(V_k\) be the exact first-neighbor
chart given by Lemma~\ref{IIIp1:lem:fiber-charts}. Its coordinate ring
inverts all initial mutable variables other than \(x_k\), and
also inverts the replacement \(x_k'\). In this ring the exchange
identity reads
\[
                        x_k=P_{k,f}/x_k'.
\]
Each irreducible nonunit factor of \(P_{k,f}\) defines a prime
divisor of \(V_k\). Its closure is a prime divisor of \(X_f\):
it is irreducible, and passage between a nonempty open subset and
its closure preserves dimension. This closure lies in \(V(x_k)\)
and hence in the initial boundary. Different prime factors have
different closures, since their intersections with \(V_k\) are
different prime divisors. Divisors supplied by different
directions are also distinct. A divisor from direction \(k\)
meets \(V_k\), where every \(x_\ell\), \(\ell\ne k\), is a
unit, whereas a divisor from direction \(\ell\) is contained in
\(V(x_\ell)\).

There are \(r-m\) ordinary initial directions. By
Theorem~\ref{IIIp1:thm:seed}, each corresponding exchange is a sum of
two geometric monomials with nonzero determinant-monomial
coefficients. Their geometric exponent vectors are different.
One can also read this last assertion from Poisson compatibility:
the spectral variables are central, and the corresponding
nonzero diagonal entry in the compatibility equation forces the
geometric part of the exchange column to be nonzero. The fixed
determinants are nonzero under \(\chi_f\), and exact chart
independence preserves the two distinct geometric monomials.
Their sum is a nonunit in the polynomial/Laurent ring of \(V_k\),
whose units are nonzero scalars times Laurent monomials in its
inverted variables. Thus every ordinary direction supplies at
least one boundary prime divisor.

In the special direction belonging to factor \(j\), put
\(u=\overline\Psi_{j;12}\), \(v=\overline\Psi_{j;21}\), and
\(\sigma=(-1)^{n-1}\). The exchange polynomial is
\begin{equation}\label{IIIp1:eq:spectral-exchange-factors}
 \begin{split}
 P_{j,f}(u,v)
 &=\det(\sigma uI+vK_j)\big|_{X_f}\\
 &=\prod_{a=1}^{d_j}
           (\sigma u+\lambda_{j,a}v)^{\mu_{j,a}}.
 \end{split}
\end{equation}
Since \(n\ge3\), \(u\) and \(v\) are distinct mutable
coordinates, both inverted in this first-neighbor chart. The
change from Laurent coordinates \((u,v)\) to \((u,w=v/u)\)
has an integral inverse. Each displayed linear factor is
associated to \(\sigma+\lambda_{j,a}w\). The quotient of the
chart ring by this factor is obtained by setting
\(w=-\sigma/\lambda_{j,a}\), a nonzero scalar; it is a
polynomial/Laurent domain. Thus the factor is prime. The roots
\(\lambda_{j,a}\) are distinct, so the resulting prime ideals
are distinct. This direction supplies exactly \(d_j\) boundary
prime divisors.

The first neighbors therefore contain the generic points of at
least
\[
 (r-m)+\sum_{j=1}^m d_j
 =r+\sum_{j=1}^m(d_j-1)
 =h
\]
distinct initial boundary divisors. Lemma~\ref{IIIp1:lem:boundary-count}
counts all such divisors as \(h\); consequently every one of
their generic points belongs to a first-neighbor chart.

Let \(b\) belong to the intersection of the initial Laurent
ring and all first-neighbor Laurent rings. It is regular on
\(V_0\). Every height-one point outside \(V_0\) lies in a
boundary divisor whose generic point belongs to some \(V_k\),
where \(b\) is regular. Thus \(b\) belongs to every height-one
localization of \(R_f\). A Noetherian normal domain is the
intersection of these localizations in its fraction field
\cite[Tag 031T]{IIIp1:Stacks}, so \(b\in R_f\).
Lemma~\ref{IIIp1:lem:fiber-charts} supplies the reverse inclusion into
every seed ring. Since the full Laurent intersection is
contained in the initial first-neighbor intersection, both are
equal to \(R_f\), proving \eqref{IIIp1:eq:fiber-upper-equality}.
\end{proof}

\begin{remark}\label{IIIp1:rem:fiber-multiplicities}
The divisor arising from \(\sigma u+\lambda_{j,a}v\) has
valuation \(\mu_{j,a}\) on the omitted special initial
variable. Indeed, in its neighboring chart all other factors
of \eqref{IIIp1:eq:spectral-exchange-factors} and \(x_k'\) are units
at that divisor. These valuations are the multiplicity vectors
in \eqref{IIIp1:eq:det-character-restriction}. For example, if
\(f_j=(T-\lambda_j)^n\) for every \(j\), then
\(\Cl(X_f)\simeq(\mathbb Z/n\mathbb Z)^m\), the initial
boundary has \(r\) prime divisors, and each special direction
has one such divisor with valuation \(n\).
\end{remark}

\section{The coupling and further questions}\label{IIIp1:sec:comparison}

The Gauss coordinates also describe the relation with the product of
the single-matrix seeds. Invert all the internal prefix minors and
then freeze them. Proposition~\ref{IIIp1:prop:gauss} gives a monomial
identification with that product. Mutating an internal prefix minor
adds a function depending on two adjacent blocks.

\begin{proposition}\label{IIIp1:prop:nonproduct}
Regard the single-matrix spectral coefficients and tail minors as a
coefficient field. A seam neighbor \(E_{j;i}\) is not a product of
rational functions belonging separately to the single-matrix blocks.
The same assertion holds after any spectral specialization in
\eqref{IIIp1:eq:fixed-polynomials}.
\end{proposition}
\begin{proof}
Let \(F_j\) be the rational field generated by the non-tail
single-matrix coordinates in block \(j\), over the field generated
by all tails and spectral coefficients. These blocks are algebraically
independent by Proposition~\ref{IIIp1:prop:gauss}; after specialization
this follows from Lemma~\ref{IIIp1:lem:fiber-charts}. Write
\(v_i\) for the single-matrix coordinate represented by
\(Z_{j;i,i+1}\), with \(v_n=1\), and write \(u_a\) for the
coordinate represented by \(Z_{j+1;a,n}\), with
\(u_n=d_n(J_{j+1})\). At the other endpoints,
\(v_1=\psi_{1,n-1}(J_j^t)\) and
\(u_1=\psi_{n-1,1}(J_{j+1}^t)\). Constant signs have no effect
on the following calculation. The monomial change in
Proposition~\ref{IIIp1:prop:gauss} transforms the seam exchange into,
up to a nonzero coefficient monomial,
\[
             v_i u_{i-1}+c\,v_{i-1}u_i,
\]
where \(c\) is a nonzero scalar times a Laurent monomial in the tail
minors and full determinants.
The omitted factor \(D_{j;i}\) also belongs to that field.
The two ratios
\(t=v_i/v_{i-1}\in F_j\) and
\(s=u_{i-1}/u_i\in F_{j+1}\) are nonconstant: each is a ratio
of two distinct independent coordinates, or of a coordinate and a
nonzero coefficient. After removing the separated factor
\(v_{i-1}u_i\), the expression is \(ts+c\).

There are derivations \(\partial_t\) and \(\partial_s\) of the
joint rational field, trivial on the coefficient field and on all
other blocks, such that \(\partial_t(t)=1\) and
\(\partial_s(s)=1\). For a ratio of two coordinates, differentiate
its numerator; for a coefficient divided by a coordinate,
differentiate the denominator. In either case multiply this partial
derivative by the inverse of its nonzero value on the ratio.
For a nonzero rational function \(h\), the notation
\(\partial\log h\) means \((\partial h)/h\). Direct calculation
gives
\[
 \partial_t\partial_s\log(ts+c)=\frac{c}{(ts+c)^2}\ne0.
\]
For a product of functions from separate blocks, this mixed
logarithmic derivative is zero. This proves the assertion. The
argument uses only the independence of the two blocks and this form
of \(c\). The tail minors remain nonzero independent coordinates,
and the fixed full determinants are nonzero, so both properties remain
valid after fixing the characteristic polynomials.
\end{proof}

The construction is compatible with the marked-variable framework
of \cite[Definition~3.5 and Proposition~4.9]{IIIp1:Voloshyn25}. Its marked
variables are the internal \(D_{j;i}\). Under the Gauss identification,
\[
 D_{j;i}=\prod_{a\le j}d_i(J_a),\qquad
 D_{m;i}=d_i(J_m)\prod_{a<m}d_i(J_a),
\]
and each inherited non-tail variable is its single-matrix counterpart
times a monomial in marked variables. Lemma~\ref{IIIp1:lem:extension}
verifies the additional neighboring Laurent containment required
for the marked directions. The fixed-fiber equality then follows
from the boundary calculation of Section~\ref{IIIp1:sec:fibers}.

\begin{problem}\label{IIIp1:prob:lower}
For which \(m,n\) and fixed characteristic polynomials is the algebra
generated over \(\C[z_2,\ldots,z_n]\) by all specialized cluster
variables equal to \(\C[X_f]\)?
\end{problem}

\begin{problem}\label{IIIp1:prob:moduli}
Identify the coupled seeds with cluster coordinates on a moduli space
of local systems, including the polynomial final boundary and the
strata with repeated eigenvalues.
\end{problem}

\appendix
\section{Poisson calculations}\label{IIIp1:sec:poisson}

We give the calculations underlying \eqref{IIIp1:eq:B-geometric}. Logarithmic expressions denote the rational differentials
$d\log f=df/f$.

\subsection{Two single matrix identities}

Write $E_{ab}=e_ae_b^t$ for the matrix units.
For an $n\times n$ matrix $J$, retain the bracket
\eqref{IIIp1:eq:single-hamiltonian}. Put $d_i=\Delta_i(J)$, with
$d_1=\det J$ and $d_{n+1}=1$, and set
\[
 v_k=\det J_{[k+1,n],[k,n-1]}\quad(1\leq k<n),
 \qquad v_n=1,
 \qquad u_a=J_{na}\quad(1\leq a\leq n).
\]
The $v_k$ and $u_a$ agree, up to the constant signs already specified,
with coordinates in \eqref{IIIp1:eq:single-frame}; $d_1$ is a Casimir and is
omitted from the geometric coordinate vectors. Write $\varepsilon_f$
for the corresponding geometric basis vector, with
$\varepsilon_1=\varepsilon_{d_1}=0$. Let
\[
 \alpha_i=\varepsilon_{v_i}-\varepsilon_{v_{i-1}},\qquad
 \beta_i=\varepsilon_{u_{i-1}}-\varepsilon_{u_i},\qquad
 \mathsf N_i=\varepsilon_{d_i}+\sum_{b=i+1}^n\varepsilon_{z_{ib}},
 \quad2\leq i\leq n.
\]

\begin{lemma}\label{IIIp1:lem:inverse-columns}
The geometric single matrix log bracket $\Omega_0$ is invertible. With
$K=\Omega_0^{-1}$ and the maps $F,\Gamma,H$ used in
Proposition~\ref{IIIp1:prop:coupled-matrix}, one has
\[
 KF=\alpha+FH,\qquad K\mathsf N=-\beta-\tfrac12F\Gamma.
\]
\end{lemma}

\begin{proof}
For a logarithmic differential $df$, write its Hamiltonian generator as
\[
 \xi_f=c_-(\nabla f\,J)-c_+(J\nabla f),\qquad \mathcal X_f(J)=[J,\xi_f].
\]
Let $F_k^{\mathrm{diag}}=\sum_{a=k}^nE_{aa}$. The gradient of
$\log d_k$ is supported on the trailing square block. In
$J\nabla\log d_k$ its off-diagonal block is strictly upper, and in
$\nabla\log d_k\,J$ it is strictly lower; both diagonal trailing
blocks are the identity. Therefore
\begin{equation}\label{IIIp1:eq:tail-generator}
 \xi_{\log d_k}=-F_k^{\mathrm{diag}}.
\end{equation}
This also represents the zero vector field when $k=1$.

For $k<n$, write $B_k=J_{[k+1,n],[k,n-1]}$ and define $t^{(k)}$ by
\[
 t^{(k)}_{[k,n-1]}=B_k^{-1}J_{[k+1,n],n},\qquad
 t^{(k)}_a=0\quad(a\notin[k,n-1]),\qquad
 \eta_k=e_n-t^{(k)}.
\]
Set $t^{(n)}=0$ and $\eta_n=e_n$. In the gradient of $\log v_k$,
rows lie in $[k,n-1]$ and columns in $[k+1,n]$. The product
$J\nabla\log v_k$ has identity diagonal block $[k+1,n]$ and no strict
lower part. The only strict upper part of $\nabla\log v_k\,J$ is
$t^{(k)}e_n^t$. Its diagonal block is $[k,n-1]$. Hence
\begin{equation}\label{IIIp1:eq:v-generator}
 \xi_{\log v_k}
 =-t^{(k)}e_n^t
  -\tfrac12(F_k^{\mathrm{diag}}+F_{k+1}^{\mathrm{diag}}-E_{nn}).
\end{equation}
For $k=n$, the right side is zero and the formula still holds.

Consider
\[
 g_i=\log v_i-\log v_{i-1}
       +\tfrac12(\log d_{i-1}-\log d_{i+1}).
\]
Equations \eqref{IIIp1:eq:tail-generator} and \eqref{IIIp1:eq:v-generator} cancel
every diagonal term, giving
\begin{equation}\label{IIIp1:eq:g-vector-field}
 \mathcal X_{g_i}(J)=[J,w_ie_n^t],\qquad w_i=\eta_i-\eta_{i-1}.
\end{equation}
The definition of $t^{(k)}$ implies
\begin{equation}\label{IIIp1:eq:w-properties}
 \operatorname{supp}(w_i)\subset[i-1,n-1],\qquad
 (w_i)_n=0,\qquad (Jw_i)_{[i+1,n]}=0.
\end{equation}

Every strict $h_{ab}(J^t)$ has rows $[b,n]$ and columns
$[a,a+n-b]$ as a minor of $J$. These rows include the last row, whereas
these columns exclude the last column. The $Jw_ie_n^t$ term of
\eqref{IIIp1:eq:g-vector-field} is consequently absent from this minor.
The other term adds multiples of its last row to its other rows, and
leaves that last row unchanged. Thus $\mathcal X_{g_i}$ fixes all strict $z$.
It also fixes every $\psi_{kl}(J^t)$. Indeed, after transposition,
\eqref{IIIp1:eq:g-vector-field} is conjugation by a strictly lower triangular
matrix. If $L$ is lower unitriangular, then $Le_n=e_n$ and the spaces
spanned by the last $k$ and last $l$ standard vectors are preserved with
determinant one. In $\Phi_{kl}(LUL^{-1})$, factor $L$ from all columns;
the remaining changes of the first two blocks are triangular column
operations with determinant one. The last block uses $L^{-1}e_n=e_n$.
This proves the required invariance directly from the determinant.

It remains to compute the action on $d_l$. If $l<i$, both the support of
$w_i$ and the last column lie inside the trailing $l$ block, so the
restriction of \eqref{IIIp1:eq:g-vector-field} is an internal commutator and
has zero determinant derivative. If $l>i$, the first term vanishes there
by \eqref{IIIp1:eq:w-properties}, and the second is a determinant-preserving
last-row operation. For $l=i$, let $B=J_{[i,n],[i,n]}$. Then
\[
 B(\eta_i)_{[i,n]}=c e_1,\qquad
 (J\eta_{i-1})_{[i,n]}=0
\]
for a scalar $c$. Since the last component of $\eta_i$ is $1$,
$c(B^{-1})_{n-i+1,1}=1$. The first term in
\eqref{IIIp1:eq:g-vector-field} therefore contributes exactly $1$ to
$\mathcal X_{g_i}\log\det B$, and its second term contributes zero. We have shown
\begin{equation}\label{IIIp1:eq:first-Hamiltonian-identity}
 \Omega_0\left(\alpha_i+\tfrac12\varepsilon_{d_{i-1}}
                -\tfrac12\varepsilon_{d_{i+1}}\right)
 =\varepsilon_{d_i}.
\end{equation}

For the second identity, define
\[
 f_i=\log u_i-\log u_{i-1}-\log d_i
       +\tfrac12(\log d_{i-1}+\log d_{i+1}).
\]
Since $\nabla\log u_a=E_{a,n}/u_a$, substitution into
\eqref{IIIp1:eq:single-hamiltonian} gives
\[
 \xi_{\log u_a}
 =-\sum_{b>a}(u_b/u_a)E_{ab}-\tfrac12(E_{aa}+E_{nn}).
\]
The diagonal terms cancel in $\xi_{f_i}$, leaving
\begin{equation}\label{IIIp1:eq:second-generator}
 S_i=\sum_{b\geq i}(u_b/u_{i-1})E_{i-1,b}
       -\sum_{b>i}(u_b/u_i)E_{ib}.
\end{equation}
This is strictly upper triangular. Hence $\mathcal X_{f_i}$ fixes every
$\psi_{kl}(J^t)$ by the preceding lower unitriangular calculation.

We compute $[J,S_i]$ on $h_{ab}(J^t)$ also when $a=b$. Its row interval
is the tail $[b,n]$, and its column interval is
$I=[a,a+n-b]$. The term $-S_iJ$ consists of additions of later rows to
earlier rows in the same tail, so contributes zero. Put
$\zeta=e_{i-1}/u_{i-1}-e_i/u_i$; then $(J\zeta)_n=0$.
If $I$ contains both $i-1$ and $i$, the term $JS_i$ is an internal
strictly triangular column operation, with trace zero. If $I$ lies
strictly to the right of $i$, its contribution is
$(J\zeta)_{[b,n]}u_I^t$, an addition of multiples of the last row to
the other rows. If $I$ ends before $i$, the contribution is zero.
The only remaining case is $a=i$. In that case the contribution is
\[
 (J\zeta)_{[b,n]}u_I^t+J_{[b,n],i}e_1^t.
\]
The first summand has zero determinant derivative, and the second scales
the first column with infinitesimal coefficient $1$. Consequently
\[
 \mathcal X_{f_i}\log h_{ab}(J^t)=\delta_{ai}\quad(2\leq a\leq b\leq n).
\]
This includes the tail variables, and proves
\begin{equation}\label{IIIp1:eq:second-Hamiltonian-identity}
 \Omega_0(-\beta_i-\tfrac12F\Gamma_i)=\mathsf N_i.
\end{equation}

The single matrix GSV compatibility provides, for every inherited
mutable coordinate $k$, a column $b_k$ such that
\[
 \Omega_0b_k=\begin{cases}
 n\varepsilon_k,&\text{at }\psi_{11},\\
 \varepsilon_k,&\text{otherwise}.
 \end{cases}
\]
In the row and quiver convention of \cite[Section~6.2]{IIIp1:GSV18}, the
corresponding logarithmic pairing is $-\delta_{uv}$; a special row is
scaled by its degree as in Section~2.1 of that paper. Transposition of
the matrix variable reverses the bracket, since
$c_-(Z)^t=-c_+(Z^t)$ and $c_+(Z)^t=-c_-(Z^t)$. Thus the transposed
coordinates used here have the displayed positive diagonal. Equation
\eqref{IIIp1:eq:first-Hamiltonian-identity} supplies preimages of every
remaining, tail, coordinate. These columns form a right inverse of
the square matrix $\Omega_0$; hence it is invertible.
Multiplication of \eqref{IIIp1:eq:first-Hamiltonian-identity} and
\eqref{IIIp1:eq:second-Hamiltonian-identity} by that inverse proves the lemma.
\end{proof}

For use in \eqref{IIIp1:eq:Omega-mix}, the conjugation weight matrix of the
single frame is $W=QF^t\Omega_0$. To verify this formula, use
\eqref{IIIp1:eq:tail-generator}: the Hamiltonian field of $d_i$ is
$\{J,\log d_i\}=-[J,F_i^{\mathrm{diag}}]$. If $w(t)$ is the weight
of a coordinate under $J\mapsto hJh^{-1}$, then
\[
 \{\log d_i,\log t\}=-\sum_{a\geq i}w(t)_a.
\]
The weights sum to zero. Taking successive differences of these tail
sums, including the first and last entries, gives exactly the formula
for $W$. In particular the tails have zero weights and
$F^t\Omega_0F=0$.

\subsection{A regular tensor and its Gauss transformation}

Identify $\mathfrak g=\Mat_n$ and its dual by the trace pairing, and
write a superscript $*$ for the corresponding transpose of an operator.
Write $\operatorname{Ad}_g(E)=gEg^{-1}$. Thus $C^*=-C$, $c_-^*=-c_+$, and
$(\operatorname{Ad}_g)^*=\operatorname{Ad}_{g^{-1}}$.
For a matrix $J$, let
\[
 \mathsf a_J(E)=[J,E].
\]
The single matrix tensor in \eqref{IIIp1:eq:single-hamiltonian} is the sum of
$\mathsf a_J C\mathsf a_J^*$ and the equivariant tensor
\begin{equation}\label{IIIp1:eq:quasi-component}
 (P_J^0)_{(a,b),(c,d)}
 =\tfrac12\bigl(\delta_{ad}(J^2)_{cb}-\delta_{cb}(J^2)_{ad}\bigr).
\end{equation}
Denote this sum by $P_J$. The identity follows by contracting both sides
with a trace gradient. On $V$,
define a regular skew tensor $P$ with diagonal blocks
$P_{K_j}^0+\mathsf a_{K_j}C\mathsf a_{K_j}^*$ and upper mixed blocks
\begin{equation}\label{IIIp1:eq:fused-tensor}
 P_{ij}=\mathsf a_{K_i}c_-\mathsf a_{K_j}^*\qquad(i<j).
\end{equation}
The lower blocks are negative transposes. Every displayed coefficient
is polynomial in matrix entries. In particular this tensor is defined
on all of $V$.

\begin{proposition}\label{IIIp1:prop:fusion-decoupling}
The tensor \eqref{IIIp1:eq:fused-tensor} is Poisson. Under the Gauss
isomorphism of Proposition~\ref{IIIp1:prop:gauss}, it becomes
\begin{equation}\label{IIIp1:eq:decoupled-Poisson}
 \sum_{j=1}^mP_{J_j}
 -\tfrac12\sum_{i<j}\sum_{a=1}^n
       \mathsf a_{J_i}(E_{aa})\wedge\mathsf a_{J_j}(E_{aa}).
\end{equation}
Its geometric log bracket is \eqref{IIIp1:eq:Omega-mix} before the monomial
change and $\Omega$ afterwards. Every characteristic coefficient of
every $K_j$ is a Casimir.
\end{proposition}

\begin{proof}
We prove the change of tensor as an operator identity. For a prefix
product $M$ write $S=\operatorname{Ad}_M$, let
$\theta=M^{-1}dM$ be its left Maurer form, and let $\mathsf a$ denote
simultaneous conjugation on the prefix. Then
\begin{equation}\label{IIIp1:eq:moment-identities}
 \theta\mathsf a=I-S^{-1},\qquad
 P\theta^*=\mathsf a Q_M,\qquad Q_M=c_--c_+S.
\end{equation}
The first identity follows by differentiating conjugation. For one
matrix, a covector $\theta^*\xi$ has trace gradient $\xi M^{-1}$;
substitution in \eqref{IIIp1:eq:single-hamiltonian} proves the second.
For completeness it is preserved under taking an ordered product.
If $M=ab$, then
$\theta_M=S_b^{-1}\theta_a+\theta_b$. Using the mixed block
$\mathsf a_a c_-\mathsf a_b^*$, the two components of
$P\theta_M^*$ have coefficients
\[
 Q_aS_b+c_-(I-S_b)=c_--c_+S_aS_b,
 \qquad
 c_+(I-S_a)S_b+Q_b=c_--c_+S_aS_b,
\]
respectively. These are $Q_M$, proving \eqref{IIIp1:eq:moment-identities}
for every prefix.

Consider that prefix as the first space and the next matrix $k$ as the
second space. On the Gauss open write $M=RT$, with $R$ upper triangular
and $T$ lower unitriangular, and replace $k$ by $y=TkT^{-1}$.
Put
\[
 L=\operatorname{Ad}_T,\qquad U=\pi_-L,\qquad U^*=L^{-1}\pi_+.
\]
Differentiation of $M=RT$ gives
\[
 dT\,T^{-1}=\pi_-\operatorname{Ad}_T(\theta)=U\theta.
\]
The derivative of $y$ along the first space is therefore
$-\mathsf a_yU\theta$, while its derivative along the second space
transports the conjugation action by $L$.

Using \eqref{IIIp1:eq:moment-identities}, the new mixed coefficient, before
applying either conjugation action, is
\[
 -Q_MU^*+c_-L^{-1}.
\]
Now $SL^{-1}=\operatorname{Ad}_R$, and upper triangular conjugation
preserves the strictly upper subspace. Hence
$c_+SU^*=c_+\operatorname{Ad}_R\pi_+=0$, and
\begin{equation}\label{IIIp1:eq:mixed-operator-cancellation}
 -Q_MU^*+c_-L^{-1}
 =c_-L^{-1}(I-\pi_+)=-\tfrac12\pi_0.
\end{equation}
The last equality holds on all three triangular subspaces: lower
conjugation preserves the strict lower subspace and sends a diagonal
matrix to itself plus a strictly lower matrix. Thus the new mixed block
is exactly $-\mathsf a\pi_0\mathsf a_y^*/2$.

We also compute the new diagonal block of the second space. The tensor
$P_k^0$ in \eqref{IIIp1:eq:quasi-component} is equivariant, so its transported
part is $P_y^0$. The remaining Lie algebra coefficient is
\begin{align*}
 E={}&LCL^{-1}+U(I-S^{-1})Q_MU^*\\
    &-U(I-S^{-1})c_-L^{-1}-Lc_+(I-S)U^*.
\end{align*}
Equation \eqref{IIIp1:eq:mixed-operator-cancellation} gives
$Q_MU^*=c_-L^{-1}+\pi_0/2$. Also
\[
 US^{-1}\pi_0=\pi_-\operatorname{Ad}_{R^{-1}}\pi_0=0,\qquad
 c_+SU^*=0.
\]
It follows that
\[
 E=LCL^{-1}+\tfrac12U\pi_0-Lc_+U^*
  =Lc_+L^{-1}(I-\pi_+)-\tfrac12I+\tfrac12\pi_-L\pi_0.
\]
On the strict lower subspace the first term is the identity and the
last term vanishes, so $E=I/2$. On the strict upper subspace the first
and last terms vanish, so $E=-I/2$. On a diagonal matrix $h$, the first
term is $h-Lh/2$; hence
\[
 Eh=(h-Lh+\pi_-Lh)/2=0.
\]
Thus $E=C$. The second diagonal block is exactly the standard tensor
$P_y$.

Apply this two-space calculation successively. Gauss decomposition is
equivariant under diagonal conjugation: uniqueness gives
$T(hMh^{-1})=hT(M)h^{-1}$ for diagonal $h$. The only surviving mixed
operator after each step is $-\pi_0/2$, so this diagonal equivariance
is precisely what is required at the next step. The result is
\eqref{IIIp1:eq:decoupled-Poisson}.

Each $P_{J_j}$ is the standard single matrix Poisson tensor
\cite[Sections~3.4 and~6.2]{IIIp1:GSV18}. Diagonal conjugation preserves it,
as is also immediate from the triangular projections in
\eqref{IIIp1:eq:single-hamiltonian}. The diagonal infinitesimal actions
commute. Therefore every Schouten bracket between distinct terms in
\eqref{IIIp1:eq:decoupled-Poisson} vanishes, and that tensor is Poisson.
The polynomial tensor $P$ is Poisson on the dense Gauss open, hence
its polynomial Jacobi identities hold on all of $V$.

For torus homogeneous functions the mixed term in
\eqref{IIIp1:eq:decoupled-Poisson} is the product of their weights multiplied
by $-1/2$. Its log matrix is therefore
$-W^tW/2$, giving \eqref{IIIp1:eq:Omega-mix}. The monomial transformation
then gives $\Omega$. Finally, every self Hamiltonian field and every
mixed field is a conjugation field on each matrix factor. Characteristic
coefficients are invariant under conjugation, proving the Casimir
assertion.
\end{proof}

\endgroup

\clearpage
\part{Upper cluster structures on nodal Hom spaces}
\begingroup
\let\theorem\ClusterTwotheorem
\let\endtheorem\endClusterTwotheorem
\let\proposition\ClusterTwoproposition
\let\endproposition\endClusterTwoproposition
\let\lemma\ClusterTwolemma
\let\endlemma\endClusterTwolemma
\let\corollary\ClusterTwocorollary
\let\endcorollary\endClusterTwocorollary
\let\definition\ClusterTwodefinition
\let\enddefinition\endClusterTwodefinition
\let\remark\ClusterTworemark
\let\endremark\endClusterTworemark
\let\example\ClusterTwoexample
\let\endexample\endClusterTwoexample
\let\problem\ClusterTwoproblem
\let\endproblem\endClusterTwoproblem
\let\conjecture\ClusterTwoconjecture
\let\endconjecture\endClusterTwoconjecture
\let\Z\ClusterTwoZ
\let\Q\ClusterTwoQ
\let\C\ClusterTwoC
\let\N\ClusterTwoN
\let\A\ClusterTwoA
\let\P\ClusterTwoP
\let\Hom\ClusterTwoHom
\let\End\ClusterTwoEnd
\let\Ext\ClusterTwoExt
\let\Spec\ClusterTwoSpec
\let\diag\ClusterTwodiag
\let\tr\ClusterTwotr
\let\rank\ClusterTworank
\let\sgn\ClusterTwosgn
\let\ord\ClusterTwoord
\let\gr\ClusterTwogr
\setlist[enumerate]{itemsep=2pt,topsep=4pt}
\setlist[itemize]{itemsep=2pt,topsep=4pt}
\ClusterPartContents{cpart2}

\section{Introduction}

Let $C$ be the rational nodal curve obtained by identifying $0$ and
$\infty$ on $\P^1$. We construct upper cluster structures on spaces of
morphisms between two explicit vector bundles on $C$. The bundles have
adjacent ranks and the same degree. Their morphisms form an affine space,
and their coefficient matrices determine a staircase of minors. These
minors give an ordinary cluster seed compatible with the natural
projective Hom Poisson structure. A reconstruction from consecutive
pivots gives both the classical coordinate ring and an integral quantum
deformation as upper cluster algebras.

\subsection{Bundles, Poisson brackets, and cluster structures}

Atiyah classified vector bundles on a smooth elliptic curve
\cite{IIIp2:Atiyah}. Quadratic
algebras associated with elliptic curves arose in Sklyanin's work on the
Yang--Baxter equation \cite{IIIp2:Sklyanin}. Odesskii and Feigin constructed
families of elliptic algebras depending on coprime discrete parameters
\cite{IIIp2:OF1989}; Feigin and Odesskii subsequently related these algebras
and their semiclassical brackets to vector bundles and extension spaces
\cite{IIIp2:FO1995}. This provides a geometric setting in which a polynomial
coordinate ring carries a distinguished quadratic Poisson structure.

Polishchuk constructed Poisson structures on moduli spaces of triples
consisting of two bundles and a morphism, and studied their changes under
Fourier--Mukai transforms and birational modifications
\cite{IIIp2:Polishchuk1998}. In particular, projectivized spaces of sections
and extensions occur in the same theory. The ranks and degrees of a pair
retain numerical information under the $SL_2(\Z)$ action: its determinant
and a residue class distinguish pairs with the same dimension of Hom.
For the adjacent-rank pair considered here, the corresponding section
residue is
\begin{equation}\label{IIIp2:intro:residue}
 r\equiv n(n+1)^{-1}\pmod N.
\end{equation}
We compute this invariant and its relation to the rank-two section
family in Proposition~\ref{IIIp2:cmp:rankorbit}.

Singular genus-one curves admit parallel geometric constructions.
Burban and Kreussler developed Fourier--Mukai transforms on nodal
Weierstrass cubics and obtained the corresponding $SL_2(\Z)$ action up
to shifts \cite{IIIp2:BK}. Bodnarchuk, Drozd, and Greuel classified simple
bundles on reduced plane cubic curves in terms of their rank,
multidegree, and determinant \cite{IIIp2:BDG}. Burban, Galinat, and Stolin
used simple bundles on a nodal cubic to construct quasi-trigonometric
solutions of the classical Yang--Baxter equation \cite{IIIp2:BGS}.
Hua and Polishchuk established the Poisson construction for complexes of
bundles on Gorenstein Calabi--Yau curves \cite[Section~3.2 and
Theorems~3.4--3.5]{IIIp2:HPbos}. Their later work relates specified extension
spaces on Kodaira cycles to Grassmannians with a twisted standard
Poisson bracket \cite[revised arXiv version, Theorem~3.2.2]{IIIp2:HPHom}. We use the
Gorenstein construction to identify the geometric bracket, and compute
its coefficients for the particular clutching matrices below.

Finkelberg, Kuznetsov, and Rybnikov studied a moduli problem on a
nodal genus-one curve giving trigonometric zastava, computed its
natural Poisson bracket, and proposed generalized minors as cluster
coordinates \cite{IIIp2:FKR}. Thus nodal moduli spaces and their
Poisson-compatible cluster coordinates already form an established
direction of investigation. The affine space treated here is the
fixed Hom space of \eqref{IIIp2:intro:bundles}.

Cluster algebras were introduced by Fomin and Zelevinsky to organize
exchange relations and the Laurent phenomenon \cite{IIIp2:FZ1}.
Berenstein, Fomin, and Zelevinsky introduced upper cluster algebras and
proved upper-bound invariance under the full-rank hypothesis
\cite[Proposition~1.8 and Corollary~1.9]{IIIp2:BFZ}. Berenstein and
Zelevinsky developed the quantum theory, including compatible skew
forms and quantum upper-bound invariance \cite{IIIp2:BZ}. These results
reduce a full upper-algebra identity to a calculation with the initial
seed and its neighbors when the required rank and coefficient
hypotheses hold.

Determinantal coordinates on periodic matrices supply an important
class of examples. Gekhtman, Shapiro, and Vainshtein constructed
generalized cluster structures using periodic staircase matrices
\cite{IIIp2:GSV1}. They proved completeness and Poisson compatibility for
the associated periodic band-matrix structures in
\cite[Theorem~5.1]{IIIp2:GSV2}. Those spaces have invertible outer-diagonal
entries and a distinguished generalized exchange. Their subsequent
work constructs a complete almost-cluster structure on the full matrix
space for a Cremmer--Gervais Poisson bracket
\cite[Theorem~2.25]{IIIp2:GSV2026}. Generalized Hurwitz matrices and their
Euclidean algorithms provide a related setting for matrix
elimination \cite{IIIp2:HKK}.

In the present Hom space, the bundle endpoint equations prescribe both
zero coefficients and repeated coefficients. We derive the resulting
mask from these equations. The seed has ordinary two-term exchanges,
and its frozen determinant is a polynomial coordinate in every
Laurent chart. Two finite cyclic recursions reconstruct every original
coefficient, including along the resultant divisor. These recursions
are the step that connects the staircase seed to the entire affine
Hom space.

For quantization, Goodearl and Yakimov constructed quantum cluster
structures on symmetric CGL extensions and identified these algebras
with their upper counterparts \cite{IIIp2:GY}. Their integral theory also
proves the equality over integral parameter rings, with prescribed
choices of noninvertible frozen variables
\cite[Theorem~4.8]{IIIp2:GYintegral}. In our coefficient coordinates, a
cyclic support condition on the semiclassical bracket obstructs every
symmetric CGL ordering; see Proposition~\ref{IIIp2:cmp:interval} and
Corollary~\ref{IIIp2:cmp:cgl}. We establish the quantum identity by an
ordered reconstruction and a direct calculation in every adjacent
quantum chart.
Chirvasitu, Kanda, and Smith proved polynomial-ring Hilbert series
and Koszulness for Feigin--Odesskii algebras at nontorsion elliptic
parameters \cite{IIIp2:CKS}. Their trigonometric degenerations provide
the comparison problem in Problem~\ref{IIIp2:cmp:quantizationproblem}.

Upper cluster structures on sections of rank-two nodal bundles,
together with their quantizations, were constructed in
\cite[Part~IV]{IIIp2:TangPhenomena}. That work also describes explicit
simple bundles of arbitrary coprime rank and degree. Here the
coefficient space is the Hom between the specified adjacent-rank
bundles, and the proof applies to all the coprime parameters in
\eqref{IIIp2:intro:parameters}. The dependence of the mask on these
parameters is essential: for example, the raw labels $-12$ and $30$
vanish when $(n,N)=(4,11)$. The classical inverse, the geometric
bracket calculation, and the quantum boundary calculation all use this
same mask.

\subsection{Statements}

Fix a field $k$ of characteristic zero and integers
\begin{equation}\label{IIIp2:intro:parameters}
 n\ge2,\qquad N\ge2n+1,\qquad \gcd(N,n(n+1))=1.
\end{equation}
In particular, $N$ is odd. Let $C=\P^1_k/(0\sim\infty)$, with the
dualizing differential $dt/t$. Let $C_m$ send the $j$th standard
coordinate vector of $k^m$ to the $(j+1\bmod m)$th, with indices
$0\le j<m$. Define bundles $E,F$ by the
normalizations and endpoint identifications
\begin{equation}\label{IIIp2:intro:bundles}
\begin{aligned}
 \widetilde E&=\bigoplus_{c=0}^{n}
 \mathcal O_{\P^1}\!\left(\left\lceil\frac{N-c}{n+1}\right\rceil\right),
 &v(\infty)&=C_{n+1}^{N}v(0),\\
 \widetilde F&=\bigoplus_{r=0}^{n-1}
 \mathcal O_{\P^1}\!\left(\left\lceil\frac{N-r}{n}\right\rceil\right),
 &w(\infty)&=C_n^{N}w(0).
\end{aligned}
\end{equation}
We use endpoint frames in which a polynomial section has its constant
coefficient at $0$ and its top coefficient at $\infty$.

For a seed $\Sigma$ with $N-1$ mutable variables and one frozen
variable $H$, write
\begin{equation}\label{IIIp2:intro:upperdefinition}
 \mathcal U^{\mathrm{pol}}_k(\Sigma)
 =\bigcap_{\Sigma'\sim\Sigma}
 k[x_1(\Sigma')^{\pm1},\ldots,x_{N-1}(\Sigma')^{\pm1},H],
\end{equation}
where the intersection is inside the common rational function field
and $\Sigma'\sim\Sigma$ means a finite sequence of ordinary seed
mutations. The superscript records the polynomial convention for the
frozen variable.

\begin{theorem}\label{IIIp2:intro:classical}
The bundles in \eqref{IIIp2:intro:bundles} have degree $N$, are simple, and
their Hom space $V=\Hom_C(E,F)$ has coefficient coordinates
$y_0,\ldots,y_{N-1}$ identifying it with $\A^N_k$.
The staircase of these coefficients has prefix minors
$F_1,\ldots,F_N$ and defines an ordinary seed $\Sigma_{n,N}$ with
mutable variables $F_1,\ldots,F_{N-1}$ and frozen variable $H=F_N$.
It satisfies
\begin{equation}\label{IIIp2:intro:mainequality}
 k[V]=k[y_0,\ldots,y_{N-1}]
 =\mathcal U^{\mathrm{pol}}_k(\Sigma_{n,N}).
\end{equation}
The compatible bracket is a homogeneous quadratic Poisson bracket
$\Pi$ of generic rank $N-1$, with Casimir $H$. Relative to the
coefficient volume $dy_0\wedge\cdots\wedge dy_{N-1}$, the tensor
$\Pi/N$ is the divergence-free affine lift of the projective
Hom Poisson bracket defined by $dt/t$.
\end{theorem}

The entries of the staircase, the exchange matrix, and its compatible
skew form are given explicitly in the next sections. In an interior
direction the exchange reads
\begin{equation}\label{IIIp2:intro:exchange}
 F_sF'_s=
 F_{s-n-1}F_{s+1}F_{s+n}
 +F_{s-n}F_{s-1}F_{s+n+1}.
\end{equation}
The endpoint formulas include the seam between the two repeated
boundary blocks. The determinant $H$ is the resultant of the bundle
map: $H(M)\ne0$ precisely when $M:E\to F$ is surjective.

Let $R_q=\Z[q^{\pm1}]$. For an integral skew form $L$, our convention
for a based quantum torus is
\begin{equation}\label{IIIp2:intro:quantumconvention}
 M(u)M(v)=q^{L(u,v)}M(u+v).
\end{equation}
A mixed quantum chart is the $R_q$-span of its based monomials with
arbitrary mutable exponents and nonnegative frozen exponent. The
quantum upper algebra $\mathcal U^{\mathrm{pol}}_{q,R_q}$ is the
intersection of these charts over all seeds in the mutation class.

\begin{theorem}\label{IIIp2:intro:quantum}
The ordered Routh reconstruction defines elements
$Y_0,\ldots,Y_{N-1}$ in the initial mixed quantum chart of
$\Sigma_{n,N}$. The algebra
\[
 A_q=R_q\langle Y_0,\ldots,Y_{N-1}\rangle
\]
has homogeneous quadratic defining relations and $R_q$-basis
\[
 Y_0^{a_0}\cdots Y_{N-1}^{a_{N-1}},
 \qquad (a_0,\ldots,a_{N-1})\in\Z_{\ge0}^{N}.
\]
Moreover,
\begin{equation}\label{IIIp2:intro:quantumupper}
 A_q=\mathcal U^{\mathrm{pol}}_{q,R_q}(\Sigma_{n,N}).
\end{equation}
Every quantum cluster variable is an $R_q$-polynomial in the $Y_i$.
The specialization at $q=1$ identifies $Y_i$ with $y_i$ and gives
$\Z[y_0,\ldots,y_{N-1}]$. After scalar extension to $k$, its
semiclassical bracket, defined by
\[
 \{\bar a,\bar b\}
 =\left.\frac{ab-ba}{q-q^{-1}}\right|_{q=1},
\]
is $\Pi$.
\end{theorem}

The proofs follow the coefficient matrix. Its integer height makes
the leading determinant terms explicit and gives irreducibility and
coprimality. A rectangular Gaussian factorization produces two
recursions, with cyclic steps $N$ modulo $n+1$ and modulo $n$; these
give an inverse without a denominator in $H$. Divisorial calculations
then identify the classical upper algebra. The geometric part computes
the Hom tensor independently and identifies it by its logarithmic
term, cyclic symmetry, and resultant Casimir. Finally, the
reconstruction is performed in a free group algebra, and two local
matrix transformations prove membership in all adjacent quantum
charts. A finite-support specialization argument gives the PBW basis,
and a leading-term argument gives the integral form.

\section{The adaptive staircase}\label{IIIp2:cl:setup}

Let $k$ be a field of characteristic zero. Throughout the paper,
\begin{equation}\label{IIIp2:cl:parameters}
 n\ge2,\qquad N\ge2n+1,\qquad \gcd(N,n(n+1))=1.
\end{equation}
In particular, $N$ is odd. For an integer $x$ and a positive integer $m$,
$[x]_m$ denotes the representative of $x$ modulo $m$ in $\{0,\ldots,m-1\}$.
Set $\ell=n(n+1)$ and $\Gamma=n\Z_{\ge0}+(n+1)\Z_{\ge0}$.

\subsection{The coefficient mask and its height}

Define, for every $t\in\Z$,
\begin{equation}\label{IIIp2:cl:denumerant}
 c(t)=\frac{t}{\ell}+1-\frac{[t]_n}{n}
                   -\frac{[-t]_{n+1}}{n+1}.
\end{equation}

\begin{lemma}\label{IIIp2:cl:denumerant-lemma}
The function $c$ is integer-valued. For $t\ge0$, it counts the pairs
$(u,v)\in\Z_{\ge0}^2$ such that $nu+(n+1)v=t$. It satisfies
\begin{equation}\label{IIIp2:cl:denumerant-identities}
 c(t+\ell)=c(t)+1,\qquad c(-t-2n-1)=-c(t),\qquad
 c(t)=0\quad(-2n\le t\le-1).
\end{equation}
The set of zeros of $x\mapsto c(x-2n)$ is
\begin{equation}\label{IIIp2:cl:zero-grid}
 E_0=\{n+(n+1)r-nc:0\le r<n,\ 0\le c\le n\}.
\end{equation}
It has one element in each residue class modulo $\ell$, and its minimum
and maximum are $-n(n-1)$ and $\ell-1$.
\end{lemma}

\begin{proof}
Put $r=[t]_n$ and $a=(t-(n+1)r)/n$. Since
$[a]_{n+1}=[-t]_{n+1}$, equation~\eqref{IIIp2:cl:denumerant} becomes
$c(t)=\lfloor a/(n+1)\rfloor+1$. This proves integrality for all $t$.
When $t\ge0$, every representation has
$v=r+nq$, $u=a-(n+1)q$. Here $q\ge0$, and $a\ge-(n-1)$, so the number
of permitted $q$ is exactly the displayed floor expression, including
the case in which it is zero. The first two identities
in~\eqref{IIIp2:cl:denumerant-identities} follow by reducing the arguments in
\eqref{IIIp2:cl:denumerant}. For $-2n\le t\le-1$, write $t=qn+r$ with
$0\le r<n$. Then $q\in\{-2,-1\}$ and $a=q-r\in[-n-1,-1]$, so $c(t)=0$.

For $x=n+(n+1)r-nc$ in~\eqref{IIIp2:cl:zero-grid}, the corresponding value of
$a$ for $t=x-2n$ is $-c-1$. Thus $c(x-2n)=0$.
Reduction modulo $n$ determines $r$, and reduction modulo $n+1$
determines $c$; hence the $\ell$ grid labels are distinct modulo $\ell$.
The first identity in~\eqref{IIIp2:cl:denumerant-identities} implies that each
residue class has at most one zero. The extrema follow by taking
$(r,c)=(0,n)$ and $(n-1,0)$.
\end{proof}

Choose $\Q$-valued functions $\rho$ on $\Z/n\Z$ and $\kappa$ on
$\Z/(n+1)\Z$, with $\rho_0=\kappa_0=0$, satisfying
\begin{align}
 \rho_{[r+N]_n}-\rho_r
   &=N\left(\frac{n-1}{2n}-\frac r n\right),
       &&0\le r<n,\label{IIIp2:cl:rho}\\
 \kappa_{[t+N]_{n+1}}-\kappa_t
   &=N\left(\frac{n}{2(n+1)}
           -\frac{[-t-2]_{n+1}}{n+1}\right),
       &&0\le t\le n.\label{IIIp2:cl:kappa}
\end{align}
The right sides sum to zero. Both additions by $N$ are single cycles,
so these equations determine $\rho$ and $\kappa$. Define
\begin{equation}\label{IIIp2:cl:extended-height}
 h_{\rm ext}(x)=\frac{x^2-(N+2n-1)x}{2\ell}
                     +\rho_{[x]_n}+\kappa_{[x]_{n+1}},
 \qquad h_i=h_{\rm ext}(i)\quad(0\le i<N).
\end{equation}
Write $h=(h_0,\ldots,h_{N-1})$.
We extend the subscripts on $h_i$, and later on $y_i$ and $e_i$, modulo
$N$; Kronecker deltas on these indices use the same convention.
Substitution of~\eqref{IIIp2:cl:rho}--\eqref{IIIp2:cl:kappa} gives
\begin{equation}\label{IIIp2:cl:height-difference}
 h_{\rm ext}(x+N)-h_{\rm ext}(x)=N c(x-2n).
\end{equation}
Indeed, the difference of the quadratic terms is
$N(x-n+\tfrac12)/\ell$, and adding the two prescribed periodic
differences gives $N$ times~\eqref{IIIp2:cl:denumerant} at $x-2n$.

Let $e_0,\ldots,e_{N-1}$ be the standard basis of $\Z^N$, and put
\begin{equation}\label{IIIp2:cl:theta}
 \theta_i=-e_i-e_{i+1}+e_{i-n}+e_{i+n+1}.
\end{equation}

\begin{lemma}\label{IIIp2:cl:height-integral}
The numbers $h_i$ are integers and
\begin{equation}\label{IIIp2:cl:theta-height}
 \langle h,\theta_i\rangle=1-N\delta_{i,n-1}.
\end{equation}
Moreover, $h_{\rm ext}(x)\ge h_{[x]_N}$ for all integers $x$.
Equality holds precisely when every step of length $N$ between $x$ and
$[x]_N$ crosses a label in $E_0$.
\end{lemma}

\begin{proof}
Before reducing arguments modulo $N$, the $\theta$-difference of the
quadratic expression in~\eqref{IIIp2:cl:extended-height} is $1$.
The $n$-periodic terms cancel in pairs, as do the $(n+1)$-periodic
terms. The argument $i-n$ can be negative only for $0\le i<n$.
For $-n\le x<0$, reflection in~\eqref{IIIp2:cl:denumerant-identities} gives
$c(x-2n)=-c(-x-1)$, which is $-1$ for $x=-1$ and zero otherwise.
The arguments $i+n+1$ which exceed $N-1$ reduce to $[0,n]$;
their height differences involve $c$ on $[-2n,-n]$ and are zero.
The reduction of $i+1=N$ also has zero height difference.
Equation~\eqref{IIIp2:cl:height-difference} therefore gives
\eqref{IIIp2:cl:theta-height}.

For integrality, write $i=n-1+tn$ modulo $N$, $0\le t<N$, and define
$g_i=t-(N-1)/2$. These are integers of sum zero, with
$g_i-g_{i-n}=1-N\delta_{i,n-1}$. Integrating
\[
 h^{\Z}_{i+n+1}-h^{\Z}_i=g_i
\]
around the single cycle of step $n+1$, starting with $h^{\Z}_0=0$,
produces an integer solution of~\eqref{IIIp2:cl:theta-height}.
The cyclic operator on the left has Fourier symbol
$z^{-n}(1-z^n)(1-z^{n+1})$. Among the $N$th roots of unity this
vanishes only at $1$, by~\eqref{IIIp2:cl:parameters}. Its kernel over $\Q$
thus consists of constants. Consequently $h=h^{\Z}$.

For $x\ge0$, $c(x-2n)\ge0$, by the counting formula and the zero
interval in~\eqref{IIIp2:cl:denumerant-identities}. For $x<0$, reflection
gives $c(x-2n)=-c(-x-1)\le0$. The telescoping sum of
\eqref{IIIp2:cl:height-difference} along the path from $x$ to $[x]_N$
therefore has one sign. It vanishes exactly when each step has
$c(x-2n)=0$, equivalently when that step starts at a label of $E_0$.
\end{proof}

\begin{definition}\label{IIIp2:cl:mask}
In the polynomial ring $R=k[y_0,\ldots,y_{N-1}]$, define
\begin{equation}\label{IIIp2:cl:masked-coefficient}
 a_x=\begin{cases}
       y_{[x]_N},&h_{\rm ext}(x)=h_{[x]_N},\\
       0,&h_{\rm ext}(x)>h_{[x]_N}.
      \end{cases}
\end{equation}
The adaptive staircase is the row-finite matrix
\begin{equation}\label{IIIp2:cl:staircase}
 S_{rc}=a_{n+(n+1)r-nc}\qquad(r,c\ge0).
\end{equation}
For $s\ge1$, let $F_s$ be its leading $s\times s$ determinant, and let
$G_s$ be the determinant with rows $0,\ldots,s-2,s$ and columns
$0,\ldots,s-1$. We put $F_0=1$, $G_0=0$, and $H=F_N$.
\end{definition}

The mask has a finite description: from each $i\in[0,N-1]$, add $N$
as long as the previous label belongs to $E_0$, and subtract $N$ as long
as the new label belongs to $E_0$. The labels so obtained are exactly
the nonzero labels in~\eqref{IIIp2:cl:masked-coefficient}. They lie in
$[-n(n-1),N+\ell-1]$. In particular, all labels in $[0,N+2n-1]$
are allowed: an overflow label reduces once to $[0,2n-1]\subset E_0$.
Two useful zero rules are
\begin{align}
 a_x&=0 &&\text{if }x<0\text{ and }-x-1\in\Gamma,\label{IIIp2:cl:lower-zero}\\
 a_x&=0 &&\text{if }x=N+2n+\gamma,\quad\gamma\in\Gamma.\label{IIIp2:cl:upper-zero}
\end{align}
For the first rule the initial height increment is
$-Nc(-x-1)<0$; for the second, the final reduction has height decrement
$Nc(\gamma)>0$. Also,
\begin{equation}\label{IIIp2:cl:repeat-coefficient}
 a_{e+N}=a_e\qquad(e\in E_0),
\end{equation}
including the cases in which both sides vanish.

\subsection{Leading monomials and irreducibility}

For $u=(u_0,\ldots,u_{N-1})\in\Z^N$, write
$y^u=\prod_{i=0}^{N-1}y_i^{u_i}$ in the Laurent polynomial ring.

Give $y_i$ weight $h_i$. For every nonzero entry of $S$, its weight is
$h_{\rm ext}(n+(n+1)r-nc)$. Expanding~\eqref{IIIp2:cl:extended-height} gives
\begin{equation}\label{IIIp2:cl:monge}
 h(S_{rc})=R_0(r)+Q_0(c)-rc,
\end{equation}
where
\begin{align*}
 R_0(r)&=\frac{(n+1)r^2+(1-N)r}{2n}+\rho_{[r]_n},\\
 Q_0(c)&=\frac{nc^2+(N-1)c-(N+n-1)}{2(n+1)}
                          +\kappa_{[c-1]_{n+1}}.
\end{align*}
For a nonzero term indexed by a permutation $\sigma$ of
$\{0,\ldots,s-1\}$, its weight
relative to the diagonal term is therefore
\begin{equation}\label{IIIp2:cl:permutation-height}
 \sum_{r=0}^{s-1}r^2-\sum_{r=0}^{s-1}r\sigma(r)
       =\frac12\sum_{r=0}^{s-1}(r-\sigma(r))^2.
\end{equation}
Write
\begin{equation}\label{IIIp2:cl:prefix}
 v_r=[n+r]_N,\qquad
 \alpha_s=\sum_{r=0}^{s-1}e_{v_r}\quad(0\le s\le N).
\end{equation}
The unique least-weight term of $F_s$, $1\le s\le N$, is $y^{\alpha_s}$.
Its relative weight-one terms are the adjacent transpositions. They
have coefficient $-1$ and relative exponents
$\theta_{v_0},\ldots,\theta_{v_{s-2}}$.
Their two off-diagonal raw labels lie in $[0,N+2n-1]$, so none is
removed by the mask. A permutation of relative weight two consists of
two disjoint adjacent transpositions. To see this, a displacement of
absolute value at least two contributes at least $4$ to the sum of
squares and requires another nonzero displacement; the total is then
at least $6$. If all displacements have absolute value at most one,
the nontrivial cycles are disjoint adjacent transpositions.

\begin{lemma}\label{IIIp2:cl:factor-lemma}
Let $f$ be a homogeneous polynomial with integer variable weights and
unique least-weight monomial $c\prod_{i\in I}y_i$, where $c\ne0$.
Suppose a connected graph on $I$ has the following property: for each
edge $\{i,j\}$, $f$ has a nonzero relative weight-one term whose relative
exponents are $-1$ at $i,j$ and nonnegative elsewhere. Then $f$ is
absolutely irreducible.
\end{lemma}

\begin{proof}
Work over an algebraic closure and write $f=gh$ with homogeneous factors.
Their least-weight parts multiply to the least-weight monomial of $f$,
so each is a monomial. Their supports partition $I$ into $I_g$ and
$I_h$. Dividing by these least monomials gives
$g/g_0=1+g_1+g_{\ge2}$ and $h/h_0=1+h_1+h_{\ge2}$, where the
subscripts indicate relative weight. Integrality of the weights makes
the weight-one part of their product exactly $g_1+h_1$.
Every negative exponent in a monomial of $g_1$ belongs to $I_g$;
every negative exponent in $h_1$ belongs to $I_h$. If an edge crossed
the partition, neither summand could supply its specified term.
Thus every edge stays within one part. Connectedness forces one part
to be empty, and the corresponding homogeneous factor has degree zero.
\end{proof}

\begin{proposition}\label{IIIp2:cl:minors}
The polynomials $F_1,\ldots,F_N$ are absolutely irreducible,
pairwise nonassociated, and algebraically independent. If $A$ is the
$N\times N$ matrix with rows $\alpha_1,\ldots,\alpha_N$, then
$A\in\mathrm{SL}_N(\Z)$.
\end{proposition}

\begin{proof}
The cyclic matrix with columns $\theta_i$ has symbol
$z^{-n}(1-z^n)(1-z^{n+1})$, so its only rational relation is
$\sum_i\theta_i=0$. In particular, the $N-1$ vectors
$\theta_i$ with $i\ne n-1$ are independent. The weight-one terms above
are consequently distinct and have their stated nonzero coefficients.
Their negative supports connect the entire prefix path
$v_0,\ldots,v_{s-1}$. Lemma~\ref{IIIp2:cl:factor-lemma} applies to $F_s$;
the case $s=1$ is a single variable. Their distinct degrees $s$ make
the polynomials nonassociated.

Subtracting each row of $A$ from its successor gives the permutation
matrix with rows $e_{v_0},\ldots,e_{v_{N-1}}$. Its sign is
$(-1)^{n(N-n)}=1$, since $N$ is odd. Thus $\det A=1$.
Distinct monomials in the $F_s$ have distinct least $y$-monomials,
because $A$ is invertible. In any finite polynomial relation, select
the least weight of those terms. Their distinct least monomials cannot
cancel. This proves algebraic independence.
\end{proof}

\subsection{The seed and its skew form}

Let $\varepsilon_1,\ldots,\varepsilon_N$ be the standard basis of the
seed exponent lattice, and set $\varepsilon_0=0$. Define
\begin{equation}\label{IIIp2:cl:exchange-matrix}
 T=(\theta_{v_0},\ldots,\theta_{v_{N-2}}),
 \qquad \widetilde B=-A^{-\mathsf T}T.
\end{equation}
Write $b_s$ for the $s$th column of $\widetilde B$.
For $i\ne j$, define
\begin{equation}\label{IIIp2:cl:lambda}
 \Lambda_{ij}=[-(n+1)^{-1}(j-i)]_N
                    +[n^{-1}(j-i)]_N-N,
 \qquad\Lambda_{ii}=0,\qquad L=A\Lambda A^{\mathsf T}.
\end{equation}
The inverses in this formula are taken modulo $N$.

\begin{proposition}\label{IIIp2:cl:seed}
The matrix $\widetilde B$ is integral. Its principal $(N-1)\times(N-1)$
part is skew-symmetric and nonsingular, and every column is primitive.
The last row and column of $L$ vanish, and
\begin{equation}\label{IIIp2:cl:compatibility}
 \widetilde B^{\mathsf T}L=N[I_{N-1}\mid0].
\end{equation}
Moreover,
\begin{equation}\label{IIIp2:cl:determinants}
 \det L_{[1,N-1],[1,N-1]}=N^{N-3},\qquad
 \det\widetilde B_{[1,N-1],[1,N-1]}=N^2.
\end{equation}
Thus $(F_1,\ldots,F_{N-1},H;\widetilde B)$ is a geometric-type seed
in $k(F_1,\ldots,F_N)$ with one frozen variable.
\end{proposition}

\begin{proof}
The formula for $\widetilde B$ is integral because $A$ is unimodular.
Every $\theta_i$ has an entry $-1$; its two negative positions are
distinct from its positive positions even when $N=2n+1$.
Unimodular changes preserve the greatest common divisor of the
coordinates, proving column primitivity.

Here is a residue verification of the required skew-form identity.
For a unit $a$ modulo $N$, put $R_a(d)=[a^{-1}d]_N$. If
\[
 f(d)=R_n(d)+R_{-n-1}(d)-N+N\delta_{d,0},
\]
then $\Lambda_{ij}=f(j-i)$. Residue symmetry gives $f(-d)=-f(d)$.
For the operator $\mathcal D f(d)=f(d-n)+f(d+n+1)-f(d)-f(d+1)$,
the first residue contributes
$N(\delta_{d,0}-\delta_{d,-n-1})$, and the second contributes
$N(\delta_{d,0}-\delta_{d,n})$.
The delta term contributes
$N(\delta_{d,n}+\delta_{d,-n-1}-\delta_{d,0}-\delta_{d,-1})$.
Therefore
\begin{equation}\label{IIIp2:cl:lambda-theta}
 \Lambda\theta_i=N(e_i-e_{i+1}).
\end{equation}
Let $\mathbf1=(1,\ldots,1)^{\mathsf T}$. All row sums of $\Lambda$
vanish. Equation~\eqref{IIIp2:cl:lambda-theta}
shows that its rank is $N-1$, and its kernel consists of constants.
Since $A^{\mathsf T}\varepsilon_N=\mathbf1$, the kernel of $L$ is
$k\varepsilon_N$. For $s<N$,
$A(e_{v_{s-1}}-e_{v_s})=\varepsilon_s$. Consequently
\[
 L\widetilde B=-N\begin{bmatrix}I_{N-1}\\0\end{bmatrix},
\]
which is equivalent to~\eqref{IIIp2:cl:compatibility}. The principal part
of $\widetilde B$ is $-N$ times the inverse of the nonsingular skew
principal part of $L$, proving its stated properties.

For completeness, the product of the nonzero eigenvalues of the cyclic
$\theta$-matrix is $N^2$: each factor $1-z^n$ or $1-z^{n+1}$ has
product $N$ over the nontrivial $N$th roots, and the factors $z^{-n}$
have product $1$. Equation~\eqref{IIIp2:cl:lambda-theta} then gives the
nonzero eigenvalue product $N^{N-2}$ for $\Lambda$.
Its adjugate is $N^{N-3}\mathbf1\mathbf1^{\mathsf T}$.
Conjugation by the unimodular $A$ gives
$\operatorname{adj}(L)=N^{N-3}\varepsilon_N\varepsilon_N^{\mathsf T}$,
which proves the first determinant formula. Taking determinants in
the principal part of~\eqref{IIIp2:cl:compatibility} proves the second.
\end{proof}

\section{Polynomial exchanges}\label{IIIp2:cl:exchanges}

For a seed $(x_1,\ldots,x_N;\widetilde B)$ with frozen variable $x_N$,
mutation in direction $s<N$ replaces $x_s$ by
\[
 x'_s=x_s^{-1}\left(\prod_{j=1}^N x_j^{[b_{js}]_+}
                   +\prod_{j=1}^N x_j^{[-b_{js}]_+}\right),
 \qquad [a]_+=\max(a,0),
\]
and replaces the exchange matrix by
\[
 b'_{ij}=
 \begin{cases}
  -b_{ij},&i=s\text{ or }j=s,\\
  b_{ij}+[b_{is}]_+[b_{sj}]_+-[-b_{is}]_+[-b_{sj}]_+,
       &i\ne s,\ j\ne s.
 \end{cases}
\]
We now compute every first mutation of the seed in
Proposition~\ref{IIIp2:cl:seed}.

\subsection{Boundary blocks and Gaussian elimination}

\begin{lemma}\label{IIIp2:cl:blocks}
The first $n$ rows of $S$ vanish in columns at least $n+1$.
Every row of index at least $N$ vanishes in columns less than $N$.
The following three $n\times(n+1)$ blocks agree:
\[
 S_{[0,n-1],[0,n]},\qquad
 S_{[N,N+n-1],[N,N+n]},\qquad
 S_{[N-n,N-1],[N-n-1,N-1]}.
\]
The last block is preceded by zeros in all earlier columns. Consequently,
\begin{equation}\label{IIIp2:cl:minor-periodicity}
 F_{N+j}=HF_j\ (0\le j\le n),\qquad
 G_N=0,\qquad G_{N+j}=HG_j\ (1\le j<n).
\end{equation}
\end{lemma}

\begin{proof}
For $0\le r<n$ and $c=n+1+q$, the entry label $x$ satisfies
$-x-1=(n+1)(n-1-r)+nq\in\Gamma$, proving the first assertion by
\eqref{IIIp2:cl:lower-zero}. For $r=N+j$ and $c=N-1-q$, the label is
$N+2n+(n+1)j+nq$, so \eqref{IIIp2:cl:upper-zero} proves the second.
The first block has labels $e\in E_0$; both other blocks have
corresponding labels $e+N$. Their equality follows from
\eqref{IIIp2:cl:repeat-coefficient}. Before the last block, row $N-n+j$
and column $N-n-2-q$ again have label $N+2n+(n+1)j+nq$.
Block triangularity now gives $F_{N+j}=HF_j$. The last row in
$G_N$ is zero. For $G_{N+j}$ the same block triangular decomposition
leaves $H$ times the defining minor $G_j$.
\end{proof}

Put $M=N+n$ and retain the first $M$ rows and all columns of $S$.
For $a\ge1$, let $J_a$ be the matrix with ones in positions $(r,r-a)$
and zeros elsewhere; on the left it has $M$ rows and columns, and on
the right it acts on the nonnegative column indices. The entry labels,
together with the first zero block, give
\begin{equation}\label{IIIp2:cl:displacement}
 SJ_{n+1}=J_nS.
\end{equation}
On the open set where $F_1,\ldots,F_M$ are nonzero, write the rectangular
Gaussian factorization
\[
 S=\mathsf L\mathsf D\mathsf U,\qquad
 \mathsf D=\diag(d_0,\ldots,d_{M-1}),\qquad
 d_r=F_{r+1}/F_r.
\]
Here $\mathsf L$ is unit lower triangular of size $M$, and $\mathsf U$
has $M$ rows, is row-finite and upper triangular, and has diagonal
entries one. This open set is nonempty by
Proposition~\ref{IIIp2:cl:minors} and \eqref{IIIp2:cl:minor-periodicity}.

\begin{lemma}\label{IIIp2:cl:band}
The matrix $\mathsf C=\mathsf L^{-1}J_n\mathsf L$ has only the
$n$th and $(n+1)$st subdiagonals:
\begin{equation}\label{IIIp2:cl:band-entries}
 \mathsf C_{r,r-n}=1,\qquad
 \mathsf C_{r,r-n-1}=d_r/d_{r-n-1}.
\end{equation}
In particular, for $n+1\le i<M$,
\begin{equation}\label{IIIp2:cl:FG-identity}
 F_iG_{i-n}-F_{i-n}G_i=F_{i+1}F_{i-n-1}.
\end{equation}
\end{lemma}

\begin{proof}
In $J_n\mathsf L$, entries above the $n$th subdiagonal vanish,
and those on that subdiagonal are one. Left multiplication by a unit
lower triangular matrix preserves these facts. On the other hand,
\eqref{IIIp2:cl:displacement} gives
$\mathsf C\mathsf D\mathsf U=\mathsf D\mathsf UJ_{n+1}$.
Let $\mathsf U_0$ be the first $M$ columns of $\mathsf U$, and let
$V$ be the first $M$ columns of $\mathsf UJ_{n+1}$.
Then $V_{rs}=\mathsf U_{r,s+n+1}$ vanishes for $s<r-n-1$, and
\[
 \mathsf C\mathsf D=\mathsf D V\mathsf U_0^{-1}.
\]
In position $(r,s)$ of $V\mathsf U_0^{-1}$, an index $t$ can
contribute only if $r-n-1\le t\le s$. Thus the entry is zero for
$s<r-n-1$. At $s=r-n-1$ its only contribution is $1$.
This proves \eqref{IIIp2:cl:band-entries}.

Cramer's rule for the first subdiagonal of Gaussian elimination gives
$\mathsf L_{i,i-1}=G_i/F_i$; denote this quotient by $\lambda_i$.
In position $(i,i-n-1)$, the equality $J_n\mathsf L=\mathsf L\mathsf C$
reads
$\lambda_{i-n}=\lambda_i+d_i/d_{i-n-1}$.
Multiplying by $F_iF_{i-n}$ gives \eqref{IIIp2:cl:FG-identity}.
\end{proof}

\subsection{The complete exchange list}

For $1\le s<N$, let $E_s$ denote the numerator prescribed by
$\widetilde B$ and put $F'_s=E_s/F_s$ in the fraction field.
To read the columns of $\widetilde B$, use
$e_{v_r}=\alpha_{r+1}-\alpha_r$ in \eqref{IIIp2:cl:theta}.
If $r_1=[s-n-1]_N$ and $r_2=[s+n]_N$, the result is
\begin{equation}\label{IIIp2:cl:column-explicit}
 b_s=\varepsilon_{s+1}-\varepsilon_{s-1}
       +\varepsilon_{r_1}-\varepsilon_{r_1+1}
       +\varepsilon_{r_2}-\varepsilon_{r_2+1}.
\end{equation}
Here $\varepsilon_0=0$, and repeated indices are counted with
multiplicity. Splitting the positive and negative parts gives the
following formulas.

\begin{proposition}\label{IIIp2:cl:partners}
Every $F'_s$ is a polynomial in $R$. The exchange numerators and
their polynomial partners are as follows.

For $n+1\le s\le N-n-1$,
\begin{align}
 E_s&=F_{s-n-1}F_{s+1}F_{s+n}
                   +F_{s-n}F_{s-1}F_{s+n+1},\label{IIIp2:cl:exchange-interior}\\
 F'_s&=G_{s-n}F_{s+n}-F_{s-n}G_{s+n}.\notag
\end{align}
For $s=N-n+r$, $0\le r<n$,
\begin{align}
 E_s&=F_{s-n-1}F_{s+1}F_r
                    +F_{s-n}F_{s-1}F_{r+1},\label{IIIp2:cl:exchange-last}\\
 F'_s&=G_{s-n}F_r-F_{s-n}G_r.\notag
\end{align}
For $1\le s<n$,
\begin{align}
 E_s&=F_{s+1}F_{s+n}F_{N+s-n-1}
                    +F_{s-1}F_{s+n+1}F_{N+s-n},\label{IIIp2:cl:exchange-first}\\
 F'_s&=F_{s+n}G_{N+s-n}-F_{N+s-n}G_{s+n}.\notag
\end{align}
Finally, the polynomial
\begin{equation}\label{IIIp2:cl:K0}
 K_0=\frac{F_{n+1}F_{N-1}+G_nH}{F_n}
\end{equation}
gives
\begin{align}
 E_n&=F_{n+1}F_{2n}F_{N-1}
                     +F_{n-1}F_{2n+1}H,\label{IIIp2:cl:exchange-special}\\
 F'_n&=F_{2n}K_0-HG_{2n}.\notag
\end{align}
\end{proposition}

\begin{proof}
Write $c_i=d_i/d_{i-n-1}$ where its index lies in the band.
Lemma~\ref{IIIp2:cl:band} gives
$c_s+c_{s+n}=\lambda_{s-n}-\lambda_{s+n}$ in the interior range.
The left side has numerator
\[
 F_{s-n-1}F_{s+1}F_{s+n}
     +F_{s-n}F_{s-1}F_{s+n+1}
\]
over $F_sF_{s-n}F_{s+n}$, while the right side is
$(G_{s-n}F_{s+n}-F_{s-n}G_{s+n})/(F_{s-n}F_{s+n})$.
This proves \eqref{IIIp2:cl:exchange-interior}.
For the last range, substitute
$F_{s+n}=HF_r$, $F_{s+n+1}=HF_{r+1}$ and $G_{s+n}=HG_r$
and cancel $H$; these identities include $r=0$ because $G_N=G_0=0$.
This proves \eqref{IIIp2:cl:exchange-last}.

For $s<n$, periodicity of the terminal Gaussian block gives
$\lambda_{N+s}=\lambda_s$ and $d_{N+s}=d_s$.
Thus
\[
 c_{s+n}+c_{N+s}=\lambda_{N+s-n}-\lambda_{s+n}.
\]
The common denominator of the left side is
$F_sF_{s+n}F_{N+s-n}$; its numerator is precisely
\eqref{IIIp2:cl:exchange-first}. The right side has numerator
$F_{s+n}G_{N+s-n}-F_{N+s-n}G_{s+n}$ over
$F_{s+n}F_{N+s-n}$, proving that formula.

It remains to justify the polynomial division in \eqref{IIIp2:cl:K0}.
Work at the generic point of the prime divisor $F_n=0$.
The polynomial $F_{n-1}$ is nonzero there, by
Proposition~\ref{IIIp2:cl:minors}. In the leading $n\times(n+1)$ block,
subtract from its last row a combination of its first $n-1$ rows
to clear columns $0,\ldots,n-2$. The entry left in column $n-1$ is
$F_n/F_{n-1}=0$. Let $r_0$ be the entry left in column $n$.
Expansion in that row in the $(n+1)\times(n+1)$ determinant gives
$F_{n+1}=-r_0G_n$. Perform the identical row operation on the last
block in Lemma~\ref{IIIp2:cl:blocks}. Its last row has zeros in all columns
except the last, whose entry is $r_0$, so $H=r_0F_{N-1}$.
Consequently the numerator of \eqref{IIIp2:cl:K0} vanishes in
$\operatorname{Frac}(R/(F_n))$. Since $(F_n)$ is prime, the numerator
is divisible by $F_n$ in $R$.

Equation~\eqref{IIIp2:cl:FG-identity} at $i=2n$ reads
$F_{2n}G_n-F_nG_{2n}=F_{2n+1}F_{n-1}$.
Multiplying the proposed $F'_n$ by $F_n$ and substituting this identity
gives \eqref{IIIp2:cl:exchange-special}. All the identities were proved
on dense open sets and are polynomial identities, so hold in $R$.
\end{proof}

When $N=2n+1$, the interior range is empty, and
\eqref{IIIp2:cl:exchange-special} becomes
\begin{equation}\label{IIIp2:cl:shortest-exchange}
 E_n=F_{n+1}F_{2n}^{\,2}+F_{n-1}H^2.
\end{equation}
The two monomials of every exchange have disjoint supports, with
repeated factors interpreted as in \eqref{IIIp2:cl:shortest-exchange}.

\subsection{Coprimality and the Jacobian}

For a polynomial with a unique least-weight monomial, write
$\operatorname{in}(f)$ for that monomial, including its coefficient,
and $\operatorname{inexp}(f)$ for its exponent.

\begin{lemma}\label{IIIp2:cl:coprime}
For every $1\le s<N$, $\gcd(F_s,F'_s)=1$ in $R$.
\end{lemma}

\begin{proof}
Fix $s$, put $i=v_{s-1}$ and $z=y^{\theta_i}$, and write
$E_s=M_++M_-$ according to the positive and negative parts of
\eqref{IIIp2:cl:column-explicit}. Its two initial exponents differ by
$\theta_i$, with
$\operatorname{in}(M_-)/\operatorname{in}(M_+)=z$.
By \eqref{IIIp2:cl:permutation-height}, the normalized determinant
$F_m/y^{\alpha_m}$ has, along the weights $\theta_i$ and $2\theta_i$,
the truncation $1-z$ if $m\ge s+1$, and $1$ if $m\le s$.
The coefficient at $2\theta_i$ is zero: weight two consists of two
distinct adjacent swaps, and the independent vectors
$\theta_{v_0},\ldots,\theta_{v_{N-2}}$ prevent their sum from being
$2\theta_i$. The same independence controls products and the
weight-two expansion of $F_s^{-2}$.

Set $\gamma=\operatorname{inexp}(M_+)-2\alpha_s$.
The exchange list gives the following counts; each factor is counted
with its multiplicity:
\[
\begin{array}{c|c|c|c}
 \text{range of }s&
 \#\{F_m\text{ in }M_+:m\ge s+1\}&
 \#\{F_m\text{ in }M_-:m\ge s+1\}&\gamma_i\\ \hline
 1\le s\le n&3&2&1\\
 n+1\le s\le N-n-1&2&1&0\\
 N-n\le s<N&1&0&-1
\end{array}
\]
Suppose $F_s^2$ divided $E_s$, and denote the polynomial quotient by
$Q$. The expansion of $Q/y^\gamma$ along the selected ray has,
through weight two, the terms
$(1-z)^3+z(1-z)^2=(1-z)^2$ in the first range,
$(1-z)^2+z(1-z)=1-z$ in the second, and
$(1-z)+z=1$ in the last. In the first range, the coefficient at
$\gamma+2\theta_i$ is $1$, and its $i$th exponent is $-1$.
In the second, the coefficient at $\gamma+\theta_i$ is $-1$ and
its $i$th exponent is $-1$. In the last, the least term already
has exponent $\gamma_i=-1$. Each conclusion contradicts that $Q$
is a polynomial. Since $F_s$ is irreducible and $E_s=F_sF'_s$,
the lemma follows.
\end{proof}

\begin{proposition}\label{IIIp2:cl:jacobian}
With columns ordered as $y_0,\ldots,y_{N-1}$, one has
\begin{align}
 \det D_y(F_1,\ldots,F_N)
       &=\prod_{s=1}^{N-1}F_s,\label{IIIp2:cl:jacobian-initial}\\
 \det D_y(F_1,\ldots,F'_s,\ldots,F_N)
       &=-F'_s\prod_{\substack{j<N\\j\ne s}}F_j.
          \label{IIIp2:cl:jacobian-neighbor}
\end{align}
\end{proposition}

\begin{proof}
Differentiate $E_s(F)=F_sF'_s$ and reduce modulo the prime $F_s$.
Because $E_s$ does not involve $F_s$, this is a relation among the
$N$ rows $dF_j$ in which the coefficient of $dF_s$ is
$-F'_s\not\equiv0$. Hence $F_s$ divides the initial Jacobian.
The $F_s$, $s<N$, are pairwise coprime, so their product divides it.
Both sides have ordinary degree $N(N-1)/2$. The least-weight term
of the determinant of the monomial derivatives is
\[
 (\det A)y^{\alpha_1+\cdots+\alpha_N-\mathbf1}
   =y^{\alpha_1+\cdots+\alpha_{N-1}},
\]
which is the least term of the asserted product; terms involving
a higher-weight derivative have strictly higher total weight.
Thus the scalar quotient is $1$.
In the birational substitution $F'_s=E_s/F_s$, the derivative with
respect to $F_s$ is $-E_s/F_s^2=-F'_s/F_s$; every other coordinate
is retained. The chain rule and \eqref{IIIp2:cl:jacobian-initial} give
\eqref{IIIp2:cl:jacobian-neighbor}.
\end{proof}

\section{A Laurent inverse}\label{IIIp2:cl:inverse}

Set
\[
 \mathcal T_0=k[F_1^{\pm1},\ldots,F_{N-1}^{\pm1},H].
\]
We construct every $y_i$ in this ring. The construction uses two
finite cyclic orders, of lengths $n+1$ and $n$.

\subsection{The upper row polynomials}

For the factorization in Lemma~\ref{IIIp2:cl:band}, write
\begin{equation}\label{IIIp2:cl:row-polynomials}
 \sum_{c\ge0}\mathsf U_{rc}t^c=t^rR_r(t),\qquad
 R_r(t)=\sum_{j\ge0}C_{rj}t^j.
\end{equation}
The indeterminate $t$ commutes with all coefficients. Define
$u_r=d_{r-n}/d_r$ whenever it occurs below, and extend the pivots
by $d_{N+r}=d_r$ for $0\le r<n$.

\begin{lemma}\label{IIIp2:cl:routh-recurrence}
The initial polynomials have the form
\[
 R_r(t)=\sum_{j=0}^{n-r}C_{rj}t^j,\qquad C_{r0}=1
 \qquad(0\le r<n).
\]
The subsequent rows satisfy
\begin{equation}\label{IIIp2:cl:row-recurrence}
 R_n=1+u_ntR_0,\qquad
 R_r=R_{r-n-1}+u_rtR_{r-n}\quad(n+1\le r<M).
\end{equation}
Their terminal coefficients obey
\begin{equation}\label{IIIp2:cl:terminal-coefficients}
 C_{N+r,j}=C_{rj}\qquad
 (0\le r<n,\ 0\le j\le n-r).
\end{equation}
\end{lemma}

\begin{proof}
The first zero block of Lemma~\ref{IIIp2:cl:blocks} persists under the
elimination defining $\mathsf U$, proving the initial degree bounds.
For $r\ge n+1$, the $r$th row of
$\mathsf C\mathsf D\mathsf U=\mathsf D\mathsf UJ_{n+1}$ is
\[
 d_{r-n}t^{r-n}R_{r-n}
      +d_rt^{r-n-1}R_{r-n-1}
       =d_rt^{r-n-1}R_r.
\]
Division by $d_rt^{r-n-1}$ gives the second recurrence.
For $r=n$, multiplication by $J_{n+1}$ discards the diagonal
coefficient in column $n$, so the row equation is
$d_0R_0=d_nt^{-1}(R_n-1)$; this gives the first recurrence.
All row polynomials consequently have constant coefficient one.
The lower-left zero block at row $N$ makes the Gaussian factors
block diagonal across that position. Uniqueness of unit Gaussian
factorization and equality of the repeated $n\times(n+1)$ block
identify its pivots and upper coefficients with the initial ones.
In row $N+r$ this identifies precisely columns
$N+r,\ldots,N+n$, proving \eqref{IIIp2:cl:terminal-coefficients}.
\end{proof}

\begin{lemma}\label{IIIp2:cl:upper-row-solve}
The polynomials $R_0,\ldots,R_{n-1}$ and
$R_N,\ldots,R_{N+n-1}$ are obtained from the $F_s$ by additions and
multiplications and inverses of mutable monomials. In particular,
all their coefficients belong to $\mathcal T_0$.
\end{lemma}

\begin{proof}
Set $C_{r0}=1$ for all rows. Determine successively the positive
coefficient levels $j=1,\ldots,n$. At level $j$, the unknown initial
indices form the proper subset
$I_j=\{0,\ldots,n-j\}$ of $\{0,\ldots,n\}$. The other initial
values are known:
\[
 C_{rj}=0\quad(n-j<r<n),\qquad
 C_{nj}=u_nC_{0,j-1}.
\]
Let $\beta(r)=[N+r]_{n+1}$. Iterating the first summand in
\eqref{IIIp2:cl:row-recurrence} and then applying
\eqref{IIIp2:cl:terminal-coefficients} gives
\begin{equation}\label{IIIp2:cl:coefficient-cycle}
 C_{rj}=C_{\beta(r),j}
   +\sum_{\substack{\beta(r)+n+1\le t\le N+r\\
                   t\equiv\beta(r)\ ({\rm mod}\ n+1)}}
            u_t C_{t-n,j-1}\qquad(r\in I_j).
\end{equation}
The sum is already known from level $j-1$. The map $\beta$ is a
single cycle because $\gcd(N,n+1)=1$. Starting at any $r\in I_j$,
iteration of $\beta$ reaches its complement. Solve
\eqref{IIIp2:cl:coefficient-cycle} backwards from that known value.
This determines every unknown using additions and multiplications.
Afterwards, \eqref{IIIp2:cl:row-recurrence} determines the new coefficient
level in rows through $N-2$.

The indices used in this induction stay within the known data.
In \eqref{IIIp2:cl:coefficient-cycle}, $t-n\le N-j$ because $r\le n-j$.
For $j\ge2$ this is at most $N-2$; for $j=1$ the only extra entry
is $C_{N-1,0}=1$. Among the $u_t$ with $n\le t<M$, the only one
with an $H$ denominator is
\[
 u_{N-1}=\frac{F_{N-n}F_{N-1}}{F_{N-n-1}H}.
\]
It never occurs in \eqref{IIIp2:cl:coefficient-cycle}: the condition
$t=N-1\equiv N+r\pmod{n+1}$ would require $r=n$, whereas
$r\in I_j$ implies $r<n$. Every positive-level recurrence in rows
through $N-2$ avoids it as well. Thus the initial polynomials lie
in $\mathcal T_0$.

Compute $R_r$ for $r\le N-2$ by \eqref{IIIp2:cl:row-recurrence}.
For $0\le s<n-1$, the recurrence for $R_{N+s}$ uses only these rows.
For the remaining terminal row, substitute the recurrence for
$R_{N-1}$ once and cancel its $H$ denominator before evaluating:
\begin{align}
 R_{N+n-1}
   &=R_{N-2}
     +\frac{HF_{n-1}}{F_{N-1}F_n}\,tR_{N-n-2}
     +\frac{F_{N-n}F_{n-1}}{F_{N-n-1}F_n}\,
                         t^2R_{N-n-1}.\label{IIIp2:cl:last-row}
\end{align}
Indeed the two coefficients are $u_{N+n-1}$ and
$u_{N+n-1}u_{N-1}$, respectively. All their denominators are
mutable monomials and all row indices are nonnegative under
\eqref{IIIp2:cl:parameters}. This completes the construction.
\end{proof}

\subsection{The second cyclic order}

Let $\lambda_{rs}=\mathsf L_{rs}$ for $0\le s\le r<n$.
The terminal row $N+r$ of the original staircase has generating
polynomial $t^NQ_r(t)$, where
\begin{equation}\label{IIIp2:cl:Q}
 Q_r(t)=\sum_{s=0}^r\lambda_{rs}d_st^sR_{N+s}(t),
 \qquad
 [t^j]Q_r(t)=a_{N+n+(n+1)r-nj}\quad(j\ge0).
\end{equation}
The second identity follows by substituting column $N+j$ into
\eqref{IIIp2:cl:staircase}.

\begin{lemma}\label{IIIp2:cl:lower-row-solve}
All $\lambda_{rs}$ and $Q_r$ in \eqref{IIIp2:cl:Q} belong to
$\mathcal T_0$. Every original coefficient is recovered by
\begin{equation}\label{IIIp2:cl:recover-y}
 y_i=[t^j]Q_r(t),\qquad
 r=[i-N]_n,\quad
 j=\frac{N+n+(n+1)r-i}{n}\qquad(0\le i<N).
\end{equation}
\end{lemma}

\begin{proof}
Start with $r=0$: $\lambda_{00}=1$ and $Q_0=d_0R_N$ are known.
Process the remaining rows in the order
\[
 0,\ [N]_n,\ [2N]_n,\ldots,[(n-1)N]_n.
\]
This visits all rows because $\gcd(N,n)=1$.
Suppose $r'$ is the preceding index and $r=[r'+N]_n$ is next.
To recover $\lambda_{rs}$ for $s=0,\ldots,r-1$, put
\[
 x=n+(n+1)r-ns,\qquad
 j_s=\frac{N+n+(n+1)r'-x}{n}.
\]
The coefficient $a_x$ equals $[t^{j_s}]Q_{r'}$, with the convention
that coefficients of negative degree are zero.
For $j_s\ge0$ this is \eqref{IIIp2:cl:Q}. To justify the convention
when $j_s<0$, write $N=mn+a$ with $1\le a<n$.
If $r=r'+a-n$ wraps, then
$j_s=m-a+n+1+s\ge0$. If $r=r'+a$, then $j_s=m-a+s$.
When the latter is negative,
\[
 x-N-2n=(n+1)r'+n(a-m-s-1)\in\Gamma,
\]
so $a_x=0$ by \eqref{IIIp2:cl:upper-zero}. This proves the assertion
for every needed index.

Now the $(r,s)$ entry of $S=\mathsf L\mathsf D\mathsf U$ gives
the triangular equation
\begin{equation}\label{IIIp2:cl:lower-recovery}
 \lambda_{rs}
  =\frac{[t^{j_s}]Q_{r'}
        -\sum_{b=0}^{s-1}\lambda_{rb}d_bC_{b,s-b}}{d_s},
 \qquad \lambda_{rr}=1.
\end{equation}
At each step the previous $\lambda_{rb}$ are known, and $d_s=F_{s+1}/F_s$
is an invertible mutable monomial because $s<n<N-1$.
Equations \eqref{IIIp2:cl:lower-recovery} and \eqref{IIIp2:cl:Q} therefore
construct the next row over $\mathcal T_0$.

The terminal rows reveal all residue classes of raw labels modulo
$n$. For $0\le i<N$, the row $r=[i-N]_n$ in
\eqref{IIIp2:cl:recover-y} has the correct residue class, and the stated
$j$ is an integer. It is nonnegative since
$N+n+(n+1)r>i$. Thus \eqref{IIIp2:cl:Q} recovers $a_i=y_i$.
\end{proof}

\begin{theorem}\label{IIIp2:cl:routh}
The prefix minors give the exact chart
\begin{equation}\label{IIIp2:cl:initial-chart}
 R[(F_1\cdots F_{N-1})^{-1}]
     =k[F_1^{\pm1},\ldots,F_{N-1}^{\pm1},H].
\end{equation}
In particular, $k(y_0,\ldots,y_{N-1})=k(F_1,\ldots,F_N)$.
Equations \eqref{IIIp2:cl:coefficient-cycle},
\eqref{IIIp2:cl:last-row}, \eqref{IIIp2:cl:lower-recovery}, and
\eqref{IIIp2:cl:recover-y} give its inverse over the entire polynomial
$H$-coordinate.
\end{theorem}

\begin{proof}
On the dense original coefficient locus where the Gaussian
factorization exists, every step of the preceding construction follows
from that factorization and the boundary blocks. Hence the recovered
expressions are the original $y_i$ as rational functions.
Lemmas~\ref{IIIp2:cl:upper-row-solve} and \ref{IIIp2:cl:lower-row-solve} place
all of them in the right side of \eqref{IIIp2:cl:initial-chart}.
This proves one inclusion; the reverse follows because the $F_s$
are polynomials in $y$ and the indicated mutable minors are inverted.
The fraction-field equality follows.
Finally, algebraic independence of the $F_s$ makes their image dense.
Composing their determinants with the recovered expressions therefore
returns the input $F_s$ identically. Every expression used in this
composition has nonnegative $H$ exponent, so these identities hold
after setting $H=0$ as well.
\end{proof}

\section{The full upper algebra and its Poisson bracket}\label{IIIp2:cl:upper-section}

\subsection{Every first neighboring chart}

For $1\le s<N$, let
\[
 \mathcal T_s
 =k[F_1^{\pm1},\ldots,F_{s-1}^{\pm1},
       (F'_s)^{\pm1},F_{s+1}^{\pm1},\ldots,F_{N-1}^{\pm1},H].
\]
These are Laurent polynomial rings with one polynomial coordinate,
since mutation is a birational involution and
Theorem~\ref{IIIp2:cl:routh} identifies the ambient field.

\begin{lemma}\label{IIIp2:cl:exchange-prime}
The exchange polynomial $E_s$ is irreducible in $\mathcal T_s$.
\end{lemma}

\begin{proof}
After inverting $H$, the two monomials of $E_s$ have exponent
difference $b_s$, a primitive vector by Proposition~\ref{IIIp2:cl:seed}.
Its $s$th coordinate is zero, so this is still a primitive vector in
the common-coordinate lattice, with the independent coordinate $F'_s$
adjoined. An integral unimodular monomial change takes $E_s$ to a
unit times $1+z_1$ in a Laurent polynomial ring. Thus it is
irreducible after inverting $H$.
The two exchange terms have no common $H$ factor. In the UFD
$\mathcal T_s$, a factor which becomes a unit after inverting $H$
is a unit times a power of $H$; such a nonunit cannot divide $E_s$.
Irreducibility therefore holds in $\mathcal T_s$.
\end{proof}

\begin{proposition}\label{IIIp2:cl:neighbor-chart}
For every $s<N$,
\begin{equation}\label{IIIp2:cl:neighbor-chart-equality}
 \mathcal T_s
   =R\left[\left(F'_s
          \prod_{\substack{j<N\\j\ne s}}F_j\right)^{-1}\right].
\end{equation}
Consequently,
\begin{equation}\label{IIIp2:cl:finite-upper}
 \mathcal T_0\cap\mathcal T_1\cap\cdots\cap\mathcal T_{N-1}=R.
\end{equation}
\end{proposition}

\begin{proof}
Let $v_s$ be the discrete valuation defined by the prime polynomial
$F_s$ in $R$. Every inverted generator of $\mathcal T_s$ has value
zero: this uses Lemma~\ref{IIIp2:cl:coprime} for $F'_s$ and
Proposition~\ref{IIIp2:cl:minors} for the other $F_j$. The frozen $H$
also has value zero. Hence reduction in the valuation ring defines
\[
 \phi_s:\mathcal T_s\longrightarrow
              \operatorname{Frac}(R/(F_s)).
\]
By \eqref{IIIp2:cl:jacobian-neighbor}, the differentials of the neighboring
coordinates form a basis of the ambient cotangent space at the generic
point of $F_s=0$. Passing to that hypersurface removes exactly one
relation, the nonzero differential of $F_s$; its generic point is
smooth in characteristic zero. Thus the images of the neighboring
coordinate differentials span a space of dimension $N-1$.
In characteristic zero this dimension is the transcendence degree
of the subfield generated by their residues. It follows that
$\ker\phi_s$ is a height-one prime of $\mathcal T_s$.
It contains $E_s=F_sF'_s$, which is irreducible by
Lemma~\ref{IIIp2:cl:exchange-prime}, so
$\ker\phi_s=(E_s)$.

Furthermore, $v_s(E_s)=1$. If $g\in\mathcal T_s$ is not divisible
by $E_s$, then $\phi_s(g)\ne0$, so $v_s(g)=0$. Factoring out the
power of $E_s$ gives
\[
 v_s(g)=\operatorname{ord}_{E_s}(g)
 \qquad(0\ne g\in\mathcal T_s),
\]
and hence equality of the valuations on the common fraction field.
The inverse in Theorem~\ref{IIIp2:cl:routh}, after the substitution
$F_s=E_s/F'_s$, puts every $y_i$ in $\mathcal T_s[E_s^{-1}]$.
Its only possible denominator divisor there is $E_s$.
Since $y_i\in R$ has $v_s(y_i)\ge0$, that denominator cancels.
Thus $R\subseteq\mathcal T_s$. The prescribed neighboring variables
are polynomials in $R$, and their inverses generate the displayed
localization, proving \eqref{IIIp2:cl:neighbor-chart-equality}.

Every element of $\mathcal T_0$ can have poles in $\Spec R$ only
along $F_1,\ldots,F_{N-1}$. Membership in $\mathcal T_s$ excludes
a pole along $F_s$, because no denominator in
\eqref{IIIp2:cl:neighbor-chart-equality} is divisible by $F_s$.
An element of the intersection therefore has no negative valuation
at any irreducible polynomial of the UFD $R$, and belongs to $R$.
The reverse inclusion follows from the exact chart equalities.
\end{proof}

\subsection{All mutations and the frozen divisor}

For each seed $\Sigma$ obtained by a finite sequence of mutations,
write its mutable coordinates as $x_1(\Sigma),\ldots,x_{N-1}(\Sigma)$,
with frozen coordinate $H$, and put
\[
 \mathcal T_\Sigma^{\rm pol}
   =k[x_1(\Sigma)^{\pm1},\ldots,x_{N-1}(\Sigma)^{\pm1},H].
\]
Define its polynomial-frozen upper cluster algebra by
\begin{equation}\label{IIIp2:cl:upper-definition}
 \mathcal U^{\rm pol}
     =\bigcap_{\Sigma}\mathcal T_\Sigma^{\rm pol}
       \ \subset k(y_0,\ldots,y_{N-1}).
\end{equation}

\begin{theorem}\label{IIIp2:cl:upper}
For every pair $(n,N)$ satisfying \eqref{IIIp2:cl:parameters},
\begin{equation}\label{IIIp2:cl:upper-equality}
 \mathcal U^{\rm pol}=k[y_0,\ldots,y_{N-1}].
\end{equation}
Every mutable cluster variable is a polynomial in the $y_i$.
\end{theorem}

\begin{proof}
First invert $H$. The full column rank and skew-symmetry established
in Proposition~\ref{IIIp2:cl:seed} satisfy the hypotheses of
\cite[Proposition 1.8 and Corollary 1.9]{IIIp2:BFZ}: the finite upper bound
is mutation invariant and equals the intersection over all seeds.
Localization at a single central element commutes with a finite
intersection of subrings of a field. Indeed, multiplying an element
in the localized intersection by the largest of its finitely many
required powers clears all denominators at once.
Using \eqref{IIIp2:cl:finite-upper}, we obtain
\begin{equation}\label{IIIp2:cl:upper-inverted}
 \bigcap_\Sigma\mathcal T_\Sigma^{\rm pol}[H^{-1}]
       =R[H^{-1}].
\end{equation}

Let $v_H$ be the valuation of the prime $H$ in $R$.
The exact initial chart \eqref{IIIp2:cl:initial-chart} gives
\[
 \kappa(v_H)=k(\overline F_1,\ldots,\overline F_{N-1}),
\]
and these residues are algebraically independent. All initial mutable
coordinates have value zero. Suppose a seed has the same property,
with residues generating this residue field.
In its normalized exchange, the two monomials have no common $H$
factor. If the frozen row of the exchange column is nonzero, reduction
modulo $H$ retains one nonzero Laurent monomial. If that row is zero,
it retains the sum of two distinct Laurent monomials. The column
cannot be zero, since full rank is preserved under matrix mutation,
and algebraic independence of the residues makes that sum nonzero.
The new coordinate therefore still has value zero. Its reduced
exchange is a birational involution: the numerator is nonzero and
does not involve the replaced coordinate. Consequently the new
residues are again algebraically independent and generate
$\kappa(v_H)$. This proves the assertion for every seed by induction.

An element of $\mathcal T_\Sigma^{\rm pol}[H^{-1}]$ is a finite sum
of Laurent mutable monomials with coefficients in $k[H^{\pm1}]$.
The independence just proved prevents its nonzero lowest $H$
coefficient from cancelling. Thus $v_H$ is the minimum $H$ exponent
in this expression, and
\[
 \mathcal T_\Sigma^{\rm pol}
   =\mathcal T_\Sigma^{\rm pol}[H^{-1}]
       \cap\{f:v_H(f)\ge0\}.
\]
Taking intersections and using \eqref{IIIp2:cl:upper-inverted} gives
$\mathcal U^{\rm pol}=R[H^{-1}]\cap\{v_H\ge0\}=R$.
The Laurent phenomenon \cite{IIIp2:FZ1} places every cluster variable in
the inverted intersection, and the same induction gives its $H$
valuation zero. Hence every cluster variable belongs to $R$.
\end{proof}

\subsection{The polynomial Poisson tensor}

Put the log-canonical bracket
\[
 \{F_s,F_t\}=L_{st}F_sF_t
\]
on the common fraction field. It is Poisson because $L$ is a
constant skew matrix. The last row of $L$ makes $H$ a Casimir.
Write $\partial_i=\partial/\partial y_i$.
The relative height of $y^a\partial_i\wedge\partial_j$ is
$\langle h,a-e_i-e_j\rangle$.

\begin{proposition}\label{IIIp2:cl:poisson}
This bracket is represented on $R$ by a homogeneous quadratic
polynomial bivector $\Pi$ of generic rank $N-1$. It has zero divergence
relative to $dy_0\wedge\cdots\wedge dy_{N-1}$, and $H$ is a Casimir.
Its weight-zero term is
\begin{equation}\label{IIIp2:cl:poisson-leading}
 \Pi_0=\sum_{i<j}\Lambda_{ij}y_i y_j
                           \partial_i\wedge\partial_j,
\end{equation}
and every other term has strictly positive relative $h$-weight.
It preserves the cyclic character of the coordinates:
$y_i\mapsto\zeta^i y_i$, where $\zeta^N=1$.
For every $i\ne n-1$, its component of relative exponent $\theta_i$ is
\begin{equation}\label{IIIp2:cl:theta-term}
 \Pi_{\theta_i}
     =N y_{i-n}y_{i+n+1}\,\partial_i\wedge\partial_{i+1}.
\end{equation}
\end{proposition}

\begin{proof}
Let $J=D_y(F_1,\ldots,F_N)$. The rational matrix of $\Pi$ is
\begin{equation}\label{IIIp2:cl:poisson-matrix}
 J^{-1}\diag(F_1,\ldots,F_N)L
       \diag(F_1,\ldots,F_N)J^{-{\mathsf T}}.
\end{equation}
Equation~\eqref{IIIp2:cl:jacobian-initial} makes its entries regular wherever
all mutable $F_s$ are nonzero. The bracket is also log-canonical in
every neighboring tuple. Indeed, for $j\ne s$, the two monomials in
$E_s$ have the same bracket coefficient with $F_j$, since their
exponent difference is $b_s$ and $(Lb_s)_j=0$ by
\eqref{IIIp2:cl:compatibility}. Division by $F_s$ subtracts the same
constant coefficient from each term. The neighboring Jacobian
\eqref{IIIp2:cl:jacobian-neighbor} therefore makes the pullback regular
where $F'_s$ and the other mutable $F_j$ are nonzero.
These opens cover every codimension-one point of $\Spec R$:
only the primes $F_s$ can be missed by the initial open, and the
$s$th neighbor contains their generic points by
Lemma~\ref{IIIp2:cl:coprime}. Normality of $R$ now makes every entry in
\eqref{IIIp2:cl:poisson-matrix} polynomial.

Scaling $y_i$ by a common scalar scales $F_s$ by its degree $s$;
the log-canonical bracket is homogeneous of degree zero as a
biderivation. Its polynomial coefficients in $y$ thus have degree
two. Its generic rank is $N-1$ because the mutable block of $L$ is
nonsingular, and its Casimir property is already true in the field.

To compute its height, put
\[
 x_{v_r}=F_{r+1}/F_r\qquad(0\le r<N).
\]
Their log-canonical matrix is $\Lambda$ in the natural index order.
The initial-term computation gives $x_i=y_i$ plus terms of strictly
higher relative height. More explicitly,
\begin{equation}\label{IIIp2:cl:pivot-first}
 x_n=y_n,\qquad
 x_{i+1}=y_{i+1}
          \bigl(1-y^{\theta_i}+\text{terms of relative height at least }2\bigr)
            \quad(i\ne n-1).
\end{equation}
These statements may be interpreted by the substitution
$y_i\mapsto t^{h_i}y_i$ and expansion in a formal parameter $t$;
the normalized coordinate Jacobian has the form identity plus
positive powers of $t$, so its inverse has the same form.
This proves \eqref{IIIp2:cl:poisson-leading} and strict positivity of the
remaining relative heights.
For one fixed $\theta_i$, the first change in logarithmic coordinates
is $\delta\log x_{i+1}=-y^{\theta_i}$, with all other components zero.
If $D\delta$ denotes its logarithmic Jacobian, then the first correction
to the pulled-back logarithmic matrix is
$-(D\delta\,\Lambda+\Lambda(D\delta)^{\mathsf T})$.
Using \eqref{IIIp2:cl:lambda-theta} gives entries
$N y^{\theta_i}$ at $(i,i+1)$ and their skew counterparts, and
zero elsewhere. This is \eqref{IIIp2:cl:theta-term}.

Every nonzero determinant term of $F_s$ has the same raw-label sum
$ns+s(s-1)/2$ modulo $N$, independent of its permutation.
Thus each $F_s$ is an eigenfunction of the indicated cyclic action.
The log-canonical bracket is invariant under the resulting scalar
rescalings of the $F_s$, which proves cyclic-character preservation.

Finally, \eqref{IIIp2:cl:jacobian-initial} gives the volume identity
\[
 dy_0\wedge\cdots\wedge dy_{N-1}
    =d\log F_1\wedge\cdots\wedge d\log F_{N-1}\wedge dH.
\]
In these coordinates the mutable bracket has constant matrix and
$H$ is central, so its divergence is zero. This holds on a dense
open set and hence, by polynomiality, on all of $\Spec R$.
\end{proof}

\section{The nodal Hom space}\label{IIIp2:geo:bundles}

Let \(k\) be a field of characteristic zero. Let \(C\) be the split
irreducible nodal curve obtained from \(\mathbb P^1_k\) by identifying
\(0\) and \(\infty\), and let \(\nu:\mathbb P^1\to C\) be its
normalization. The differential \(dt/t\) trivializes the dualizing
sheaf of \(C\): its residues at the two preimages of the node are
opposite. We use the endpoint frames of \(\mathcal O(d)\) in which a
polynomial section has values at \(0\) and \(\infty\) equal to its
constant coefficient and its coefficient of \(t^d\), respectively.
A clutching matrix \(G\) imposes \(v(\infty)=Gv(0)\).

In this section put \(a=n+1\), \(b=n\), and \(\ell=ab\), and retain
the cyclic permutation matrices \(C_m\) from the introduction.
Define bundles \(E,F\) by
\begin{equation}\label{IIIp2:geo:bundle-data}
\begin{aligned}
 \nu^*E&=\bigoplus_{c=0}^{a-1}\mathcal O(d^E_c),
 &d^E_c&=\left\lceil\frac{N-c}{a}\right\rceil,
 &G_E&=C_a^N,\\
 \nu^*F&=\bigoplus_{r=0}^{b-1}\mathcal O(d^F_r),
 &d^F_r&=\left\lceil\frac{N-r}{b}\right\rceil,
 &G_F&=C_b^N .
\end{aligned}
\end{equation}
Writing \(N=qm+s\), \(0<s<m\), shows that the corresponding list of
degrees has \(s\) entries \(q+1\) followed by \(m-s\) entries \(q\).
Thus \(E\) and \(F\) have ranks \(a,b\) and degree \(N\).

Retain the masked coefficients \(a_x\), the extended height
\(h_{\rm ext}\), and the denumerant \(c(t)\) from
Section~\ref{IIIp2:cl:setup}. In the notation of this section their
identities are
\begin{equation}\label{IIIp2:geo:height-data}
\begin{gathered}
 c(t)=\frac{t}{ab}+1-\frac{[t]_b}{b}
                      -\frac{[-t]_a}{a},\qquad
 h_{\rm ext}(x+N)-h_{\rm ext}(x)=Nc(x-2b),\\
 E_0=\{b+ar-bc:0\le r<b,\ 0\le c<a\},\qquad
 a_x=
 \begin{cases}
 y_{[x]_N},&h_{\rm ext}(x)=h_{[x]_N},\\
 0,&h_{\rm ext}(x)>h_{[x]_N}.
 \end{cases}
\end{gathered}
\end{equation}
The set \(E_0\) is a complete set of representatives modulo \(ab\),
lies in \((-ab,ab)\), and is the zero set of \(c(x-2b)\).

\begin{proposition}\label{IIIp2:geo:hom}
The formula
\begin{equation}\label{IIIp2:geo:map-matrix}
 M_{rc}(t)=\sum_{p=0}^{d^F_r-d^E_c}
       a_{\ell p+b+ar-bc}\,t^p,\qquad
 0\le r<b,\quad 0\le c<a,
\end{equation}
with an empty sum when \(d^F_r-d^E_c<0\), identifies
\(\operatorname{Hom}_C(E,F)\) with \(\mathbb A^N_k\), with coordinates
\(y_0,\ldots,y_{N-1}\). Moreover,
\[
 H^1(C,E^\vee\otimes F)=0,\qquad
 \operatorname{Hom}_C(F,E)=0.
\]
\end{proposition}

\begin{proof}
For \(r'=[r-N]_b\) and \(c'=[c-N]_a\), the ceiling formulas give
\[
 bd^F_r=N-r+r',\qquad ad^E_c=N-c+c'.
\]
Subtracting after multiplication by \(a,b\), respectively, yields
\begin{equation}\label{IIIp2:geo:endpoint-label}
 \ell(d^F_r-d^E_c)+b+ar-bc=N+b+ar'-bc'.
\end{equation}
The endpoint equation for a bundle map is
\begin{equation}\label{IIIp2:geo:endpoint}
 M_\infty C_a^N=C_b^N M_0.
\end{equation}
Consequently each equation identifies a top coefficient with a
constant coefficient whose integer label is smaller by \(N\).
An endpoint of a negative-degree entry is zero.

The coefficient positions with labels \(0,\ldots,N-1\) are present
and distinct. Indeed a label \(i\) determines
\[
 r=[i]_b,\qquad c=[i+1]_a,\qquad
 p=\frac{i-b-ar+bc}{ab}.
\]
The last expression is an integer. Since \(b+ar-bc<ab\), the
inequality \(i\ge0\) gives \(p\ge0\). If \(p>d^F_r-d^E_c\), then
\eqref{IIIp2:geo:endpoint-label} and \(b+ar'-bc'>-ab\) give
\[
 i\ge N+b+ar'-bc'+ab>N,
\]
a contradiction. Each coefficient of negative label is a constant
coefficient, since \(b+ar-bc>-ab\). Each coefficient of label at
least \(N\) is a top coefficient: a smaller exponent has label at
most \(N+b+ar'-bc'-ab<N\).

Thus the equations form finite chains of labels differing by \(N\).
Every chain reaches either its unique representative in
\([0,N-1]\) or an absent endpoint. Every actual edge has its smaller
label in \(E_0\), so its height difference is zero by
\eqref{IIIp2:geo:height-data}. We check that absent endpoints have
strictly greater height than their representatives.

Write
\[
 N=q_b b+s_b=q_a a+s_a,\qquad
 0<s_b<b,\quad 0<s_a<a.
\]
Since \(q_b\ge q_a\), a negative difference \(d^F_r-d^E_c\) can only be
\(-1\), and then \(q_a=q_b=q\), \(r\ge s_b\), and \(c<s_a\).
Here \(s_b=s_a+q\), and the constant label \(x=b+ar-bc\) satisfies
\begin{equation}\label{IIIp2:geo:absent-constant}
 x-N-2b=a(r-s_b)+b(s_a-1-c)\in\langle a,b\rangle.
\end{equation}
It follows that \(c(x-N-2b)\ge1\). All subsequent steps reducing a
label at least \(N\) have nonnegative denumerant increment, because
\(c(t)\ge0\) for \(t\ge-2b\). Hence
\(h_{\rm ext}(x)>h_{[x]_N}\). The formal top label of the same
degree-\(-1\) entry is \(z=x-ab<0\). Since \(x\in E_0\),
\[
 c(z-2b)=c(x-2b)-1=-1.
\]
Every later step has a nonpositive increment, so
\(h_{\rm ext}(z)>h_{[z]_N}\). The signs follow from the
nonnegative representation count and the identities
\[
 c(t+ab)=c(t)+1,\qquad c(t)=0\quad(-2b\le t\le-1).
\]

Actual endpoint edges preserve height, whereas the endpoints of
every forced-zero chain have strictly greater height. Thus
\eqref{IIIp2:geo:height-data} keeps exactly the chains meeting
\([0,N-1]\). Their \(N\) representatives are free, which proves
\eqref{IIIp2:geo:endpoint} and the asserted description of the Hom space.

We also record the zero extension to coefficient positions outside
the indicated polynomial degrees. If \(p<0\) and
\(x=abp+x_0\), \(x_0\in E_0\), then
\(c(x-2b)=p<0\). Moving toward \([0,N-1]\) gives one strictly
negative increment and no positive increment. If \(p>d^F_r-d^E_c\),
then \eqref{IIIp2:geo:endpoint-label} gives
\[
 c(x-N-2b)=p-(d^F_r-d^E_c)>0,
\]
and the increments in the decreasing direction have the opposite
sign. In both cases \(a_x=0\). This proves that
\eqref{IIIp2:geo:map-matrix} is also valid when coefficient extraction
uses arbitrary integer degrees.

Finally, Riemann--Roch on the arithmetic-genus-one curve gives
\[
 \chi(E^\vee\otimes F)=a\deg F-b\deg E=N.
\]
The Hom computation gives \(h^0=N\), so \(h^1=0\). Serre duality,
using \(\omega_C\simeq\mathcal O_C\), identifies the dual of this
\(H^1\) with \(\operatorname{Hom}_C(F,E)\).
\end{proof}

\subsection{Endomorphism primitives}\label{IIIp2:geo:primitive-section}

The primitive needed below can be solved for either rank in
\eqref{IIIp2:geo:bundle-data}. Removing a common line-bundle twist gives
the normalization
\[
 \widetilde G_m=\mathcal O(1)^s\oplus\mathcal O^{m-s},
 \qquad s=[N]_m,\qquad G_m\text{ has clutch }C_m^s.
\]
Put \(\delta_i=1\) for \(0\le i<s\) and \(\delta_i=0\) otherwise.
Let
\[
 T(i,j)=([i+s]_m,[j+s]_m).
\]
For residue matrices \(A_\lambda\) at nonzero smooth points
\(u_\lambda\), put
\[
 A=\sum_\lambda A_\lambda,\qquad
 B=\sum_\lambda u_\lambda A_\lambda,\qquad \tr A=0.
\]
The letters \(A,B\) in this subsection denote residue matrices.
We seek a meromorphic endomorphism
\begin{equation}\label{IIIp2:geo:primitive-shape}
 R(t)=\sum_\lambda\frac{u_\lambda A_\lambda}{t-u_\lambda}
                      +X+tY.
\end{equation}
Its residue with respect to \(dt/t\) at \(u_\lambda\) is
\(A_\lambda\).

\begin{lemma}\label{IIIp2:geo:primitive}
The following formulas solve the endpoint conditions for
\eqref{IIIp2:geo:primitive-shape}, uniquely up to a scalar endomorphism.
On the diagonal, set \(i_j=[js]_m\) and
\begin{equation}\label{IIIp2:geo:diagonal-primitive}
 X_{i_j i_j}=-\sum_{\lambda=0}^{j-1}A_{i_\lambda i_\lambda},
 \qquad 0\le j<m.
\end{equation}
For \(i<j\), let \(k_+\) be the first positive integer for which
the first coordinate of \(T^{k_+}(i,j)\) exceeds the second, and put
\begin{equation}\label{IIIp2:geo:forward-primitive}
 X_{ij}=\sum_{\lambda=0}^{k_+-1}A_{T^\lambda(i,j)}
                          +B_{T^{k_+}(i,j)}.
\end{equation}
For \(i>j\), let \(k_-\) be the first positive integer for which
the first coordinate of \(T^{-k_-}(i,j)\) is smaller than the
second, and put
\begin{equation}\label{IIIp2:geo:backward-primitive}
 X_{ij}=-\sum_{\lambda=1}^{k_--1}A_{T^{-\lambda}(i,j)}.
\end{equation}
Set \(Y_{ij}=0\) except when \(i<s\le j\). In that case use the
same first-backward-crossing definition of \(k_-\) and set
\begin{equation}\label{IIIp2:geo:linear-primitive}
 Y_{ij}=-\sum_{\lambda=1}^{k_--1}A_{T^{-\lambda}(i,j)}.
\end{equation}
In particular, \(\End_C(E)=\End_C(F)=k\).
\end{lemma}

\begin{proof}
At zero the fiber of \(R\) is \(X-A\). At infinity its fiber \(Z\)
is given entrywise by
\begin{equation}\label{IIIp2:geo:primitive-endpoint}
\begin{array}{c|ccc}
 \delta_i-\delta_j&0&-1&1\\ \hline
 Z_{ij}&X_{ij}&B_{ij}&Y_{ij}.
\end{array}
\qquad
 Z_{ij}=(X-A)_{T^{-1}(i,j)}.
\end{equation}
In degree \(-1\) one also requires \(X_{ij}=0\).
The expansion of the pole sum at infinity is
\(B/t+O(t^{-2})\), which explains its occurrence in that column
of the table.

The nonzero degree differences along an off-diagonal orbit
alternate between \(1\) and \(-1\). Indeed,
\[
 \delta_{[i+\lambda s]_m}
 =\left\lfloor\frac{i+\lambda s}{m}\right\rfloor
  -\left\lfloor\frac{i+(\lambda-1)s}{m}\right\rfloor .
\]
Subtracting this identity for \(i,j\) expresses the degree
difference as the successive change of a function taking two
adjacent integer values. The function is nonconstant, since the
coprime rotation visits every residue. Hence its nonzero changes
alternate. Between crossings, the ordinary difference of the two
indices is constant.

On a segment with degree difference zero, shifting either sum
\eqref{IIIp2:geo:forward-primitive} or \eqref{IIIp2:geo:backward-primitive}
by one step gives \(X_{ij}=X_{T^{-1}(i,j)}-A_{T^{-1}(i,j)}\).
At a degree-\(-1\) position, \(i\ge s>j\), its predecessor has
first index smaller than second. Thus the sum defining \(X_{ij}\)
is empty, while the forward formula at the predecessor reads
\(X_{T^{-1}(i,j)}=A_{T^{-1}(i,j)}+B_{ij}\).
At a degree-\(1\) position, \(i<s\le j\), its predecessor has
first index greater than second. The backward sum for \(Y_{ij}\)
is the sum for this predecessor with its first term adjoined;
therefore \(Y_{ij}=X_{T^{-1}(i,j)}-A_{T^{-1}(i,j)}\).
These are all three cases in \eqref{IIIp2:geo:primitive-endpoint}.
On the diagonal, \eqref{IIIp2:geo:diagonal-primitive} telescopes, and
the final endpoint equation is exactly \(\tr A=0\).

The same equations with zero residue data give zero off-diagonal
entries and one common diagonal constant. This proves uniqueness
modulo scalars. Applying this conclusion without poles gives
\(\End_C(G_m)=k\). Common line-bundle twists preserve
endomorphism rings, so it applies to \(E,F\).
\end{proof}

\section{The natural Poisson bracket}\label{IIIp2:geo:poisson-section}

\subsection{The secondary differential}\label{IIIp2:geo:secondary}

Put \(V=\Hom_C(E,F)\). For \(M\ne0\), consider the two-term complex
\(\mathcal C_M=[E\xrightarrow{M}F]\), with \(E\) in degree \(-1\).
Write \(\End(\mathcal C_M)\) for its endomorphisms in
the derived category of coherent sheaves on \(C\).
Its endomorphism complex is
\begin{equation}\label{IIIp2:geo:end-complex}
 \mathcal Hom(F,E)\longrightarrow
 \mathcal End(E)\oplus\mathcal End(F)\longrightarrow
 \mathcal Hom(E,F),
\end{equation}
in internal degrees \(-1,0,1\). Proposition~\ref{IIIp2:geo:hom},
Lemma~\ref{IIIp2:geo:primitive}, and Serre duality give the two
cohomology rows
\begin{equation}\label{IIIp2:geo:two-rows}
\begin{array}{c|ccccc}
 q=0&0&\longrightarrow&k^2&\longrightarrow&V\\
 q=1&V^*&\longrightarrow&k^2&\longrightarrow&0 .
\end{array}
\end{equation}
The first scalar map has image \(kM\) and diagonal kernel.
The dual scalar map has kernel
\(M^\perp=\{\alpha\in V^*:\alpha(M)=0\}\).
After these maps, the only possible higher differential is
\begin{equation}\label{IIIp2:geo:d-two}
 d_2:M^\perp\longrightarrow V/kM.
\end{equation}

The Calabi--Yau construction on a Gorenstein curve identifies
\eqref{IIIp2:geo:d-two} with the Poisson tensor on \(\mathbb P V\);
we use \cite[Section 3.2 and Theorems 3.4--3.5]{IIIp2:HPbos}.
Its fixed-term construction applies here because \(E,F\) are
vector bundles, \(C\) is Gorenstein with a specified trivialization
of \(\omega_C\), and both bundles are simple. After choosing the
representative \(M\) of a projective point, its tangent and
cotangent spaces are represented by \(V/kM\) and \(M^\perp\).
We now compute this differential in the coefficient coordinates.
All bundles, endpoint equations and coefficient formulas are defined
over \(\mathbb Q\). The construction of the displayed differential
commutes with extension of the ground field. Its Poisson identity,
verified over \(\mathbb C\) by the cited construction, is a
polynomial identity over \(\mathbb Q\), since
\(\mathbb Q\hookrightarrow\mathbb C\) is faithful. Extending
scalars from \(\mathbb Q\) proves the same identity over every
characteristic-zero field \(k\).

Write \(P_m(t;A,B)=X+tY\) for the formulas of
Lemma~\ref{IIIp2:geo:primitive}. Use those same linear formulas also for
arbitrary residue matrices, fixing the displayed diagonal gauge.
For an elementary \(a\)-by-\(b\) matrix
\(A_0=E_{\beta\alpha}\), define the \(b\)-by-\(a\) matrix
\begin{align}
 K(t,u;A_0)={}&
 \frac{u}{t-u}\bigl(M(u)A_0M(t)-M(t)A_0M(u)\bigr)
 \notag\\
 &+P_b(t;M(u)A_0,uM(u)A_0)M(t)
 \notag\\
 &-M(t)P_a(t;A_0M(u),uA_0M(u)).
 \label{IIIp2:geo:kernel}
\end{align}
For source and target coefficients, choose their unique positions
\((\alpha,\beta,p)\) and \((r,c,q)\) whose raw labels lie in
\(0,\ldots,N-1\), as in Proposition~\ref{IIIp2:geo:hom}, and extract
\([u^p t^q]K_{rc}(t,u;E_{\beta\alpha})\).
Antisymmetrize this expression by subtracting the expression with
source and target interchanged and dividing by \(2\).
The resulting entries define the homogeneous quadratic bivector
\(\mathcal B=\sum_{i<j}\mathcal B_{ij}\partial_i\wedge\partial_j\)
on \(V\), where \(\partial_i=\partial/\partial y_i\).

To see \eqref{IIIp2:geo:kernel} directly, represent a cotangent class by
principal parts of \(\mathcal Hom(F,E)\) on the smooth locus.
Composition on the left and right with \(M\) gives principal
parts in \(\mathcal End(F)\) and \(\mathcal End(E)\). Their traces
agree and vanish precisely for a class in \(M^\perp\).
The pole \(u/(t-u)\) has residue \(1\) with respect to \(dt/t\);
Lemma~\ref{IIIp2:geo:primitive} gives the regular corrections to both
principal parts. Taking their difference after composition with
\(M\) gives \eqref{IIIp2:geo:kernel}. The numerator of its pole term
vanishes at \(t=u\), so that term is polynomial after division by
\(t-u\). Altering a scalar primitive adds a multiple of \(M\).
Consequently the induced map to \(V/kM\) is
\eqref{IIIp2:geo:d-two}. The antisymmetrization preserves this map,
since that differential is skew under Serre duality.

Let
\[
 \mathcal E=\sum_{i=0}^{N-1}y_i\partial_i.
\]
A different linear extension of the trace-zero formulas changes
\(\mathcal B\) by \(\mathcal E\wedge A\), where \(A\) is a linear
vector field. The projective tensor is therefore independent of
that extension.

Every term of \eqref{IIIp2:geo:kernel} preserves the sum of coefficient
labels modulo \(N\). For the pole this follows by adding the two
polynomial degrees and the row and column offsets. Along a
same-order segment of a primitive orbit, the ordinary difference
of the two indices is constant. At a crossing it changes by the
rank, and the extra factor \(u\) or \(t\) in
\eqref{IIIp2:geo:kernel} compensates for that change. Hence
\begin{equation}\label{IIIp2:geo:cyclic}
 \mathcal B_{ij}\text{ is homogeneous of degree }i+j
                  \text{ for the grading }\deg y_i=i\pmod N.
\end{equation}

\subsection{Heights of the kernel terms}\label{IIIp2:geo:height}

For the coefficient position \((r,c,p)\), put
\[
 I(r,c,p)=abp+b+ar-bc,\qquad U=ap-c,\qquad W=bp+r.
\]
Then \(I=bU+ar+b=aW+b(1-c)\).
Set \(\chi_c=\kappa_{[c-1]_a}\), where
\(\rho,\kappa\) are the periodic height potentials. Their
differences are
\begin{equation}\label{IIIp2:geo:potential-differences}
\begin{aligned}
 \rho_{[r+N]_b}-\rho_r
     &=\frac Nb\left(\frac{b-1}{2}-r\right),\\
 \chi_{[c+N]_a}-\chi_c
     &=\frac Na\left(c-\frac{a-1}{2}\right).
\end{aligned}
\end{equation}
For the specified coordinates \(0\le I<N\), the exact ranges are
\begin{equation}\label{IIIp2:geo:grid-ranges}
\begin{aligned}
 -r-1&\le U\le d^F_r-r-2
       &&\text{in a fixed row }r,\\
 \max(c-1,0)&\le W\le
      c-1+\left\lfloor\frac{N-c}{a}\right\rfloor
       &&\text{in a fixed column }c.
\end{aligned}
\end{equation}
For example, the first range follows by solving
\(0\le bU+ar+b<N\); its upper endpoint is
\(\lceil(N-r)/b\rceil-r-2\). The second follows from
\(0\le aW+b(1-c)<N\). Each integer in either interval corresponds
to a unique coefficient position.

Let the source be \((\alpha,\beta,p)\), the target be \((r,c,q)\),
and put
\[
 I=I(\alpha,\beta,p),\quad J=I(r,c,q),\quad
 \Delta U=U_{\rm source}-U_{\rm target},\quad
 \Delta W=W_{\rm source}-W_{\rm target}.
\]
The interval lengths in \eqref{IIIp2:geo:grid-ranges} give
\begin{equation}\label{IIIp2:geo:range-estimates}
 |\Delta U+\alpha-r|\le q_b,\qquad
 |\Delta W-(\beta-c)|\le q_a,
 \qquad q_b=\lfloor N/b\rfloor,\quad q_a=\lfloor N/a\rfloor.
\end{equation}
For the first inequality, \(U+r\) lies between \(-1\) and
\(d^F_r-2\), and \(d^F_r\le q_b+1\). For the second,
\(W-c\) lies between \(-1\) and \(q_a-1\).

\begin{lemma}\label{IIIp2:geo:positive-height}
Every nonlogarithmic term of \(\mathcal B_{ij}\) has strictly
greater height than \(y_i y_j\).
\end{lemma}

\begin{proof}
We enumerate the row primitive, column primitive, and pole terms
of \eqref{IIIp2:geo:kernel}. The masked coefficients that occur in a
nonzero product have height \(h_{\rm ext}\) at their integer
labels by \eqref{IIIp2:geo:height-data}.

First consider a row primitive entry \(P_{rh}\) receiving the
residue entry \(A_{e\alpha}\). Let \(v\) be the signed number of
forward clutch steps from \((r,h)\) to \((e,\alpha)\), and put
\[
 z=e-r,\qquad w=\frac{vN-z}{b},\qquad d=\alpha-r.
\]
The four possible families are as follows. The row marked
\(B=uA\) is the \(B\)-term in \(X\).
\begin{equation}\label{IIIp2:geo:row-height-table}
\begin{array}{c|c|c|c|c}
 \text{term}&v&\tau&Q&Q+d\\ \hline
 X,\ \text{forward }A&v\ge0&h-r>0&w-z&w+\tau\\
 X,\ \text{backward }A&v\le-1&h-r<0&w-z&w+\tau\\
 B=uA&v\ge1&h-r>0&w-z+a&w+\tau+1\\
 tY&v\le-1&h-r-b<0&w-z&w+\tau
\end{array}
\end{equation}
In every row the input labels are \(I-a\tau,J+a\tau\), and
\begin{equation}\label{IIIp2:geo:row-height}
 \Delta h=\tau(Q-\Delta U).
\end{equation}
Here is the expansion giving this formula. The quadratic part of
\(h_{\rm ext}\) contributes
\[
 \frac{(I-a\tau)^2+(J+a\tau)^2-I^2-J^2}{2ab}
 =\tau\left(-\Delta U+\frac{a(\tau-d)}b\right),
\]
because \(J-I=-b\Delta U-ad\). Column potentials cancel.
Telescoping \eqref{IIIp2:geo:potential-differences} along the indicated
row orbit gives
\[
 \rho_e+\rho_h-\rho_\alpha-\rho_r=\frac{Nv\tau}{b}.
\]
On each ordinary segment the difference of the two row indices is
constant; each step contributes \(N\tau/b\), and reversing a step
reverses its sign. At the \(tY\) crossing that constant is
\(h-r-b\), as recorded in the table. The identity
\(d=z+\tau\) holds in the first, second and fourth rows, while
\(d=z+\tau-b\) holds in the third. Substitution gives precisely
the four displayed values of \(Q\).

If \(v\ge1\), integrality and \(|z|<b\) give \(w\ge q_b\);
thus \(Q+d\ge q_b+1\), while \(\tau>0\).
If \(v\le-1\), then \(w\le-q_b\), so
\(Q+d\le-q_b-1\), while \(\tau<0\).
Combining these inequalities with
\eqref{IIIp2:geo:range-estimates} proves positivity for every nonzero
row step.

For a column primitive entry \(P_{hc}\) receiving \(A_{\beta e}\),
put
\[
 z=\beta-h,\qquad w=\frac{vN-z}{a},\qquad d=\beta-c.
\]
The corresponding table is
\begin{equation}\label{IIIp2:geo:column-height-table}
\begin{array}{c|c|c|c|c}
 \text{term}&v&\tau&Q&Q-d\\ \hline
 X,\ \text{forward }A&v\ge0&c-h>0&w+z&w+\tau\\
 X,\ \text{backward }A&v\le-1&c-h<0&w+z&w+\tau\\
 B=uA&v\ge1&c-h>0&w+z&w+\tau\\
 tY&v\le-1&c-h-a<0&w+z-b&w+\tau+1
\end{array}
\end{equation}
The input labels are \(I-b\tau,J+b\tau\). The quadratic part and
the column potentials give, respectively,
\[
 \tau\left(-\Delta W+\frac{b(d+\tau)}a\right),
 \qquad
 \chi_e+\chi_h-\chi_\beta-\chi_c=\frac{Nv\tau}{a}.
\]
Since \(z=d+\tau\) in the first three rows and
\(z=d+\tau+a\) in the last, their sum is
\begin{equation}\label{IIIp2:geo:column-height}
 \Delta h=\tau(Q-\Delta W).
\end{equation}
Positive steps have \(w\ge q_a\) and \(Q-d\ge q_a+1\).
Negative \(X\) steps have \(Q-d\le-q_a-1\).
For the last row, write \(s=[N]_a\).
The output has \(h<s\le c\). If \(v=-1\), then
\(z=a-s\) and \(w=-q_a-1\). If \(v\le-2\), then
\[
 w\le\left\lfloor\frac{-2N+a-1}{a}\right\rfloor
       \le-q_a-1.
\]
As \(\tau\le-1\), the entry \(Q-d=w+\tau+1\) is again at most
\(-q_a-1\). Equation~\eqref{IIIp2:geo:range-estimates} now proves
positivity for all nonzero column steps.

Antisymmetrizing the pole gives
\begin{equation}\label{IIIp2:geo:skew-pole}
 \frac{u+t}{2(t-u)}
 \bigl(M_{r\beta}(u)M_{\alpha c}(t)
              -M_{\alpha c}(u)M_{r\beta}(t)\bigr).
\end{equation}
For an interior coefficient in this divided difference, the
input polynomial degrees \(R,S\) satisfy \(R+S=p+q\) and either
\(R<p<S\) or \(S<p<R\). If \(X\) is the first input label, the
other is \(I+J-X\); row and column potentials cancel, and
\begin{equation}\label{IIIp2:geo:pole-height}
 \Delta h=\frac{(X-I)(X-J)}{ab}>0.
\end{equation}
Indeed \(X-I=ab(R-p)+a(r-\alpha)\) and
\(X-J=ab(R-q)+b(c-\beta)\). In the first case both are negative,
and in the second both are positive, since the offset terms have
absolute value less than \(ab\).

It remains to combine the two pole endpoints with the zero-step
primitive terms. Their respective coefficients and heights are
\begin{equation}\label{IIIp2:geo:pole-endpoints}
\begin{array}{c|c}
 \text{coefficient}&\text{height difference}\\ \hline
 \tfrac12\bigl(\sgn(q-p)+\sgn(\alpha-r)\bigr)
   &(\alpha-r)\bigl(\beta-c-a(p-q)\bigr)\\
 \tfrac12\bigl(\sgn(p-q)+\sgn(\beta-c)\bigr)
   &(c-\beta)\bigl(r-\alpha-b(p-q)\bigr).
\end{array}
\end{equation}
These formulas follow by retaining the first and last terms of
the divided difference \eqref{IIIp2:geo:skew-pole}; the row and column
zero-step primitives contribute
\(\sgn(\alpha-r)/2\) and \(-\sgn(c-\beta)/2\).
If \(p\ne q\), the sign of a nonzero coefficient forces the two
factors in the corresponding height expression to have the same
sign, unless its row or column difference vanishes. A vanishing
difference gives the logarithmic product of source and target.
For this sign check, use \(|\beta-c|<a\) and \(|\alpha-r|<b\).
If \(p=q\), the endpoint products coincide; their combined
coefficient is
\(\bigl(\sgn(\alpha-r)+\sgn(\beta-c)\bigr)/2\), and their height
is \((\alpha-r)(\beta-c)\). A nonzero nonlogarithmic contribution
again has strictly positive height. The diagonal primitive terms
are logarithmic. This exhausts \eqref{IIIp2:geo:kernel}.
\end{proof}

\subsection{The logarithmic coefficients}\label{IIIp2:geo:logarithmic}

For the specified coefficient \(i=I(r,c,p)\in[0,N-1]\), set
\[
 \lambda^{E}_c=[N^{-1}c]_a,\qquad
 \lambda^{F}_r=[N^{-1}r]_b
\]
and define the two integers
\begin{equation}\label{IIIp2:geo:orders}
\begin{aligned}
 p_i&=-W+c+\left\lfloor\frac{\lambda^{E}_c N}{a}\right\rfloor
                                      +q_a-1,\\
 q_i&= U+r-\left\lfloor\frac{\lambda^{F}_r N}{b}\right\rfloor
                                      +N-q_b .
\end{aligned}
\end{equation}
Each list \((p_i)\), \((q_i)\) is a permutation of
\(0,\ldots,N-1\). To prove this, order columns by increasing
\(\lambda^{E}_c\), with the entries of each column in decreasing
order of \(W\). The number of entries in column \(c\) is
\[
 C_c=q_a+\mathbf1_{1\le c\le s_a}.
\]
For \(c_j=[jN]_a\), the carry identity
\[
 \mathbf1_{1\le c_j\le s_a}
 =\left\lfloor\frac{js_a-1}{a}\right\rfloor
  -\left\lfloor\frac{(j-1)s_a-1}{a}\right\rfloor
 \qquad (1\le j<a)
\]
gives the total size of the preceding column blocks by telescoping.
Adding the within-column position
\(c-1+\lfloor(N-c)/a\rfloor-W\) gives the first formula in
\eqref{IIIp2:geo:orders}; for \(c=0\) this position is \(q_a-1-W\).
For the second list, order rows by decreasing \(\lambda^{F}_r\) and
within each row by increasing \(U\). The row size is
\[
 R_r=d^F_r=q_b+\mathbf1_{r<s_b}.
\]
For \(r_j=[jN]_b\),
\[
 \sum_{j=0}^{v}d^F_{r_j}
     =(v+1)q_b+1+\left\lfloor\frac{vs_b}{b}\right\rfloor .
\]
The number of preceding rows in decreasing order is therefore
\(N-\sum_{j=0}^{\lambda^{F}_r}d^F_{r_j}\). Adding the position
\(U+r+1\) inside row \(r\) gives the second formula in
\eqref{IIIp2:geo:orders}. Both formulas thus enumerate an actual order
on the \(N\) coefficient positions.

Let \(b_{ij}\) be the coefficient of \(y_i y_j\) in
\(\mathcal B_{ij}\), with \(i\) the target and \(j\) the source.
We claim
\begin{equation}\label{IIIp2:geo:log-coefficients}
 b_{ij}=\frac12\bigl(\sgn(p_i-p_j)+\sgn(q_i-q_j)\bigr).
\end{equation}
The diagonal row primitive
\eqref{IIIp2:geo:diagonal-primitive}, after antisymmetrization,
contributes
\(\tfrac12\sgn(\lambda^{F}_\alpha-\lambda^{F}_r)\).
The column primitive has the opposite sign in
\eqref{IIIp2:geo:kernel}, and contributes
\(\tfrac12\sgn(\lambda^{E}_c-\lambda^{E}_\beta)\).
These give the comparisons between distinct row and column
blocks in the two orders. If the row is the same, the endpoint
and zero-step terms in \eqref{IIIp2:geo:pole-endpoints} give
\[
 \frac12\sgn\bigl(a(q-p)+\beta-c\bigr),
\]
which is the comparison by increasing \(U\). If the column is
the same, their contribution is
\[
 -\frac12\sgn\bigl(b(q-p)+r-\alpha\bigr),
\]
which is the comparison by decreasing \(W\). If both row and
column are the same, these two comparisons cancel.
Lemma~\ref{IIIp2:geo:positive-height} excludes any further logarithmic
contribution. This proves \eqref{IIIp2:geo:log-coefficients}.

Define the row divergence of \(\mathcal B\) by
\begin{equation}\label{IIIp2:geo:row-divergence}
 D=\sum_i D_i\partial_i,\qquad
 D_i=\sum_j\partial_j\mathcal B_{ij}.
\end{equation}
Every nonlogarithmic term has zero contribution to this sum:
if differentiating a term of \(\mathcal B_{ij}\) by \(y_j\)
leaves \(y_z\), the cyclic grading \eqref{IIIp2:geo:cyclic} gives
\(z=i\pmod N\), so that term was logarithmic. Summing the signs
in \eqref{IIIp2:geo:log-coefficients} consequently gives
\begin{equation}\label{IIIp2:geo:divergence-formula}
 D_i=(p_i+q_i-(N-1))y_i.
\end{equation}
Put
\begin{equation}\label{IIIp2:geo:omega}
 \Omega=N\mathcal B+\mathcal E\wedge D.
\end{equation}

The logarithmic part of \(\Omega\) is the matrix \(\Lambda\)
of Proposition~\ref{IIIp2:cl:seed}. For completeness, the integer formulas
\eqref{IIIp2:geo:orders} give
\[
 ap_i\equiv-i+aq_a-1\pmod N,\qquad
 bq_i\equiv i-b(q_b+1)\pmod N.
\]
Indeed \(a\lfloor\lambda^{E}_cN/a\rfloor=\lambda^{E}_cN-c\)
and \(b\lfloor\lambda^{F}_rN/b\rfloor=\lambda^{F}_rN-r\);
substituting the expressions for \(I\) gives the two congruences.
For \(i\ne j\), put \(X=p_i-p_j\), \(Y=q_i-q_j\).
Both are nonzero integers strictly between \(-N\) and \(N\).
The logarithmic coefficient of \eqref{IIIp2:geo:omega} is
\[
 \frac N2(\sgn X+\sgn Y)-X-Y
                 =N-[X]_N-[Y]_N.
\]
Using the preceding congruences and
\([-z]_N=N-[z]_N\) for \(z\not\equiv0\pmod N\), this becomes
\begin{equation}\label{IIIp2:geo:log-Lambda}
 \Lambda_{ij}
 =[-a^{-1}(j-i)]_N+[b^{-1}(j-i)]_N-N.
\end{equation}
Since \(D\) is diagonal, its correction in \eqref{IIIp2:geo:omega}
is logarithmic. Thus all nonlogarithmic terms of \(\Omega\)
retain the strictly positive heights of
Lemma~\ref{IIIp2:geo:positive-height}.

\subsection{The determinant and the projective rank}\label{IIIp2:geo:resultant-section}

\begin{proposition}\label{IIIp2:geo:resultant}
The polynomial \(H=F_N\) is the determinant of the map
\begin{equation}\label{IIIp2:geo:section-map}
 H^0(\mathbb P^1,\nu^*E(-\infty))
       \xrightarrow{\,M\,}
 H^0(\mathbb P^1,\nu^*F(-\infty)).
\end{equation}
It is nonzero at \(M\) exactly when \(M:E\to F\) is surjective
as a bundle map. The natural Poisson tensor on \(\mathbb P V\)
is symplectic on this locus.
\end{proposition}

\begin{proof}
Each space in \eqref{IIIp2:geo:section-map} has dimension \(N\).
Index its source monomials \(t^s\) in column \(c\) by
\(\xi=as+c\), and its target monomials \(t^u\) in row \(r\) by
\(\eta=bu+r\). The permitted degrees
\(0\le s<d^E_c\), \(0\le u<d^F_r\) make each index run exactly
through \(0,\ldots,N-1\). The coefficient of the multiplication
matrix has label
\[
 ab(u-s)+b+ar-bc=b+a\eta-b\xi.
\]
By Proposition~\ref{IIIp2:geo:hom}, coefficient positions outside the
polynomial degrees are zero under the same mask. Thus this
matrix is exactly the leading \(N\)-by-\(N\) block of \(S\);
its determinant is \(H\).

Suppose \(H(M)\ne0\). The target bundle
\(\nu^*F(-\infty)\) is globally generated, because \(d^F_r\ge1\).
Surjectivity on its global sections implies surjectivity on every
fiber of \(\mathbb P^1\). The two endpoint maps are intertwined
by the invertible clutching matrices, so their common fiber map
at the node is also surjective. Nakayama's lemma then gives
surjectivity on \(C\). The kernel is a line bundle \(K\) of
degree \(\deg E-\deg F=0\). Conversely, a bundle surjection has
normalization kernel \(\mathcal O_{\mathbb P^1}\). Twisting its
exact sequence by \(-\infty\), and using
\(H^0(\mathcal O(-1))=H^1(\mathcal O(-1))=0\), shows that
\eqref{IIIp2:geo:section-map} is an isomorphism.

The total-degree-zero filtration of the hypercohomology spectral
sequence \eqref{IIIp2:geo:two-rows} gives
\[
 0\longrightarrow k\longrightarrow
 \End(\mathcal C_M)\longrightarrow
 \ker d_2\longrightarrow0.
\]
Since \(\dim M^\perp=N-1\),
\begin{equation}\label{IIIp2:geo:rank-formula}
 \rank\pi_{[M]}=N-\dim\End(\mathcal C_M),
\end{equation}
where \(\pi\) is the natural projective tensor.
For \(H(M)\ne0\), the complex \(\mathcal C_M\) is
quasi-isomorphic to \(K[1]\). Its endomorphism space is \(k\),
so the rank in \eqref{IIIp2:geo:rank-formula} is \(N-1\).
\end{proof}

\subsection{The affine lift and its Casimir}\label{IIIp2:geo:lift-section}

We give the divergence calculation with fixed signs. For a polynomial
multivector define
\begin{equation}\label{IIIp2:geo:BV}
 \Delta\bigl(f\partial_{i_1}\wedge\cdots\wedge\partial_{i_p}\bigr)
 =\sum_{\lambda=1}^p(-1)^{\lambda-1}
   (\partial_{i_\lambda}f)
   \partial_{i_1}\wedge\cdots
   \widehat{\partial_{i_\lambda}}\cdots\wedge\partial_{i_p}.
\end{equation}
In particular, the row divergence in
\eqref{IIIp2:geo:row-divergence} is \(D=-\Delta\mathcal B\).

\begin{lemma}\label{IIIp2:geo:lift}
The bivector \(\Omega\) in \eqref{IIIp2:geo:omega} is Poisson and
has zero divergence. It is independent of the choice of the
quadratic representative \(\mathcal B\) of the projective tensor.
Relative to the volume \(dy_0\wedge\cdots\wedge dy_{N-1}\), the
divergence-free lift of the projective bracket normalized by
\(dt/t\) is \(\Omega/N\).
\end{lemma}

\begin{proof}
Expanding \eqref{IIIp2:geo:BV} on a wedge with the Euler field gives
\begin{equation}\label{IIIp2:geo:Euler-Koszul}
 \Delta(\mathcal E\wedge W)
       =NW-\mathcal E\wedge\Delta W+[\mathcal E,W].
\end{equation}
For a multivector whose coefficient degree equals its exterior
degree, the last term is zero. Also \(\Delta^2=0\).
Consequently \(D\) is a linear vector field with \(\Delta D=0\),
and
\[
 \Delta\Omega=N\Delta\mathcal B+ND=0.
\]
If \(A\) is a linear vector field, then
\[
 -\Delta(\mathcal E\wedge A)
       =(\tr A)\mathcal E-NA.
\]
Replacing \(\mathcal B\) by \(\mathcal B+\mathcal E\wedge A\)
in \eqref{IIIp2:geo:omega} therefore leaves \(\Omega\) unchanged.
Its projectivization is \(N\pi\).

Set \(J=[\Omega,\Omega]\), using the Schouten bracket.
The identity that \(\Delta\) is a derivation of this bracket,
with the exterior-degree signs, gives \(\Delta J=0\), since
\(\Delta\Omega=0\). The projective Poisson identity gives
\(\mathcal E\wedge J=0\). The coefficients of \(J\) have degree
three, and its exterior degree is three; hence
\([\mathcal E,J]=0\). Applying
\eqref{IIIp2:geo:Euler-Koszul} to \(\mathcal E\wedge J=0\) yields
\[
 0=NJ-\mathcal E\wedge\Delta J=NJ.
\]
Characteristic zero gives \(J=0\).

Finally, a representative of \(\pi\) with zero divergence must
equal \(\Omega/N\): the difference of two representatives has
the form \(\mathcal E\wedge A\), and the preceding computation
shows that zero divergence forces
\(NA=(\tr A)\mathcal E\), whose wedge with \(\mathcal E\)
vanishes.
\end{proof}

\begin{proposition}\label{IIIp2:geo:casimir}
The determinant \(H\) is a Casimir of \(\Omega\).
\end{proposition}

\begin{proof}
Let \(m=(N-1)/2\), set
\(\mathrm{vol}=dy_0\wedge\cdots\wedge dy_{N-1}\), and put
\[
 \eta=\iota_{\Omega^m}\mathrm{vol}.
\]
This is a polynomial one-form. Expanding \(\Delta\) on the
product \(\Omega^m\) gives
\[
 \Delta(\Omega^m)
   =m(\Delta\Omega)\wedge\Omega^{m-1}
      -\binom m2[\Omega,\Omega]\wedge\Omega^{m-2}=0,
\]
where the second term is absent for \(m=1\).
From \eqref{IIIp2:geo:BV}, a \(p\)-vector \(P\) satisfies
\(\iota_{\Delta P}\mathrm{vol}
 =(-1)^{p-1}d(\iota_P\mathrm{vol})\). Hence \(d\eta=0\).

The homogeneous polynomial \(\iota_{\mathcal E}\eta\) represents
the top exterior power of the projective tensor \(N\pi\).
By Proposition~\ref{IIIp2:geo:resultant} it is nonzero, and all of its
zeros lie on \(H=0\). Its degree is \(N\), because \(\Omega^m\)
has coefficient degree \(N-1\) and contraction with
\(\mathcal E\) adds one. The polynomial \(H\) is absolutely
irreducible of degree \(N\), by the classical minor theorem.
Factoring over an algebraic closure therefore gives
\[
 \iota_{\mathcal E}\eta=cH,\qquad c\in k^\times.
\]
The scalar belongs to \(k\), by comparing the coefficient of
the leading monomial of \(H\).

The Euler weight of \(\eta\) is \(N\). Cartan's formula and
\(d\eta=0\) give
\[
 N\eta=\mathcal L_{\mathcal E}\eta
     =d(\iota_{\mathcal E}\eta)
        +\iota_{\mathcal E}d\eta=c\,dH.
\]
For an odd-dimensional skew tensor, the one-form obtained by
contracting its maximal exterior power with a volume form lies
in its kernel. To verify this, choose a basis over the fraction
field in which the tensor is a sum of independent two-dimensional
skew blocks and a zero direction. The contracted one-form is
a scalar multiple of the covector in that zero direction.
The resulting identity is polynomial, so holds everywhere.
Thus \(\Omega^\sharp(\eta)=0\), and the displayed equation
implies \(\Omega^\sharp(dH)=0\).
\end{proof}

\subsection{Identification with the seed bracket}\label{IIIp2:geo:uniqueness-section}

\begin{lemma}\label{IIIp2:geo:uniqueness}
There is at most one quadratic polynomial Poisson bivector with
the following properties: its height-zero part is the logarithmic
tensor \(\Lambda\); its remaining terms have strictly positive
height; it preserves the cyclic grading \(\deg y_i=i\pmod N\);
and \(H\) is a Casimir.
\end{lemma}

\begin{proof}
Let \(\Pi_1,\Pi_2\) have these properties, and suppose
\(\Delta_0=\Pi_1-\Pi_2\ne0\). Let \(\Delta_h\) be its nonzero
part of least positive height. Comparing the least-height terms
in their Jacobi identities gives
\[
 [\Pi_{\log},\Delta_h]=0,\qquad
 \Pi_{\log}=\sum_{i<j}\Lambda_{ij}
                    (y_i\partial_i)\wedge(y_j\partial_j).
\]
Put \(v_i=y_i\partial_i\). Decompose \(\Delta_h\) by Laurent
weights as \(y^w v_i\wedge v_j\).
Because the bivector is quadratic polynomial, \(\sum w_i=0\),
and every negative entry of \(w\) equals \(-1\).
There are at most two such entries. With no negative entry,
the weight is zero and the term is logarithmic, of height zero.
With one negative entry, \(w=e_u-e_v\) with \(u\ne v\);
cyclic homogeneity would require \(u-v\equiv0\pmod N\),
which is impossible.

Suppose there are two negative entries, at \(i,j\).
The polynomial bivector space of that weight is one-dimensional:
it is spanned by \(y^w v_i\wedge v_j\).
Since the vector fields \(v_i\) commute, its bracket with
\(\Pi_{\log}\) is
\[
 y^w\left(\sum_t(\Lambda w)_t v_t\right)
                       \wedge v_i\wedge v_j.
\]
Thus \(\Lambda w\) lies in
\(\operatorname{span}(e_i,e_j)\).
The row sums of \(\Lambda\) vanish, so this span reduces to
\(k(e_i-e_j)\). The identities of the seed construction,
\[
 \ker\Lambda=k(1,\ldots,1),\qquad
 \Lambda\theta_t=N(e_t-e_{t+1}),
\]
and \(\sum w_i=0\), now imply, after a cyclic shift with
\(i=0,j=d\), that
\begin{equation}\label{IIIp2:geo:interval-weight}
 w=t\sum_{u=0}^{d-1}\theta_u
\end{equation}
for a scalar \(t\).

For \(s_d=\sum_{u=0}^{d-1}\theta_u\), the coefficients at
the two endpoints \(0,d\) are both
\[
 -1+\mathbf1_{d\ge n+1}+\mathbf1_{d\ge N-n}.
\]
If \(n+1\le d\le N-n-1\), they are zero and cannot give the
required negative coefficients. If \(2\le d\le n\), they are
\(-1\), forcing \(t=1\), but each interior position
\(1,\ldots,d-1\) has coefficient \(-2\): both positive blocks
of the \(\theta_u\) miss this interval. Such a weight cannot
come from a polynomial bivector. If \(d\ge N-n\), replace
\(s_d\) by \(-s_d=\sum_{u=d}^{N-1}\theta_u\) and apply the
same argument to the complementary interval.
The only possible weights are therefore the single
\(\theta_i\).

Their heights are \(1\) for \(i\ne n-1\), and \(1-N\) for
\(i=n-1\). It follows that \(h=1\) and
\[
 \Delta_h=\sum_{i\ne n-1}c_i\,y^{\theta_i}
                                v_i\wedge v_{i+1}.
\]
Both tensors annihilate \(H\), whose leading term is
\(H_0=\prod_i y_i\). Taking the least relative height in
\(\Delta_0^\sharp(dH)=0\) gives, with one common sign depending
only on contraction convention,
\[
 H_0\sum_{i\ne n-1}c_i\,y^{\theta_i}(v_i-v_{i+1})=0.
\]
The \(\theta_i\) are distinct. Comparing their Laurent weights
forces every \(c_i=0\), a contradiction.
\end{proof}

\begin{theorem}\label{IIIp2:geo:poisson}
Under the identification of Proposition~\ref{IIIp2:geo:hom}, the
Poisson tensor \(\Pi\) of the initial seed is
\[
 \Pi=\Omega=N\mathcal B+\mathcal E\wedge D.
\]
Thus the seed is compatible with \(N\) times the
divergence-free affine lift of the natural Hom bracket defined
using \(dt/t\). Its Casimir is the determinant of
\eqref{IIIp2:geo:section-map}, and its generic rank is \(N-1\).
\end{theorem}

\begin{proof}
The algebraic tensor of Proposition~\ref{IIIp2:cl:poisson} is quadratic,
polynomial, has logarithmic leading matrix \(\Lambda\), has
strictly positive remaining heights, and annihilates \(H\).
Every permutation term of \(F_s\) has the same cyclic label sum
\[
 ns+\frac{s(s-1)}2\pmod N.
\]
Indeed its raw sum is
\(\sum_{r=0}^{s-1}(n+(n+1)r-n\sigma(r))\),
which is the displayed expression. The seed logarithmic
bracket and its pullback therefore preserve the cyclic grading.
For \(\Omega\), all these properties follow from
\eqref{IIIp2:geo:cyclic}, Lemma~\ref{IIIp2:geo:positive-height},
\eqref{IIIp2:geo:log-Lambda}, Lemma~\ref{IIIp2:geo:lift}, and
Proposition~\ref{IIIp2:geo:casimir}.
Lemma~\ref{IIIp2:geo:uniqueness} gives equality. The rank follows
either from the seed matrix or from
Proposition~\ref{IIIp2:geo:resultant}.
\end{proof}

\section{The quantum coefficient algebra}\label{IIIp2:qu:construction}

Put $R_q=\Z[q,q^{-1}]$.  Let $\varepsilon_1,\ldots,\varepsilon_N$
be the standard basis of the seed lattice and put $\varepsilon_0=0$.
The based quantum torus associated with $L$ is the free $R_q$-module
with basis $M(a)$, $a\in\Z^N$, and multiplication
\begin{equation}\label{IIIp2:qu:torus}
 M(a)M(b)=q^{L(a,b)}M(a+b).
\end{equation}
It embeds in the division ring of fractions of its scalar extension to
$\Q(q)$.  In this section $F_s=M(\varepsilon_s)$ denotes the initial
quantum variable, and $H=F_N$.  Its specialization at $q=1$ is the
corresponding classical minor.  Since $L(\varepsilon_N,a)=0$, $H$ is
central.  The initial mixed chart is
\begin{equation}\label{IIIp2:qu:mixedchart}
 \mathcal T_{0,R_q}^{\mathrm{pol}}
 =\bigoplus_{\substack{a\in\Z^N\\a_N\ge0}}R_qM(a).
\end{equation}
Thus the mutable variables are inverted and $H$ is polynomial.

The compatibility identity
$\widetilde B^{\mathsf T}L=N[I_{N-1}\mid0]$ defines a quantum seed in
the convention of \cite{IIIp2:BZ}, with $q_{\mathrm{BZ}}^{1/2}=q$.
For a column $b_k$ of $\widetilde B$, write
$[b_k]_+=(\max(b_{ik},0))_i$.  Mutation replaces $F_k$ by
\begin{equation}\label{IIIp2:qu:mutation}
 F'_k=M(U_k)+M(V_k),\qquad
 U_k=-\varepsilon_k+[b_k]_+,\quad
 V_k=-\varepsilon_k+[-b_k]_+.
\end{equation}
The two exponent vectors satisfy
\begin{equation}\label{IIIp2:qu:exchange-pairing}
 U_k-V_k=b_k,\qquad
 L(U_k,V_k)=L(b_k,V_k)=N(V_k)_k=-N.
\end{equation}
For every seed $t$ in this mutation class, let
$\mathcal T_{t,R_q}^{\mathrm{pol}}$ be its mixed chart, and put
$\mathcal T_{t,R_q}^{\mathrm{inv}}
=\mathcal T_{t,R_q}^{\mathrm{pol}}[H^{-1}]$.
The quantum upper algebra and the initial finite intersection are
\begin{equation}\label{IIIp2:qu:upper-def}
 \mathcal U_{R_q}^{\mathrm{pol}}
 =\bigcap_t\mathcal T_{t,R_q}^{\mathrm{pol}},\qquad
 \mathcal U_{R_q}^{\star}
 =\mathcal T_{0,R_q}^{\mathrm{pol}}
   \cap\bigcap_{k=1}^{N-1}\mathcal T_{k,R_q}^{\mathrm{pol}}.
\end{equation}
Here $k$ denotes the seed obtained by one mutation from the initial seed.
The same notation with another coefficient ring means scalar extension
of each chart before taking the indicated intersection.

\subsection{An ordered reconstruction}

We first give a finite formula in independent noncommuting invertible
letters $d_0,\ldots,d_{N-1}$.  All expressions lie in their free group
algebra over $\Z$.  Extend the letters by $d_{r+N}=d_r$, set
\begin{equation}\label{IIIp2:qu:pivot-ratios}
 m=n+1,\qquad \mu=N+n,\qquad u_r=d_r^{-1}d_{r-n},
\end{equation}
and let $t$ be a central polynomial variable.  The following formulas
specify every multiplication order.

For $0\le r<n$, seek
\begin{equation}\label{IIIp2:qu:initial-rows}
 R_r(t)=\sum_{j=0}^{n-r}C_{rj}t^j,\qquad C_{r0}=1.
\end{equation}
Set $C_{rj}=0$ for $j<0$, and use the recurrences
\begin{equation}\label{IIIp2:qu:row-recurrence}
 R_n=1+u_ntR_0,\qquad
 R_r=R_{r-m}+u_rtR_{r-n}\quad(r\ge m).
\end{equation}
The initial coefficients are determined in the order $j=1,\ldots,n$.
At level $j$ the unknown rows form
$I_j=\{0,\ldots,n-j\}$.  The values with $n-j<r<n$ are zero, and
$C_{nj}=u_nC_{0,j-1}$.  For $r\in I_j$ define
\begin{equation}\label{IIIp2:qu:upper-cycle}
 \begin{split}
  \beta(r)&=[N+r]_m,\\
  D_{rj}&=\sum_{\substack{\beta(r)+m\le s\le N+r\\s\equiv\beta(r)\pmod m}}
              u_sC_{s-n,j-1},\\
  C_{rj}&=C_{\beta(r),j}+D_{rj}.
 \end{split}
\end{equation}
The map $r\mapsto[r+N]_m$ is one cycle.  Because $I_j$ is a proper
subset of $\{0,\ldots,m-1\}$, iteration from any unknown row reaches
the known complement.  Back-substitution in
\eqref{IIIp2:qu:upper-cycle} determines that row by additions and left
multiplications.  After the initial values at level $j$ have been
found, \eqref{IIIp2:qu:row-recurrence} determines $C_{sj}$ for $s\le N-2$.
All entries needed on the right of \eqref{IIIp2:qu:upper-cycle} have already
been computed: $s-n\le N-j$, and the only additional case is
$j=1$, $s-n=N-1$, where $C_{N-1,0}=1$.

The edge $u_{N-1}$ never occurs in \eqref{IIIp2:qu:upper-cycle}.
Indeed $s=N-1$ there would imply $r\equiv n\pmod m$, whereas $r<n$.
Once \eqref{IIIp2:qu:initial-rows} is known, form the entire polynomials
$R_0,\ldots,R_{N-2}$ by \eqref{IIIp2:qu:row-recurrence}, and then form
$R_N,\ldots,R_{N+n-2}$.  Each of the latter recurrences uses rows at
most $N-2$.  Define the last required row directly by
\begin{equation}\label{IIIp2:qu:last-row}
 R_{N+n-1}=R_{N-2}
    +d_{n-1}^{-1}d_{N-1}\,tR_{N-n-2}
    +d_{n-1}^{-1}d_{N-n-1}\,t^2R_{N-n-1}.
\end{equation}
This is the result of substituting the recurrence for $R_{N-1}$ once,
using the ordered cancellation
\begin{equation}\label{IIIp2:qu:last-cancellation}
 u_{N+n-1}u_{N-1}
 =d_{n-1}^{-1}d_{N-1}d_{N-1}^{-1}d_{N-n-1}
 =d_{n-1}^{-1}d_{N-n-1}.
\end{equation}

The lower coefficients are recovered in the order
\begin{equation}\label{IIIp2:qu:lower-order}
 r_j=[jN]_n,\qquad 0\le j<n.
\end{equation}
For $r=0$ put $\ell_{00}=1$ and $Q_0=d_0R_N$.
Suppose that $r\ne0$ follows $r'$ in \eqref{IIIp2:qu:lower-order}.
For $0\le s<r$ set
\begin{equation}\label{IIIp2:qu:known-entry}
 \lambda_{rs}=n+mr-ns,\qquad
 j_{rs}=\frac{N+n+mr'-\lambda_{rs}}n,\qquad
 \xi_{rs}=\begin{cases}
 [t^{j_{rs}}]Q_{r'}(t),&j_{rs}\ge0,\\
 0,&j_{rs}<0.
 \end{cases}
\end{equation}
The index $j_{rs}$ is integral since $r\equiv r'+N\pmod n$.
Define successively
\begin{equation}\label{IIIp2:qu:lower-recovery}
 \ell_{rs}=
 \left(\xi_{rs}-\sum_{b=0}^{s-1}\ell_{rb}d_bC_{b,s-b}\right)d_s^{-1},
 \qquad \ell_{rr}=1,
 \qquad
 Q_r(t)=\sum_{s=0}^r\ell_{rs}d_st^sR_{N+s}(t).
\end{equation}
In particular, division by $d_s$ is on the right.
For $0\le i<N$ set
\begin{equation}\label{IIIp2:qu:free-generators}
 r(i)=[i-N]_n,\qquad
 j(i)=\frac{N+n+mr(i)-i}n,\qquad
 \mathcal Y_i(d)=[t^{j(i)}]Q_{r(i)}(t).
\end{equation}
Here $j(i)$ is a nonnegative integer.  These formulas define
$\mathcal Y_i$ before any cluster-algebra membership is asserted.

\begin{proposition}\label{IIIp2:qu:free-routh}
The formulas \eqref{IIIp2:qu:initial-rows}--\eqref{IIIp2:qu:free-generators}
are finite noncommutative Laurent polynomials.  They reconstruct the
adaptive coefficient staircase from its consecutive Gaussian pivots.
Every repeated coefficient has the prescribed value and every masked
coefficient is zero.  Moreover,
\begin{equation}\label{IIIp2:qu:free-leading}
 \mathcal Y_{v_r}(d)=d_r+\text{terms of height greater than }h_{v_r},
 \qquad 0\le r<N,
\end{equation}
when $d_r$ is assigned height $h_{v_r}$.
Each $\mathcal Y_i$ is homogeneous of ordinary degree one when
$\deg d_r=1$.
\end{proposition}

\begin{proof}
Fix a positive integer $h$ and replace the $N$ coefficient variables
of the adaptive staircase by independent $h\times h$ matrices $\mathsf Y_i$.
Their scalar entries are independent commuting indeterminates over
$\Q$.  Take the first $\mu$ block rows and all columns.  On the
Gaussian-elimination open set factor
\[
 S=\mathsf L\mathsf D\mathsf U,
 \qquad \mathsf D=\diag(d_0,\ldots,d_{\mu-1}),
\]
where the lower and upper factors have identity diagonal blocks.
The index identities for the adaptive mask give
$SJ_m=J_nS$.  Consequently
\begin{equation}\label{IIIp2:qu:block-displacement}
 \mathsf C=\mathsf L^{-1}J_n\mathsf L,
 \qquad \mathsf C\mathsf D\mathsf U
       =\mathsf D\mathsf UJ_m.
\end{equation}
Since $(J_n\mathsf L)_{rs}=\mathsf L_{r-n,s}$, multiplication by
$\mathsf L^{-1}$ gives
$\mathsf C_{rs}=0$ for $s>r-n$ and
$\mathsf C_{r,r-n}=I_h$.  Let $\mathsf U_0$ be the first $\mu$
columns of $\mathsf U$, and let $\mathsf W_0$ be the first $\mu$
columns of $\mathsf UJ_m$.  Then
$\mathsf C\mathsf D=\mathsf D\mathsf W_0\mathsf U_0^{-1}$.
In the $(r,s)$ entry of $\mathsf W_0\mathsf U_0^{-1}$ a summation
index $t$ must satisfy $r-m\le t\le s$.
Thus it is zero for $s<r-m$, and at $s=r-m$ its sole summand is
$I_h$.  This proves
\begin{equation}\label{IIIp2:qu:two-bands}
 \mathsf C_{r,r-n}=I_h,\qquad
 \mathsf C_{r,r-m}=d_rd_{r-m}^{-1},
\end{equation}
with every other entry zero.

Write the generating polynomial of row $r$ of $\mathsf U$ as
$t^rR_r(t)$.  The rows $r<n$ of
\eqref{IIIp2:qu:block-displacement} give \eqref{IIIp2:qu:initial-rows}.
For $r=n$, multiplication by $J_m$ removes the diagonal term of
that row, giving $d_n t^{-1}(R_n-I_h)=d_0R_0$.
For $r\ge m$, the same equation reads
\[
 d_{r-n}t^{r-n}R_{r-n}+d_rt^{r-m}R_{r-m}
      =d_rt^{r-m}R_r.
\]
Left division by $d_r$ gives \eqref{IIIp2:qu:row-recurrence} with the
displayed order of its factors.

The lower-left zero block at row $N$ makes $\mathsf L$ block
diagonal across $N$.  The next $n\times(n+1)$ coefficient block
copies the first one.  Uniqueness of normalized block elimination
therefore gives
\begin{equation}\label{IIIp2:qu:terminal-copy}
 d_{N+r}=d_r,\qquad
 [t^j]R_{N+r}=[t^j]R_r
 \quad(0\le r<n,\ 0\le j\le n-r).
\end{equation}
Unrolling the first term in \eqref{IIIp2:qu:row-recurrence} and applying
\eqref{IIIp2:qu:terminal-copy} yields exactly \eqref{IIIp2:qu:upper-cycle}.
Its cyclic solution and \eqref{IIIp2:qu:last-cancellation} consequently
recover the actual upper rows.

For the actual terminal coefficient row $N+r$, multiplication of
the factors gives
\[
 S_{N+r}(t)=t^NQ_r(t),\qquad
 [t^j]Q_r=a_{N+n+mr-nj}.
\]
This proves the recovery rule \eqref{IIIp2:qu:known-entry} whenever
$j_{rs}\ge0$.  To verify its zero convention, write $N=pn+a$ with
$1\le a<n$.  If $r=r'+a$ without wraparound, then
$j_{rs}=p-a+s$.  When this is negative,
\[
 \lambda_{rs}-N-2n
     =(n+1)r'+n(a-p-s-1)\in\langle n,n+1\rangle.
\]
 The denumerant at $\lambda_{rs}-N-2n$ is positive.  The height
 increment from $\lambda_{rs}-N$ to $\lambda_{rs}$ is therefore
 positive, and subsequent steps toward the canonical interval
 have the same weak sign.  The adaptive height equality fails,
 so this coefficient is zero.
If the step wraps around, $j_{rs}=p-a+n+1+s\ge0$.
Solving the leading entries of the original row gives precisely
\eqref{IIIp2:qu:lower-recovery}.  Thus the entire algorithm recovers the
original coefficient matrices from their pivots at every block size.

It remains to pass from these actual pivots to independent letters.
The height formula for each nonzero staircase entry has the form
$R(r)+Q(s)-rs$.  Replace a coefficient matrix of label $i$ by
$\epsilon^{2h_i}$ times that matrix.  Scalar row and column
rescaling then makes its $(r,s)$ entry
$\epsilon^{(r-s)^2}$ times its coefficient matrix.  The normalized
first $N$ Gaussian pivots therefore have the form
$d_r=\mathsf Y_{v_r}+O(\epsilon)$.  The Jacobian of the pivot map in their $Nh^2$ scalar
entries has a permutation matrix as its lowest term.  The map is
dominant.  Its rational left inverse, already constructed above,
is consequently a rational right inverse as well.  All recovered
zero and repetition identities thus hold for arbitrary generic
invertible pivot matrices of size $h$.

Every expression in the reconstruction is a finite sum of reduced
words in the $d_r$ and $d_r^{-1}$.  Such words are separated by
invertible matrices of varying finite sizes.  Indeed, for a finite
set of distinct reduced words take the identity and all their
prefixes as a finite set of vertices.  Right multiplication by a
generator, wherever both endpoints occur, is a partial bijection.
Extend it to a permutation of the same finite set.  Acting on row
vectors by the associated permutation matrices reads each reduced
word from left to right, including inverse letters.  The row vector
at the identity reaches the distinct vertices represented by the
given words.  A nonzero linear combination of the words therefore
has a nonzero matrix evaluation.  The identities valid at all block
sizes hold in the free group algebra itself.

The normalized pivot map above is the identity, up to the fixed
cyclic permutation, plus terms of positive $\epsilon$-order.  Its
formal inverse has the same property.  That inverse is the finite
Laurent reconstruction.  Applying the word-separation argument to
each coefficient of its $\epsilon$-expansion proves
\eqref{IIIp2:qu:free-leading}.  Finally, $u_r$, all $C_{rj}$, and all
$\ell_{rs}$ have ordinary degree zero, whereas each summand of
$Q_r$ has degree one.  This proves the final assertion.
\end{proof}

For $0\le r<N$, define the Weyl pivots and the quantum coefficients by
\begin{equation}\label{IIIp2:qu:Y-definition}
 \gamma_r=\varepsilon_{r+1}-\varepsilon_r,\qquad
 d_r=M(\gamma_r),\qquad
 Y_i=\mathcal Y_i(d_0,\ldots,d_{N-1}),\qquad
 A_q=R_q\langle Y_0,\ldots,Y_{N-1}\rangle.
\end{equation}
Extend the pivot indices periodically by
$\gamma_{r+N}=\gamma_r$ and $d_{r+N}=d_r$ for all integers $r$.
The normalization in \eqref{IIIp2:qu:Y-definition} fixes the phases of all
pivots.  Assign $\deg M(a)=\sum_{s=1}^Nsa_s$ and give the pivot
lattice the height determined by $\operatorname{ht}(\gamma_r)=h_{v_r}$.
The vectors $\gamma_r$ form an integral basis.  Proposition
\ref{IIIp2:qu:free-routh} gives
\begin{equation}\label{IIIp2:qu:Y-leading}
 Y_{v_r}=M(\gamma_r)+\text{terms of strictly greater height},
 \qquad \deg Y_i=1.
\end{equation}
The expressions defining $Y_i$ have coefficients in $R_q$ and belong
to $\mathcal T_{0,R_q}^{\mathrm{pol}}$: the only inverted pivot with
a negative $H$-exponent is $d_{N-1}^{-1}$, and
\eqref{IIIp2:qu:upper-cycle} avoids it while
\eqref{IIIp2:qu:last-cancellation} removes its only remaining occurrence.
The right divisions in \eqref{IIIp2:qu:lower-recovery} use $s<n<N-1$.
At $q=1$ the formulas are the classical inverse of
Theorem~\ref{IIIp2:cl:routh}, so $Y_i\bmod(q-1)=y_i$.

\section{Darboux transformations and neighboring charts}\label{IIIp2:qu:darboux}

\subsection{The common torus and a two-term identity}

Fix $1\le k<N$ and first invert $H$.  An initial based monomial
whose $k$th exponent is zero is a unit in the common torus of the two
seeds.  One with nonnegative $k$th exponent belongs to the new
Laurent chart: express its nonnegative power of $F_k$ by the reverse
mutation, and multiply by the common-torus monomial.

In the following calculations put
\begin{equation}\label{IIIp2:qu:c-and-g}
 c_r=d_rd_{r-m}^{-1},\qquad g=c_{k+n},\qquad P_k=c_k+c_{k+n},
 \qquad \delta_r=\gamma_r-\gamma_{r-m}.
\end{equation}
Here $c_r$ is a pivot ratio and is distinct from the denumerant
$c(t)$.  Cyclic invariance of
$L(\gamma_r,\gamma_s)=\Lambda_{v_r,v_s}$ shows that
$c_r=q^\kappa M(\delta_r)$ with one integer $\kappa$ independent
of $r$.  Subtracting the vectors $\delta_r$ gives
\[
 \delta_k-\delta_{k+n}=b_k,
 \qquad (\delta_k)_k=(\delta_{k+n})_k=-1.
\]
Let $w=\delta_k-U_k=\delta_{k+n}-V_k$.  Since $w_k=0$,
$L(w,b_k)=-Nw_k=0$.  Hence the exact quantum identity is
\begin{equation}\label{IIIp2:qu:Pk-exchange}
 P_k=q^{\kappa-L(w,U_k)}M(w)F'_k.
\end{equation}
It follows that $P_k$ belongs to the new Laurent chart.
The exponents needed below are
\begin{equation}\label{IIIp2:qu:exponent-table}
 \begin{split}
 \operatorname{exp}_k(d_r)
   &=\mathbf1_{[r]_N=k-1}-\mathbf1_{[r]_N=k},\\
 \operatorname{exp}_k(c_r)
   &=\mathbf1_{[r]_N=k-1}+\mathbf1_{[r]_N=k+n+1}
      -\mathbf1_{[r]_N=k}-\mathbf1_{[r]_N=k+n}.
 \end{split}
\end{equation}
All indices on the right are read modulo $N$ and multiplicities
are retained.

\subsection{A cyclic reconstruction of a lower factor}

\begin{lemma}\label{IIIp2:qu:lower-lemma}
Let $B$ be a unit lower triangular $\mu\times\mu$ matrix over an
associative ring.  Suppose it is block diagonal across $N$ and its
terminal $n\times n$ block equals its initial $n\times n$ block.
Suppose $KB=BJ_n$, where $K$ has no entries above its $n$th
subdiagonal and that subdiagonal consists of ones.
Then the first $N\times N$ block of $B$ is a polynomial, with
integer coefficients and ordered products, in the entries of $K$.
\end{lemma}

\begin{proof}
For $0\le j<N$ set
\[
 a_t^{(j)}=\begin{cases}B_{t+j,t},&0\le t<N-j,\\
 0,&N-j\le t<N,\end{cases}
 \qquad a_t^{(0)}=1.
\]
For $0\le t<N-j$, compare entry $(t+n+j,t)$ of $KB=BJ_n$.
The contribution of the $n$th subdiagonal is $a_t^{(j)}$;
all deeper contributions have smaller superscript.  Thus
\begin{equation}\label{IIIp2:qu:lower-cycle}
 a_{[t+n]_N}^{(j)}
   =a_t^{(j)}+
     \sum_{h=1}^jK_{t+n+j,t+j-h}a_t^{(j-h)}.
\end{equation}
If $t+n\ge N$, the entry on the right of the matrix equation
lies in the terminal block, so its identification with
$a_{[t+n]_N}^{(j)}$ uses the assumed copy of that block.  If
$t+n<N\le t+n+j$, that entry lies in the zero lower-left block,
as prescribed by the second line of the definition of $a_t^{(j)}$.
All row indices are at most $N+n-1$.

For $j\ge1$ the last $j$ values of $a_t^{(j)}$ are known to be zero.
Addition by $n$ is a single cycle modulo $N$.  Starting at any
remaining index and following this cycle reaches a known zero.
Solving \eqref{IIIp2:qu:lower-cycle} backwards determines the desired
value using addition, subtraction, and multiplication by entries
already known at smaller superscripts.  Induction on $j$ proves
the statement.
\end{proof}

\subsection{The lower gauge}

The universal reconstruction provides the rectangular factorization
\begin{equation}\label{IIIp2:qu:factorization}
 S=\mathsf L V,\qquad V=\mathsf D\mathsf U,\qquad
 \mathsf A=\mathsf L^{-1},\qquad
 \mathsf C=\mathsf A J_n\mathsf A^{-1},\qquad \mathsf C V=VJ_m.
\end{equation}
The matrix $\mathsf C$ has the two bands in \eqref{IIIp2:qu:two-bands},
now with scalar entries $1,c_r$.  Its entry $c_r$ is present only
when $r\ge m$; in particular it has no entry $c_n$ at a negative
column.  The matrix $\mathsf A$ has the block properties in
Lemma~\ref{IIIp2:qu:lower-lemma}, and
\begin{equation}\label{IIIp2:qu:V-copy}
 V_{N+r,N+r+j}=V_{r,r+j}
 \quad(0\le r<n,\ 0\le j\le n-r).
\end{equation}

Define the finite index sets and the lower gauge
\begin{equation}\label{IIIp2:qu:G}
 \mathcal I_k=\{k\}\cup\{N+k:N+k<\mu\},\qquad
 \mathcal J_k=\{r-1:r\in \mathcal I_k\},\qquad
 G=I+\sum_{r\in \mathcal I_k}gE_{r,r-1}.
\end{equation}
Every nontrivial block of $G$ is contained on one side of the cut
at $N$, and the terminal blocks copy their initial counterparts.
Hence $\mathsf A'=G\mathsf A$ has the hypotheses on $B$ in
Lemma~\ref{IIIp2:qu:lower-lemma}.  It satisfies
\begin{equation}\label{IIIp2:qu:Cprime}
 \mathsf C'\mathsf A'=\mathsf A'J_n,\qquad
 \mathsf C'=G\mathsf CG^{-1}.
\end{equation}
Writing $G=I+E$, one has $E^2=E\mathsf CE=0$.
For the latter assertion, a nonzero term would require the
difference of two shear rows to be $n+1$ or $n+2$; distinct shear
rows differ by $N\ge2n+1$, and $n\ge2$.
Consequently $\mathsf C'=\mathsf C+E\mathsf C-\mathsf CE$.
Its full list of possible nonzero bands is
\begin{equation}\label{IIIp2:qu:Cprime-bands}
 \begin{aligned}
 \mathsf C'_{i,i-n}&=1,\\
 \mathsf C'_{i,i-m}
    &=c_i+\mathbf1_{i\in \mathcal I_k}g
            -\mathbf1_{i-n\in \mathcal I_k}g,\\
 \mathsf C'_{i,i-n-2}
    &=\mathbf1_{i\in \mathcal I_k}gc_{i-1}
           -\mathbf1_{i-m\in \mathcal I_k}c_ig.
 \end{aligned}
\end{equation}
Entries with a row or column outside the matrix are omitted.
In the middle band the two negative-exponent positions become
$c_k+g=P_k$ and $c_{k+n}-g=0$ whenever their columns exist.
The last band consists of $gc_{k-1}$ or $-c_{k+n+1}g$ and their
periodic copies; each has nonnegative $k$th exponent by
\eqref{IIIp2:qu:exponent-table}.  Thus every entry of $\mathsf C'$ lies
in the new chart.  Lemma~\ref{IIIp2:qu:lower-lemma} proves that the first
$N\times N$ block of $\mathsf A'$ does as well.  Its inverse is the finite
sum $\sum_{j=0}^{N-1}(-1)^j(\mathsf A'-I)^j$ on that block, so it has the
same property.

\subsection{The upper gauge and its bands}

On every full pair $(r-1,r)$, $r\in \mathcal I_k$, put the block
\begin{equation}\label{IIIp2:qu:T-block}
 T_r=\begin{pmatrix}g&1\\0&-g^{-1}\end{pmatrix},
 \qquad
 T_r^{-1}=\begin{pmatrix}g^{-1}&1\\0&-g\end{pmatrix}
\end{equation}
in an otherwise identity upper triangular matrix $T$.
If $k=n$, put the additional scalar $g$ in its last diagonal
position $(\mu-1,\mu-1)$.  This is the initial half of the next
periodic pair, whose second row would lie outside the matrix.
Set
\begin{equation}\label{IIIp2:qu:upper-gauge}
 W=TV,\qquad K=T\mathsf CT^{-1},\qquad
 \Delta=\diag(W),\qquad Z=\Delta^{-1}W,\qquad
 \widehat K=\Delta^{-1}K\Delta.
\end{equation}
At a full pair the new diagonal entries are
\begin{equation}\label{IIIp2:qu:new-pivots}
 \Delta_{r-1}=gd_{k-1}=d_{k+n},\qquad
 \Delta_r=-g^{-1}d_k=-d_{k-1}d_{k+n}^{-1}d_k.
\end{equation}
Both have $k$th exponent zero.  The unchanged pivots have that
property too.  At the additional last row for $k=n$, the pivot is
$gd_{n-1}=d_{2n}$.  Thus every diagonal entry of $\Delta$ and its
inverse belongs to the common torus.

Here is a complete entry calculation for $K$.  Let
$\tau_i=T_{ii}$ and let $\chi_i=\mathbf1_{i\in \mathcal J_k}$ be the scalar
indicator of a first row of a full block.  The off-diagonal entries of both $T$ and $T^{-1}$
at $(i,i+1)$ equal $\chi_i$.  Therefore
\begin{equation}\label{IIIp2:qu:K-expansion}
 K_{ij}=\tau_i\mathsf C_{ij}\tau_j^{-1}
   +\chi_i\mathsf C_{i+1,j}\tau_j^{-1}
   +\tau_i\mathsf C_{i,j-1}\chi_{j-1}
   +\chi_i\mathsf C_{i+1,j-1}\chi_{j-1}.
\end{equation}
Its possible bands have depths $m,n,n-1$.  The depth-$m$ band is
$K_{i,i-m}=\tau_ic_i\tau_{i-m}^{-1}$.  It also follows from $KW=WJ_m$
that
\begin{equation}\label{IIIp2:qu:deepest-band}
 K_{i,i-m}=\Delta_i\Delta_{i-m}^{-1}.
\end{equation}
Indeed, in column $i-m$ of that equation upper triangularity
of $W$ permits only the summation index $i-m$ on the left,
and the right side is $W_{ii}=\Delta_i$.
All entries in this band are therefore common-torus units.
The depth-$n$ band is the following exhaustive table:
\begin{equation}\label{IIIp2:qu:K-table}
\begin{array}{c|c}
 \text{condition}&K_{i,i-n}\\ \hline
 i\in \mathcal J_k&P_k\\
 i\in \mathcal I_k&-g^{-1}\\
 i-n\in \mathcal J_k&g^{-1}\\
 i-n\in \mathcal I_k&0\\
 \text{all other rows}&1\\
 k=n,\ i=\mu-1&g
\end{array}
\end{equation}
The first four conditions are disjoint; the last line replaces the
ordinary-row value.  To obtain the first line, for example,
\eqref{IIIp2:qu:K-expansion} contributes $g$ from the old depth-$n$
band and $c_k$ from the shifted depth-$m$ band.  The fourth line
is $-g+c_{k+n}=0$.  At depth $n-1$, an entry is $1$ if
$i\in \mathcal J_k$ or $i-n+1\in \mathcal I_k$, and is zero otherwise.
These two conditions are disjoint.  A fourth, shallower band
would require two shear rows at distance $n-1$ or $n$; their
distance is $N$, so its entries vanish.  These calculations also
cover the truncation at the first and last rows by omitting
out-of-range matrix entries.

Thus all entries of $K$ belong to the new chart except possibly
the single entry
\begin{equation}\label{IIIp2:qu:exceptional-entry}
 K_{\mu-1,N-1}=g\qquad(k=n).
\end{equation}
No row $i\le\mu-2$ has an entry in column $\mu-1$.
Equation~\eqref{IIIp2:qu:deepest-band} also shows that the deepest
band of $\widehat K$ consists of ones.

\subsection{The upper cyclic equations}

Write $Z_{r,r+j}=z_{rj}$, with $z_{r0}=1$ and $z_{rj}=0$ for
$j<0$.  Comparing column $r+j-m$ in $\widehat KZ=ZJ_m$ gives,
when $r+j\ge m$,
\begin{equation}\label{IIIp2:qu:z-recurrence}
 z_{rj}=z_{r-m,j}+b_{rj},\qquad
 b_{rj}=\sum_{s>r-m}\widehat K_{rs}
                z_{s,j-(m+s-r)}.
\end{equation}
The first term is omitted if $r<m$.
Every coefficient index on the right is strictly less than $j$;
negative indices contribute zero.  The sum is finite.

At level $j\ge1$ the initial unknown rows are again
$I_j=\{0,\ldots,n-j\}$, interpreted as empty for $j>n$.
For $n-j<r\le n$, equation \eqref{IIIp2:qu:z-recurrence} determines
$z_{rj}$ from the preceding coefficient levels.  For $r\in I_j$
unrolling it gives
\begin{equation}\label{IIIp2:qu:z-cycle}
 z_{rj}=z_{\beta(r),j}
    +\sum_{\substack{\beta(r)+m\le s\le N+r\\
                     s\equiv\beta(r)\pmod m}}b_{sj},
 \qquad \beta(r)=[N+r]_m,
\end{equation}
provided the terminal equality $z_{N+r,j}=z_{rj}$ holds.
Addition by $N$ modulo $m$ visits the whole index set, so
back-substitution from the known complement of $I_j$ solves
these equations with additions only.  Equation
\eqref{IIIp2:qu:z-recurrence} then computes the other rows at level $j$.

For $k\ne n$, the terminal equalities used here follow from
\eqref{IIIp2:qu:V-copy}: each full block of $T$ and each new pivot
copies across $N$.  In its first row a full block mixes degree
$j$ of row $k-1$ with degree $j-1$ of row $k$.
The bound $j\le n-k+1$ gives $j-1\le n-k$, exactly the repeated
range of the second row.  All other rows use the unaltered
copy relation.  Induction in \eqref{IIIp2:qu:z-cycle} therefore puts
all required entries of $W$ in the new chart.

For $k=n$, one terminal relation changes.  At row $n-1$ and
degree one the initial full block contributes $V_{n,n}=d_n$,
whereas the last partial block contributes no second row.
After division by the common pivot $d_{2n}$ this gives
\begin{equation}\label{IIIp2:qu:boundary-defect}
 z_{\mu-1,1}=z_{n-1,1}-d_{2n}^{-1}d_n.
\end{equation}
All other terminal relations required in
\eqref{IIIp2:qu:z-cycle} are unchanged.  In the equation for
$z_{n-1,1}$, the unrolled sum contains the term
$d_{2n}^{-1}gd_{N-1}$ from \eqref{IIIp2:qu:exceptional-entry} exactly
once.  Combining it with the moved boundary difference gives
\begin{equation}\label{IIIp2:qu:boundary-completion}
 d_{2n}^{-1}gd_{N-1}+d_{2n}^{-1}d_n
       =d_{2n}^{-1}(g+c_n)d_{N-1}.
\end{equation}
The equality uses $c_n=d_nd_{N-1}^{-1}$ in that order.
The right side belongs to the new chart by
\eqref{IIIp2:qu:Pk-exchange}, and its outside factors are common-torus
units.  Use this combined term in the degree-one cyclic equation.
For $j\ge2$ its largest required terminal row is
$N+n-j\le\mu-2$.  Since $K_{r,\mu-1}=0$ for $r\le\mu-2$,
all further levels are computed without the exceptional last
row.  This proves regularity of the first $N$ rows of $W$
also when $k=n$.

On every full block direct ordered multiplication gives
\begin{equation}\label{IIIp2:qu:GT}
 (GT^{-1})_{\{r-1,r\}}
       =\begin{pmatrix}g^{-1}&1\\1&0\end{pmatrix}.
\end{equation}
These entries belong to the new chart because $g^{-1}$ has
positive $k$th exponent.  The first $N$ rows contain full
blocks only.  Hence their entries in $GV=(GT^{-1})W$ belong
to that chart.  Finally
\begin{equation}\label{IIIp2:qu:recover-S}
 S=(G\mathsf A)^{-1}(GV)
\end{equation}
and the already reconstructed lower factor show that the first
$N$ rows of $S$ are regular there.  Their diagonal entries have
labels $n,n+1,\ldots,n+N-1$ and represent every $Y_i$.

\begin{proposition}\label{IIIp2:qu:neighbor-inverted}
For every $i$ and every first mutation $k$, the explicitly
defined $Y_i$ belongs to
$\mathcal T_{k,R_q}^{\mathrm{inv}}$.
\end{proposition}

\begin{proof}
The calculations above use integer sums, ordered products,
inverses of common-torus monomials, and
\eqref{IIIp2:qu:Pk-exchange}.  Each scalar introduced by based
multiplication is a power of $q$.  Thus every displayed
regular expression is defined over $R_q$.  Formula
\eqref{IIIp2:qu:recover-S} gives the asserted expressions for the
coefficients $Y_i$.
\end{proof}

\subsection{The central frozen valuation}

\begin{lemma}\label{IIIp2:qu:H-valuation}
In the ambient division ring over $\Q(q)$ there is a discrete
valuation $v_H$ such that, in every seed, it is the minimum
$H$-exponent of a nonzero Laurent expression.  For every seed
and for $D=R_q$ or $D=\Q(q)$,
\begin{equation}\label{IIIp2:qu:H-chart}
 \mathcal T_{t,D}^{\mathrm{pol}}
  =\mathcal T_{t,D}^{\mathrm{inv}}\cap\{f:v_H(f)\ge0\}.
\end{equation}
Every mutable variable has valuation zero.
\end{lemma}

\begin{proof}
Let $D_0$ be the division ring of the initial mutable quantum
torus over $\Q(q)$.  The initial ambient division ring is
$D_0(H)$ with central variable $H$.  Its $H$-adic valuation
defines $v_H$, and its residue division ring is $D_0$.

Induct along a mutation sequence.  Suppose the current mutable
variables have valuation zero and their residue monomials
are linearly independent and generate $D_0$ as a division
ring.  If $b_{Nk}\ne0$, exactly one monomial in the exchange
survives modulo $H$.  On the mutable exponent lattice the
resulting replacement fixes the other basis vectors and
replaces the $k$th by a vector whose $k$th coefficient is
$-1$.  It is a unimodular monomial change, so the new residues
again form a quantum toric frame of $D_0$.

If $b_{Nk}=0$, both exchange terms survive.  Because $H$ is
central, deletion of its row and column from the compatible
pair leaves $B_{\mathrm{mut}}^{\mathsf T}L_{\mathrm{mut}}=NI$.
The residue exchange is therefore the ordinary quantum
mutation of this compatible principal pair.  Quantum seed
mutation \cite[\S4]{IIIp2:BZ} produces another toric frame of the
same division ring.  In particular the sum is nonzero and
the new variable has valuation zero.  Centrality of $H$
persists under every mutation, since each new variable is a
sum of elements commuting with $H$.

Thus, in every seed, distinct mutable frame monomials have
independent residues.  In a Laurent expression, collect
the terms with the smallest $H$-exponent.  Their residue
cannot vanish unless all their scalar coefficients vanish.
Its valuation is exactly that exponent.  This proves
\eqref{IIIp2:qu:H-chart}; over $R_q$, removal of nonexistent negative
$H$ powers changes no scalar coefficients.
\end{proof}

\begin{corollary}\label{IIIp2:qu:neighbor-polynomial}
Every $Y_i$ belongs to $\mathcal U_{R_q}^{\star}$.
\end{corollary}

\begin{proof}
The initial formula has nonnegative $H$-valuation.
Proposition~\ref{IIIp2:qu:neighbor-inverted} puts it in every first
neighboring chart with $H$ inverted.  Lemma~\ref{IIIp2:qu:H-valuation}
places it in each corresponding mixed chart.
\end{proof}

\section{PBW bases and the integral upper algebra}\label{IIIp2:qu:pbw-section}

\subsection{A finite-dimensional specialization argument}

Let $\mathcal K=\Q(q)$,
$\mathcal O=\Q[q,q^{-1}]_{(q-1)}$, and $\pi=q-1$.
Thus $\mathcal O$ is a discrete valuation ring with residue field
$\Q$.  Write $\mathcal U_{\mathcal K}^{\star}$ for the finite
intersection of mixed charts over $\mathcal K$.

\begin{lemma}\label{IIIp2:qu:dimension}
The intersection $\mathcal U_{\mathcal K}^{\star}$ is graded by
ordinary degree.  Its homogeneous components satisfy
\begin{equation}\label{IIIp2:qu:dimension-bound}
 \dim_{\mathcal K}\mathcal U_{\mathcal K}^{\star}[d]
 \le\binom{N+d-1}{N-1}\quad(d\ge0),
 \qquad \mathcal U_{\mathcal K}^{\star}[d]=0\quad(d<0).
\end{equation}
\end{lemma}

\begin{proof}
The minimum valuation of the coefficients of a nonzero initial
quantum Laurent polynomial is multiplicative.  Indeed its lowest
coefficient reduction lies in a commutative Laurent polynomial
domain, and the reductions of two nonzero lowest parts have
nonzero product.  It therefore extends to a valuation $v_\pi$ of
the ambient division ring by $v_\pi(ab^{-1})=v_\pi(a)-v_\pi(b)$.
Each first-neighbor variable has valuation zero, with residue its
classical counterpart.  Those classical variables, together with
$H$, are algebraically independent and generate the classical
function field.  Distinct Laurent monomials in them are linearly
independent.  Consequently $v_\pi$ is also the minimum coefficient
valuation in every neighboring chart.

Set
\[
 \mathcal U_{\mathcal O}^{\star}
   =\mathcal U_{\mathcal K}^{\star}
       \cap\mathcal T_{0,\mathcal O}^{\mathrm{pol}}.
\]
By the preceding minimum-valuation statement its elements have
$\mathcal O$ coefficients in every neighboring chart.
Reduction modulo $\pi$ therefore maps it into the classical finite
intersection.  That intersection is $\Q[y_0,\ldots,y_{N-1}]$ by
\eqref{IIIp2:cl:finite-upper}.  The kernel is exactly
$\pi\mathcal U_{\mathcal O}^{\star}$: if its initial coefficients
are all divisible by $\pi$, division by $\pi$ stays in the initial
$\mathcal O$ chart and in every $\mathcal K$ chart.  Thus
\begin{equation}\label{IIIp2:qu:reduction-injection}
 \mathcal U_{\mathcal O}^{\star}/\pi\mathcal U_{\mathcal O}^{\star}
       \lhook\joinrel\longrightarrow \Q[y_0,\ldots,y_{N-1}].
\end{equation}

Give $F_s$ degree $s$.  Every exchange is homogeneous, with the
two exchange monomials of the same degree, so every chart is
$\Z$-graded.  The homogeneous decomposition of an element in one
chart agrees with that in another: adjoin a central variable $z$
and replace each homogeneous element of degree $d$ by $z^d$
times that element.  Equality in the common division ring gives
equality of the coefficients of the distinct powers of $z$.
Hence each homogeneous component belongs to every chart of the
finite intersection.  The map \eqref{IIIp2:qu:reduction-injection}
preserves this grading.

Fix a finite-dimensional subspace
$E\subset\mathcal U_{\mathcal K}^{\star}[d]$.
Take the union $S$ of the supports, in the initial based torus,
of a $\mathcal K$-basis of $E$.  It is a finite set, so we may
regard $E$ as a subspace of $\mathcal K^S$.  The module
\[
 \mathcal L=E\cap\mathcal O^S
\]
is a finite free $\mathcal O$-module: it is a submodule of the
finite free module $\mathcal O^S$, and $\mathcal O$ is a principal
ideal domain.  Clearing powers of $\pi$ in the chosen basis shows
that $\mathcal L$ spans $E$ over $\mathcal K$; its rank is
$\dim_{\mathcal K}E$.  Moreover
\begin{equation}\label{IIIp2:qu:lattice-saturation}
 \mathcal L\cap\pi\mathcal U_{\mathcal O}^{\star}
      =\pi\mathcal L.
\end{equation}
For if $f=\pi g$ belongs to the left side, then $g\in E$ because
$E$ is a $\mathcal K$-subspace.  Scalar division does not change
its initial support, and $g$ has integral coefficients.  Thus
$g\in\mathcal L$.  The reverse inclusion follows from the
definition of $\mathcal L$.

It follows from \eqref{IIIp2:qu:reduction-injection} and
\eqref{IIIp2:qu:lattice-saturation} that $\mathcal L/\pi\mathcal L$
embeds into the degree-$d$ part of $\Q[y]$.  Its dimension is
$\dim_{\mathcal K}E$.  For $d\ge0$ this gives the binomial bound
in \eqref{IIIp2:qu:dimension-bound}; for $d<0$ it gives $E=0$.
As this holds for every finite-dimensional $E$, it bounds the
entire homogeneous component.
\end{proof}

\begin{proposition}\label{IIIp2:qu:generic-pbw}
Over $\mathcal K$, the finite intersection equals the coefficient
algebra, and its ordered monomials form a basis:
\begin{equation}\label{IIIp2:qu:generic-equality}
 \mathcal U_{\mathcal K}^{\star}
   =\mathcal K\langle Y_0,\ldots,Y_{N-1}\rangle
   =\bigoplus_{a\in\Z_{\ge0}^N}\mathcal K
          Y_0^{a_0}\cdots Y_{N-1}^{a_{N-1}}.
\end{equation}
This algebra has homogeneous quadratic defining relations.
\end{proposition}

\begin{proof}
Refine the height order on the exponent lattice by a fixed
lexicographic order.  This gives a translation-invariant total
order.  By \eqref{IIIp2:qu:Y-leading}, an ordered $Y$ monomial has a
least based exponent
\[
 \sum_{r=0}^{N-1}a_{v_r}\gamma_r
\]
with coefficient a power of $q$.  The $\gamma_r$ form an integral
basis, so these least exponents are distinct.  In a finite
linear relation, the smallest least exponent occurs only once;
its coefficient is nonzero.  Thus the ordered monomials are
linearly independent.

Corollary~\ref{IIIp2:qu:neighbor-polynomial} puts them in
$\mathcal U_{\mathcal K}^{\star}$.  At degree $d$ their number is
$\binom{N+d-1}{N-1}$, exactly the upper bound in
Lemma~\ref{IIIp2:qu:dimension}.  They consequently form a basis of
that component.  The negative components vanish, and the graded
decomposition proves \eqref{IIIp2:qu:generic-equality}.

For $i<j$, expand $Y_jY_i$ in the ordered degree-two basis.
Its leading exponent agrees with that of $Y_iY_j$, and
$L(\gamma_{[j-n]_N},\gamma_{[i-n]_N})=\Lambda_{ji}$.
Hence the leading coefficient comparison gives relations
\begin{equation}\label{IIIp2:qu:quadratic-relations}
 Y_jY_i=q^{2\Lambda_{ji}}Y_iY_j+
    \sum_{\substack{0\le a\le b<N\\h_a+h_b>h_i+h_j}}
          c_{ji}^{ab}(q)Y_aY_b,
 \qquad c_{ji}^{ab}(q)\in\mathcal K.
\end{equation}
To justify the strict inequality in this sum, subtract the
displayed leading commutation term.  Every based exponent of
the difference has height greater than $h_i+h_j$.
In its finite ordered expansion, a least term of height at
most $h_i+h_j$ would have a unique least exponent and could
not cancel.  No such term occurs.

The coefficients in \eqref{IIIp2:qu:quadratic-relations} are uniquely
specified by a finite procedure: substitute
\eqref{IIIp2:qu:free-generators} into the left side, compare the least
remaining exponent with the least exponents of the ordered
quadratic products, subtract the matching multiple, and continue.
The already established degree-two basis makes this procedure
finite and exhausts the expression.

Use \eqref{IIIp2:qu:quadratic-relations} to replace any adjacent reversed
pair in a word.  The principal term swaps that pair and reduces
the inversion count.  Every other term strictly increases the
sum of the generator heights.  At word length $d$, set $M_d=d\max_i h_i$.  The ordered pair
$(M_d-\text{word height},\text{inversion count})$ consists of
nonnegative integers and strictly decreases lexicographically
at every replacement.  This proves termination.  Every word reduces to a linear
combination of ordered words.  Their independence in the
coefficient algebra shows that the kernel of the resulting
presentation is zero.  Thus the displayed quadratic relations
are defining relations.
\end{proof}

\subsection{Integral coefficients}

\begin{lemma}\label{IIIp2:qu:integral-saturation}
Inside the initial torus over $\mathcal K$ one has
\begin{equation}\label{IIIp2:qu:integral-intersection}
 \mathcal K\langle Y_0,\ldots,Y_{N-1}\rangle
   \cap\mathcal T_{0,R_q}^{\mathrm{pol}}
 =\bigoplus_{a\in\Z_{\ge0}^N}R_qY_0^{a_0}\cdots Y_{N-1}^{a_{N-1}}.
\end{equation}
\end{lemma}

\begin{proof}
Take the finite generic PBW expansion of an element on the left.
Choose the smallest least exponent among its nonzero ordered
summands.  No other summand contributes to that exponent.
Its coefficient in the initial torus is the corresponding
PBW coefficient times a power of $q$.
Since the former is in $R_q$, so is the PBW coefficient.
Subtract that ordered summand and repeat.  The original PBW
expansion is finite, so this process proves that every one of
its coefficients is integral.  The reverse inclusion follows
from the integral Laurent formulas for $Y_i$.
\end{proof}

\begin{theorem}\label{IIIp2:qu:integral-theorem}
The coefficient algebra $A_q$ has the $R_q$-basis
\begin{equation}\label{IIIp2:qu:integral-basis}
 \{Y_0^{a_0}\cdots Y_{N-1}^{a_{N-1}}:a\in\Z_{\ge0}^N\}.
\end{equation}
Its relations \eqref{IIIp2:qu:quadratic-relations} have all coefficients
in $R_q$ and form a homogeneous quadratic presentation.
Moreover
\begin{equation}\label{IIIp2:qu:integral-upper}
 A_q=\mathcal U_{R_q}^{\star}
        =\mathcal U_{R_q}^{\mathrm{pol}}.
\end{equation}
Every quantum cluster variable is an $R_q$-linear combination
of the monomials \eqref{IIIp2:qu:integral-basis}.
\end{theorem}

\begin{proof}
The reverse quadratic products have integral initial Laurent
coefficients.  Applying Lemma~\ref{IIIp2:qu:integral-saturation} to
their generic degree-two expansions puts every
$c_{ji}^{ab}(q)$ in $R_q$.  The same terminating reduction as
in Proposition~\ref{IIIp2:qu:generic-pbw} now works over $R_q$;
the distinct leading exponents give independence there.
This proves the basis and the presentation.

Corollary~\ref{IIIp2:qu:neighbor-polynomial} gives
$A_q\subset\mathcal U_{R_q}^{\star}$.
An element of $\mathcal U_{R_q}^{\star}$ belongs to its generic
counterpart and to the initial integral chart.  Proposition
\ref{IIIp2:qu:generic-pbw} and Lemma~\ref{IIIp2:qu:integral-saturation}
give the reverse inclusion.  Thus
$A_q=\mathcal U_{R_q}^{\star}$.

Localization at the central $H$ commutes with this finite
intersection.  Indeed, an element in each localized chart has
a power of $H$ clearing its denominator in that chart; take
the largest of these finitely many powers.  Berenstein--Zelevinsky's
upper-bound invariance theorem \cite[Theorem~5.1]{IIIp2:BZ}, over the
integer coefficient group ring and with the compatible pair
already established, now gives
\begin{equation}\label{IIIp2:qu:inverted-upper}
 A_q[H^{-1}]=\bigcap_t\mathcal T_{t,R_q}^{\mathrm{inv}}.
\end{equation}
The convention $q_{\mathrm{BZ}}^{1/2}=q$ identifies their based
multiplication with \eqref{IIIp2:qu:torus}; the frozen coefficient
group is generated by $H$.  Intersect
\eqref{IIIp2:qu:inverted-upper} with the nonnegative $v_H$ ring.
Lemma~\ref{IIIp2:qu:H-valuation} changes every seed chart to its
mixed chart.  On the left,
\[
 A_q[H^{-1}]\cap\{v_H\ge0\}
 =\left(\bigcap_{t=0,1,\ldots,N-1}
           \mathcal T_{t,R_q}^{\mathrm{inv}}\right)
       \cap\{v_H\ge0\}
 =\mathcal U_{R_q}^{\star}=A_q.
\]
This proves the second equality in \eqref{IIIp2:qu:integral-upper}.

The quantum Laurent theorem \cite[Corollary~5.2]{IIIp2:BZ} puts each
cluster variable in every inverted chart.  By
Lemma~\ref{IIIp2:qu:H-valuation} it has $H$-valuation zero, so it
belongs to every mixed chart and hence to $A_q$.
The established basis supplies its polynomial expression.
\end{proof}

\begin{corollary}\label{IIIp2:qu:base-change}
For every commutative $R_q$-algebra $D$, the ordered monomials
in the images of the $Y_i$ form a $D$-basis of $A_q\otimes_{R_q}D$.
The natural homomorphism from this algebra to
$\mathcal T_{0,R_q}^{\mathrm{pol}}\otimes_{R_q}D$ is injective.
In particular $A_q$ is flat over $R_q$, and
\begin{equation}\label{IIIp2:qu:classical-specialization}
 A_q/(q-1)A_q\simeq\Z[y_0,\ldots,y_{N-1}],
 \qquad Y_i\longmapsto y_i.
\end{equation}
\end{corollary}

\begin{proof}
The basis in Theorem~\ref{IIIp2:qu:integral-theorem} remains a module
basis after tensoring.  The least coefficient of each ordered
monomial in its initial Laurent expansion is a power of $q$,
which remains a unit in $D$.  In any nonzero finite linear
combination choose its smallest least exponent.  The
corresponding nonzero coefficient stays nonzero after
multiplication by that unit.  Its image in the initial chart
is nonzero, proving injectivity even when $D$ has zero divisors.
For $D=R_q/(q-1)$ the explicit reconstruction gives $Y_i=y_i$,
and these coordinates are independent.  They generate the
polynomial ring in \eqref{IIIp2:qu:classical-specialization}.
\end{proof}

\begin{proposition}\label{IIIp2:qu:semiclassical}
For $a,b\in A_q$, the element $(ab-ba)/(q-q^{-1})$ belongs to
$A_q$.  Its specialization at $q=1$ defines a Poisson bracket
on $\Z[y_0,\ldots,y_{N-1}]$.  Over a field of characteristic
zero this bracket is the tensor $\Pi$ constructed above.
\end{proposition}

\begin{proof}
For initial based monomials,
\[
 \frac{M(u)M(v)-M(v)M(u)}{q-q^{-1}}
  =\frac{q^{L(u,v)}-q^{-L(u,v)}}{q-q^{-1}}M(u+v).
\]
The scalar quotient belongs to $\Z[q,q^{-1}]$ for every
integer $L(u,v)$ and specializes to $L(u,v)$.
Bilinearity gives integral initial Laurent coefficients for
$(ab-ba)/(q-q^{-1})$ when $a,b\in A_q$.
It lies in the generic coefficient algebra, so
Lemma~\ref{IIIp2:qu:integral-saturation} puts it in $A_q$.

Changing a lift by an element of $(q-1)A_q$ changes this
quotient by an element of $(q-1)A_q$, so its specialization
is well defined.  The commutator identities give
antisymmetry, the Leibniz rule, and Jacobi after division by
the indicated central parameter and specialization.
The flatness in Corollary~\ref{IIIp2:qu:base-change} permits these
divisions without torsion.  On the initial seed it is
\[
 \{F_r,F_s\}=L_{rs}F_rF_s.
\]
The classical inverse identifies the function fields, hence
this is exactly $\Pi$.  The geometric identification of
$\Pi$ therefore gives the stated normalized Hom bracket.
\end{proof}

\section{Coefficient orderings and rank residues}\label{IIIp2:cmp:section}

\subsection{An interval obstruction}

For a total ordering $z_1,\ldots,z_N$ of the coefficient coordinates,
consider the following condition: for every $a<b$, there is a scalar
$\lambda_{ba}\in k$ such that
\begin{equation}\label{IIIp2:cmp:intervalcondition}
 \{z_b,z_a\}-\lambda_{ba}z_az_b
 \in k[z_{a+1},\ldots,z_{b-1}].
\end{equation}
For adjacent indices the ring on the right is $k$.

\begin{proposition}\label{IIIp2:cmp:interval}
No total ordering of $y_0,\ldots,y_{N-1}$ satisfies
\eqref{IIIp2:cmp:intervalcondition} for the bracket $\Pi$. The assertion
also holds after multiplying the individual coordinates by nonzero
scalars.
\end{proposition}
\begin{proof}
The height-one term computed in Proposition~\ref{IIIp2:cl:poisson} gives,
for every $i\ne n-1$ modulo $N$, the nonzero monomial
\begin{equation}\label{IIIp2:cmp:edge}
 N y_{i-n}y_{i+n+1}
\end{equation}
in $\{y_i,y_{i+1}\}$. Both indices on the right differ from $i$ and
$i+1$: the possible differences are $n,n+1$, and $N$ is at least
$2n+1$. Higher-height terms cannot cancel this monomial. Thus both
variables in \eqref{IIIp2:cmp:edge} would have to lie strictly between
$y_i$ and $y_{i+1}$ in an ordering satisfying
\eqref{IIIp2:cmp:intervalcondition}. Every variable occurring in such a
monomial is therefore excluded from both extremes of that ordering.

If $N>2n+1$, a fixed $y_j$ occurs in the monomial associated with
$i=j+n$ and with $i=j-n-1$, modulo $N$. These are distinct edges.
At most one of them is the deleted edge $i=n-1$, so every variable
occurs for a retained edge. This excludes all variables from the
extremes, a contradiction.

If $N=2n+1$, the two edges just listed coincide and
\eqref{IIIp2:cmp:edge} is a square. The only variable absent from the
retained-edge monomials is $y_{N-1}$, corresponding to $i=n-1$.
A total order of $N\ge5$ distinct variables has two distinct extremes,
so it cannot have both extremes among this one-element set. This is
again a contradiction. Nonzero scalar multiplication preserves the
support and the nonvanishing of \eqref{IIIp2:cmp:edge}, proving the last
assertion.
\end{proof}

Recall the interval condition for a symmetric CGL presentation
\cite[Definition~3.4]{IIIp2:GYintegral}: if its ordered generators are
$Z_1,\ldots,Z_N$, the Ore correction to
$Z_bZ_a=\lambda_{ba}(q)Z_aZ_b+\delta_b(Z_a)$ belongs to the
subalgebra generated by $Z_{a+1},\ldots,Z_{b-1}$. A presentation
compatible with specialization at $q=1$ means that these relations
are defined over $k[q^{\pm1}]_{(q-1)}$, that the $Z_i$ specialize to
the specified polynomial coordinates, and that their ordered
monomials give the specialized polynomial basis.

\begin{corollary}\label{IIIp2:cmp:cgl}
The natural generators $Y_0,\ldots,Y_{N-1}$, in any order and after
scalar rescaling by units at $q=1$, do not give a symmetric CGL
presentation compatible with specialization at $q=1$.
\end{corollary}
\begin{proof}
Suppose such a presentation exists. Specializing an Ore relation
shows that $\lambda_{ba}(1)=1$ and that every coefficient of the
correction term vanishes at $q=1$, since its monomials involve only
the strictly intermediate variables. In the local parameter ring,
$q-q^{-1}$ is $(q-1)$ times a unit. Divide the relation by
$q-q^{-1}$ after subtracting $Z_aZ_b$, and specialize. This gives
\eqref{IIIp2:cmp:intervalcondition} for the specialized coordinates.
Proposition~\ref{IIIp2:cmp:interval} gives a contradiction.
\end{proof}

\subsection{The numerical pair invariant}

For primitive vectors $v,w\in\Z^2$ with $\det(v,w)=N>0$, choose
$g\in SL_2(\Z)$ such that $gv=(1,0)$. Then $gw=(r,N)$, and
$r\pmod N$ is independent of $g$. Indeed, the stabilizer of $(1,0)$
consists of the matrices
$\left(\begin{smallmatrix}1&t\\0&1\end{smallmatrix}\right)$,
which replace $r$ by $r+tN$. This is the numerical invariant of
bundle pairs used in \cite[Section~4]{IIIp2:Polishchuk1998}.

\begin{proposition}\label{IIIp2:cmp:rankorbit}
For $v=(n+1,N)$ and $w=(n,N)$, the pair invariant is
$r=n(n+1)^{-1}\pmod N$. It is neither $2$ nor $2^{-1}$.
Under the transformations $r\mapsto r^{-1}$ and $r\mapsto1-r$,
its orbit meets the orbit of $2$ exactly when $N=2n+1$.
\end{proposition}
\begin{proof}
Choose integers $u,v_0$ with $u(n+1)+v_0N=1$. Then
\[
 g=\begin{pmatrix}u&v_0\\-N&n+1\end{pmatrix}
 \in SL_2(\Z),\qquad
 g(n+1,N)^{\mathsf T}=(1,0)^{\mathsf T},
\]
and
$g(n,N)^{\mathsf T}=(un+v_0N,N)^{\mathsf T}$.
Its first coordinate is congruent to $n(n+1)^{-1}$.
The equality $r=2$ would imply $N\mid n+2$, whereas
$0<n+2<N$. The equality $r=2^{-1}$ would imply $N\mid n-1$,
whereas $0<n-1<N$.

Both $r$ and $1-r=(n+1)^{-1}$ are units modulo $N$.
The two transformations therefore have the orbit
\[
 \left\{r,r^{-1},1-r,(1-r)^{-1},
 \frac{r}{r-1},\frac{r-1}{r}\right\}.
\]
The orbit of $2$ is $\{2,2^{-1},-1\}$. Since the first two
possibilities were excluded, intersection is equivalent to $r=-1$.
This is equivalent to $N\mid2n+1$, which under
\eqref{IIIp2:intro:parameters} is exactly $N=2n+1$.
\end{proof}

For example, at $(n,N)=(2,7)$ the residue is $3$, its orbit is
$\{3,5\}$, and the orbit of $2$ is $\{2,4,6\}$.
The orbit comparison describes numerical transformations of pairs.
A correspondence on the full affine Hom spaces additionally has to
specify its action on the coefficient ring and the resultant divisor.

\subsection{Further questions}

\begin{problem}\label{IIIp2:cmp:lowerproblem}
Determine the parameters $(n,N)$ for which the algebra generated by
all cluster variables and $H$ equals $k[y_0,\ldots,y_{N-1}]$.
For each parameter pair, determine which coefficient coordinates
$y_i$ occur as cluster variables.
\end{problem}

\begin{problem}\label{IIIp2:cmp:mutationproblem}
For fixed $N$, classify the mutation classes of the seeds
$\Sigma_{n,N}$. Determine when numerical transformations of the
bundle pairs lift to regular Poisson isomorphisms of their affine
Hom spaces that preserve the resultant and identify the seed
mutation classes.
\end{problem}

\begin{problem}\label{IIIp2:cmp:quantizationproblem}
Determine the relation between the Routh coefficient algebra $A_q$
and trigonometric degenerations of the Feigin--Odesskii algebras
\cite{IIIp2:FO1995,IIIp2:CKS}.
Find presentations and parameter identifications that preserve the
coefficient specialization and the central determinant.
\end{problem}

\endgroup

\clearpage
\part{Cluster structures on finite classical quotients}
\begingroup
\let\theorem\ClusterThreetheorem
\let\endtheorem\endClusterThreetheorem
\let\proposition\ClusterThreeproposition
\let\endproposition\endClusterThreeproposition
\let\lemma\ClusterThreelemma
\let\endlemma\endClusterThreelemma
\let\corollary\ClusterThreecorollary
\let\endcorollary\endClusterThreecorollary
\let\definition\ClusterThreedefinition
\let\enddefinition\endClusterThreedefinition
\let\example\ClusterThreeexample
\let\endexample\endClusterThreeexample
\let\remark\ClusterThreeremark
\let\endremark\endClusterThreeremark
\let\F\ClusterThreeF
\let\Z\ClusterThreeZ
\let\A\ClusterThreeA
\let\U\ClusterThreeU
\let\GL\ClusterThreeGL
\let\SL\ClusterThreeSL
\let\Sp\ClusterThreeSp
\let\Spec\ClusterThreeSpec
\let\Frac\ClusterThreeFrac
\let\Pf\ClusterThreePf
\let\Res\ClusterThreeRes
\let\diag\ClusterThreediag
\let\pair\ClusterThreepair
\let\eps\ClusterThreeeps
\let\tr\ClusterThreetr
\setlength{\emergencystretch}{5em}
\ClusterPartContents{cpart3}

\section{Introduction}

Invariant theory for finite classical groups provides explicit polynomial and rational coordinates in the defining characteristic. Dickson determined the polynomial invariants of the general linear group acting on its natural representation \cite{IIIp3:Dickson}. His generators arise as the coefficients of an additive polynomial whose roots form the $\F_q$-span of the coordinate functions. The same polynomial is represented by the Frobenius frame
\[
 (x,x^{(q)},\ldots,x^{(q^{n-1})}).
\]
Its determinant specifies the open set on which these vectors form a basis.

The action on a vector and a covector has a richer invariant ring. Bonnaf\'e and Kemper studied these actions, determined the unipotent invariant ring, and formulated a conjecture for the general linear group \cite{IIIp3:BK}. Chen proved the dimension-two case \cite{IIIp3:Chen}; Chen and Wehlau proved the general conjecture \cite{IIIp3:CW}. Their Proposition~9 also gives a polynomial presentation of the entire invariant ring after the constant Dickson invariant is inverted. Chen and Wehlau subsequently described invariant fields for several vectors and covectors \cite{IIIp3:CWfields}. Han and Zhang \cite[Theorem~1.1]{IIIp3:HZ} extend homogeneous invariant-field generators for an arbitrary subgroup of $\GL_n(\F_q)$ to generators for the vector--covector invariant field by adjoining Frobenius pairings. These results supply the invariant-theoretic background for the linear construction in Section~\ref{IIIp3:sec:linear}.

For the natural representation of a finite symplectic group, the basic invariants are Frobenius pairings. Carlisle and Kropholler determined the symplectic invariant ring; presentations are given in Benson \cite[Section~8.3]{IIIp3:Benson}, Singh \cite[Section~3]{IIIp3:Singh}, and, over $\F_2$, Kropholler, Mohseni Rajaei and Segal \cite[Proposition~8.1]{IIIp3:KRS}. The matrix relations in the last reference, together with its Lemma~14.4(iii), also give polynomial coordinates after the top Frobenius Pfaffian is inverted. Rational invariants of finite classical groups were studied by Carlisle and Kropholler \cite{IIIp3:CK}, Chu \cite{IIIp3:Chu}, Tang and Wan \cite{IIIp3:TW}, and Nan and Chen \cite{IIIp3:NC}. In particular, rationality of the symplectic invariant field and generators given by Frobenius pairings are established results.

A second source of coordinates is the finite moment problem. A reduced rational function determines Hankel matrices and, when their leading determinants are invertible, a tridiagonal Jacobi matrix. Gekhtman, Shapiro and Vainshtein used Weyl functions to construct cluster structures for Coxeter--Toda systems \cite{IIIp3:GSV}. Their Theorem~5.1(ii) identifies the complex coordinate ring of a rational-function space with a cluster algebra after specified frozen variables are inverted. For a cyclic symplectic matrix--vector pair, reciprocal spectral symmetry reduces a degree-$2m$ Weyl function to a degree-$m$ rational function under $t=\lambda+\lambda^{-1}$. Miki treats this compression, its Pfaffian--Hankel identities, and the relation to Jacobi matrices \cite[Section~3, Theorem~3 and Corollaries~4, 6]{IIIp3:Miki}.

Cluster algebras were introduced by Fomin and Zelevinsky \cite{IIIp3:FZ1}. Their finite-type classification and polygon models describe the type-$A$ pattern used here \cite{IIIp3:FZ2}. Tridiagonal determinants with independent lower-diagonal parameters, their three-term recurrence, and their relation to cluster characters are also explicit in Dupont \cite[Proposition~4.1 and Corollaries~4.2, 4.5]{IIIp3:Dupont}. Section~\ref{IIIp3:sec:continuant} gives the complete coefficient calculation for the precise Jacobi ring required below, including its polynomial frozen boundary.

The principal construction of this paper connects these coordinates by a specified map on the finite symplectic quotient. We first form a paired symplectic Gram--Schmidt frame $E(x)$ of the Frobenius orbit and then take the ordinary symplectic operator
\[
 S(x)=E(x)^{(q)}E(x)^{-1}.
\]
Its compressed Weyl function gives the quotient coordinates. An explicit reverse recursion reconstructs the Frobenius orbit, and Lang's theorem \cite{IIIp3:Lang} converts the recursion into an isomorphism of finite \'etale torsors. Frobenius modules and Lang maps also occur in constructions of additive polynomials for finite groups of Lie type; see Albert and Maier \cite[Section~4.2]{IIIp3:AM}. Here the recursion identifies the particular natural vector quotient with the full Jacobi parameter space, and an exact Pfaffian formula controls its domain.

\subsection{The symplectic quotient}
Fix a prime power $q$ and a field $k\supseteq\F_q$. Superscripts $(q)$ mean entrywise $q$th powers. Let $V=k^{2m}$, $m\geq1$, with alternating form
\[
 \pair{u}{v}=u^{\tr}\Omega v,
 \qquad \Omega=\diag\left(
 \begin{pmatrix}0&1\\-1&0\end{pmatrix},\ldots,
 \begin{pmatrix}0&1\\-1&0\end{pmatrix}\right).
\]
Write $G_q=\Sp_{2m}(\F_q)$. For the universal vector $x$, set
\begin{equation}\label{IIIp3:eq:frob-open}
 z_i=x^{(q^i)},\qquad
 D_s=\Pf\bigl(\pair{z_i}{z_j}\bigr)_{0\leq i,j<2s},\qquad
 D_0=1,\qquad U_m=D(D_1\cdots D_m)\subset V.
\end{equation}
Here $D(f)$ denotes the principal affine open where $f$ is invertible. In particular,
$D_m=\det(z_0,\ldots,z_{2m-1})$.

The frame used throughout the paper has the following normalization. Having constructed $(e_a,f_a)$ for $a<r$, put
\begin{align}
 P_r(w)&=\sum_{a<r}\bigl(\pair{w}{f_a}e_a-\pair{w}{e_a}f_a\bigr),\nonumber\\
 e_r&=z_{2r}-P_r(z_{2r}),\qquad
 w_r=z_{2r+1}-P_r(z_{2r+1}),\label{IIIp3:eq:gs}\\
 h_r&=\pair{e_r}{w_r},\qquad f_r=h_r^{-1}w_r,\qquad
 E=(e_0,f_0,\ldots,e_{m-1},f_{m-1}).\nonumber
\end{align}
Lemma~\ref{IIIp3:lem:gs} proves that $h_r=D_{r+1}/D_r$, so every term is regular on $U_m$.

Let $W_m$ be the following affine scheme. Start with independent coefficients of
\[
 A(t)=t^m+A_{m-1}t^{m-1}+\cdots+A_0,\qquad
 B(t)=B_{m-1}t^{m-1}+\cdots+B_0.
\]
Expand $H(t)=B(t)/A(t)=\sum_{j\geq0}\nu_jt^{-j-1}$ at infinity and define
\begin{equation}\label{IIIp3:eq:hankel}
 \Delta_s=\det(\nu_{i+j})_{0\leq i,j<s},\qquad \Delta_0=1.
\end{equation}
Each $\nu_j$ is a polynomial in the displayed coefficients. By definition,
\[
 W_m=\Spec k[A_0,\ldots,A_{m-1},B_0,\ldots,B_{m-1},
                  (\Delta_1\cdots\Delta_m)^{-1}].
\]

\begin{theorem}\label{IIIp3:thm:sp}
For every $m\geq1$ and every $k\supseteq\F_q$, the frame \eqref{IIIp3:eq:gs} defines a regular $G_q$-invariant morphism
\[
 U_m\longrightarrow W_m,\qquad x\longmapsto H_x,
\]
characterized by
\begin{equation}\label{IIIp3:eq:main-weyl}
 \pair{x}{(\lambda I-S(x))^{-1}x}
       =\lambda^{-1}H_x(\lambda+\lambda^{-1}),
 \qquad S(x)=E(x)^{(q)}E(x)^{-1}.
\end{equation}
It induces an isomorphism $U_m/G_q\simeq W_m$. More precisely, there is an explicitly constructed regular map $L:W_m\to\Sp_{2m}$ for which
\begin{equation}\label{IIIp3:eq:main-torsor}
 U_m\simeq
 \{(H,g)\in W_m\times\Sp_{2m}:g^{-1}g^{(q)}=L(H)\}
\end{equation}
as $G_q$-torsors over $W_m$. Under this isomorphism,
\begin{equation}\label{IIIp3:eq:main-pf}
 D_s=\Delta_s\prod_{1\leq r<s}D_r^{2(q-1)}
     =\Delta_s\prod_{1\leq j<s}
          \Delta_j^{2(q-1)(2q-1)^{s-1-j}}.
\end{equation}
In Jacobi coordinates, the induced ring isomorphism is
\begin{equation}\label{IIIp3:eq:main-ring}
 k[V]^{G_q}[(D_1\cdots D_m)^{-1}]
 \simeq R_m:=
 k[a^{\pm1},\beta_1^{\pm1},\ldots,\beta_{m-1}^{\pm1},
                  \alpha_0,\ldots,\alpha_{m-1}],
\end{equation}
where
\begin{equation}\label{IIIp3:eq:jacobi-parameters}
 H(t)=a\bigl((tI-J)^{-1}\bigr)_{00},\quad
 J=\begin{pmatrix}
 \alpha_0&1&&0\\
 \beta_1&\alpha_1&\ddots&\\
 &\ddots&\ddots&1\\
 0&&\beta_{m-1}&\alpha_{m-1}
 \end{pmatrix},\quad
 a=\Delta_1,\quad \beta_i=\frac{\Delta_{i+1}\Delta_{i-1}}{\Delta_i^2}.
\end{equation}
The construction and its inverse hold in characteristic two as well.
\end{theorem}

For indices $r\leq s$, write $J_{[r,s]}$ for the principal submatrix on consecutive indices $r,\ldots,s$. For $m=1$, the matrix in \eqref{IIIp3:eq:jacobi-parameters} means $J=(\alpha_0)$.

\begin{corollary}\label{IIIp3:cor:sp-cluster}
For $m\geq2$, the ring in \eqref{IIIp3:eq:main-ring} is a cluster algebra of type $A_{m-1}$ and equals its upper cluster algebra. An initial cluster is
\[
 d_i=\det J_{[0,i-1]},\qquad 1\leq i<m.
\]
The frozen variables are $a,\beta_1,\ldots,\beta_{m-1},\rho$, where $\rho=\det J$. The coefficient ring is
\[
 k[a^{\pm1},\beta_1^{\pm1},\ldots,\beta_{m-1}^{\pm1},\rho].
\]
With $d_0=1$ and $d_m=\rho$, the initial exchanges are
\[
 d_i d_i'=d_{i+1}+\beta_i d_{i-1}\qquad(1\leq i<m).
\]
Thus $\rho$ is retained as a polynomial frozen variable. For $m=1$ both algebras are the rank-zero coefficient ring $k[a^{\pm1},\rho]$.
\end{corollary}

Theorem~\ref{IIIp3:thm:sp} is proved in Sections~\ref{IIIp3:sec:moments}--\ref{IIIp3:sec:frobenius}; Corollary~\ref{IIIp3:cor:sp-cluster} is proved in Section~\ref{IIIp3:sec:continuant}. The cluster variables there are the proper interval continuants of $J$. Section~\ref{IIIp3:sec:linear} gives the vector--covector construction for $\GL_n(\F_q)$ and the determinant subgroups between $\SL_n(\F_q)$ and $\GL_n(\F_q)$, together with the full Weyl--Hankel argument over arbitrary fields.

\section{Finite moments and Jacobi coordinates}\label{IIIp3:sec:moments}

We use a finite moment calculation over a commutative $k$-algebra $C$. This will also specify all denominators in \eqref{IIIp3:eq:jacobi-parameters}.

\begin{lemma}\label{IIIp3:lem:jacobi}
Suppose $A\in C[t]$ is monic of degree $m$, $\deg B<m$, and the determinants \eqref{IIIp3:eq:hankel} are units for $1\leq s\leq m$. Then there are unique
\[
 a,\beta_1,\ldots,\beta_{m-1}\in C^\times,
 \qquad \alpha_0,\ldots,\alpha_{m-1}\in C
\]
for which \eqref{IIIp3:eq:jacobi-parameters} holds. Conversely, these Jacobi parameters give a point of $W_m(C)$. The two constructions are regular and satisfy
\begin{equation}\label{IIIp3:eq:delta-jacobi}
 \Delta_s=a^s\prod_{i=1}^{s-1}\beta_i^{s-i}.
\end{equation}
Consequently $W_m\simeq\Spec R_m$.
\end{lemma}

\begin{proof}
The equality $A(t)H(t)=B(t)$ gives the recurrence
\begin{equation}\label{IIIp3:eq:moment-recurrence}
 \nu_{j+m}+A_{m-1}\nu_{j+m-1}+\cdots+A_0\nu_j=0
 \qquad(j\geq0).
\end{equation}
Define a $C$-linear functional $\ell:C[t]/(A)\to C$ by
$\ell(t^j)=\nu_j$ for $0\leq j<m$. Equation~\eqref{IIIp3:eq:moment-recurrence} proves that $\ell(t^j)=\nu_j$ for every $j\geq0$. The symmetric form $(f,g)=\ell(fg)$ has Gram matrix $(\nu_{i+j})_{i,j<m}$ and is perfect.

For $0\leq i\leq m$, solve for a monic polynomial $p_i$ of degree $i$ satisfying
\begin{equation}\label{IIIp3:eq:orthogonality}
 \ell(p_i t^j)=0\qquad(0\leq j<i).
\end{equation}
For $1\leq i\leq m$, the coefficient matrix of this system has determinant $\Delta_i$, so the solution is unique and uses only $\Delta_i^{-1}$. Put $p_0=1$. At $i=m$, recurrence~\eqref{IIIp3:eq:moment-recurrence} and uniqueness give $p_m=A$. The change from $1,t,\ldots,t^i$ to $p_0,\ldots,p_i$ is unit triangular. Taking Gram determinants therefore gives
\[
 \eta_i:=\ell(p_i^2)=\Delta_{i+1}/\Delta_i
 \qquad(0\leq i<m).
\]
Each $\eta_i$ is a unit. Multiplication by $t$ is self-adjoint for $(\ ,\ )$. Expand $tp_i-p_{i+1}$ in the basis $p_0,\ldots,p_i$. For $j<i-1$, its pairing with $p_j$ is
$\ell(p_i t p_j)=0$ because $\deg(tp_j)<i$. Its coefficient at $p_{i-1}$ is $\eta_i/\eta_{i-1}$, since the coefficient of $p_i$ in $tp_{i-1}$ is $1$. Thus
\begin{equation}\label{IIIp3:eq:orthogonal-recurrence}
 tp_i=p_{i+1}+\alpha_i p_i+\beta_i p_{i-1},\qquad
 \alpha_i=\frac{\ell(tp_i^2)}{\eta_i},\quad
 \beta_i=\frac{\eta_i}{\eta_{i-1}}\ (i\geq1),
\end{equation}
where the last term is omitted for $i=0$, giving $p_1=t-\alpha_0$, and the last formula is used for $1\leq i<m$. The equation for $i=m-1$ is read modulo $A$.

Set $b_0=1$, $b_i=\beta_1\cdots\beta_i$, and use the basis $p_i/b_i$ of $C[t]/(A)$. Formula~\eqref{IIIp3:eq:orthogonal-recurrence} says that multiplication by $t$ has the matrix $J$ in \eqref{IIIp3:eq:jacobi-parameters}. Its characteristic polynomial is $A$, since the monomial basis gives the companion matrix of $A$. The functional $\ell$ is $a$ times the zeroth coordinate, where $a=\eta_0=\nu_0$, because every $p_i$ with $i>0$ is orthogonal to $1$. Expanding the resolvent at infinity gives
\[
 B(t)/A(t)=a\bigl((tI-J)^{-1}\bigr)_{00}.
\]
This also proves uniqueness, since the moment sequence determines the polynomials $p_i$ and all coefficients in \eqref{IIIp3:eq:orthogonal-recurrence}.

Conversely, start with the stated Jacobi parameters and define the monic polynomials by \eqref{IIIp3:eq:orthogonal-recurrence}. Their recurrence is the determinant recurrence for the leading blocks of $tI-J$, so $p_m=\det(tI-J)$. Put
\[
 D=\diag(a/b_0,\ldots,a/b_{m-1}).
\]
The identity $DJ=J^{\tr}D$ follows entry by entry from $b_i=\beta_i b_{i-1}$. If $u_0,\ldots,u_{m-1}$ are the standard coordinate vectors, induction in the recurrence gives $p_i(J)u_0=b_i u_i$. Hence, for the functional $\ell(f)=a u_0^{\tr}f(J)u_0$,
\[
 \ell(p_i p_j)
 =(p_i(J)u_0)^{\tr}D(p_j(J)u_0)
 =\begin{cases}a b_i&i=j,\\0&i\ne j.\end{cases}
\]
The Gram determinant in the monomial basis is consequently
$\prod_{i=0}^{s-1}(a b_i)$, which is \eqref{IIIp3:eq:delta-jacobi}. It is a unit. The numerator of the resolvent has degree below $m$, and all its coefficients are polynomial in $a,\beta,\alpha$. The forward construction uses only the units $\Delta_i$; the reverse construction is polynomial. The uniqueness just proved shows that the two maps are inverse over $C$.
\end{proof}

\section{Cyclic symplectic pairs}\label{IIIp3:sec:cyclic}

A cyclic symplectic pair over a commutative ring $C$ consists of a free module of rank $2m$ with a perfect alternating form, an isometry $S$, and a vector $v$ such that
$(v,Sv,\ldots,S^{2m-1}v)$ is a basis. All forms in this section are alternating also when $2=0$ in $C$.

\begin{lemma}\label{IIIp3:lem:compression}
For a cyclic symplectic pair, write
\[
 P(\lambda)=\det(\lambda I-S),\qquad
 M(\lambda)=\pair{v}{(\lambda I-S)^{-1}v}
             =Q(\lambda)/P(\lambda).
\]
There are unique polynomials $A$ monic of degree $m$ and $B$ of degree below $m$ such that
\begin{equation}\label{IIIp3:eq:compression}
 P(\lambda)=\lambda^m A(\lambda+\lambda^{-1}),\qquad
 Q(\lambda)=\lambda^{m-1}B(\lambda+\lambda^{-1}).
\end{equation}
For $R=S+S^{-1}$, the moments of $H=B/A$ are
\begin{equation}\label{IIIp3:eq:compressed-moments}
 \nu_j=\pair{v}{S R^jv}.
\end{equation}
Moreover,
\begin{equation}\label{IIIp3:eq:pf-hankel}
 \Pf\bigl(\pair{S^iv}{S^jv}\bigr)_{0\leq i,j<2s}
 =\det(\nu_{i+j})_{0\leq i,j<s}\qquad(1\leq s\leq m).
\end{equation}
Two such pairs with the same $A,B$ are related by a unique isometry intertwining $S$ and carrying one cyclic vector to the other.
\end{lemma}

\begin{proof}
Put $\mu_i=\pair{v}{S^iv}$ for all integers $i$. Isometry and alternation give
$\mu_0=0$ and $\mu_{-i}=-\mu_i$. The adjoint of $S$ is $S^{-1}$, so
\[
 M(\lambda)
 =-\pair{v}{(\lambda I-S^{-1})^{-1}v}
 =\pair{v}{S(I-\lambda S)^{-1}v}.
\]
Using $\pair{v}{v}=0$ in
$(I-\lambda S)^{-1}=I+\lambda S(I-\lambda S)^{-1}$ yields
\begin{equation}\label{IIIp3:eq:reciprocity}
 M(\lambda^{-1})=\lambda^2M(\lambda).
\end{equation}
The Pfaffian congruence identity gives $\det S=1$. Since $S^{-1}$ is conjugate to $S^{\tr}$ through the form matrix, $P(\lambda)=\lambda^{2m}P(\lambda^{-1})$. Also $\deg Q\leq2m-2$, because the coefficient of $\lambda^{-1}$ in $M$ is zero. Equation~\eqref{IIIp3:eq:reciprocity} now gives
$Q(\lambda)=\lambda^{2m-2}Q(\lambda^{-1})$.

Every symmetric Laurent polynomial is a polynomial in $t=\lambda+\lambda^{-1}$. Indeed, its coefficients at $\lambda^i$ and $\lambda^{-i}$ agree, and
$c_i=\lambda^i+\lambda^{-i}$ satisfies $c_{i+1}=t c_i-c_{i-1}$ for $i\geq2$, with $c_1=t$ and $c_2=t^2-2$. Subtract the highest symmetric pair successively, leaving the constant coefficient at the end. The leading coefficient at each step is $1$. Apply this procedure to $\lambda^{-m}P$ and $\lambda^{-(m-1)}Q$ to obtain \eqref{IIIp3:eq:compression}, with uniqueness and coefficients valid over $C$.

Expansion of $R^j$ shows $\pair{v}{R^jv}=0$: terms of opposite exponent cancel using $\mu_{-i}=-\mu_i$, and the exponent-zero term is a multiple of $\mu_0$. Moreover
$\pair{v}{S^{-1}R^jv}=-\pair{v}{SR^jv}$. From
\[
 (\lambda I-S)(\lambda I-S^{-1})
   =\lambda\bigl((\lambda+\lambda^{-1})I-R\bigr)
\]
we therefore obtain
\[
 M(\lambda)=\lambda^{-1}
 \pair{v}{S((\lambda+\lambda^{-1})I-R)^{-1}v}.
\]
This proves \eqref{IIIp3:eq:compressed-moments}.

Consider the ordered list
\begin{equation}\label{IIIp3:eq:interlaced-frame}
 v,Sv,Rv,SRv,\ldots,R^{s-1}v,SR^{s-1}v.
\end{equation}
The vectors $R^iv$ form an isotropic family: their pairings equal
$\pair{v}{R^{i+j}v}=0$, since $R$ is self-adjoint. The vectors $SR^iv$ are another isotropic family, and the cross-pairing is $\nu_{i+j}$. In this interlaced order the Pfaffian of the Gram matrix is $\det(\nu_{i+j})_{i,j<s}$; the signs from grouping the two families and from the block Pfaffian cancel.

The list \eqref{IIIp3:eq:interlaced-frame} and
$S^{-(s-1)}(v,Sv,\ldots,S^{2s-1}v)$ have transition determinant $1$. To check it, order Laurent powers as
$1,S,S^{-1},S^2,S^{-2},\ldots,S^{-(s-1)},S^s$.
Each new column of \eqref{IIIp3:eq:interlaced-frame} has coefficient $1$ at its new outermost power and involves earlier powers otherwise. Reordering these powers into increasing order has $s(s-1)$ inversions, an even number. The common shift $S^{-(s-1)}$ is an isometry. Pfaffian congruence proves \eqref{IIIp3:eq:pf-hankel}.

Finally, $A,B$ determine $P,Q$ and the sequence $\mu_i$ by expansion at infinity and the recurrence given by $P$. Its constant coefficient is $1$, so the recurrence also determines the negative indices. For two pairs, send $S^iv$ to $\widetilde S^i\widetilde v$ for $0\leq i<2m$. This is an invertible linear map because both lists are bases. Cayley--Hamilton with the same $P$ proves that it intertwines $S$ on the last basis vector as well as the preceding ones. The Gram entries are $\mu_{j-i}$, so the map is an isometry. Its values on a basis establish uniqueness.
\end{proof}

\begin{lemma}\label{IIIp3:lem:block-pair}
Every point $H\in W_m(C)$ has a cyclic symplectic realization, regular in its Jacobi parameters. It can be taken on $C^m\oplus C^m$ as
\begin{equation}\label{IIIp3:eq:block-pair}
 \Omega_D=\begin{pmatrix}0&D\\-D&0\end{pmatrix},\quad
 S_0=\begin{pmatrix}0&-I\\ I&J\end{pmatrix},\quad
 v_0=(u_0,0),\quad
 D=\diag(a/b_0,\ldots,a/b_{m-1}),
\end{equation}
where $u_0$ is the first standard coordinate vector of $C^m$, $b_i=\beta_1\cdots\beta_i$, and $b_0=1$.
\end{lemma}

\begin{proof}
The entries of $D$ are units, so $\Omega_D$ is perfect alternating. The identity $DJ=J^{\tr}D$ from Lemma~\ref{IIIp3:lem:jacobi} gives
$S_0^{\tr}\Omega_D S_0=\Omega_D$. Direct multiplication gives
\[
 S_0^{-1}=\begin{pmatrix}J&I\\-I&0\end{pmatrix},\qquad
 S_0+S_0^{-1}=\diag(J,J).
\]
The $i$th vector $J^iu_0$ has no coordinate beyond $i$, and its coordinate at $i$ is $b_i$. Thus $(u_0,Ju_0,\ldots,J^{m-1}u_0)$ is a basis, with determinant $\prod_i b_i$. The interlaced list \eqref{IIIp3:eq:interlaced-frame} for $(S_0,v_0)$ consists of these vectors in the two direct summands and is a basis. The determinant-one Laurent change in the proof of Lemma~\ref{IIIp3:lem:compression} shows that the ordinary $S_0$-Krylov list is also a basis.

Solving $(\lambda I-S_0)(u,w)=(u_0,0)$ gives
\[
 u=(\lambda I-J)w,\qquad
 w=\lambda^{-1}\bigl((\lambda+\lambda^{-1})I-J\bigr)^{-1}u_0.
\]
Pairing with $v_0$ yields
$\pair{v_0}{(\lambda I-S_0)^{-1}v_0}
=\lambda^{-1}a((tI-J)^{-1})_{00}$ at $t=\lambda+\lambda^{-1}$.
The characteristic polynomial is
$\det(\lambda^2 I-\lambda J+I)=\lambda^m\det(tI-J)$, as follows by block elimination with the indeterminate $\lambda$ invertible. These are the prescribed $A,B$. Every matrix entry in \eqref{IIIp3:eq:block-pair} is regular in $R_m$.
\end{proof}

\section{Frobenius frames and the inverse map}\label{IIIp3:sec:frobenius}

\begin{lemma}\label{IIIp3:lem:gs}
Let $(z_0,\ldots,z_{2m-1})$ be a list in a free module of rank $2m$ with a perfect alternating form. Suppose its leading Gram Pfaffians $D_s$ are units. Then \eqref{IIIp3:eq:gs} produces a symplectic frame, with
\[
 h_r=D_{r+1}/D_r.
\]
The construction commutes with every isometry, and all coefficients of the frame and its inverse use only the units $D_s$ as denominators.
\end{lemma}

\begin{proof}
The formula for $P_r$ makes $w-P_r(w)$ orthogonal to all earlier $e_a,f_a$: pair it separately with $e_a$ and $f_a$, using $\pair{e_a}{f_b}=\delta_{ab}$ and the vanishing of the other pairings. The replacement of $(z_{2r},z_{2r+1})$ by $(e_r,w_r)$ subtracts earlier vectors and therefore has determinant $1$ on each leading list. Its Gram matrix is the orthogonal sum of the preceding Gram matrix and
$\left(\begin{smallmatrix}0&h_r\\-h_r&0\end{smallmatrix}\right)$.
Hence $D_{r+1}=D_r h_r$. Division by this unit gives $\pair{e_r}{f_r}=1$ and completes the induction. The full Gram determinant is $D_m^2$, so the list is a basis and the frame is invertible. In coordinates with form matrices $\Omega'$ on the original module and $\Omega$ on the paired standard module, the frame satisfies $E^{\tr}\Omega'E=\Omega$, giving
$E^{-1}=\Omega^{-1}E^{\tr}\Omega'$. Equivariance follows from the same formulas, which use only vector operations and pairings.
\end{proof}

\begin{proposition}\label{IIIp3:prop:adaptation}
Let $(S,v)$ be a cyclic symplectic pair over an $\F_q$-algebra $C$, and suppose the determinants $\Delta_s$ of its compressed moments are units. There is a regular construction of vectors $z_0,\ldots,z_{2m}$ and a symplectic frame $E$ such that, with
\[
 c_i=E^{-1}z_i,\qquad L=E^{-1}SE,
\]
one has
\begin{equation}\label{IIIp3:eq:adapted-recursion}
 z_0=v,\qquad c_0=\eps_0,\qquad c_{i+1}=L c_i^{(q)}\quad(0\leq i<2m).
\end{equation}
Here $\eps_0$ is the first standard vector in $C^{2m}$. If $\mathscr D_s$ denotes the leading Gram Pfaffian of the $z_i$, then
\begin{equation}\label{IIIp3:eq:adapted-pf}
 \mathscr D_s=\Delta_s\prod_{1\leq r<s}\mathscr D_r^{2(q-1)}.
\end{equation}
The construction commutes with isometries of cyclic pairs.
\end{proposition}

\begin{proof}
Start with $z_0=v$. When the $i$th column of its paired Gram--Schmidt frame has been formed, write
\[
 E_i=\sum_{j=0}^i r_{ji}z_j,
 \qquad
 r_{ii}=\begin{cases}1&i=2r,\\h_r^{-1}&i=2r+1.\end{cases}
\]
Define the next vector by
\begin{equation}\label{IIIp3:eq:reverse-recursion}
 z_{i+1}=r_{ii}^{-q}
   \left(SE_i-\sum_{j<i}r_{ji}^{q}z_{j+1}\right).
\end{equation}
We verify that every step is defined on exactly the stated open set.

For $0\leq i<2m$, induction expresses $z_i$ in the first $i+1$ vectors of the ordinary Krylov basis, with leading coefficient $\kappa_i$. In a step with $i<2m-1$, the summation in \eqref{IIIp3:eq:reverse-recursion} has degree at most $i$ in this list. Consequently
\[
 \kappa_{i+1}=\kappa_i r_{ii}^{1-q}.
\]
After each completed pair this gives
\begin{equation}\label{IIIp3:eq:kappa}
 \kappa_{2r}=\kappa_{2r+1}=\mathscr D_r^{q-1}
 \quad(0\leq r<m),\qquad \mathscr D_0=1.
\end{equation}
Indeed, the even step preserves $\kappa$, and the odd step multiplies it by
$h_r^{q-1}=(\mathscr D_{r+1}/\mathscr D_r)^{q-1}$.
Pfaffian congruence for the triangular change from the ordinary Krylov list, followed by \eqref{IIIp3:eq:pf-hankel}, gives
\[
 \mathscr D_s=\Delta_s\prod_{i=0}^{2s-1}\kappa_i
             =\Delta_s\prod_{r=1}^{s-1}\mathscr D_r^{2(q-1)}.
\]
The induction can be performed before any new division: from $z_0,\ldots,z_{2r}$, the even column has diagonal coefficient $1$, so \eqref{IIIp3:eq:reverse-recursion} produces $z_{2r+1}$. The last display then makes $\mathscr D_{r+1}$ a unit, allowing the division by $h_r$ in the odd column. The next even vector is then defined. This proves \eqref{IIIp3:eq:kappa}, \eqref{IIIp3:eq:adapted-pf}, and regularity through the last step. All denominators are monomials in the $\Delta_s$.

Let $T=(r_{ji})_{0\leq j,i<2m}$ be the triangular coefficient matrix, and let $Z=(z_0,\ldots,z_{2m-1})$. Thus $E=ZT$ and
$C_0:=(c_0,\ldots,c_{2m-1})=T^{-1}$. Equation~\eqref{IIIp3:eq:reverse-recursion}, multiplied by $E^{-1}$, gives the matrix identity
\[
 L=(c_1,\ldots,c_{2m})T^{(q)}.
\]
Right multiplication by $C_0^{(q)}=(T^{(q)})^{-1}$ proves
$(c_1,\ldots,c_{2m})=LC_0^{(q)}$, which is \eqref{IIIp3:eq:adapted-recursion}.
The first frame column is $z_0$, giving $c_0=\eps_0$.
Every coefficient $r_{ji}$ is obtained from pairings. An isometry of cyclic pairs preserves these coefficients and carries each successive $z_i,E_i$ to its counterpart. This proves equivariance.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{IIIp3:thm:sp}]
First take $x\in U_m$ over any $k$-algebra. Lemma~\ref{IIIp3:lem:gs} gives its regular frame $E(x)\in\Sp_{2m}$. Since the standard form is defined over $\F_q$, the matrix
$S(x)=E(x)^{(q)}E(x)^{-1}$ is symplectic. Its first column relation gives $S(x)x=x^{(q)}$. If $E_i=\sum_{j\leq i}r_{ji}z_j$ for the actual Frobenius chain, then
\begin{equation}\label{IIIp3:eq:forward-frame}
 S(x)E_i=E_i^{(q)}=\sum_{j\leq i}r_{ji}^{q}z_{j+1}.
\end{equation}
Solving this relation for $z_{i+1}$ is precisely \eqref{IIIp3:eq:reverse-recursion}. As in the leading-coefficient induction above, the actual Frobenius chain is triangular in the ordinary Krylov list with diagonal
$\kappa_{2r}=\kappa_{2r+1}=D_r^{q-1}$. These are units, and the Frobenius chain is a basis because $D_m$ is a unit. Hence $x$ is cyclic for $S(x)$.

Lemma~\ref{IIIp3:lem:compression} now defines $A_x,B_x$ and $H_x$. Their coefficients are regular: $S(x)$ is regular, and the reciprocal coefficient transformations in \eqref{IIIp3:eq:compression} are polynomial with diagonal entries $1$. The same triangular change of frame gives
\[
 D_s=\Delta_s\prod_{r<s}D_r^{2(q-1)}.
\]
Therefore every $\Delta_s$ is a unit and $H_x\in W_m$. If $\gamma\in G_q$, the Frobenius chain of $\gamma x$ is $\gamma$ times the chain of $x$. Equivariance in Lemma~\ref{IIIp3:lem:gs} gives $E(\gamma x)=\gamma E(x)$ and $S(\gamma x)=\gamma S(x)\gamma^{-1}$, so $H_{\gamma x}=H_x$.

For the inverse construction, take the universal $H\in W_m$ and its block realization \eqref{IIIp3:eq:block-pair}. Apply Proposition~\ref{IIIp3:prop:adaptation} on the alternating module with form $\Omega_D$. Its frame $E$ identifies that module with the standard symplectic module; hence
\[
 L(H)=E^{-1}S_0E\in\Sp_{2m}(\mathcal O(W_m)).
\]
The map $L$ is regular. It is independent of the chosen realization: Lemma~\ref{IIIp3:lem:compression} gives the unique isometry of any two cyclic realizations with the same $A,B$, and Proposition~\ref{IIIp3:prop:adaptation} makes their adapted frames correspond. Conjugating both $S$ and its frame leaves $E^{-1}SE$ unchanged.

The Lang morphism
\[
\mathcal L:\Sp_{2m}\longrightarrow\Sp_{2m},\qquad g\longmapsto g^{-1}g^{(q)}
\]
is a finite \'etale torsor for left multiplication by the constant group $G_q$ \cite{IIIp3:Lang}. Here the split symplectic group is smooth and connected; the differential of Frobenius is zero, so the differential of the Lang map is invertible. Surjectivity is Lang's theorem. The torsor identity holds as an identity of schemes: the map
\[
 G_q\times\Sp_{2m}\longrightarrow
 \Sp_{2m}\times_{\mathcal L,\,\Sp_{2m},\,\mathcal L}\Sp_{2m},
 \qquad(\gamma,g)\longmapsto(g,\gamma g)
\]
has inverse $(g,g')\mapsto(g'g^{-1},g)$. Indeed, equality of the two Lang images is equivalent to $(g'g^{-1})^{(q)}=g'g^{-1}$. The fixed scheme of entrywise Frobenius is the constant group $G_q$, since $z^q-z$ has its distinct roots in $\F_q$. Thus the surjective \'etale Lang map is a $G_q$-torsor; finite \'etaleness follows by descent from the finite constant group. Pull it back along $L$ and denote the resulting torsor by $T_L$.

On $T_L$, there is a universal symplectic matrix $g$ satisfying $g^{(q)}=gL(H)$. With the adapted coordinates $c_i$ of Proposition~\ref{IIIp3:prop:adaptation}, set $x=g\eps_0$. Induction using \eqref{IIIp3:eq:adapted-recursion} yields
\[
 x^{(q^i)}=g c_i\qquad(0\leq i\leq2m).
\]
The paired Gram--Schmidt frame of $(c_i)$ is the identity, because $c_i=E^{-1}z_i$. Its leading Gram Pfaffians are units by \eqref{IIIp3:eq:adapted-pf}. Equivariance gives
\[
 x\in U_m,\qquad E(x)=g,\qquad
 S(x)=g L(H)g^{-1},\qquad H_x=H.
\]
This defines $\Psi:T_L\to U_m$, $(H,g)\mapsto g\eps_0$.

Conversely, for an actual $x\in U_m$, relation~\eqref{IIIp3:eq:forward-frame} shows that reverse adaptation recovers its original Frobenius chain, column by column. The realization-independence of $L$ then gives
\[
 L(H_x)=E(x)^{-1}S(x)E(x)=E(x)^{-1}E(x)^{(q)}.
\]
Thus $\Phi(x)=(H_x,E(x))$ is a morphism $U_m\to T_L$. The displayed identities give
$\Psi\Phi(x)=E(x)\eps_0=x$ and $\Phi\Psi(H,g)=(H,g)$. All formulas are identities over the coordinate rings, and therefore remain identities after arbitrary base change. They prove \eqref{IIIp3:eq:main-torsor} with its left $G_q$-action.

Faithfully flat descent along the torsor identifies its invariant coordinate ring with $\mathcal O(W_m)$. Localization by the invariant $D_1\cdots D_m$ commutes with taking invariants: if a fraction with this denominator is fixed, its numerator is fixed, since the polynomial ring is a domain. Hence
\[
 \mathcal O(U_m)^{G_q}=k[V]^{G_q}[(D_1\cdots D_m)^{-1}]
                      \simeq\mathcal O(W_m).
\]
Lemma~\ref{IIIp3:lem:jacobi} proves \eqref{IIIp3:eq:main-ring}. Finally, solve the triangular monomial recurrence \eqref{IIIp3:eq:main-pf} successively. If $c=2(q-1)$, the exponent of $\Delta_j$ in $D_s$ is $c(1+c)^{s-1-j}$ for $j<s$: it is $c$ at $s=j+1$, and the recurrence multiplies the running sum by $1+c$. Since $1+c=2q-1$, this is the closed formula in \eqref{IIIp3:eq:main-pf}.
\end{proof}

\begin{example}\label{IIIp3:ex:sp2}
For $m=1$, put $a=\pair{x}{x^{(q)}}$ and $\xi_2=\pair{x}{x^{(q^2)}}$. Then
\[
 E=(x,x^{(q)}/a),\qquad
 Sx=x^{(q)},\qquad S^2x=a^{1-q}x^{(q^2)}.
\]
Consequently $H(t)=a/(t-\alpha_0)$ with $\alpha_0=\xi_2/a^q$. The quotient ring is $k[a^{\pm1},\alpha_0]$, and $\rho=\alpha_0$ is the polynomial frozen coordinate. For $m=2$, the leading determinant formulas give
\[
 D_1=a,\qquad \Delta_2=a^2\beta_1,\qquad D_2=a^{2q}\beta_1.
\]
The single cluster exchange is $\alpha_0\alpha_1=\rho+\beta_1$.
\end{example}

\section{The continuant cluster structure}\label{IIIp3:sec:continuant}

This section proves Corollary~\ref{IIIp3:cor:sp-cluster}. The continuant model is the classical type-$A$ model of \cite{IIIp3:FZ2,IIIp3:Dupont}; we give its full coefficient calculation for the Jacobi ring \(R_m\).

\subsection{Mutation and the coefficient ring}
We use exchange matrices with mutable rows. An extended seed consists of an algebraically independent tuple
\[
 (x_1,\ldots,x_N,f_1,\ldots,f_s)
\]
over \(k\), together with an integer matrix
\(\widetilde B=(b_{ij})\) having \(N\) rows and \(N+s\) columns and a skew-symmetric principal \(N\times N\) part. The \(x_i\) are mutable and the \(f_j\) are frozen. In products indexed by all columns, put \(x_{N+j}=f_j\) for \(1\leq j\leq s\). For an integer \(r\), write \([r]_+=\max(r,0)\). Mutation at a mutable index \(k\) with nonzero exchange numerator replaces \(x_k\) by
\begin{equation}\label{IIIp3:cl:exchange}
 x_k'=\frac{\prod_j x_j^{[b_{kj}]_+}
                   +\prod_j x_j^{[-b_{kj}]_+}}{x_k},
\end{equation}
where the extended index \(j\) includes the frozen variables. It changes the matrix by
\begin{equation}\label{IIIp3:cl:matrix-mutation}
 b_{ij}'=
 \begin{cases}
 -b_{ij},&i=k\ \text{or}\ j=k,\\
 b_{ij}+[b_{ik}]_+[b_{kj}]_+
             -[-b_{ik}]_+[-b_{kj}]_+,&i\ne k,\ j\ne k.
 \end{cases}
\end{equation}
Every other variable remains fixed. All exponents in these formulas are integers.

Fix a coefficient ring \(C\) obtained from \(k[f_1,\ldots,f_s]\) by inverting a specified subset of the \(f_j\). The cluster algebra is the \(C\)-algebra generated by all mutable variables obtained by mutation. With the same coefficient convention, its upper cluster algebra is
\begin{equation}\label{IIIp3:cl:upper-definition}
 \U=\bigcap_{\mathbf x}C[x_1^{\pm1},\ldots,x_N^{\pm1}]
\end{equation}
inside the ambient rational function field, where the intersection runs over all seeds. The Laurent phenomenon with polynomial frozen coefficients, in the form of \cite[Proposition~11.2]{IIIp3:FZ2}, gives \(\A\subseteq\U\). We check its application to our coefficient ring below.

Assume first that \(m\geq2\), and put \(N=m-1\). For a consecutive principal submatrix of \(J\), set
\[
 K_{r,s}=\det J_{[r,s]}\quad(0\leq r\leq s\leq N),
 \qquad K_{r,r-1}=1,\qquad K_{r,r-2}=0.
\]
Expansion at the last or first row gives the two recurrences
\begin{equation}\label{IIIp3:cl:continuant}
 K_{r,s}=\alpha_sK_{r,s-1}-\beta_sK_{r,s-2}
         =\alpha_rK_{r+1,s}-\beta_{r+1}K_{r+2,s}
\end{equation}
for intervals of length at least two, with \(K_{r,r}=\alpha_r\).
Define
\begin{equation}\label{IIIp3:cl:initial-variables}
 d_i=K_{0,i-1}\quad(1\leq i\leq m),\qquad
 d_0=1,\qquad \rho=d_m.
\end{equation}
Our coefficient ring is
\begin{equation}\label{IIIp3:cl:coefficient-ring}
 C=k[a^{\pm1},\beta_1^{\pm1},\ldots,\beta_N^{\pm1},\rho].
\end{equation}
In particular, \(\rho\) is a polynomial generator of \(C\).

Take the mutable tuple \((d_1,\ldots,d_N)\). Its extended matrix is given by
\begin{equation}\label{IIIp3:cl:initial-matrix}
 \begin{aligned}
 b_{i,d_{i+1}}&=1 &&(1\leq i<N),\\
 b_{i,d_{i-1}}&=-1 &&(2\leq i\leq N),\\
 b_{i,\beta_j}&=-\delta_{ij} &&(1\leq i,j\leq N),\\
 b_{i,\rho}&=\delta_{iN},\qquad b_{i,a}=0 &&(1\leq i\leq N).
 \end{aligned}
\end{equation}
All other entries are zero.
Thus its principal part is the linearly oriented \(A_N\) matrix.

\begin{lemma}\label{IIIp3:cl:seed-and-generation}
The extended variables \(d_1,\ldots,d_N,a,\beta_1,\ldots,\beta_N,\rho\) are algebraically independent over \(k\) and generate \(\Frac(R_m)\). The initial exchanges are
\begin{equation}\label{IIIp3:cl:initial-exchanges}
 d_i d_i'=d_{i+1}+\beta_i d_{i-1}\qquad(1\leq i\leq N),
\end{equation}
where \(d_m=\rho\), and \(d_i'=\alpha_i\). Consequently \(R_m\subseteq\A\).
\end{lemma}

\begin{proof}
The recurrence \eqref{IIIp3:cl:continuant} gives
\[
 \alpha_0=d_1,\qquad
 \alpha_i=\frac{d_{i+1}+\beta_i d_{i-1}}{d_i}
       \quad(1\leq i\leq N).
\]
These formulas show equality of the fields generated by the extended variables and by \(a,\beta_1,\ldots,\beta_N,\alpha_0,\ldots,\alpha_N\). Both tuples have \(2m\) elements, and the second tuple is algebraically independent. Hence the extended variables are a transcendence basis as well. The displayed field calculation uses the inverses of \(d_i\) only to establish the ambient field.

Applying \eqref{IIIp3:cl:exchange} to \eqref{IIIp3:cl:initial-matrix} gives \eqref{IIIp3:cl:initial-exchanges}. The recurrence then identifies the replaced variable with \(\alpha_i\). Together with \(d_1=\alpha_0\), the initial variables and their individual one-step mutations contain every polynomial generator of \(R_m\). The remaining generators \(a^{\pm1},\beta_i^{\pm1}\) are in \(C\). This proves the last assertion.
\end{proof}

\subsection{All mutations as polygon flips}
Use a polygon with vertices \(0,1,\ldots,m+1\), in this cyclic order. An arc means a boundary edge or a diagonal. For two-dimensional column vectors define
\begin{equation}\label{IIIp3:cl:polygon-vectors}
 v_0=\binom10,\qquad v_1=\binom01,\qquad
 v_{i+1}=\alpha_{i-1}v_i-\beta_{i-1}v_{i-1}
       \quad(1\leq i\leq m),
\end{equation}
where \(\beta_0=1\). Put
\[
 \gamma_0=\gamma_1=1,\qquad
 \gamma_i=\prod_{r=1}^{i-1}\beta_r\quad(2\leq i\leq m).
\]
For an arc with endpoints \(i<j\), let
\begin{equation}\label{IIIp3:cl:arc-functions}
 p_{ij}=\det(v_i,v_j),\qquad X_{ij}=\gamma_i^{-1}p_{ij}.
\end{equation}
Taking adjacent determinants in \eqref{IIIp3:cl:polygon-vectors} gives
\[
 p_{i,i+1}=\beta_{i-1}p_{i-1,i}=\gamma_i\quad(i\geq1),
 \qquad p_{0,1}=1.
\]
For fixed \(i\), the recurrence in \(j\) for \(p_{ij}\), starting with \(p_{ii}=0\) and \(p_{i,i+1}=\gamma_i\), is the recurrence \eqref{IIIp3:cl:continuant}. Hence
\begin{equation}\label{IIIp3:cl:arc-continuant}
 p_{ij}=\gamma_iK_{i,j-2},\qquad X_{ij}=K_{i,j-2}.
\end{equation}
This includes the empty-interval convention on short boundary edges. Thus
\[
 X_{i,i+1}=1,\qquad X_{0,m+1}=\rho.
\]
The determinant identity for four two-dimensional columns is
\[
 p_{ac}p_{bd}=p_{ad}p_{bc}+p_{ab}p_{cd}
       \qquad(a<b<c<d).
\]
For example, it follows by writing the third and fourth columns in the basis formed by the first two when their determinant is invertible, clearing that determinant, and obtaining a polynomial identity in all eight entries. Substituting \eqref{IIIp3:cl:arc-functions} gives
\begin{equation}\label{IIIp3:cl:normalized-plucker}
 X_{ac}X_{bd}=X_{ad}X_{bc}
        +\left(\prod_{r=b}^{c-1}\beta_r\right)X_{ab}X_{cd}.
\end{equation}

We next verify that these identities give every matrix mutation with the frozen columns in \eqref{IIIp3:cl:initial-matrix}.

\begin{lemma}\label{IIIp3:cl:polygon-matrix}
Let \(T\) be a triangulation. For each triangle with vertices \(i<j<k\), add the entries
\[
 B_{ij,ik}=B_{ik,jk}=B_{jk,ij}=1
\]
and their skew-symmetric negatives. Summing over triangles gives an integer skew-symmetric matrix on all arcs of \(T\). Retain the rows indexed by diagonals and the columns indexed by all arcs. A flip changes this rectangular matrix by \eqref{IIIp3:cl:matrix-mutation}, with the label of the flipped diagonal retained.
\end{lemma}

\begin{proof}
It suffices to compute the contribution of the two triangles meeting the flipped diagonal. For a quadrilateral \(a<b<c<d\), denote its sides by
\[
 A=ab,\qquad B=bc,\qquad C_1=cd,\qquad D=ad
\]
and its diagonal by \(K=ac\). The two triangles contribute
\[
 B_{A,K}=B_{K,B}=B_{B,A}=1,\qquad
 B_{K,D}=B_{D,C_1}=B_{C_1,K}=1.
\]
Mutation reverses the entries incident to \(K\). Among the side entries, the product terms in \eqref{IIIp3:cl:matrix-mutation} add \(1\) to \(B_{A,B}\) and \(B_{C_1,D}\), cancelling their old values \(-1\); they add \(1\) to \(B_{A,D}\) and \(B_{C_1,B}\). The other side entries remain unchanged, and the reverse entries are their negatives. These are exactly the contributions of the triangles \((a,b,d)\) and \((b,c,d)\), with diagonal \(K'=bd\). All other triangles are unchanged. This verifies the entries with mutable rows, including the boundary columns.
\end{proof}

For an arc \(e=(i,j)\), \(i<j\), define its weight vector \(w(e)\in\Z^N\) by
\begin{equation}\label{IIIp3:cl:arc-weight}
 w(e)_r=
 \begin{cases}1&r<i,\\0&r\geq i,\end{cases}
 \qquad 1\leq r\leq N.
\end{equation}
Then \(p_e=\beta^{w(e)}X_e\), where
\(\beta^u=\prod_{r=1}^N\beta_r^{u_r}\).
The weights satisfy the coordinatewise identity
\begin{equation}\label{IIIp3:cl:tropical}
 w(ac)+w(bd)=
 \min\{w(ad)+w(bc),\,w(ab)+w(cd)\}\quad(a<b<c<d).
\end{equation}
Indeed, the weight of \((i,j)\) depends only on \(i\) and increases coordinatewise with \(i\). The first vector on the right and the vector on the left both equal \(w(ac)+w(bc)\); replacing \(w(bc)\) by \(w(cd)\) can only increase its coordinates.

\begin{lemma}\label{IIIp3:cl:frozen-columns}
For a triangulation \(T\) with polygon matrix \(B(T)\), define the row vectors
\begin{equation}\label{IIIp3:cl:coefficient-weights}
 s_e^\pm=\sum_f[\pm B(T)_{ef}]_+w(f),\qquad
 \Gamma_e=s_e^+-s_e^-=\sum_fB(T)_{ef}w(f),
\end{equation}
where \(e\) is a diagonal and \(f\) runs over all arcs of \(T\). The normalized arc functions \(X_e\) have extended matrix consisting of the diagonal columns of \(B(T)\), its column for the long boundary edge \((0,m+1)\), the \(N\) columns of \(\Gamma\), and a zero column for \(a\). These columns obey \eqref{IIIp3:cl:matrix-mutation}. At the fan based at \(0\), this is the matrix \eqref{IIIp3:cl:initial-matrix}.
\end{lemma}

\begin{proof}
For a flip \(e\leftrightarrow e'\), the two monomials in the unnormalized exchange have weight sums \(s_e^+\) and \(s_e^-\). Equation~\eqref{IIIp3:cl:tropical} says
\[
 w(e)+w(e')=\min(s_e^+,s_e^-).
\]
Dividing the exchange by \(\beta^{w(e)+w(e')}\) therefore makes the two coefficient exponent vectors
\[
 s_e^\pm-\min(s_e^+,s_e^-)=[\pm\Gamma_e]_+.
\]
The short boundary variables become \(1\). The long boundary variable is \(\rho\), has weight zero, and retains its polygon matrix column. This proves the asserted exchange polynomials.

We verify their coefficient matrix mutation as well. Suppose the label \(k\) is flipped and write \(w_k,w_k'\) for its old and new weights. For \(i\ne k\), substitute \eqref{IIIp3:cl:matrix-mutation} into the sum defining \(\Gamma_i'\), separating the column \(k\). This gives
\begin{align*}
 \Gamma_i'
 &=\Gamma_i-B_{ik}(w_k+w_k')
       +[B_{ik}]_+s_k^+-[-B_{ik}]_+s_k^-\\
 &=\Gamma_i+[B_{ik}]_+\Gamma_k
       +B_{ik}(s_k^--w_k-w_k')\\
 &=\Gamma_i+[B_{ik}]_+\Gamma_k+B_{ik}[-\Gamma_k]_+\\
 &=\Gamma_i+[B_{ik}]_+[\Gamma_k]_+
                  -[-B_{ik}]_+[-\Gamma_k]_+ .
\end{align*}
The third line uses \(w_k+w_k'=\min(s_k^+,s_k^-)\), and the last line uses \(B_{ik}=[B_{ik}]_+-[-B_{ik}]_+\). Positive parts are taken coordinatewise. The reversed row gives \(\Gamma_k'=-\Gamma_k\). These are exactly the mutation formulas for every frozen \(\beta_r\) column. The long-edge column obeys the same rule by Lemma~\ref{IIIp3:cl:polygon-matrix}, and the zero column for \(a\) stays zero.

At the fan based at \(0\), its diagonals are \((0,i+1)\), \(1\leq i\leq N\). The quadrilateral at this diagonal has vertices \((0,i,i+1,i+2)\). The positive polygon monomial is \(X_{0,i+2}X_{i,i+1}\), and the negative one is \(X_{0,i}X_{i+1,i+2}\). Their weight difference is
\[
 w(i,i+1)-w(i+1,i+2)=-\eps_i
\]
in \(\Z^N\), where \(\eps_i\) is its \(i\)th standard basis vector. Thus \(\Gamma_i=-\eps_i\), as required for the \(\beta\) columns. The only occurrence of the long edge is in the positive monomial of the last row. The remaining diagonal entries are \(b_{i,i+1}=1\) and \(b_{i,i-1}=-1\), proving \eqref{IIIp3:cl:initial-matrix}.
\end{proof}

\begin{proposition}\label{IIIp3:cl:all-cluster-variables}
The mutable variables of the seed \eqref{IIIp3:cl:initial-matrix} are exactly
\begin{equation}\label{IIIp3:cl:all-continuants}
 K_{r,s}\qquad
 0\leq r\leq s\leq N,\qquad (r,s)\ne(0,N).
\end{equation}
In particular, \(\A=R_m\).
\end{proposition}

\begin{proof}
Each mutation flips the corresponding diagonal. Lemmas~\ref{IIIp3:cl:polygon-matrix} and \ref{IIIp3:cl:frozen-columns}, starting from Lemma~\ref{IIIp3:cl:seed-and-generation}, identify both its variable and its full extended matrix with the normalized polygon model. Induction on the length of a mutation sequence therefore gives \(X_{ij}=K_{i,j-2}\) at every diagonal in every seed.

Every diagonal belongs to a triangulation. The flip graph of triangulations is connected. Indeed, if a triangulation is not the fan at \(0\), the union of its triangles incident to \(0\) has an internal boundary side \(ac\). On one side of \(ac\) lies a triangle \(0ac\), and on the other lies a triangle \(abc\). Flipping \(ac\) replaces it by \(0b\), increasing the number of diagonals incident to \(0\). Repeating this step produces the fan. Reversing these flips reaches the given triangulation from that fan. Thus every polygon diagonal occurs in a reachable seed.

The diagonals \((i,j)\) are precisely the nonempty intervals \([i,j-2]\) other than the full interval \([0,N]\). This proves \eqref{IIIp3:cl:all-continuants}. The highest-degree monomial in the \(\alpha\) variables of \(K_{r,s}\) is \(\prod_{i=r}^s\alpha_i\), with coefficient \(1\); every other determinant term uses at least one lower- or upper-diagonal entry and has lower total \(\alpha\)-degree. This proves that the listed variables are distinct and nonzero over every field. They all lie in \(R_m\), giving \(\A\subseteq R_m\). The reverse inclusion was proved in Lemma~\ref{IIIp3:cl:seed-and-generation}.
\end{proof}

\subsection{The upper cluster algebra}
We use two fans to control denominators.

\begin{lemma}\label{IIIp3:cl:two-fans}
The successive mutations at \(1,2,\ldots,N\) replace the initial fan by the fan at vertex \(1\). Its variables are
\[
 e_i=K_{1,i}\qquad(1\leq i\leq N).
\]
They satisfy
\begin{equation}\label{IIIp3:cl:wronskian}
 d_i e_i=e_{i-1}d_{i+1}+\prod_{r=1}^i\beta_r
          \qquad(1\leq i\leq N),
 \qquad e_0=1,\quad d_m=\rho.
\end{equation}
Moreover,
\begin{equation}\label{IIIp3:cl:localization-intersection}
 R_m[(d_1\cdots d_N)^{-1}]
 \ \cap\
 R_m[(e_1\cdots e_N)^{-1}]
 =R_m
\end{equation}
inside \(\Frac(R_m)\).
\end{lemma}

\begin{proof}
Before the \(i\)th flip, the quadrilateral around \((0,i+1)\) has vertices \((0,1,i+1,i+2)\). Its new diagonal is \((1,i+2)\), with function \(K_{1,i}\). This proves the fan assertion and gives \eqref{IIIp3:cl:wronskian} from \eqref{IIIp3:cl:normalized-plucker}. The same identity follows directly from \eqref{IIIp3:cl:continuant}: if
\[
 W_i=d_i e_i-e_{i-1}d_{i+1},
\]
then substitution of the recurrences at the right endpoint gives \(W_i=\beta_iW_{i-1}\), starting with \(W_1=\beta_1\).

The ring
\[
 R_0=k[a^{\pm1},\beta_1^{\pm1},\ldots,\beta_N^{\pm1},
                        \alpha_1,\ldots,\alpha_N]
\]
is a UFD, and \(R_m=R_0[\alpha_0]\). Consecutive tail continuants are coprime in \(R_0\). Indeed, the second recurrence in \eqref{IIIp3:cl:continuant} and the fact that \(\beta_{r+1}\) is a unit give
\[
 \gcd(K_{r,s},K_{r+1,s})
  =\gcd(K_{r+1,s},K_{r+2,s}).
\]
Iterating reaches the pair \(K_{s,s}=\alpha_s\), \(K_{s+1,s}=1\). Hence the gcd is \(1\).

For \(i\geq2\), expansion at the first row gives
\[
 d_i=\alpha_0K_{1,i-1}-\beta_1K_{2,i-1}.
\]
The two coefficients are coprime in \(R_0\), so this is a primitive polynomial of degree one in \(\alpha_0\). It is irreducible over \(\Frac(R_0)\), hence irreducible in \(R_m\) by Gauss's lemma. The same conclusion for \(d_1=\alpha_0\) is immediate. Each \(e_j\) is a nonzero element of \(R_0\). A polynomial of positive \(\alpha_0\)-degree cannot divide it in \(R_0[\alpha_0]\). Thus the products \(d_1\cdots d_N\) and \(e_1\cdots e_N\) are coprime in the UFD \(R_m\).

Take an element of the intersection in \eqref{IIIp3:cl:localization-intersection} and write it as a reduced fraction in \(R_m\). Membership in the first localization makes every prime factor of its denominator divide \(d_1\cdots d_N\); membership in the second makes that factor divide \(e_1\cdots e_N\). Coprimality forces the denominator to be a unit. This proves \eqref{IIIp3:cl:localization-intersection}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{IIIp3:cor:sp-cluster}]
For \(m\geq2\), the polynomial-coefficient Laurent theorem of \cite[Proposition~11.2]{IIIp3:FZ2} applies first to the universal seed over \(\Z\) with coefficient generators \(\beta_1,\ldots,\beta_N,\rho\). Every exchange coefficient is a monomial with nonnegative exponents in these generators; the initial coefficients include each \(\beta_i\) and \(\rho\) individually. Thus the ground ring in that theorem is \(\Z[\beta_1,\ldots,\beta_N,\rho]\). Invert the \(\beta_i\), adjoin the independent variable \(a^{\pm1}\), and pass to \(k\). The determinant formulas \eqref{IIIp3:cl:all-continuants} ensure that every denominator variable specializes to a nonzero polynomial: its leading \(\alpha\)-monomial has coefficient \(1\). Therefore the integral Laurent identities remain valid in the rational function field over \(k\). This proves
\[
 \A\subseteq\bigcap_{\mathbf x}C[x_1^{\pm1},\ldots,x_N^{\pm1}]=\U
\]
with the exact coefficient ring \eqref{IIIp3:cl:coefficient-ring}.

An element of \(\U\) belongs in particular to the Laurent rings of the two fans in Lemma~\ref{IIIp3:cl:two-fans}. Since \(C\subset R_m\), these Laurent rings are contained respectively in the two localizations in \eqref{IIIp3:cl:localization-intersection}. That lemma gives \(\U\subseteq R_m\). Proposition~\ref{IIIp3:cl:all-cluster-variables} consequently yields
\[
 \A=\U=R_m.
\]
The principal exchange matrix \eqref{IIIp3:cl:initial-matrix} is of type \(A_N\). Equivalently, the mutable variables correspond to the diagonals of an \((N+3)\)-gon and number \(N(N+3)/2\), as in the finite-type classification \cite{IIIp3:FZ2}.

For \(m=1\), put \(\rho=\alpha_0\) and take the empty mutable seed over \(k[a^{\pm1},\rho]\). Its cluster algebra and upper cluster algebra both equal that coefficient ring. Combining these statements with the quotient identification in Theorem~\ref{IIIp3:thm:sp} proves the corollary for every \(m\). In all cases the affine scheme \(\Spec R_m\) retains its divisor \(\rho=0\), since \eqref{IIIp3:cl:coefficient-ring} includes \(\rho\) polynomially.
\end{proof}

\section{Linear and special linear quotients}\label{IIIp3:sec:linear}

We give a characteristic-free realization of the Weyl--Hankel cluster
structure on a vector--covector quotient.  The invariant-ring localization
is the one in Chen--Wehlau \cite[Proposition~9]{IIIp3:CW}; the cluster model and
its Hankel seed are due to Gekhtman--Shapiro--Vainshtein
\cite[Theorem~5.1(ii)]{IIIp3:GSV}.  We include the algebraic proofs with the
normalizations used here.

\subsection{The Moore open set}

Let \(k\supseteq\F_q\) be a field, let \(n\geq2\), and let
\(G=\GL_n(\F_q)\) act on column vectors by
\[
g(x,y)=(gx,g^{-\mathsf T}y).
\]
Write \(k[x,y]=k[x_1,\ldots,x_n,y_1,\ldots,y_n]\), and put
\begin{equation}\label{IIIp3:gl:moore}
 X=(x,x^{(q)},\ldots,x^{(q^{n-1})}),\qquad
 D_M=\det X,\qquad T=X^{(q)}X^{-1}.
\end{equation}
The entries of \(T\) are regular on \(D_M\ne0\).
The Moore determinant is a nonzero polynomial: in its determinant
expansion the diagonal monomial \(\prod_{i=1}^n x_i^{q^{i-1}}\)
occurs exactly once, with coefficient \(1\), since the exponents
\(1,q,\ldots,q^{n-1}\) are distinct.
There are unique \(a_0,\ldots,a_{n-1}\) such that
\begin{equation}\label{IIIp3:gl:additive-relation}
 x^{(q^n)}+\sum_{i=0}^{n-1}a_i x^{(q^i)}=0.
\end{equation}
In the basis \(X\), the operator \(T\) has ones immediately below its
diagonal and last column \(-(a_0,\ldots,a_{n-1})^{\mathsf T}\).  Consequently
\begin{equation}\label{IIIp3:gl:characteristic}
 P(\lambda)=\det(\lambda I-T)
   =\lambda^n+\sum_{i=0}^{n-1}a_i\lambda^i,
 \qquad (-1)^na_0=\det T=D_M^{q-1}.
\end{equation}

\begin{proposition}\label{IIIp3:gl:moore-ring}
The elements \(a_0,\ldots,a_{n-1}\) are polynomial invariants and are
algebraically independent.  If
\(u_i=y^{\mathsf T}x^{(q^i)}\) for \(0\leq i<n\), then
\begin{equation}\label{IIIp3:gl:localized-invariants}
 k[x,y]^G[(D_M^{q-1})^{-1}]
 =k[a_0^{\pm1},a_1,\ldots,a_{n-1},u_0,\ldots,u_{n-1}].
\end{equation}
\end{proposition}

\begin{proof}
Put \(K=k(a_0,\ldots,a_{n-1})\subseteq F=k(x_1,\ldots,x_n)\).
The polynomial
\[
 L(z)=z^{q^n}+\sum_{i=0}^{n-1}a_i z^{q^i}
\]
has derivative \(a_0\ne0\).  Equation \eqref{IIIp3:gl:additive-relation}
shows that its roots contain the \(\F_q\)-span of \(x_1,\ldots,x_n\).
These elements are \(\F_q\)-linearly independent, so this span contains
\(q^n\) elements and is the entire root set.  Hence
\[
 L(z)=\prod_{c\in\F_q^n}(z-c_1x_1-\cdots-c_nx_n).
\]
In particular its coefficients \(a_i\) belong to \(k[x]\), and \(F\) is
its splitting field over \(K\).
Every \(K\)-automorphism of \(F\) permutes its roots and takes the ordered
\(\F_q\)-basis \(x_1,\ldots,x_n\) to another such basis.
Conversely, every element of \(\GL_n(\F_q)\) fixes the coefficients of
this product.  The Galois group is therefore \(G\), and \(F^G=K\).
Since \(F/K\) is finite, \(K\) has transcendence degree \(n\); thus its
\(n\) displayed generators are algebraically independent.
This is the usual splitting-field description of the Dickson invariants
\cite{IIIp3:Dickson}.

Let
\[
 C=k[a_0^{\pm1},a_1,\ldots,a_{n-1}],
 \qquad B=k[x,D_M^{-1}].
\]
Each \(x_j\) is integral over \(C\), by the equation \(L(x_j)=0\).
Moreover,
\[
 D_M^{-1}=\frac{D_M^{q-2}}{(-1)^na_0}\in C[x],
\]
so \(B=C[x]\) is integral over \(C\).
An element of \(B^G\) is integral over \(C\) and belongs to
\(\Frac(C)=K\).  The ring \(C\), being a localization of a polynomial
ring, is integrally closed.  It follows that \(B^G=C\).

The invertible change of variables
\[
 y^{\mathsf T}=(u_0,\ldots,u_{n-1})X^{-1}
\]
gives \(B[y]=B[u_0,\ldots,u_{n-1}]\).
The \(u_i\) are independent variables over \(B\), fixed by \(G\).
Comparing their polynomial coefficients gives
\[
 (B[y])^G=B^G[u_0,\ldots,u_{n-1}]=C[u_0,\ldots,u_{n-1}].
\]
Finally, localization at the invariant \(D_M^{q-1}\) commutes with
taking invariants: an invariant fraction with this denominator has
invariant numerator.  Inverting \(D_M^{q-1}\) also inverts \(D_M\).
This proves \eqref{IIIp3:gl:localized-invariants}.
\end{proof}

Define the ordinary moments
\begin{equation}\label{IIIp3:gl:moments}
 m_s=y^{\mathsf T}T^s x\quad(s\in\mathbb Z).
\end{equation}
For \(0\leq s<n\), these moments equal \(u_s\).
All indices are subsequently governed by the ordinary linear recurrence
\begin{equation}\label{IIIp3:gl:recurrence}
 m_{s+n}+\sum_{i=0}^{n-1}a_i m_{s+i}=0.
\end{equation}
Forward recursion uses a monic leading coefficient, and backward
recursion uses the unit \(a_0\).
Thus the moments with nonnegative index are polynomial invariants.
For
\[
 \tau_{r,s}=\det(m_{s+i+j})_{0\leq i,j<r},\qquad
 \tau_{0,s}=1,\qquad \tau_{-1,s}=0,
\]
put \(F=\tau_{n,0}\) and \(Z=((-1)^na_0)^{-1}\).

\begin{proposition}\label{IIIp3:gl:weyl-quotient}
The map determined by
\[
 M(\lambda)=y^{\mathsf T}(\lambda I-T)^{-1}x
            =\frac{Q(\lambda)}{P(\lambda)}
\]
identifies
\begin{equation}\label{IIIp3:gl:quotient-scheme}
 \Spec k[x,y]^G[(D_M^{q-1}F)^{-1}]
\end{equation}
with the coefficient scheme of monic \(P\) of degree \(n\) and
\(\deg Q<n\), on which \(P(0)\) and \(\Res(P,Q)\) are units.
Its coordinate ring is
\begin{equation}\label{IIIp3:gl:R}
 R_k=k[a_0^{\pm1},a_1,\ldots,a_{n-1},
             m_0,\ldots,m_{n-1},F^{-1}].
\end{equation}
\end{proposition}

\begin{proof}
Expansion at infinity gives
\[
 M(\lambda)=\sum_{s\geq0}m_s\lambda^{-s-1}.
\]
Multiplication by \(P\), followed by \eqref{IIIp3:gl:recurrence}, cancels all
negative powers.  The coefficient of \(\lambda^{n-1-j}\) in \(Q\) is
\[
 m_j+a_{n-1}m_{j-1}+\cdots+a_{n-j}m_0
 \qquad(0\leq j<n),
\]
where the sum after \(m_j\) is empty for \(j=0\).
This is a triangular polynomial change of coordinates with diagonal
entries \(1\), and has a polynomial inverse by successive substitution.

The determinant identity
\begin{equation}\label{IIIp3:gl:resultant}
 F=(-1)^{n(n-1)/2}\Res(P,Q)
\end{equation}
fixes the remaining localization.  To prove it, first take independent
coefficients over \(\mathbb Z\), and pass to the characteristic-zero
splitting field where \(P\) has distinct roots
\(\lambda_1,\ldots,\lambda_n\).
Partial fractions give
\[
 m_s=\sum_{j=1}^n
       \frac{Q(\lambda_j)}{P'(\lambda_j)}\lambda_j^s.
\]
The Hankel matrix is a Vandermonde matrix times the diagonal matrix of
these weights times the transpose Vandermonde matrix.  Its determinant is
\[
 \frac{\prod_{i<j}(\lambda_j-\lambda_i)^2
                  \prod_jQ(\lambda_j)}
      {\prod_jP'(\lambda_j)}
 =(-1)^{n(n-1)/2}\prod_jQ(\lambda_j).
\]
Both sides of \eqref{IIIp3:gl:resultant} are polynomials with integer
coefficients in the universal coefficients of \(P,Q\).
Their equality in the generic splitting field therefore proves the
identity over \(\mathbb Z\) and after specialization to \(k\).
Now apply Proposition~\ref{IIIp3:gl:moore-ring} and the triangular coordinate
change above.
\end{proof}

\subsection{The Weyl--Hankel algebra over an arbitrary field}

In this subsection \(k\) is any field.  We start with independent
variables \(a_0,\ldots,a_{n-1},m_0,\ldots,m_{n-1}\), invert \(a_0\),
and use \eqref{IIIp3:gl:recurrence} to define all \(m_s\).
We retain \(R_k,F,Z,\tau_{r,s}\) from \eqref{IIIp3:gl:R}.
The same formulas also define \(R_{\mathbb Z}\).

Desnanot--Jacobi applied to an \((r+1)\)-row Hankel matrix gives
\begin{equation}\label{IIIp3:gl:DJ}
 \tau_{r,s}\tau_{r,s+2}
 =\tau_{r,s+1}^{\,2}+\tau_{r-1,s+2}\tau_{r+1,s}.
\end{equation}
The recurrence gives the further identities
\begin{equation}\label{IIIp3:gl:full-Hankel}
 \tau_{n,s}=FZ^{-s},\qquad \tau_{n+1,s}=0
 \qquad(s\in\mathbb Z).
\end{equation}
Indeed, the columns of a full Hankel matrix shift by the companion
matrix of \(P\), of determinant \((-1)^na_0=Z^{-1}\).
For \(n+1\) columns the recurrence supplies a linear dependence.
These arguments prove the identities over \(\mathbb Z\).

The ring has a second useful presentation:
\begin{equation}\label{IIIp3:gl:free-moment-model}
 R_k\simeq k[m_0,\ldots,m_{2n-1},
                      (\tau_{n,0}\tau_{n,1})^{-1}],
\end{equation}
with independent variables \(m_0,\ldots,m_{2n-1}\) on the right.
For completeness, solve
\[
 (m_{i+j})_{0\leq i,j<n}
 (a_0,\ldots,a_{n-1})^{\mathsf T}
 =-(m_n,\ldots,m_{2n-1})^{\mathsf T}.
\]
Cramer's rule uses only \(\tau_{n,0}^{-1}\).
If \(C\) is the resulting companion matrix, the matrix equation
\[
 (m_{i+j})_{i,j<n}C=(m_{i+j+1})_{i,j<n}
\]
shows that
\[
 (-1)^na_0=\frac{\tau_{n,1}}{\tau_{n,0}}.
\]
The constant coefficient is therefore a unit.
The first \(n\) recurrence equations reproduce successively the
prescribed moments \(m_n,\ldots,m_{2n-1}\).
This construction and the original recurrence are inverse ring maps,
proving \eqref{IIIp3:gl:free-moment-model}.

Put \(N=n-1\), and order an extended seed as
\begin{equation}\label{IIIp3:gl:seed}
 (A_1,B_1,\ldots,A_N,B_N,F,Z),\qquad
 A_j=\tau_{j,0},\quad B_j=\tau_{j,1}.
\end{equation}
The \(A_j,B_j\) are mutable, and \(F,Z\) are inverted frozen variables.
Here is the full exchange matrix in the row convention.
Let
\[
 U_0=\begin{pmatrix}0&2\\-2&0\end{pmatrix},\qquad
 W_0=\begin{pmatrix}-1&0\\2&-1\end{pmatrix},\qquad
 W_1=\begin{pmatrix}-1&0\\1&1\end{pmatrix}.
\]
Form a \(2n\)-by-\(2n\) skew-symmetric matrix \(\widehat B\) in \(2\)-by-\(2\)
blocks.  Its diagonal blocks are \(-U_0\) in positions \(1,\ldots,N\)
and \(\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)\) in
position \(n\).  Its blocks immediately above the diagonal are
\(-W_0\) in positions \(1,\ldots,n-2\) and \(-W_1\) in position \(n-1\).
The blocks below the diagonal are their negative transposes; all
remaining blocks are zero.  The exchange matrix consists of the first
\(2n-2\) rows of \(\widehat B\).
In particular its initial exchanges are
\begin{align}
 A_jA_j'&=A_{j-1}B_j^2+B_{j-1}^2A_{j+1}
                      &&(1\leq j\leq N),\label{IIIp3:gl:exchange-A}\\
 B_jB_j'&=A_j^2B_{j+1}+B_{j-1}A_{j+1}^2
                      &&(1\leq j<N),\label{IIIp3:gl:exchange-B}\\
 B_NB_N'&=A_N^2+B_{N-1}FZ,\label{IIIp3:gl:exchange-last}
\end{align}
where \(A_0=B_0=1\) and \(A_n=F\).
This is the Hankel seed of \cite{IIIp3:GSV} with
\(\varepsilon=(2,0,\ldots,0)\).

\begin{theorem}\label{IIIp3:gl:hankel}
For every field \(k\), the seed \eqref{IIIp3:gl:seed} with the displayed
exchange matrix defines a cluster algebra satisfying
\[
 \A_k=\U_k=R_k,
\]
where both algebras have coefficient ring \(k[F^{\pm1},Z^{\pm1}]\).
The same equality holds over \(\mathbb Z\).
\end{theorem}

\begin{proof}
We establish independence, generation, and regularity.

\smallskip\noindent
\emph{Independence and exchange polynomials.}
The highest moment \(m_{2j-2}\) occurs in \(A_j\) linearly with
coefficient \(A_{j-1}\); the highest moment \(m_{2j-1}\) occurs in
\(B_j\) linearly with coefficient \(B_{j-1}\).
Starting with \(A_1=m_0\), \(B_1=m_1\), these equations recover the
moments through \(m_{2n-3}\).
Then \(F=\tau_{n,0}\) recovers \(m_{2n-2}\), and
\(\tau_{n,1}=F/Z\) recovers \(m_{2n-1}\).
These rational inverses and \eqref{IIIp3:gl:free-moment-model} show that
\eqref{IIIp3:gl:seed} is a transcendence basis of \(\Frac(R_k)\).
The same argument works over \(\mathbb Q\).

The integer matrix \(\widehat B\) has determinant \(1\).
To see this, write \(J_2=\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)\).
Block elimination over \(\mathbb Q\) gives successive diagonal blocks
\[
 -2J_2,\ -\frac32J_2,\ \ldots,\
 -\frac{n}{n-1}J_2,\ \frac1nJ_2.
\]
For an internal block the scalar changes by \(s\mapsto-2-1/s\),
using \(\det W_0=1\); for the last block it changes by
\(s\mapsto1+1/s\), using \(\det W_1=-1\).
Their scalar product is \((-1)^{n-1}\), so the determinant is its square,
namely \(1\).
Full skew-symmetric matrix mutation is a unimodular congruence:
\(\widehat B'=E\widehat B E^{\mathsf T}\), where \(E\) is the identity
except that \(E_{kk}=-1\) and \(E_{ik}=[\widehat b_{ik}]_+\) for \(i\ne k\).
Thus every mutated full matrix has determinant \(1\).
In particular, every mutable row is nonzero.  Its two exchange
monomials have different integer exponent vectors, so their sum is a
nonzero nonunit in the Laurent polynomial ring over every field.

\smallskip\noindent
\emph{The initial neighboring seeds.}
Their new variables have the following expressions in \(R_k\):
\begin{align}
 A_j'&=\tau_{j-1,0}\tau_{j,2}
           -\tau_{j-2,2}\tau_{j+1,0}
                         &&(1\leq j\leq N),\label{IIIp3:gl:neighbor-A}\\
 B_j'&=\tau_{j,-1}\tau_{j+1,1}
           -\tau_{j-1,1}\tau_{j+2,-1}
                         &&(1\leq j<N),\label{IIIp3:gl:neighbor-B}\\
 B_N'&=\tau_{N,-1}.\label{IIIp3:gl:neighbor-last}
\end{align}
We verify these expressions from \eqref{IIIp3:gl:DJ}.
Multiplying the right side of \eqref{IIIp3:gl:neighbor-A} by \(\tau_{j,0}\)
gives
\[
 \tau_{j-1,0}\tau_{j,1}^2+
 \bigl(\tau_{j-1,0}\tau_{j-1,2}
             -\tau_{j,0}\tau_{j-2,2}\bigr)\tau_{j+1,0}
 =A_{j-1}B_j^2+B_{j-1}^2A_{j+1}.
\]
For \eqref{IIIp3:gl:neighbor-B}, multiplication by \(\tau_{j,1}\) gives
\[
 \tau_{j,0}^2\tau_{j+1,1}
 +\tau_{j-1,1}
   \bigl(\tau_{j+1,-1}\tau_{j+1,1}
                     -\tau_{j,1}\tau_{j+2,-1}\bigr)
 =A_j^2B_{j+1}+B_{j-1}A_{j+1}^2.
\]
At the endpoint, \eqref{IIIp3:gl:DJ} and
\(\tau_{n,-1}=FZ\) give
\(\tau_{N,1}\tau_{N,-1}=A_N^2+B_{N-1}FZ\).
The conventions for \(r=0,-1\) cover \(j=1\) in these formulas.
Negative moments belong to \(R_k\) by backward recurrence.

\smallskip\noindent
\emph{Generation by a sequence of mutations.}
Let \(\sigma\) be the word
\[
 A_1,A_2,\ldots,A_N,B_1,B_2,\ldots,B_N.
\]
For \(0\leq r\leq n-1\), after \(\sigma^r\) the variables in these
positions are
\begin{align}
 A_j(r)&=\tau_{j,2r}\,
                  Z^{\max\{0,2(j+r-n)\}},\label{IIIp3:gl:sweep-A}\\
 B_j(r)&=\tau_{j,2r+1}\,
                  Z^{\max\{0,2(j+r-n)+1\}}.\label{IIIp3:gl:sweep-B}
\end{align}
The submatrix with the \(Z\) column removed returns to its initial
value after each word.  The \(Z\) column at the start of the next word is
\begin{equation}\label{IIIp3:gl:sweep-column}
 b_{A_j,Z}(r)=0,\qquad
 b_{B_j,Z}(r)=\delta_{j,n-r}-\delta_{j,n-r-1}.
\end{equation}
A Kronecker delta is zero when its second index lies outside
\(\{1,\ldots,N\}\).

Here is an entrywise verification of the matrix assertion.  Use
\(e_{A_j},e_{B_j},e_F,e_Z\) for column unit vectors, with
\(e_{A_0}=e_{B_0}=0\) and \(e_{A_n}=e_{B_n}=e_F\).
Set \(k_r=n-r-1\), so \(1\leq k_r\leq N\) during the required
transitions \(0\leq r\leq n-2\).
Before mutation at \(A_j\), its signed row is
\[
 e_{A_{j-1}}+e_{A_{j+1}}-2e_{B_j}.
\]
Indeed, before mutation at \(A_{j-1}\), the pending row of \(A_j\)
has entries \(-1\) at \(A_{j-1}\) and \(2\) at \(B_{j-1}\).
Mutation at \(A_{j-1}\) changes the former to \(1\) and subtracts \(2\)
from the latter.  Earlier \(A\)-mutations have no entry connecting
them to that pending row.  This proves the row formula by induction
on \(j\), including the frozen column \(F\) at \(j=N\).

After all \(A\)-mutations, the row of \(B_j\) is
\[
 -e_{B_{j-1}}+e_{B_{j+1}}
   +2e_{A_{j-1}}-2e_{A_j}
   +(\delta_{j,k_r+1}-\delta_{j,k_r})e_Z.
\]
During the subsequent \(B\)-mutations, mutation at \(B_{j-1}\)
changes the entry at \(B_{j-1}\) to \(1\), cancels the entry
\(2e_{A_{j-1}}\), and subtracts
\(\delta_{j-1,k_r}e_Z\).
Since \(\delta_{j-1,k_r}=\delta_{j,k_r+1}\), the signed row immediately
before mutation at \(B_j\) is
\[
 e_{B_{j-1}}+e_{B_{j+1}}
       -2e_{A_j}-\delta_{j,k_r}e_Z.
\]
After this mutation its \(Z\) entry is \(\delta_{j,k_r}\);
the following mutation at \(B_{j+1}\) subtracts
\(\delta_{j+1,k_r}\).  The final entry is therefore
\(\delta_{j,k_r}-\delta_{j,k_r-1}\), which is
\eqref{IIIp3:gl:sweep-column} for \(r+1\).
For the other columns, a completed \(B_j\)-mutation restores
\[
 -e_{A_{j-1}}+e_{A_{j+1}}+2e_{B_{j-1}}-2e_{B_j}
\]
as the row of \(A_j\).
The row of \(B_j\), after mutation at \(B_{j+1}\), is restored to
\[
 -e_{B_{j-1}}+e_{B_{j+1}}+2e_{A_j}-2e_{A_{j+1}}
 \quad(j<N).
\]
At \(j=N\) the latter row has
\(-e_{B_{N-1}}+2e_{A_N}-e_F\).
These are precisely the initial rows.  This proves the full extended
matrix assertion.

The exchanges furnished by these rows are
\begin{align*}
 A_j(r)A_j(r+1)
   &=B_j(r)^2+A_{j-1}(r+1)A_{j+1}(r),\\
 B_j(r)B_j(r+1)
   &=Z^{\delta_{j,n-r-1}}A_j(r+1)^2
                  +B_{j-1}(r+1)B_{j+1}(r),
\end{align*}
where the boundary values are \(A_0=B_0=1\) and \(A_n=B_n=F\).
Identity \eqref{IIIp3:gl:DJ} proves \eqref{IIIp3:gl:sweep-A}--\eqref{IIIp3:gl:sweep-B}
by induction.  The powers of \(Z\) match because, for the integer
\(t=j+r-n\),
\begin{align*}
 \max(0,2t)+\max(0,2t+2)&=2\max(0,2t+1),\\
 \max(0,2t+1)+\max(0,2t+3)
   &=2\max(0,2t+2)+\delta_{t,-1}.
\end{align*}
The neighboring products have these same total exponents;
\eqref{IIIp3:gl:full-Hankel} supplies the boundary \(F\).
For \(j=1\), the successive seeds contain
\[
 m_0,m_1,m_2,m_3,\ldots,m_{2n-2},Zm_{2n-1}.
\]
The frozen variable \(Z\) is a unit, so all \(2n\) moments belong to
\(\A_k\).  Since \(\tau_{n,0}=F\) and \(\tau_{n,1}=F/Z\) are units
there, \eqref{IIIp3:gl:free-moment-model} gives \(R_k\subseteq\A_k\).

\smallskip\noindent
\emph{Regularity and the upper algebra.}
We use the following algebraic version of the regularity argument in
\cite{IIIp3:GSV}.  Suppose that a cluster algebra \(\A\) lies in the fraction
field of a normal UFD \(R\), that its frozen variables are units of
\(R\), and that \(R\subseteq\A\).  Suppose also that the initial mutable
variables and their individual first mutations belong to \(R\), and
that every exchange polynomial is a nonunit binomial in the
corresponding Laurent ring.  Then
\begin{equation}\label{IIIp3:gl:normality-claim}
 \A=\U=R.
\end{equation}
Here and below the Laurent rings use the given field as constants,
or use \(\mathbb Z\) in the integral version.

To prove the claim, first let a Laurent unit in the variables of any
seed belong to \(R\).  All its mutable exponents are nonnegative.
In fact, if the exponent of a mutable \(z_i\) were \(-d<0\),
writing \(z_i=P_i/z_i'\) would express this unit in the adjacent
Laurent ring as a Laurent unit divided by \(P_i^d\).
This contradicts the Laurent phenomenon \cite{IIIp3:FZ1} and \(R\subseteq\A\):
a nonunit cannot divide a unit in a Laurent polynomial ring.

It follows that every cluster variable belonging to \(R\) is
irreducible in \(R\).  It is a nonunit, since otherwise its inverse
would contradict the preceding observation.  If \(z_i=fg\) in \(R\),
then \(f,g\in\A\) are units in the Laurent ring of the seed containing
\(z_i\).  Their mutable exponent vectors are nonnegative and add to
the \(i\)-th unit vector.  One factor therefore contains only frozen
variables and a constant unit, and is a unit of \(R\).
Distinct initial mutable variables are not associates: otherwise
their ratio would be a regular Laurent unit with a negative mutable
exponent.  An initial variable \(x_i\) is also coprime to its first
mutation \(x_i'\).  Otherwise irreducibility would make them
associates, whereas
\[
 \frac{x_i'}{x_i}=\frac{(x_i')^2}{P_i}
\]
cannot belong to the adjacent Laurent ring.

Let \(x_1,\ldots,x_\ell\) be the initial mutable variables.  The open sets
\[
 D(x_1\cdots x_\ell),\qquad
 D\!\left(x_i'\prod_{j\ne i}x_j\right)\quad(1\leq i\leq\ell)
\]
meet every height-one prime of \(R\).  Indeed, a height-one prime
outside the first set is generated by one of the irreducible \(x_i\);
coprimality puts it in the \(i\)-th neighboring open set.
Every element of \(\U\) lies in the Laurent rings of these seeds, and
therefore in \(R_{\mathfrak p}\) for every height-one prime
\(\mathfrak p\).  Normality gives
\[
 R=\bigcap_{\operatorname{ht}\mathfrak p=1}R_{\mathfrak p}.
\]
Thus \(\U\subseteq R\), and
\(R\subseteq\A\subseteq\U\) proves \eqref{IIIp3:gl:normality-claim}.

Apply this claim to \eqref{IIIp3:gl:R}.  The ring is a normal UFD;
generation has just been proved, the first neighboring variables are
regular by \eqref{IIIp3:gl:neighbor-A}--\eqref{IIIp3:gl:neighbor-last}, and the
exchange-polynomial condition follows from \(\det\widehat B=1\).
This proves the theorem over \(k\).  All determinant and matrix
identities are integral, and the same UFD argument applies to
\(R_{\mathbb Z}\); it proves the integral statement as well.
\end{proof}

\subsection{Determinant subgroups and frozen roots}

Let \(H\leq\F_q^\times\), set \(h=|H|\), \(d=(q-1)/h\), and put
\[
 G_H=\{g\in\GL_n(\F_q):\det g\in H\},\qquad E=D_M^h.
\]
The identity \eqref{IIIp3:gl:characteristic} becomes
\[
 (-1)^na_0=E^d.
\]

\begin{theorem}\label{IIIp3:gl:subgroups}
On the same Moore and Hankel open set,
\begin{equation}\label{IIIp3:gl:subgroup-ring}
 k[x,y]^{G_H}[(D_M^{q-1}F)^{-1}]
 =k[E^{\pm1},a_1,\ldots,a_{n-1},
              m_0,\ldots,m_{n-1},F^{-1}].
\end{equation}
This ring is the cluster algebra and the upper cluster algebra obtained
from \eqref{IIIp3:gl:seed} by replacing the frozen unit \(Z\) with \(W=E^{-1}\)
and multiplying its exchange-matrix column by \(d\), so that \(Z=W^d\).
The resulting morphism to \eqref{IIIp3:gl:quotient-scheme} is finite
\'etale of degree \(d\).  In particular \(H=\{1\}\) gives
\(\SL_n(\F_q)\), with \(d=q-1\).
\end{theorem}

\begin{proof}
Under \(g\in G\), the element \(E\) is multiplied by \((\det g)^h\).
Its stabilizer in \(G\) is exactly \(G_H\), since the \(h\)-th roots
of unity in \(\F_q^\times\) form its subgroup \(H\).
The Galois correspondence used in Proposition~\ref{IIIp3:gl:moore-ring}
therefore gives
\[
 k(x)^{G_H}=k(E,a_1,\ldots,a_{n-1}).
\]
These \(n\) generators are algebraically independent, by transcendence
degree. Each \(x_j\) satisfies the monic equation \(L(x_j)=0\) over
\[
 k[E^{\pm1},a_1,\ldots,a_{n-1}].
\]
Moreover, \(D_M^{-1}=D_M^{q-2}/E^d\), so
\(k[x,D_M^{-1}]\) is integral over this normal ring.
The same integrality argument and the same invariant \(u_i\)-coordinate
change as before prove \eqref{IIIp3:gl:subgroup-ring}.
The determinant root in the invariant field is also described in
\cite[Proposition~2.2]{IIIp3:CWfields}.

Algebraically the ring on the right is
\begin{equation}\label{IIIp3:gl:root-base-change}
 R_k'=R_k\otimes_{k[Z^{\pm1}]}k[W^{\pm1}],
 \qquad Z\longmapsto W^d.
\end{equation}
It is a domain: substituting \(a_0=(-1)^nW^{-d}\) in \eqref{IIIp3:gl:R}
exhibits it as a localization of a polynomial ring over
\(k[W^{\pm1}]\).
The fraction field in \eqref{IIIp3:gl:root-base-change} is finite over
\(\Frac(R_k)\), so it still has transcendence degree \(2n\).
The \(2n\) initial variables with \(W\) in place of \(Z\) generate it,
since their field contains \(Z=W^d\) and all the old seed variables.
They are therefore algebraically independent, giving the rational function field
\[
 k(A_1,B_1,\ldots,A_N,B_N,F,W).
\]
Multiplication of the frozen column by the positive integer \(d\)
commutes with every matrix mutation, since
\([db]_+=d[b]_+\).
Inductively, every new mutable variable is exactly the image of the
corresponding old variable under \(Z=W^d\).
Theorem~\ref{IIIp3:gl:hankel} then shows that these variables and
\(F^{\pm1},W^{\pm1}\) generate \(R_k'\).  All of them belong to that
ring, so the new cluster algebra is \(R_k'\).

The equality for upper cluster algebras follows directly from their
Laurent rings.  The polynomial \(W^d-Z\) is irreducible over
\(k(A_1,B_1,\ldots,A_N,B_N,F,Z)\), by Eisenstein at \(Z\) over the
polynomial ring in \(Z\) with the other seed variables as coefficient
field.  Hence \(1,W,\ldots,W^{d-1}\) is a basis of the common fraction
field extension.  If \(L_t\) denotes the old Laurent ring of a seed,
its new Laurent ring is
\[
 L_t'=\bigoplus_{j=0}^{d-1}W^jL_t.
\]
Expansion in this common basis is unique.  Thus belonging to every
\(L_t'\) is equivalent to having all expansion coefficients in every
\(L_t\), and
\[
 \bigcap_tL_t'
 =\bigoplus_{j=0}^{d-1}W^j\!\left(\bigcap_tL_t\right)
 =\bigoplus_{j=0}^{d-1}W^jR_k=R_k'.
\]
Finally, \eqref{IIIp3:gl:root-base-change} is free of rank \(d\), and the
derivative \(dW^{d-1}\) of \(W^d-Z\) is a unit: \(W\) is a unit and
\(d\mid(q-1)\).  This proves that the covering is finite \'etale.
\end{proof}

\begin{remark}\label{IIIp3:gl:rank-one}
For \(n=1\), the same open quotient has coordinate ring
\(k[F^{\pm1},Z^{\pm1}]\) and a seed of rank zero.
The determinant-subgroup construction replaces \(Z\) by \(W^d\)
exactly as above.  For \(q=2\), \(\GL_n(\F_q)=\SL_n(\F_q)\) and
the determinant covering has degree \(1\).
\end{remark}

\endgroup

\clearpage
\part{Cluster structures on norm charts of type \texorpdfstring{II$_1$}{II1} unprojections}
\begingroup
\let\theorem\ClusterFourtheorem
\let\endtheorem\endClusterFourtheorem
\let\proposition\ClusterFourproposition
\let\endproposition\endClusterFourproposition
\let\lemma\ClusterFourlemma
\let\endlemma\endClusterFourlemma
\let\corollary\ClusterFourcorollary
\let\endcorollary\endClusterFourcorollary
\let\definition\ClusterFourdefinition
\let\enddefinition\endClusterFourdefinition
\let\problem\ClusterFourproblem
\let\endproblem\endClusterFourproblem
\let\example\ClusterFourexample
\let\endexample\endClusterFourexample
\let\remark\ClusterFourremark
\let\endremark\endClusterFourremark
\let\Spec\ClusterFourSpec
\let\Frac\ClusterFourFrac
\let\Hom\ClusterFourHom
\let\Skew\ClusterFourSkew
\let\GL\ClusterFourGL
\let\Q\ClusterFourQ
\let\C\ClusterFourC
\let\A\ClusterFourA
\let\Up\ClusterFourUp
\let\un\ClusterFourun
\let\TT\ClusterFourTT
\lstset{language=Python,basicstyle=\ttfamily\footnotesize,
  columns=fullflexible,keepspaces=true,showstringspaces=false,upquote=true,
  breaklines=true,breakatwhitespace=false,frame=single,
  rulecolor=\color{black!25},xleftmargin=0.5em,xrightmargin=0.5em,
  commentstyle=\color{black!65},aboveskip=0.8em,belowskip=0.8em}
\ClusterPartContents{cpart4}

\section{Introduction}

Unprojection constructs a new ring from a codimension-one subscheme of a
Gorenstein scheme. Type II unprojection allows a nonnormal centre. Reid's
description of its key variety uses the parametrization
$y_i=x_i\tau$, $z=\tau^2$ and the resulting two-row determinantal
relations \cite[\S9.5]{IIIp4:Reid}. These formats arose in explicit birational
geometry; Papadakis discusses their relation to the elliptic involutions
on Fano hypersurfaces in \cite[\S4.2]{IIIp4:Pap06}. Papadakis defined type II
unprojection as an algebra generated by an inverse ideal in the generic
case, proved its Gorenstein property, and defined the corresponding
specialized constructions by base change \cite[Definition 2.2 and
\S3]{IIIp4:Pap06}. His later paper gives the skew-symmetric and symmetric
matrix format for type II$_1$ \cite[\S2]{IIIp4:Pap08}. We use this format with
all its matrix coefficients independent and with arbitrary size $n\ge2$.

The basic local operation is elimination of these independent
coefficients. The centre is cut out by the minors of
\[
\begin{pmatrix}
Y_1&\cdots&Y_n&zX_1&\cdots&zX_n\\
X_1&\cdots&X_n&Y_1&\cdots&Y_n
\end{pmatrix}.
\]
Inverting the minor $Y_1^2-zX_1^2$ restores the original ring from its
unprojection ring. In each defining equation, this minor is the
coefficient of one independent symmetric-matrix entry. Eliminating these
entries leaves all the skew-symmetric matrix entries free. One further
symmetric-matrix entry supplies a cylinder coordinate. This last
coordinate is part of the original parameter space.

Cylinders over affine surfaces of the form $x^m z=y^2-1$ occur in
Danielewski's examples for the cancellation problem; their history is
recalled in \cite[Introduction]{IIIp4:MJP}. Russell's explicit isomorphism
between the cylinders for $m=1$ and $m=2$ is recorded in
\cite[Remark 3.1]{IIIp4:SY} and derived again in \cite[\S5.1]{IIIp4:MJP}.
Moser-Jauslin and Poloni also construct explicit cylinder isomorphisms
for more general Danielewski surfaces \cite{IIIp4:MJP}. We use Russell's
formulas with an invertible parameter $w$ in place of $1$. The resulting
isomorphism carries $x^2z=y^2-w$ to $xv=u^2-w$ and fixes $x,w$.
Its formulas involve only $2^{-1}$ and $w^{-1}$, so they apply to the
entire norm principal open. Section~\ref{IIIp4:sec:cylinder} verifies both
composites in the coordinate rings.

Fomin and Zelevinsky introduced ordinary cluster algebras through
binomial exchange relations \cite{IIIp4:FZ}. The relation $xv=u^2+q$ is the
rank-one example with frozen variables $u,q,s$, of which $q$ is inverted.
The other factors are supplied by the coordinate-ring theorem of Geiss,
Leclerc and Schr\"oer \cite[Theorem 3.3]{IIIp4:GLS}. For $n\ge4$, the type $D_n$
unipotent radical associated with an $A_{n-1}$ Levi subgroup is the full
space of skew-symmetric matrices. The cited theorem gives an ordinary
cluster algebra equal to its full coordinate ring, with polynomial
frozen variables. We identify this group explicitly and give the
descent from the complex field in the cited theorem to an arbitrary
field of characteristic zero. The quantum coordinate rings of
skew-symmetric matrices have also been studied by Zhang and Tang
\cite{IIIp4:ZT}; the ordinary structures used here come from \cite{IIIp4:GLS}.

Unprojection and cluster formats already meet in the work of Coughlan
and Ducat on Fano threefolds \cite{IIIp4:CD}. Their rank-two formats carry
type I Gorenstein projections and multiple unprojection structures
\cite[\S\S1.2.4, 4.2.1]{IIIp4:CD}. Ducat discusses further connections
with Mori flips and diptych varieties in \cite{IIIp4:Ducat}. The present
calculation concerns the specified norm principal opens in the generic
type II$_1$ format. It combines the centre-complement property of
unprojection, elementary coefficient elimination, Russell's
isomorphism, and the full-coordinate-ring theorem of \cite{IIIp4:GLS}.
The product presentation and the coordinate maps are given in
Theorem~\ref{IIIp4:thm:main}. Polarization provides a cover by at most
$n(n+1)/2$ such opens. Questions about their transition maps and
specialized coefficients are stated in Section~\ref{IIIp4:sec:problems}.

\section{The generic type \texorpdfstring{II$_1$}{II1} format}\label{IIIp4:sec:format}

Let $k$ be a field of characteristic zero and let $n\ge2$. All variables
in the following list are algebraically independent over $k$:
\[
z,\quad X_i,Y_i\ (1\le i\le n),\quad
a_{ij}^{\nu}\ (i<j),\quad b_{ij}^{\nu}\ (i\le j),
\qquad 1\le\nu\le n-1.
\]
Write $S$ for their polynomial ring. Let $A^{\nu}$ be the skew-symmetric
matrix with upper-triangular entries $a_{ij}^{\nu}$, and let $B^{\nu}$
be the symmetric matrix with entries $b_{ij}^{\nu}$ for $i\le j$.
With $X,Y$ viewed as column vectors, set
\begin{align}
F_{ij}&=X_iY_j-X_jY_i &&(i<j),\label{IIIp4:eq:F}\\
G_{ij}&=Y_iY_j-zX_iX_j &&(i\le j),\label{IIIp4:eq:G}\\
f_{\nu}&=X^tA^{\nu}Y+Y^tB^{\nu}Y-zX^tB^{\nu}X\notag\\
&=\sum_{i<j}a_{ij}^{\nu}F_{ij}
  +\sum_i b_{ii}^{\nu}G_{ii}
  +2\sum_{i<j}b_{ij}^{\nu}G_{ij}.\label{IIIp4:eq:incidence}
\end{align}
Here a superscript $t$ denotes matrix transpose. Define
\begin{equation}\label{IIIp4:eq:R-I}
R=S/(f_1,\ldots,f_{n-1}),\qquad
I=(F_{ij},G_{ij})R,\qquad N=G_{11}.
\end{equation}
Images of polynomial variables in quotients retain their names.
For a ring $T$ and an element $h$, write $T_h=T[h^{-1}]$ and
$D_T(h)=\{\mathfrak p\in\Spec T:h\notin\mathfrak p\}$.
For an ideal $J\subset T$, write
$V_T(J)=\{\mathfrak p\in\Spec T:J\subset\mathfrak p\}$.

The ideal $I$ is the ideal of all two-by-two minors of the matrix in the
introduction: minors within its first block are $-F_{ij}$, those within
its second block are $zF_{ij}$, and the cross-block minors are $G_{ij}$,
with $G_{ji}=G_{ij}$. This is Papadakis's generic complete-intersection
type II$_1$ format \cite[\S2]{IIIp4:Pap08}.

\begin{lemma}[Coefficient elimination]\label{IIIp4:lem:eliminate}
Let $S^{\circ}$ be the polynomial ring obtained from $S$ by omitting
$b_{11}^{1},\ldots,b_{11}^{n-1}$. Then
\begin{equation}\label{IIIp4:eq:eliminate}
R_N\cong S^{\circ}_N.
\end{equation}
The isomorphism fixes all generators of $S^{\circ}$ and sends
$b_{11}^{\nu}$ to $-h_{\nu}/N$, where
\begin{equation}\label{IIIp4:eq:hnu}
h_{\nu}=\sum_{i<j}a_{ij}^{\nu}F_{ij}
       +\sum_{i=2}^n b_{ii}^{\nu}G_{ii}
       +2\sum_{i<j}b_{ij}^{\nu}G_{ij}.
\end{equation}
\end{lemma}

\begin{proof}
Equation~\eqref{IIIp4:eq:incidence} reads
$f_{\nu}=Nb_{11}^{\nu}+h_{\nu}$, and every $h_{\nu}$ belongs to
$S^{\circ}$. Substitution $b_{11}^{\nu}\mapsto-h_{\nu}/N$ therefore
defines a homomorphism $R_N\to S^{\circ}_N$. Inclusion of the remaining
variables defines a homomorphism in the other direction. Their composite
on $S^{\circ}_N$ fixes every generator. In $R_N$, the relation
$Nb_{11}^{\nu}+h_{\nu}=0$ implies
$b_{11}^{\nu}=-h_{\nu}/N$, so the other composite fixes the omitted
generators as well. Thus both composites are identities.
\end{proof}

We next specify the unprojection ring and its relation to the generic
construction. Over $\Q$, the generic complete-intersection ring in
\cite[\S3.1]{IIIp4:Pap06} is a normal domain. The correspondence with the
coefficients above can be seen directly. If
$c_i=(Y_i,X_i)^t$ and $d_i=(zX_i,Y_i)^t$, a general linear combination
of all their minors has the form
\[
\sum_{i<j}(-\lambda_{ij}+z\mu_{ij})F_{ij}
 +\sum_i\gamma_{ii}G_{ii}
 +\sum_{i<j}(\gamma_{ij}+\gamma_{ji})G_{ij}.
\]
Replace these coefficients by
\[
a_{ij}=-\lambda_{ij}+z\mu_{ij},\quad
b_{ii}=\gamma_{ii},\quad
b_{ij}=(\gamma_{ij}+\gamma_{ji})/2,
\]
and retain $r_{ij}=\mu_{ij}$ and $e_{ij}=\gamma_{ji}$ for $i<j$.
The inverse transformation is
\[
\lambda_{ij}=zr_{ij}-a_{ij},\quad \mu_{ij}=r_{ij},\quad
\gamma_{ij}=2b_{ij}-e_{ij},\quad
\gamma_{ji}=e_{ij},\quad \gamma_{ii}=b_{ii}.
\]
Applying it to each of the $n-1$ equations expresses the all-minor
generic ring as a polynomial extension of $R_{\Q}$, the ring
\eqref{IIIp4:eq:R-I} over $\Q$. In particular, $R_{\Q}$ is a domain.
Lemma~\ref{IIIp4:lem:eliminate} shows that $(R_{\Q})_N$ is nonzero, so
$N\ne0$ in $R_{\Q}$. The inclusion $R_{\Q}\hookrightarrow(R_{\Q})_N$ and
Lemma~\ref{IIIp4:lem:eliminate}, tensored with $k$, give an inclusion
\[
R=R_{\Q}\otimes_{\Q}k\ \hookrightarrow\ S^{\circ}_N.
\]
Tensoring preserves the inclusion because a field extension is flat.
The ring on the right is a localization of a polynomial ring over $k$,
and is a domain. Thus $R$ is a domain. Also $N\ne0$, as is seen in
$S^{\circ}_N$.

\begin{definition}\label{IIIp4:def:unprojection}
The generic type II$_1$ unprojection ring of the datum
\eqref{IIIp4:eq:R-I} is
\begin{equation}\label{IIIp4:eq:unprojection}
\un=R[I^{-1}]\subset\Frac R,
\qquad
I^{-1}=\{h\in\Frac R:hI\subset R\}.
\end{equation}
\end{definition}

This agrees with the generic construction of
\cite[Definition 2.2]{IIIp4:Pap06} in the independent-coefficient format
of \cite{IIIp4:Pap08}. The agreement also commutes with the field extension
$\Q\subset k$. Here are the module details. For a nonzero ideal $J$ in
a domain $T$, multiplication identifies $J^{-1}$ with $\Hom_T(J,T)$.
Indeed, choose $0\ne d\in J$. If $\varphi:J\to T$ is $T$-linear,
then $d\varphi(e)=e\varphi(d)$ for all $e\in J$, so
$\varphi(e)=(\varphi(d)/d)e$. This proves surjectivity, and injectivity
follows by evaluating at $d$. In a Noetherian ring, $J$ has a finite
presentation. Applying $\Hom(-,T)$ to that presentation and then a flat
base change shows that $\Hom_T(J,T)$ commutes with flat base change:
both sides are the kernel of the same map between finite free modules
after tensoring. Polynomial extensions and field extensions are flat.
Consequently the redundant coefficient variables above add just a
polynomial factor to the inverse ideal and its generated algebra.
Writing $\un_{\Q}$ for the ring \eqref{IIIp4:eq:unprojection} over $\Q$, we have
\[
\un_{\Q}\otimes_{\Q}k=R[I^{-1}].
\]
For this last equality the rings embed in
$\Frac(R_{\Q})\otimes_{\Q}k
=(R_{\Q}\setminus\{0\})^{-1}R\subset\Frac R$; the images of the
inverse ideals generate the same subalgebra.

\begin{lemma}[The complement of the centre]\label{IIIp4:lem:offcentre}
For every nonzero $h\in I$, the inclusion $R\subset\un$ induces
$\un_h=R_h$ inside $\Frac R$.
\end{lemma}

\begin{proof}
If $g\in I^{-1}$, then $gh\in R$, so $g=(gh)/h\in R_h$.
Every generator of $\un$ therefore belongs to $R_h$. This gives
$\un_h\subset R_h$ after localization; the reverse inclusion follows
from $R\subset\un$.
\end{proof}

For a construction obtained from the generic one by base change, the
same identity holds on the corresponding principal open after base
change: localization commutes with tensor products. This uses the
base-change definition in \cite[Definition 3.1]{IIIp4:Pap06}.

\section{Russell's isomorphism with an invertible parameter}
\label{IIIp4:sec:cylinder}

The following is the relative form of Russell's cylinder formulas
\cite[Remark 3.1]{IIIp4:SY}; see also \cite[\S5.1]{IIIp4:MJP}.

\begin{proposition}\label{IIIp4:prop:cylinder}
Let $K$ be a commutative ring in which $2$ is invertible. There is an
isomorphism of $K[w^{\pm1},x]$-algebras
\begin{equation}\label{IIIp4:eq:cylinder}
\frac{K[w^{\pm1},x,y,z,t]}{(x^2z-y^2+w)}
\ \cong\
\frac{K[w^{\pm1},x,u,v,s]}{(xv-u^2+w)}.
\end{equation}
The coordinates $u,v,s$ of the right-hand presentation are given in
the left-hand ring by
\begin{align}
u&=y+xt,\notag\\
v&=xz+2yt+xt^2,\label{IIIp4:eq:forward}\\
s&=-\frac{yz+3yt^2+3xzt+xt^3}{2w}.\notag
\end{align}
The inverse coordinate expressions are
\begin{align}
t&=\frac{uv}{2w}+xs,\notag\\
y&=u-xt,\label{IIIp4:eq:inverse}\\
z&=t^2-\frac{v^2}{w}-2us.\notag
\end{align}
\end{proposition}

\begin{proof}
Denote the left and right rings by $L$ and $T$, respectively.
Multiplication by $x$ is injective in both rings. To see this for $L$,
regard its relation as the monic polynomial $y^2-x^2z-w$ in $y$.
It makes $L$ free with basis $1,y$ over $K[w^{\pm1},x,z,t]$.
Multiplication by the indeterminate $x$ is injective in this polynomial
ring and hence in its free module $L$. The monic polynomial
$u^2-xv-w$ gives the corresponding proof for $T$ over
$K[w^{\pm1},x,v,s]$.

Let $U,V,S$ denote the expressions in \eqref{IIIp4:eq:forward} and set
$H=yz+3yt^2+3xzt+xt^3$. In $L$, the equality $y^2=w+x^2z$ gives
\[
U^2-w=(y+xt)^2-w=x(xz+2yt+xt^2)=xV.
\]
Thus these expressions define a homomorphism $T\to L$. Expanding the
product gives
\begin{align}
UV&=xyz+2y^2t+3xyt^2+x^2zt+x^2t^3\notag\\
  &=2wt+xH,\notag
\end{align}
and consequently
\begin{equation}\label{IIIp4:eq:aux}
2wt-UV=2wxS.
\end{equation}

In $T$, put
\[
T_0=\frac{uv}{2w}+xs,\qquad
Y_0=u-xT_0,\qquad
Z_0=T_0^2-\frac{v^2}{w}-2us.
\]
Since $u^2=w+xv$, we have
\begin{equation}\label{IIIp4:eq:reverseaux}
v-2uT_0=v-\frac{u^2v}{w}-2uxs
       =-x\left(\frac{v^2}{w}+2us\right).
\end{equation}
It follows that
\[
Y_0^2-w=x(v-2uT_0)+x^2T_0^2=x^2Z_0.
\]
The expressions \eqref{IIIp4:eq:inverse} therefore define a homomorphism
$L\to T$.

Substituting \eqref{IIIp4:eq:forward} in $T_0$, equation~\eqref{IIIp4:eq:aux}
gives $T_0=t$. It then gives $Y_0=y$. The relation just proved implies
$x^2Z_0=Y_0^2-w=y^2-w=x^2z$; injectivity of multiplication by $x^2$
gives $Z_0=z$. The resulting endomorphism of $L$ fixes every generator.

For the other composite, $Y_0+xT_0=u$, and
\begin{align*}
xZ_0+2Y_0T_0+xT_0^2
 &=2uT_0-\frac{xv^2}{w}-2xus\\
 &=\frac{(u^2-xv)v}{w}=v.
\end{align*}
Let $S_0$ be the image of the last expression in
\eqref{IIIp4:eq:forward} after substituting $Y_0,Z_0,T_0$. Applying
\eqref{IIIp4:eq:aux} to these expressions yields
$2wT_0-uv=2wxS_0$. The definition of $T_0$ gives
$2wT_0-uv=2wxs$. As $2w$ is a unit and multiplication by $x$ is
injective, $S_0=s$. This composite also fixes every generator.
\end{proof}

The coordinate expressions lie in the displayed rings: their only
denominators are powers of $2$ and $w$. In particular, they define maps
at points with $x=0$ or $z=0$. In the cluster presentation we put
\begin{equation}\label{IIIp4:eq:q}
q=-w,
\end{equation}
so that the binomial exchange relation is $xv=u^2+q$.

\section{The ordinary cluster factors}\label{IIIp4:sec:cluster}

\subsection{Coefficient convention and the rank-one factor}

We use ordinary cluster algebras of geometric type, with specified
frozen variables allowed to remain polynomial. More precisely, a seed
consists of an algebraically independent tuple $(z_1,\ldots,z_m)$ and
an integer $m\times r$ matrix $\widetilde B=(b_{ij})$ whose leading
$r\times r$ block is skew-symmetrizable. The first $r$ variables are
mutable; the remaining ones are frozen. A specified subset of the
frozen variables is inverted in the coefficient ring. For a mutable
index $j$, mutation replaces $z_j$ by $z_j'$ with
\begin{equation}\label{IIIp4:eq:mutation}
z_jz_j'=\prod_{b_{ij}>0}z_i^{b_{ij}}
       +\prod_{b_{ij}<0}z_i^{-b_{ij}},
\end{equation}
where an empty product is $1$. The matrix changes by
\[
b'_{i\ell}=\begin{cases}
-b_{i\ell},&i=j\text{ or }\ell=j,\\
b_{i\ell}+[b_{ij}]_+[b_{j\ell}]_+
             -[-b_{ij}]_+[-b_{j\ell}]_+,&\text{otherwise},
\end{cases}
\qquad [a]_+=\max(a,0).
\]
The ordinary cluster algebra is the subalgebra of the rational function
field generated by all variables obtained by mutation, the frozen
variables, and the specified frozen inverses. These are the usual
exchange rules \cite{IIIp4:FZ}; the choice of coefficient ring is part of
our convention.

\begin{proposition}\label{IIIp4:prop:rankone}
Let $k$ be any field, let $C=k[u,s,q^{\pm1}]$, and let
$P=u^2+q$. The seed with mutable variable $x$, frozen variables
$u,q,s$, and extended exchange column
\begin{equation}\label{IIIp4:eq:rankoneseed}
\widetilde B=(0,2,-1,0)^t
\quad\text{in the row order }(x,u,q,s)
\end{equation}
defines the ordinary cluster algebra
\begin{equation}\label{IIIp4:eq:rankone}
\A_1=C[x,P/x]\cong C[x,v]/(xv-u^2-q).
\end{equation}
As a $C$-module it has basis
\begin{equation}\label{IIIp4:eq:basis}
1,\quad x^i\ (i\ge1),\quad v^j\ (j\ge1).
\end{equation}
With the same coefficient convention, its upper cluster algebra is
\begin{equation}\label{IIIp4:eq:upperone}
\Up_1=C[x^{\pm1}]\cap C[v^{\pm1}]=\A_1
\end{equation}
inside $\Frac(C)(x)$.
\end{proposition}

\begin{proof}
The first mutation is $xv=P$. The next mutation changes the signs of
the column again and gives $vx'=P$, hence $x'=x$. These are the only
two mutable variables, so the generated algebra is $C[x,P/x]$.

Consider the surjective homomorphism
$C[X,V]/(XV-P)\to C[x,P/x]$ which sends $X$ to $x$ and $V$ to $P/x$.
Repeatedly replacing $XV$ by $P$ expresses every residue class as
\begin{equation}\label{IIIp4:eq:normalform}
c_0+\sum_{i\ge1}c_iX^i+\sum_{j\ge1}d_jV^j,
\qquad c_i,d_j\in C,
\end{equation}
with finite sums. Its image is the Laurent polynomial
\[
c_0+\sum_{i\ge1}c_ix^i+\sum_{j\ge1}d_jP^jx^{-j}.
\]
If it is zero, uniqueness of Laurent coefficients gives $c_i=0$ for
every $i$ and $d_jP^j=0$ for every $j$. Since $C$ is a domain and
$P\ne0$, each $d_j$ is zero. The map is injective, and
\eqref{IIIp4:eq:normalform} is unique. This proves both
\eqref{IIIp4:eq:rankone} and \eqref{IIIp4:eq:basis}.

To compute the intersection, write
$f=\sum_i c_ix^i\in C[x^{\pm1}]$. Replacing $x$ by $P/v$ gives
$f=\sum_i c_iP^iv^{-i}$ in $\Frac(C)[v^{\pm1}]$. The exponents
$-i$ are distinct, so $f\in C[v^{\pm1}]$ precisely when
$c_iP^i\in C$ for every $i$. For $i\ge0$ this is automatic. For
$i=-j<0$, it says $c_{-j}\in P^jC$. Thus every element of the
intersection has the form \eqref{IIIp4:eq:normalform} with $X=x,V=v$,
and conversely each such element belongs to both Laurent rings.
This proves \eqref{IIIp4:eq:upperone}.
\end{proof}

The term rank one refers to the mutable part of the seed. The basis
\eqref{IIIp4:eq:basis} is the normal-form basis for this single-relation
ring. In all subsequent uses, $u,s$ are polynomial frozen variables
and $q$ is an invertible frozen variable.

\subsection{Full skew-symmetric matrix coordinate rings}

Let $\Skew_n$ be the affine space of $n\times n$ skew-symmetric
matrices over a field of characteristic zero. Its coordinate ring is
$k[a_{ij}:i<j]$. We recall the precise form of the existing cluster
structure needed here.

\begin{proposition}[Consequence of Geiss--Leclerc--Schr\"oer]
\label{IIIp4:prop:skew}
For $n\ge4$ and any field $k$ of characteristic zero,
$k[\Skew_n]$ admits an ordinary cluster algebra structure with
$n(n-3)/2$ mutable variables and $n$ polynomial frozen variables.
For $n=2,3$ we choose the structure in which every coordinate $a_{ij}$
is frozen.
\end{proposition}

\begin{proof}
Use the split root system $D_n$, with positive roots
$e_i-e_j,e_i+e_j$ for $i<j$ and simple roots
\[
\alpha_i=e_i-e_{i+1}\quad(1\le i\le n-1),\qquad
\alpha_n=e_{n-1}+e_n.
\]
The $e_i$ here are the standard basis vectors in its Euclidean root
space. Let $J=\{\alpha_1,\ldots,\alpha_{n-1}\}$, let $w_J$ be
the longest element in its $A_{n-1}$ Weyl group, and let $w_0$ be
the longest element of $D_n$. Set $w=w_0w_J$. Since $w_J$ reverses
the order of the $e_i$, it sends all positive difference roots to
negative roots and preserves positivity of the sum roots. The element
$w_0$ interchanges positive and negative roots. Hence
\begin{equation}\label{IIIp4:eq:inversions}
\{\alpha>0:w(\alpha)<0\}
=\{e_i+e_j:i<j\}.
\end{equation}

Let $G$ be the split simply connected group of type $D_n$, and let
$N_+$ and $N_-$ be its positive and negative maximal unipotent
subgroups. In the convention of \cite{IIIp4:GLS},
\[
N(w)=N_+\cap w^{-1}N_-w.
\]
By \cite[Lemma 17.1]{IIIp4:GLS}, this is the unipotent radical of the
parabolic subgroup with Levi root system $J$. It can also be identified
in matrices. Write $I_n$ for the identity matrix of size $n$. For
\[
Q_0=\begin{pmatrix}0&I_n\\ I_n&0\end{pmatrix},\qquad
h(A)=\begin{pmatrix}I_n&A\\0&I_n\end{pmatrix},
\]
one has
\[
h(A)^tQ_0h(A)=\begin{pmatrix}0&I_n\\I_n&A+A^t\end{pmatrix}.
\]
Thus $h(A)$ preserves $Q_0$ exactly when $A^t=-A$, and
$h(A)h(B)=h(A+B)$. These matrices form the unipotent radical
stabilizing the first isotropic $n$-plane. Their root subgroups are
exactly those in \eqref{IIIp4:eq:inversions}; they give
$N(w)\cong\Skew_n$. The central isogeny from the simply connected
split group to the orthogonal group restricts to an isomorphism on
this radical, as is also seen from the same root-subgroup coordinates.

Over $\C$, \cite[Theorem 3.3]{IIIp4:GLS} identifies the ordinary cluster
algebra for $N(w)$ with $\C[N(w)]$. Its frozen generators remain
polynomial in this statement. For a reduced word of $w$, there are
$\ell(w)$ seed variables, where $\ell(w)$ is its Coxeter length,
and one frozen variable for each simple reflection in the support of
$w$, the set of simple reflections occurring in a reduced word
\cite[\S\S2.4, 2.6]{IIIp4:GLS}.
By \eqref{IIIp4:eq:inversions}, $\ell(w)=n(n-1)/2$. Its support is all
of $D_n$. Indeed, the inversion root $e_1+e_2$ has expansion
\[
e_1+e_2=\alpha_1+2\alpha_2+\cdots+2\alpha_{n-2}
            +\alpha_{n-1}+\alpha_n.
\]
Every coefficient is positive. If $w$ lay in a proper standard
parabolic subgroup, its inversion roots would lie in the span of the
corresponding proper set of simple roots, contradicting this
expansion. The number of mutable variables is therefore
$n(n-1)/2-n=n(n-3)/2$.

We give the field-of-definition argument. Choose the split Chevalley
model over $\Q$. The initial generalized minors in the GLS seed are
matrix coefficients in highest-weight representations
\cite[\S7.1, Proposition 7.2]{IIIp4:GLS}. These representations, their
highest-weight vectors and the standard Weyl representatives can be
chosen over $\Q$. In a weight basis, the root-subgroup matrices are
finite exponentials of rational nilpotent matrices, and the Weyl
representatives come from the rational matrices
$\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)$ in
the simple $\mathrm{SL}_2$ subgroups. The minors and their restrictions
to $\Skew_n$ are consequently polynomials over $\Q$. Their algebraic
independence follows from the complex seed, and their exchange matrix
has integer entries.

Every variable obtained by mutation is a rational function in
$\Q(a_{ij}:i<j)$. The complex coordinate-ring theorem makes it a
polynomial in $\C[a_{ij}:i<j]$. The identity
\begin{equation}\label{IIIp4:eq:descentintersection}
\Q(a_{ij})\cap\C[a_{ij}]=\Q[a_{ij}]
\end{equation}
now gives polynomiality over $\Q$. To check this identity, write the
rational function as $f/g$ with $f,g\in\Q[a_{ij}]$ and $g\ne0$.
Polynomiality over $\C$ says that the class of $f$ in
$\Q[a_{ij}]/(g)$ becomes zero after tensoring with $\C$.
Faithful flatness of $\C/\Q$ makes that class zero already, so
$f\in g\Q[a_{ij}]$.

Let $A_{\Q}$ be the $\Q$-subalgebra generated by these cluster
variables and the polynomial frozen variables. Flatness embeds
$A_{\Q}\otimes_{\Q}\C$ in $\C[a_{ij}]$, and its image is the
complex cluster algebra. By the cited theorem this image is the whole
coordinate ring. Applying faithful flatness to the vector-space
quotient $\Q[a_{ij}]/A_{\Q}$ yields
$A_{\Q}=\Q[a_{ij}]$. Tensoring with $k$ gives
$k\otimes_{\Q}A_{\Q}=k[a_{ij}]$, with the same rational seed
and integer exchange rules. The inclusion of the polynomial ring on
the initial seed into $\Q[a_{ij}]$ also stays injective after the
flat extension to $k$, so the initial seed remains algebraically
independent. This proves the claim for every
characteristic-zero field.

For $n=2,3$, an independent tuple of frozen variables with no mutable
columns generates its polynomial ring, which gives the stated choice.
\end{proof}

\subsection{Independent products}

\begin{lemma}\label{IIIp4:lem:product}
Suppose ordinary cluster algebras over $k$ use mutually disjoint sets
of independent seed variables. Their tensor product over $k$, together
with a polynomial ring in further independent frozen variables, is an
ordinary cluster algebra. Its mutable rank is the sum of the mutable
ranks of the factors.
\end{lemma}

\begin{proof}
Place the extended exchange matrices in disjoint blocks, with all
cross-block entries zero, and add zero rows for the further frozen
variables. Matrix mutation preserves the zero cross-block entries:
each correction term in the mutation formula contains a cross-block
entry whenever its row and column belong to different blocks.
Equation~\eqref{IIIp4:eq:mutation} for a variable in one block therefore
involves only that block. Any mutation sequence restricts independently
to each block, and every variable of a factor is obtained by mutating
in that block alone. Thus the total generated algebra is the algebra
generated by the separate factors and the additional frozen variables.

The natural map from their tensor product into the rational function
field in all seed variables is injective. Each factor embeds in a
rational function field on its own variables; tensoring these
inclusions over a field preserves injectivity. For a finite tensor
expression in the rational function fields, clear a denominator in
each separate variable set. The resulting polynomial expression
embeds in the polynomial ring on the disjoint union of the variables.
This proves injectivity of the latter tensor-product map as well.
The generated algebra is consequently the asserted tensor product.
The mutable columns are exactly the union of those of its blocks.
\end{proof}

\section{The norm charts and their finite cover}\label{IIIp4:sec:main}

Define the following set of free coordinates:
\begin{equation}\label{IIIp4:eq:Tset}
\TT=\{X_i,Y_i:2\le i\le n\}
\ \cup\
\{b_{ij}^{\nu}: i\le j,\ (i,j)\ne(1,1),\
             (\nu,i,j)\ne(1,1,2)\}.
\end{equation}
The superscript $\nu$ ranges from $1$ to $n-1$ as before. For each
$\nu$, let $\Skew_n^{(\nu)}$ be the copy of $\Skew_n$ with
coordinates $a_{ij}^{\nu}$.

\begin{theorem}\label{IIIp4:thm:main}
Let $k$ have characteristic zero, let $n\ge2$, and let $\un$ be the
generic independent-coefficient type II$_1$ unprojection ring of
Definition~\ref{IIIp4:def:unprojection}. There is a $k$-algebra isomorphism
\begin{equation}\label{IIIp4:eq:main}
\un_N\ \cong\
k[\TT]\otimes_k
\left(\bigotimes_{\nu=1}^{n-1}k[\Skew_n^{(\nu)}]\right)
\otimes_k
\frac{k[q^{\pm1},u,s,x,v]}{(xv-u^2-q)},
\qquad q=-N.
\end{equation}
The isomorphism fixes the skew coefficients and the variables in
$\TT$. It gives an ordinary cluster algebra structure on the entire
ring $\un_N$. The variables in $\TT$ and the frozen variables of
the skew factors are polynomial frozen variables; in the rank-one
factor $u,s$ are polynomial and $q$ is invertible. With the choices
in Proposition~\ref{IIIp4:prop:skew}, its mutable rank is
\begin{equation}\label{IIIp4:eq:rank}
1+(n-1)\frac{n(n-3)}2\quad(n\ge4),
\end{equation}
and is $1$ for $n=2,3$.
\end{theorem}

\begin{proof}
By Lemmas~\ref{IIIp4:lem:offcentre} and \ref{IIIp4:lem:eliminate},
$\un_N=R_N\cong S^{\circ}_N$. In this polynomial localization take
\[
x=X_1,\qquad y=Y_1,\qquad t=b_{12}^{1}.
\]
The variable $t$ exists since $n\ge2$. All the entries in $\TT$ and
all the $a_{ij}^{\nu}$ are independent of $x,y,z,t$, and
$N=y^2-x^2z$. Consequently
\begin{align*}
S^{\circ}_N
&=k[\TT,a_{ij}^{\nu}:i<j]\otimes_k
         k[x,y,z,t,(y^2-x^2z)^{-1}]\\
&\cong k[\TT,a_{ij}^{\nu}:i<j]\otimes_k
         \frac{k[w^{\pm1},x,y,z,t]}{(x^2z-y^2+w)}.
\end{align*}
The second isomorphism introduces $w=y^2-x^2z$ and its inverse;
eliminating $w$ is its inverse. Apply
Proposition~\ref{IIIp4:prop:cylinder} and then $q=-w$. This gives
\eqref{IIIp4:eq:main}.

More explicitly, the forward coordinate expressions are
\eqref{IIIp4:eq:forward}, with $x=X_1$, $y=Y_1$, $t=b_{12}^{1}$,
$w=N$, and with all remaining free coordinates fixed. Given the
coordinates on the right of \eqref{IIIp4:eq:main}, put $w=-q$ and recover
$t,y,z$ from \eqref{IIIp4:eq:inverse}. Set $X_1=x$, $Y_1=y$ and
$b_{12}^{1}=t$. For each $\nu$ recover the remaining eliminated
entry by $b_{11}^{\nu}=-h_{\nu}/w$, using
\eqref{IIIp4:eq:hnu}. Each defining equation then vanishes, and the two
maps are inverse by Lemma~\ref{IIIp4:lem:eliminate} and
Proposition~\ref{IIIp4:prop:cylinder}. Thus the displayed maps specify the
isomorphism on every generator of $R_N=\un_N$.

Proposition~\ref{IIIp4:prop:rankone} supplies the last factor's ordinary
cluster structure. Proposition~\ref{IIIp4:prop:skew} supplies the structures
on the full skew factors. Applying Lemma~\ref{IIIp4:lem:product} and
freezing the coordinates of $k[\TT]$ proves the ordinary cluster
algebra assertion. Its mutable rank is one plus the ranks of the
$n-1$ skew factors, giving \eqref{IIIp4:eq:rank} and the stated small sizes.
\end{proof}

For reference, the free polynomial factor has
\[
|\TT|=(2n-2)+(n-1)\left(\frac{n(n+1)}2-1\right)-1
       =\frac{n^3+n-4}{2}
\]
variables. The product in \eqref{IIIp4:eq:main} has dimension
$n^3-n^2+n+2$, equal to that of the polynomial localization in
Lemma~\ref{IIIp4:lem:eliminate}.

\begin{theorem}\label{IIIp4:thm:cover}
In $R$, put
\begin{align}
N_i&=Y_i^2-zX_i^2 &&(1\le i\le n),\notag\\
N^+_{ij}&=(Y_i+Y_j)^2-z(X_i+X_j)^2 &&(1\le i<j\le n).
\label{IIIp4:eq:norms}
\end{align}
Let $\pi:\Spec\un\to\Spec R$ be the morphism induced by inclusion.
Then
\begin{equation}\label{IIIp4:eq:cover}
\pi^{-1}(\Spec R\setminus V_R(I))
=\bigcup_i D_{\un}(N_i)\ \cup\
 \bigcup_{i<j}D_{\un}(N^+_{ij}).
\end{equation}
Each open in this cover has a coordinate ring of the form
\eqref{IIIp4:eq:main}, after an invertible linear change of the $X,Y$
coordinates and the matrix coefficients. In particular, each admits
the ordinary cluster structure of Theorem~\ref{IIIp4:thm:main}.
\end{theorem}

\begin{proof}
Let $J_N$ be the ideal generated by all the elements in
\eqref{IIIp4:eq:norms}. The identity
\begin{equation}\label{IIIp4:eq:polarization}
N^+_{ij}-N_i-N_j=2G_{ij}
\end{equation}
shows that $J_N=(G_{ij}:i\le j)$, because $2$ is a unit. Direct
expansion gives
\begin{equation}\label{IIIp4:eq:square}
F_{ij}^2=X_i^2G_{jj}+X_j^2G_{ii}-2X_iX_jG_{ij}.
\end{equation}
Indeed, after substituting \eqref{IIIp4:eq:G}, the two terms in
$zX_i^2X_j^2$ cancel the last such term, and the remaining expression
is $X_i^2Y_j^2+X_j^2Y_i^2-2X_iX_jY_iY_j$.
Thus $J_N\subset I\subset\sqrt{J_N}$, which gives
$\sqrt I=\sqrt{J_N}$. The same inclusions hold in $\un$ because
\eqref{IIIp4:eq:polarization} and \eqref{IIIp4:eq:square} are polynomial
identities. Taking complements of the corresponding closed sets
proves \eqref{IIIp4:eq:cover}.

For the chart assertion let $e_1,\ldots,e_n$ be the standard column
vectors of $k^n$, and let $\ell$ be either a row vector $e_i^t$
or $e_i^t+e_j^t$. Choose $M\in\GL_n(k)$ with first row $\ell$.
Such a matrix is obtained from a permutation matrix, followed, in
the second case, by adding the appropriate row to its first row.
Make the changes
\begin{equation}\label{IIIp4:eq:congruence}
X'=MX,\qquad Y'=MY,\qquad
A^{\prime\nu}=M^{-t}A^{\nu}M^{-1},\qquad
B^{\prime\nu}=M^{-t}B^{\nu}M^{-1}.
\end{equation}
Congruence preserves skew-symmetry and symmetry. Each transformation
is an invertible linear transformation of its coordinate space, so
the transformed entries are independent variables. Substitution gives
\[
X^tA^{\nu}Y+Y^tB^{\nu}Y-zX^tB^{\nu}X
=X'^tA^{\prime\nu}Y'+Y'^tB^{\prime\nu}Y'
  -zX'^tB^{\prime\nu}X'.
\]
Thus the incidence equations retain exactly their generic format,
and the substitutions induce an automorphism of $R$.
The first transformed norm is
$(Y'_1)^2-z(X'_1)^2=(\ell Y)^2-z(\ell X)^2=N_{\ell}$,
where $N_{\ell}$ is the chosen element of \eqref{IIIp4:eq:norms}.
The automorphism sends $N$ to $N_{\ell}$, so $N_{\ell}\ne0$.
It belongs to $I$ by \eqref{IIIp4:eq:polarization}. Lemma~\ref{IIIp4:lem:offcentre}
gives $\un_{N_{\ell}}=R_{N_{\ell}}$. In this ring, use the primed
coordinates and repeat Lemma~\ref{IIIp4:lem:eliminate}, choosing
$b_{12}^{\prime1}$ as the cylinder coordinate. The proof of
Theorem~\ref{IIIp4:thm:main} then applies verbatim to these explicitly
transformed equations.
\end{proof}

\begin{remark}\label{IIIp4:rem:basechange}
The identities \eqref{IIIp4:eq:polarization} and \eqref{IIIp4:eq:square} prove
the same radical-ideal equality after every base change over
$\mathbb Z[1/2]$. In each new ring they give the two ideal inclusions
directly. For the independent-coefficient format, coefficient
elimination and the cylinder formulas apply over any base ring where
$2$ is invertible, on each norm principal open. The ordinary
cluster structures of Theorems~\ref{IIIp4:thm:main} and \ref{IIIp4:thm:cover}
use the characteristic-zero skew factors and the independent
coefficients specified in Section~\ref{IIIp4:sec:format}.
\end{remark}

\section{Examples and questions}\label{IIIp4:sec:problems}

\begin{example}[Size two]\label{IIIp4:ex:n2}
For $n=2$ the single equation is
\begin{align*}
0={}&a_{12}^{1}(X_1Y_2-X_2Y_1)
  +b_{11}^{1}(Y_1^2-zX_1^2)\\
 &+2b_{12}^{1}(Y_1Y_2-zX_1X_2)
  +b_{22}^{1}(Y_2^2-zX_2^2).
\end{align*}
Take $t=b_{12}^{1}$ and $N=Y_1^2-zX_1^2$. Formula~\eqref{IIIp4:eq:main}
becomes
\[
\un_N\cong
k[X_2,Y_2,b_{22}^{1},a_{12}^{1}]
\otimes_k k[q^{\pm1},u,s,x,v]/(xv-u^2-q).
\]
The four coordinates in the first factor are polynomial frozen
variables. The mutable rank is one.
\end{example}

\begin{example}[Mixed norms in the cover]\label{IIIp4:ex:mixed}
In size two, take $z=1$, $X_1=X_2=1$, $Y_1=1$, $Y_2=-1$, and
set all incidence coefficients to zero. The defining equation then
holds, while
\[
N_1=N_2=0,\qquad F_{12}=-2,\qquad N^+_{12}=-4.
\]
This point lies in the complement of the centre and is covered by
the mixed norm open. It explains the inclusion of the $N^+_{ij}$ in
Theorem~\ref{IIIp4:thm:cover}.
\end{example}

\begin{example}[A boundary point of the rank-one presentation]
\label{IIIp4:ex:boundary}
The point
\[
x=v=0,\qquad u=1,\qquad q=-1,\qquad s=0
\]
belongs to the affine hypersurface in \eqref{IIIp4:eq:rankone}. The two
mutable Laurent opens are $D(x)$ and $D(v)$, and both omit this
point. Under \eqref{IIIp4:eq:inverse} it corresponds to
$w=1$, $x=0$, $y=1$, $z=0$, $t=0$. Thus the full affine cluster
presentation in Theorem~\ref{IIIp4:thm:main} includes points where both
$X_1$ and $z$ vanish.
\end{example}

The transition maps of the norm-open cover are given by
\eqref{IIIp4:eq:congruence}, coefficient elimination, and the two cylinder
formulas. Their relation to seed mutation leads to the following
questions.

\begin{problem}\label{IIIp4:prob:transition}
For which pairs of the specified norm charts can one choose the
skew-factor seeds so that their transition map, after suitable
localization at frozen variables, is a composition of ordinary seed
mutations, seed relabellings and invertible changes of coefficient
monomials?
\end{problem}

\begin{problem}\label{IIIp4:prob:specialization}
Determine the coefficient specializations of the generic type
II$_1$ format for which its norm principal opens admit ordinary
cluster presentations compatible with specialization. Which of
these presentations retain a cylinder coordinate and the full skew
factors of Theorem~\ref{IIIp4:thm:main}?
\end{problem}

\begin{problem}\label{IIIp4:prob:global}
Determine when the generic type II$_1$ unprojection ring $\un$
admits an ordinary cluster structure whose localizations at the
specified norms recover the structures of Theorem~\ref{IIIp4:thm:cover}.
Determine the analogous question for upper cluster algebras.
\end{problem}

\appendix
\section{Symbolic verification of the coordinate identities}
\label{IIIp4:app:code}

The following SageMath code checks the two hypersurface identities,
the auxiliary identity and both coordinate composites in
Proposition~\ref{IIIp4:prop:cylinder}, followed by
\eqref{IIIp4:eq:polarization} and \eqref{IIIp4:eq:square}. It works with rational
functions in independent variables and tests their exact equality
with zero. All expressions in the cylinder maps have denominators
generated by $2$ and the displayed norm. The proofs above establish
the ring isomorphisms and the cluster statements.

\begin{lstlisting}
# Exact identities for the norm-chart coordinate maps and finite cover.
# Run with: sage TypeII_Norm_Verification.sage
from sage.all import QQ, PolynomialRing

checks = []

def verify(label, expression):
    assert expression == 0, (label, expression)
    checks.append(label)
    print(label + ': 0')

# Source: w = y^2 - x^2*z is invertible.
P = PolynomialRing(QQ, names=('x', 'y', 'z', 't'))
F = P.fraction_field()
x, y, z, t = map(F, P.gens())
w = y*y - x*x*z
u = y + x*t
v = x*z + 2*y*t + x*t*t
H = y*z + 3*y*t*t + 3*x*z*t + x*t*t*t
s = -H/(2*w)
verify('forward relation', x*v - u*u + w)
verify('auxiliary identity', 2*w*t - u*v - 2*w*x*s)
t_back = u*v/(2*w) + x*s
y_back = u - x*t_back
z_back = t_back*t_back - v*v/w - 2*u*s
verify('source composition t', t_back - t)
verify('source composition y', y_back - y)
verify('source composition z', z_back - z)

# Target: w = u^2 - x*v is invertible.
P = PolynomialRing(QQ, names=('x', 'u', 'v', 's'))
F = P.fraction_field()
x, u, v, s = map(F, P.gens())
w = u*u - x*v
t = u*v/(2*w) + x*s
y = u - x*t
z = t*t - v*v/w - 2*u*s
verify('inverse relation', y*y - x*x*z - w)
verify('target composition u', y + x*t - u)
verify('target composition v', x*z + 2*y*t + x*t*t - v)
H = y*z + 3*y*t*t + 3*x*z*t + x*t*t*t
verify('target composition s', -H/(2*w) - s)

# Polynomial identities for each pair i < j.
P = PolynomialRing(QQ, names=('Xi', 'Xj', 'Yi', 'Yj', 'z'))
Xi, Xj, Yi, Yj, z = P.gens()
Ni = Yi*Yi - z*Xi*Xi
Nj = Yj*Yj - z*Xj*Xj
Gij = Yi*Yj - z*Xi*Xj
Fij = Xi*Yj - Xj*Yi
Nij = (Yi + Yj)**2 - z*(Xi + Xj)**2
verify('polarization', Nij - Ni - Nj - 2*Gij)
verify('square identity',
       Fij**2 - Xi**2*Nj - Xj**2*Ni + 2*Xi*Xj*Gij)

assert len(checks) == 11
print('PASS: %d exact identities' % len(checks))
\end{lstlisting}

\begingroup
\raggedright

\endgroup

\endgroup

\par\bigskip
\noindent Zhili College, Tsinghua University, Beijing 100084, China\par
\noindent\textit{Email address:} \href{mailto:tangqy24@mails.tsinghua.edu.cn}{tangqy24@mails.tsinghua.edu.cn}

\end{document}